\documentclass[11pt]{article}
\usepackage[letterpaper,textwidth=6.5in,textheight=9.1in,centering]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,enumitem,microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Hard spheres at high activity in dimension twenty-four},pdfauthor={},bookmarksdepth=2}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{remark}[theorem]{Remark}
\allowdisplaybreaks
\setlist{itemsep=.25\baselineskip,parsep=0pt,topsep=.4\baselineskip}
\makeatletter
\renewcommand*\l@section{\@dottedtocline{1}{0em}{2.45em}}
\makeatother
\title{\vspace{-2.5em}Translation symmetry breaking in a gas of hard spheres in dimension $24$}
\author{\vspace{-2em}}
\date{\vspace{-1em}\large Revised working draft, December 2026}
\AtBeginDocument{%
  \setlength{\abovedisplayskip}{7pt plus 2pt minus 3pt}%
  \setlength{\belowdisplayskip}{7pt plus 2pt minus 3pt}%
  \setlength{\belowdisplayshortskip}{5pt plus 2pt minus 2pt}}
\begin{document}
\maketitle

\begin{abstract}
We propose a proof that a gas of hard spheres in $\mathbb R^{24}$
has a Gibbs state with periodic intensity at every sufficiently high
activity. Its periods form a dilate of the Leech lattice. For spheres
of radius one and activity $e^t$, the dilation is $1+1/t+o(t^{-1})$.
The main geometric ingredient is a local formula for the difference
between the maximum and actual numbers of particles in a periodic box.
It lets us compare fillings with different numbers of particles while
allowing both vacancies and changes of orientation. The argument
also gives the constant term of the pressure as $t\to\infty$ and
covers an interval of densities up to close packing.
\end{abstract}

\section{Crystallization at finite activity}
\label{intro:sec}

Cut a Leech packing along a hyperplane. Rotate one half by an
orthogonal map preserving the half-space and separate the halves
by a vacant slab of width two. The resulting packing still
has maximal asymptotic density. An estimate on density alone
therefore says little about the relative positions of distant
particles. We ask whether, at a fixed finite activity, the
centers of hard spheres can retain a common choice of origin
and orientation throughout space.

\subsection{The model and the result}

Let $d=24$. A packing is a set $X\subset\mathbb R^d$ whose
distinct points are at distance at least two. We write
$\xi=\sum_{x\in X}\delta_x$ for its counting measure.
At activity $z=e^t$ the conditional law in a bounded Borel
set $D$, given the exterior, assigns weight
\[
       \frac{z^n}{n!}\,dx_1\cdots dx_n,\qquad x_i\in D,
\]
to each filling compatible with the hard core, including
exclusions with the exterior. Sum over $n\ge0$ and normalize.
A Gibbs law has these conditional distributions. In particular
every bounded region has positive probability of being empty.

Take the Leech lattice $\Lambda$ with shortest distance two
and covolume one. Its number density is maximal
\cite{localCKMRV}. Let $T$ have a basis of $\Lambda$ as columns.
For $a>0$ put
\[
   D_a=aT[0,1)^d,\qquad
   G_i(a)=2\pi a^{-1}T^{-\mathsf T}e_i,\quad 1\le i\le d .
\]
\begin{theorem}\label{intro:main}
For every sufficiently large $t$ there is a Gibbs law $\mu_t$
whose group of translation symmetries is exactly $a(t)\Lambda$,
where
\[
                      a(t)=1+\frac{1+o(1)}t .
\]
The law is ergodic under this lattice and its intensity has the
same group of periods. The origin may be
chosen so that, for $a=a(t)$,
\begin{equation}\label{intro:fourier}
 \mathbb E_{\mu_t}\int_{D_a}\cos(G_i(a)\cdot x)\,d\xi(x)
           \ge 1-C\exp(-c\sqrt{\log t}),\qquad 1\le i\le d .
\end{equation}
There is also an extremal Gibbs law whose periods are contained
in $a(t)\Lambda$.
\end{theorem}

The volume tends to infinity at fixed $t$. The asymptotic formula
for $a(t)$ describes what happens afterwards as $t$ increases.
The translates of $\mu_t$ indexed by a primitive cell are distinct.
Section~\ref{end:sec} also gives bounds on vacancies and displacements,
and computes the Bragg intensities of the translation average.
Ergodicity under $a(t)\Lambda$ and extremality among all Gibbs laws
are different assertions. We leave open whether an extremal law
can be chosen with every period of $\mu_t$.

By Theorem~\ref{de:thm} one can prescribe any number density
$\rho<1$ sufficiently close to one by choosing the activity.
Then $a=1+(1-\rho)/24+o(1-\rho)$, and the empirical density
equals $\rho$ almost surely in every Gibbs state at that activity.

\subsection{What close packing gives}

There are even repulsive systems in which a Leech lattice
minimizes the energy at each density but the Gibbs law is unique
at every positive activity. G\"obel, Jenssen, Michelen, Pappik,
Perkins and Schiller \cite[Section~1.1.2]{spectral} give the
example with Boltzmann factor $1-e^{-|x|^2}$, using universal
optimality \cite{universal}. For hard spheres the analogous factor
vanishes on an open ball. The resulting inequalities on contact
lengths are essential to the argument below.

B\"or\"oczky, Radchenko and Ramos \cite[Theorem~1.6]{BRR}
proved local stability of near-optimal periodic packings.
Cohen, Cohn and Viazovska \cite[Theorem~4.1]{localCCV} proved
uniqueness at the optimum for isometry-invariant point processes.
We need an estimate for a single packing that can be applied
on one side of a cut. An error proportional to the area of
the cut would overwhelm the cost of a single vacancy.

We use a local density inequality, an idea familiar from the
Kepler problem \cite{HF} and from hard-core lattice gases
\cite{HJ}. Theorem~\ref{thm:localscore} assigns to each point
$x$ a bounded nonnegative function $e_X(x)$ of a fixed
neighborhood. Up to a constant, this function bounds from
above the local discrepancy from the nearest isometric copy
of $\Lambda$. In a period cell $T$ of volume $V$ with $N$
centers it satisfies
\[
    \int_T e_X(x)\,dx=V-N,\qquad
    z^N=e^{tV}\exp\left\{-t\int_T e_X(x)\,dx\right\}.
\]
Thus the pure gas already has a finite-range energy with the
required Euclidean symmetries. There is no need to add an
attractive potential. The difficulty is locality. The
auxiliary function of Cohn, Kumar, Miller, Radchenko and
Viazovska \cite{localCKMRV} has infinite range. We factor
its Fourier contribution as a square and truncate the kernel,
correcting it on each fitted star so that the square still
vanishes on a Leech packing. The linear cost of opening a
contact absorbs the remaining error on nearly perfect patches.
On a cut we keep the terms exchanged between neighboring
cells. Their antisymmetry gives the cancellation in
Section~\ref{vol:cut}.

\subsection{The free volume calculation}

Independently of the multiscale comparison, Theorem~\ref{fv:pressure}
gives the pressure $p(t)$ and the number density $\rho$ in every
stationary Gibbs law with error bounds
\[
 p(t)=t-d\log t+s-d+O(t^{-1/107}\log^2 t),\qquad
 \rho=1-d/t+O(t^{-1-1/214}\log t).
\]
Here $s$ is the entropy per site of the linear inequalities
\[
           2+(b/2)\cdot(u_{x+b}-u_x)\ge0,\qquad
                   x\in\Lambda,\quad b\in\Lambda,\quad |b|=2.
\]
To see the normalization, try centers $(1+1/t)x+u_x/t$.
The inequality makes the projection of the corresponding
center difference on $b/2$ at least two. A change of the
dilation to $1+\alpha/t$ changes the allowance from $2$ to
$2\alpha$, giving a gain $d\log\alpha$ in entropy per site and
a loss $d\alpha$ from the lower site density to leading order.
The optimum is $\alpha=1$. The upper bound in
Section~\ref{fv:sec} recovers this calculation even with
unrestricted neighbors by averaging the available contact
openings over blocks and point group elements.

In Section~\ref{lin:sec} the linear model itself has bounded
mean-square displacement, uniformly in the period after removing
the common translation. But even a very generous fixed bound
on the displacement differences excludes large holes. We show
in \eqref{lin:gap} that for a natural ordered family this costs
a strictly positive amount of pressure at every fixed large $t$.
Thus neither the pressure asymptotics nor the ordered linear
model gives Theorem~\ref{intro:main}.

We use two recent results in the fluctuation estimates. For
convex constraints we use the dimension-free Poincar\'e
inequality of Song and Zhang \cite{lin:sz,lin:bkl}. The small
interactions generated by the replacements can destroy convexity.
Section~\ref{ls:sec} treats the resulting curvature error using
the proof of the logarithmic Sobolev inequality in
\cite{contactLSI}. Section~\ref{reg:sec} applies this estimate
to the contact law. Neither functional inequality is needed
for the local energy or for the pressure asymptotics in
Section~\ref{fv:sec}.

\subsection{How to select an origin}

Consider a large torus with periods $a\ell\Lambda$. Sample the
gas, choose a lattice site uniformly, and translate that site to
the origin. If the distance to the nearest particle is typically
of order $1/t$, the same will be true at every lattice site.
The problem is to select configurations for which this statement
holds while retaining the Gibbs equations in the limit.

A useful allowance is that our selection may cost $o(V)$ in the
logarithm of probability. Indeed a fixed local Gibbs equation can
be tested on order $V$ separated lattice translates. Conditional
on the rest of the configuration the centered errors are
independent and bounded. A fixed nonzero average error therefore
costs order $V$ in the logarithm. Section~\ref{end:sec} uses
this observation for a sequence of tori with dilations converging
to $a(t)$.

To see what must be estimated, consider a vacancy surrounded by
a wide annulus of particles with unambiguous lattice labels.
Filling the hole requires moving many particles, even if the
boundary is almost regular. Moreover, simply forbidding vacancies
would lose pressure. We compare the two integrals at their
common boundary and retain the integral over the old contents
as a weight on the new configuration. We use the method of
the working draft \cite{RD} for parallel rhombic dodecahedra
and the treatment of variable orientations in \cite{OneWell}.
We give the estimates here without assuming the crystallization
claims of either draft.

\paragraph{Two kinds of replacement.}
A physical replacement may change the number of particles and
their neighbors. For the auxiliary procedure we fix the neighbor
graph. Given a unit normal $n$ on an edge, split its exclusion
indicator into a smooth weight supported on
$n\cdot(X_j-X_i)>2$ and its nonnegative remainder. The smooth
weight also cuts off large increments. Mark the edge when the
remainder is selected. Such a mark signifies either a large
increment or a pair in a thin shell.

\paragraph{The contribution of removed defects.}
After a replacement we sum over all possible old interiors.
The first-order term of the logarithm changes a regular
interaction. We represent higher orders by marks and an explicit
shift of the activity. Thus even the term without surviving marks
retains the contribution of defects removed earlier. The exact
identities in Sections~\ref{pass:sec}--\ref{pass:walls} require
an estimate for a single replacement, \eqref{pass:single}.

\paragraph{The comparison at fixed boundary.}
Couple the sample with a regular periodic crystal, then exchange
their interiors by interpolating across the annulus. One output
gives a trial filling for the actual boundary. The other places
the defect in a crystal whose exterior pressure and stress we
can estimate. An arbitrarily small clearance on one contact
could spoil the interpolation. We therefore choose the fraction
exchanged using the clearances of the regular sample and account
for its effect on the Jacobian in Section~\ref{ax:sec}.

\paragraph{The mean placement.}
Pin the particles at the defects and subtract the mean position
at each free site. For the centered fluctuations,
Proposition~\ref{reg:main} gives a supporting inequality for the
log integral. Its linear term in the contact openings must match
the change of volume \emph{exactly}, even for fixed $t$. We
choose the dilation by maximizing the regular pressure.
The resulting identity \eqref{ca:radial} gives the coefficient
in \eqref{vol:full}, as we check in Proposition~\ref{ab:master}.
The remaining loss is quadratic for small strains and linear
for large ones.

\paragraph{Rotations.}
The local orientation may vary across the sample. We need to
choose the normals before knowing which edges are marked.
The Piola identity in Lemma~\ref{fr:piola} controls the deviation
from these normals. To compare the fluctuation integral with
the homogeneous one we add quadratic penalties on averages at
successive scales and vary the rotations of adjacent frames.
The error from isolated defects in \eqref{pm:bulk},
\eqref{pm:stress} and \eqref{cn:pressure} grows more slowly
than any prescribed positive power of their separation.

\subsection{The two inductions}

Why is a single vacancy troublesome? Its original cost is fixed,
yet it may survive to an arbitrarily large scale. At each step
either another defect interferes or the replacement fails a test.
Section~\ref{en:section} counts these alternatives recursively.
At radius $r_i=r_0 B^i$ we need the relative weight of a
replacement to be at most $\exp(-cm_i)$, where $m_i=m_0\tau^i$
and $1<\tau\ll B$. This leaves very little room for errors
that grow with the radius.

In the auxiliary procedure let $L=(\log t)^{1/40}$. A large
increment in an otherwise regular ball of radius $L$ costs at
least $cL^{24}$ by Lemma~\ref{en:ball}. A marked edge with
small increment lies in a shell of thickness $O(t^{-1/4})$
in thermal units, giving a saving of order $\log t=L^{40}$
in the logarithm on separated edges. We take $m_0^a=L^{20}$.
The cost of recording the block averages is at most
$C(L^{.65}r^\eta)^{24}\log^3(2r)$. Starting at
$r_0^a=\lceil L^{N_0}\rceil$, choose $\eta$ so that
$15.6+24\eta N_0<20$ and $B^{24\eta}<\tau$.

In the physical procedure, comparing different graphs costs
at most $C_\nu L^{C_\nu}\sum_b b^\nu N_b$, where $N_b$
counts dyadic boxes of side $b$ near defects, including a
top box. We can take $\nu>0$ so small that $B^\nu<\tau$ and
$L^{C_\nu}(r_0^p)^\nu=o(t\delta^2)$, since $r_0^p$ grows
at most polynomially in $t$ and $\delta=(\log t)^{-A}$.
See \eqref{en:dyadic} for the sum over boxes.

The order of the two inductions matters. Given the physical
factors through the preceding step, Proposition~\ref{cl:aux}
starts the auxiliary estimates at level zero, keeping the
sites fixed. We then choose $a_j$ by maximizing \eqref{ca:def}.
Proposition~\ref{cl:phys} uses that value to estimate the next
physical factor, now allowing the number of sites to vary.
The two pressure bounds follow from \eqref{cl:free} and
\eqref{end:mass}.

\clearpage
\begingroup\small
\tableofcontents
\endgroup
\bigskip
\subsection*{Guide to the main estimates}
The geometry and the pressure asymptotics can be read separately
from the finite-activity argument. For the local energy use
Theorem~\ref{thm:localscore} and Proposition~\ref{prop:localbulk}.
For the constant in the pressure use Theorem~\ref{fv:pressure}.
The finite-activity proof uses the local energy and the fluctuation
bound of Section~\ref{lin:sec}. One can follow its estimates
backwards from the two bounds
\[
  p_j\le p(t)\le p_j+
     C_\nu L^{C_\nu}(R_j^p)^{-d+\nu}
        +C e^{-c m_j^p}+C e^{-c m_{h(j)}^a}.
\]
\begin{itemize}
\item The lower bound counts the complete regular sector
in \eqref{end:mass}. Equation~\eqref{pass:prob} bounds the
probability that a given location was replaced, conditionally
on the result. These two facts transfer order to the gas.
\item The upper bound is Proposition~\ref{cl:phys}. It uses
the single replacement estimate at fixed graph in
Proposition~\ref{cl:aux} and the count of surviving defects in
Proposition~\ref{en:sum}.
\item Both comparisons use Proposition~\ref{ax:exchange} to
move the old interior to a periodic background. The loss is
controlled by the tests in Section~\ref{ax:testsec}.
Proposition~\ref{jo:dom} permits several tests in one integral.
\item Proposition~\ref{ab:master} bounds the resulting entropy
and energy. Its inputs include the volume estimate
\eqref{vol:full}, the centered inequality \eqref{reg:tangent},
the pressure and stress estimates \eqref{pm:bulk} and
\eqref{pm:stress}, and the change of frames in
Proposition~\ref{prop:leech-connection}.
\end{itemize}
\clearpage

\subsection*{Notation for the two replacement procedures}
\pdfbookmark[1]{Notation for the replacement procedures}{notation}

The table collects notation used across sections. Each reference
gives the definition or the estimate for which the quantity is
introduced. Local notation within proofs, especially within
Section~\ref{ls:sec}, is independent of these conventions.

\medskip
\begingroup
\small
\renewcommand{\arraystretch}{1.24}
\noindent\begin{tabular}{@{}p{.22\linewidth}@{\hspace{.025\linewidth}}p{.75\linewidth}@{}}
\hline
\multicolumn{2}{@{}l}{\textit{Geometry and energy}}\\
$P,\ K,\ b,\ n_b$ & Point group of $\Lambda$, number of minimal
steps, one such step, and $n_b=b/2$. A numbering identifies
the neighbors by their steps, as in \eqref{lg:transport}.\\
$\delta,\ D$ & Geometric tolerance $(\log t)^{-A}$ and count
of deficiencies, with the outer collar included in a free box.
See Sections~\ref{lg:section} and \ref{vol:sec}.\\
$Y,\ Z,\ Q_v,\ Q_e$ & Mean placement, reference placement, site
and edge frames in the chosen numbering. The reference
uses only geometric pins, as in Section~\ref{fr:subchoice}.\\
$\psi(w),\ E_a$ & $\min(|w|^2,|w|)$ and its integral on scaled
strain. See Lemma~\ref{fr:piola}. The convolution root
in Section~\ref{sec:local} is separate.\\
$s_e^A,\ s_e$ & Thermal change of bond length from $|Ab|$ or
from $2a$ in \eqref{vol:lin}. In Sections~\ref{pass:sec}
and~\ref{diff:sec} the local variable $s_e$ instead denotes
the projected clearance above two in thermal units.\\
\hline
\multicolumn{2}{@{}l}{\textit{Scales and weights}}\\
$p,\ a$ as superscripts & Physical procedure (particle number
can change) and auxiliary procedure (fixed labels). The scalar
$a$ without a superscript denotes a dilation.\\
$r_i,\ h_i,\ R_i$ & Core radius, cut radius $2\mathcal K r_i$
and outer radius $10^5\mathcal K r_i$ at grade $i$.
See Section~\ref{pass:sec}.\\
$m_i,\ h(i)$ & Cost scale at grade $i$, and auxiliary time
corresponding to physical grade $i$. Physical terms born at
$i$ activate at $h(i)+1$. See \eqref{en:clock}.\\
$L,\ \varepsilon$ & Thermal cap width $(\log t)^{1/40}$ and
tangent wall width $t^{-1/4}$. The geometric test radius
in Section~\ref{lg:section} stays fixed.\\
$A(I),\ W_i,\ T_{i\sigma}$ & Reverse weight of a set of slots,
regular energy from one slot, and positive weight for a recorded
higher order term. See \eqref{pass:gas}--\eqref{pass:coin}.\\
\hline
\multicolumn{2}{@{}l}{\textit{Comparing integrals}}\\
$F,\ \lambda$ & Log integral minimized over linear tilts and
its derivative in a lower allowance. See Proposition~\ref{reg:main}.\\
$F_*,\ \mathcal J$ & Regular comparison log integral and
entropy minus expected energy of a trial, with the activity
convention of Proposition~\ref{ab:master}.\\
$H_j,\ f_j(s),\ p_j$ & Log site weight, regular log integral
per site, and maximum pressure per physical volume at physical
time $j$. See \eqref{ca:def}.\\
$s_j,\ a_j$ & Optimizing dilation parameter and physical
spacing multiplier $1+s_j/t$ in \eqref{ca:match}.\\
\hline
\end{tabular}
\endgroup

\paragraph{Conventions.}
Unless otherwise stated, constants $c,C>0$ may change from
line to line and are independent of $t$, the volume and the
number of replacement steps. Errors $o(1)$ as $t\to\infty$
are uniform in these steps. A material coordinate is a
lattice label, possibly in a local chart only. A physical
coordinate is a particle position. Thermal displacements are
physical displacements multiplied by $t$, so the log activity
per particle in these variables is $t-d\log t$. We count
contact edges once in displacement integrals and use both
orders in the pair sums of Section~\ref{sec:local}.

\clearpage

\section{A local formula for the packing deficit}\label{sec:local}

Throughout this section $d=24$, the minimum allowed distance is $2$,
and $\Lambda$ is the Leech lattice of covolume one.
Let $S=\{a\in\Lambda:|a|=2\}$ and $K=|S|=196560$.
For a packing $X$ set
\[
 b_X(y)=\min\{3,\operatorname{dist}(y,X)\},\qquad
 \Delta_L(X,x)=\min_{\mathcal L}\sup_{y\in B_L(x)}
                   |b_X(y)-b_{\mathcal L}(y)| ,
\]
where $\mathcal L$ ranges over isometric copies of $\Lambda$. The minimum
exists by compactness, since one can take the translation vector in a
rotated fundamental cell relative to $x$. A discrepancy at most
$\delta<1$ matches every point of either set in $B_L(x)$ to a unique
point of the other at distance at most $\delta$. The partner may lie
just outside the ball. Conversely, matches in both directions on
$B_{L+3}(x)$ with error $\delta$ imply $\Delta_L(X,x)\le\delta$.

\begin{theorem}\label{thm:localscore}
For each fixed $L\ge20$ there is a bounded nonnegative Borel function
$e_X(x)$ of the packing in a ball of fixed radius about $x$, invariant
under simultaneous isometries of $X$ and $x$, such that
\begin{equation}\label{eq:localscore}
 e_X(x)\ge c_L\Delta_L(X,x),\qquad
 \int_T e_X(x)\,dx=V-N .
\end{equation}
Here $T$ is any period cell of $X$, of volume $V$ and containing $N$
points modulo periods. For packings $X,Y$ coinciding outside a bounded set,
\begin{equation}\label{eq:localchange}
 \int_{\mathbb R^d}(e_X-e_Y)\,dx=\#(Y\setminus X)-\#(X\setminus Y).
\end{equation}
There is a constant $P>L$ such that, when $\Delta_P(X,x)$ is sufficiently
small,
\begin{equation}\label{eq:localupper}
 e_X(x)\le C_L\Delta_P(X,x).
\end{equation}
\end{theorem}

The sharp linear programming bound involves an auxiliary function of
infinite range. To obtain a local formula we first control how a nearly
perfect patch is determined by its contact lengths. We then truncate a
convolution square, preserving its value on every perfect packing.
The contact estimate will allow us to absorb the error of truncation.

\subsection{Contact lengths and overlapping patches}

We use the kissing number bound, the fact that $S/2$ is a spherical
$11$-design, and the inner products $\{0,\pm1,\pm2,\pm4\}$ on $S$
\cite{localCS,localBG,leechCK,lin:dgs}. Write
$\mathcal G=\{A\in O(d):A\Lambda=\Lambda\}$ for the point group.
It acts transitively on $S$ \cite[Section~1]{leechCK}.

\begin{lemma}\label{star:gen}
The minimal steps generate $\Lambda$. For $u\in S$ the set
$\{a\in S:a\cdot u=2\}$ spans $\mathbb R^d$. For every nonzero
$v\in\mathbb R^d$ the minimal steps with $a\cdot v\ne0$ generate
$\Lambda$ over $\mathbb Z$.
\end{lemma}
\begin{proof}
The generation claim for all steps follows from the kissing bound.
Indeed they span $\mathbb R^d$ by the design property, and a vector $v$
in the Voronoi cell at zero of their integer span satisfies
$|v\cdot a|\le2$ for $a\in S$. If $|v|\ge2$, then $v/|v|$ could be
adjoined to $S/2$ with all new inner products at most $1/2$.
This contradicts the kissing number bound. The cell thus has radius
strictly less than $2$, which also proves the generation assertion
by taking shortest representatives of cosets in $\Lambda$.

Fix $u\in S$. The layer $a\cdot u=2$ is nonempty. Indeed for
uniform $a\in S$ the design identities give
\[
 \mathbb E\big[(a\cdot u)^4-(a\cdot u)^2\big]
 =\frac{3\cdot16^2}{24\cdot26}-\frac{16}{24}
 >\frac{2(4^4-4^2)}K ,
\]
and only the two layers $a\cdot u=\pm2$ can contribute beyond
$a=\pm u$. Interpolate the indicator of $2$ on the seven possible
inner products by a polynomial of degree at most six. Applying the
design identity again shows that $\sum_{a\cdot u=2}aa^{\mathsf T}$
is invariant under the orthogonal group fixing $u$. It is positive
definite, since each summand has positive trace along $u$ and on
$u^\perp$. In particular two neighboring closed stars
$\{0\}\cup S$ and $u+(\{0\}\cup S)$ have an affinely spanning
intersection, which contains the layer and zero.

Finally, if $u\cdot v=0$ with $u\in S$, the spanning assertion
gives $a\in S$ with $a\cdot u=2$ and $a\cdot v\ne0$. Then
$a$ and $u-a$ are minimal steps, both nonorthogonal to $v$,
and their sum is $u$. This proves the last claim.
\end{proof}

Fix a small $h>0$ with $2+h<\sqrt6$. Write
\[
 g(X,U)=\max\bigl(\{ |p-q|-2:p,q\in X\cap U,\ 2\le |p-q|\le 2+h\}
                  \cup\{0\}\bigr).
\]
We decrease $h$ below when necessary. All uses of $g$ are on bounded
sets. The star at $p$ consists of $p$ and its neighbors within
$2+h$. With exactly $K$ such neighbors, let $Q_p S$ be a best
fit of $S$ to their vectors from $p$ in squared error,
minimizing over orthogonal maps and bijections. If $g_p$ is the largest
gap $|q-p|-2$ in this star, each fitted vector has error at most $C g_p$.
Indeed distinct normalized directions have inner product at most
$1/2+Cg_p$ by the cosine rule. The Lipschitz stability theorem of
B\"or\"oczky and Glazyrin \cite[Theorem~4]{localBG} gives such a fit,
and also rules out more than $K$ neighbors. Use a slightly larger
positive tolerance and take a limit by compactness if $g_p=0$.
Minimizing the sum of squared errors increases the maximum by at
most a factor $\sqrt K$. For $h$ small the fitted set is unique. Two
matchings with small error differ by an orthogonal symmetry of $S$,
since the finitely many permutations not preserving its Gram matrix
are separated from exact fits by compactness. For a fixed matching
the optimum is unique by polar decomposition, as the cross-moment
matrix is close, up to rotation, to the invertible matrix
$\sum_{a\in S}aa^{\mathsf T}$. Thus $Q_p$ is determined modulo the
point group of $\Lambda$, by generation. In particular the fitted
lattice is measurable and covariant under isometries.

We give one propagation estimate for both fixed and growing patches.
Choose $\eta>0$ sufficiently small compared with $h$ and call a
center $p$ regular here if $\Delta_{10}(X,p)\le\eta$. Its star
then consists of the center and the $K$ labeled nearest neighbors.
The same chart labels the entire star of any such neighbor $q$.
Indeed the matching error in a difference is at most $2\eta$,
and $2+2\eta<2+h<\sqrt6-2\eta$. In these labels both fitted
rotations can be taken with the original matching by the finite
permutation argument. Their affine maps, each sending its center
exactly to the true position, differ by at most $C(g_p+g_q)$ on
the common star. Its affine span and the finite list of overlaps
therefore give
\[
 \min_{A\in\mathcal G}\|Q_q A-Q_p\|\le C(g_p+g_q).
\]

\begin{lemma}\label{lem:localcharts}
There are constants $c_0,C$ with the following property. Suppose
$p\in X$, $r\ge10$, and every center in $B_{r+c_0}(p)$ is regular
with star gaps at most $G$. If $r^2G$ is sufficiently small, $X$
matches $p+Q_p\Lambda$ in both directions in $B_r(p)$ to error
at most $Cr^2G$, and
\begin{equation}\label{eq:localpropagate}
 \min_{A\in\mathcal G}\|Q_q A-Q_p\|\le CrG
 \qquad(q\in X\cap B_r(p)).
\end{equation}
Consequently for each fixed $l\ge10$ there are $m>l$ and
$\delta_*>0$ such that
\begin{equation}\label{eq:fixedgaps}
 \Delta_m(X,x)\le\delta_*
 \quad\Longrightarrow\quad
 \Delta_l(X,x)\le C_l g(X,B_m(x)).
\end{equation}
In the latter case one rigid motion fits the original labels
in $B_{l+3}(x)$ and their star rotations, modulo $\mathcal G$,
to the same order.
\end{lemma}
\begin{proof}
For each lattice vector of length at most five fix a word of
minimal steps representing it, using Lemma~\ref{star:gen}.
A lattice site within $r+3$ of the origin can be reached in
$O(r)$ steps staying within $r+c_0-2$. Indeed divide the segment
into pieces of length at most one and round the division points
to lattice sites. The covering radius is less than two, so the
fixed words suffice, with a uniform bound on their excursions.

Start at $p$ with frame $Q_p$. At each step take the actual
neighbor specified by the current frame and align its frame as
above. After $j$ steps the frame error relative to $Q_p$ is at
most $CjG$, and summing the step errors gives position error
at most $Cj^2G$. Inductively this is less than one, so the
path stays in the tested ball. Separation makes the endpoint
unique for its label and distinct for distinct labels. Every
center in $B_r(p)$ occurs, since its distance to some constructed
center is at most the covering radius plus $Cr^2G$, strictly
less than two. This also gives \eqref{eq:localpropagate}.

For \eqref{eq:fixedgaps} take a matched center $p$ within two of
$x$, $r=l+6$ and $m>r+c_0+15$. With $\delta_*$ small the hypotheses
hold with $G=g(X,B_m(x))\le2\delta_*$. The fitted frame at $p$
differs from the original one by $O(\delta_*)$ after a symmetry.
On this fixed ball separation therefore identifies the constructed
labels with the original ones. The margin of three gives the
claim for truncated distance functions.
\end{proof}

\subsection{The sharp auxiliary function}

Use the Fourier transform with kernel $\exp(-2\pi i x\cdot\xi)$.
Let $f$ be the real radial Schwartz function of Cohn, Kumar,
Miller, Radchenko and Viazovska \cite[Section~4]{localCKMRV}.
Identifying a radial function with its radial profile, we have
\begin{align}
 & f(0)=\widehat f(0)=1,\qquad \widehat f\ge0,\qquad
   f(r)\le0\quad(r\ge2),\nonumber\\
 & \{r\ge2:f(r)=0\}=\{\sqrt{2n}: n=2,3,\ldots\},\qquad
 f'(2)=-\frac{1}{16380}=-\frac d{2K}.\label{eq:magiclocal}
\end{align}
The zeros beyond two are double. In particular the coefficient
of the gap for each \emph{ordered} contact is $d/(2K)$.
If $T$ is a period cell then, with $T^*$ denoting the reciprocal
lattice, Poisson summation gives the exact formula
\begin{equation}\label{eq:localLP}
 V-N =
 \sum_{p\in X\bmod T}\sum_{q\in X\setminus\{p\}} -f(p-q)
 +\frac1V\sum_{k\in T^*}\widehat f(k)
  \left|\sum_{p\in X\bmod T}e^{-2\pi i k\cdot p}
                    -V\mathbf 1_{\{k=0\}}\right|^2 .
\end{equation}
The first sum includes periodic images. In particular for each
$\epsilon>0$ one may choose $h$ so that the right side dominates
$(1-\epsilon)d/(2K)$ times the sum of the gaps in $[0,h]$
over ordered pairs.

\begin{lemma}\label{lem:localsqrt}
There is a real radial Schwartz function $\psi$ with
$\int\psi=1$, $\psi*\psi=f$, and
$\sum_{p\in\mathcal L}\psi(x-p)=1$ for every isometric copy
$\mathcal L$ of $\Lambda$.
\end{lemma}

\begin{proof}
For $r>\sqrt2$, equation (4.2) and the argument following (4.4)
of \cite{localCKMRV} give
\[
 \widehat f(r)=\sin^2(\pi r^2/2)F(r^2),\qquad
 F(s)=\int_0^\infty B(t)e^{-\pi st}\,dt \quad(s>2),
\]
where $B$ is nonnegative and not identically zero. On $r\le\sqrt2$
strict positivity follows from the same paper, equation (4.5) and
the positive term preceding it, with $\widehat f(\sqrt2)=1/156$.
Define $\widehat\psi$ by the positive square root on $r<2$ and by
$-\sin(\pi r^2/2)\sqrt{F(r^2)}$ on $r>\sqrt2$. These formulas agree
on the overlap. The decreasing function $F$ decays faster than
any power, by sampling at odd integers where $F(s)=\widehat f(\sqrt s)$.
Each $|F^{(j)}(s)|/F(s)$ is bounded for $s\ge3$, since it is
$\pi^j$ times the moment of $t^j$ under the normalized integrand
and this moment decreases under further exponential tilting.
Thus all derivatives of $\sqrt F$ decay faster than any power.
This proves the Schwartz assertion. Poisson summation on the
self-dual lattice gives the last identity because $\widehat\psi$
vanishes on the nonzero dual vectors.
\end{proof}

Write $H_X(x)=\sum_{p\in X}\psi(x-p)-1$. We claim
\begin{equation}\label{eq:localzero}
 H_X\equiv0 \quad\Longleftrightarrow\quad X\text{ is an isometric copy of }\Lambda.
\end{equation}
The following argument uses the integrality observation in
\cite[Lemma~3.3 and Theorem~4.1]{localCCV}. If $H_X=0$ then
$\sum_{q\in X}f(x-q)=1$ by convolution. Evaluating at every $p\in X$
forces all pair distances squared to be even by \eqref{eq:magiclocal}.
Also $X$ has number density one. Indeed the integral of
$\sum_{p\in X}\psi(x-p)$ over a cube of side $s\ge1$ differs from
its count by $O(s^{d-1})$, by separation and rapid decay.
After translating one point to zero, the group generated by $X$
is even integral by polarization. It is discrete by the positive
lower bound on nonzero squared norms, and has full rank by the
density. Its covolume is at least one by integrality and at most
one by density. It cannot contain a vector $v$ of length $\sqrt2$,
since then $X$ and $X+v$ would be disjoint subsets of this lattice,
both of density one. Thus the generated lattice itself is a
packing of number density one. Periodic uniqueness
\cite[Theorem~1.1]{localCKMRV} identifies it as a copy of $\Lambda$.
A missing lattice site $y$ would have
$\sum_{q\in X} f(y-q)=0$, a contradiction.
The converse follows from Lemma~\ref{lem:localsqrt}.

For every $m,\delta>0$ there exist $M<\infty$ and $a>0$ such that
\begin{equation}\label{eq:localcompact}
 \Delta_m(X,y)\ge\delta
       \quad\Longrightarrow\quad \int_{B_M(y)} H_X^2\ge a.
\end{equation}
Otherwise translate $y$ to zero and pass to a local limit of packings
with the integrals on growing balls tending to zero. Local compactness
follows by applying the compactness theorem for bounded equicontinuous
families to the truncated distance functions. Any limit is the
truncated distance to its zero set, by taking limits of nearest points
wherever the limiting value is below three. Separation and the
Schwartz tails give local uniform convergence of the sums defining
$H_X$. The discrepancy on a fixed ball is continuous under this
convergence of truncated distances, by the triangle inequality.
The limit would contradict \eqref{eq:localzero}.

\subsection{Truncation and redistribution}

Fix $l=L$ and take the constants $m,\delta_*$ from
Lemma~\ref{lem:localcharts}. All constants below are uniform for
large $R$, until we fix $R$ at the end of the proof.
Choose a smooth radial cutoff equal to one on $B_{1/2}(0)$
and supported in $B_1(0)$, and let $s_R$ be its dilation to
radius $R$ times $\psi$. Choose a nonnegative smooth radial
probability density $w$ supported in $B_3(0)$ and positive on
$B_2(0)$. At a point with a fitted star use the kernel
\begin{equation}\label{eq:localpsi}
 \psi_p(x)=s_R(x-p)+
 \frac{w(x-p)}{\sum_{v\in Q_p\Lambda} w(x-p-v)}
 \left(1-\sum_{v\in Q_p\Lambda}s_R(x-p-v)\right).
\end{equation}
At other points use $s_R(x-p)+(1-\int s_R)w(x-p)$.
The denominator in \eqref{eq:localpsi} is bounded away from zero
by the covering radius. The translates of this kernel by $Q_p\Lambda$
sum to one by construction, so its integral is one by covolume one.
The other formula has integral one directly. For a perfect packing
all the kernels are translates of the same fitted kernel and sum to one.

For every $n$, the difference of $\psi_p(p+\cdot)$ from $\psi$
is $O_n(R^{-n})$ in any fixed Schwartz seminorm, also with one
derivative in the fitted rotation when present. To verify this,
replace the parenthesis in \eqref{eq:localpsi} by the lattice sum
of $\psi-s_R$, using Lemma~\ref{lem:localsqrt}. The correction is
supported in $B_3(0)$ and a rotation derivative costs at most
one power of the summation distance. This proves the assertion
by rapid decay. In particular
\[
 H_R(x)=\sum_{p\in X}\psi_p(x)-1
\]
approximates $H_X$ uniformly over all packings. Thus
\eqref{eq:localcompact} holds for $H_R$ with $a/2$ in place of $a$
when $m,\delta_*$ are fixed and $R$ is sufficiently large.

Define
\begin{align*}
 A_p&=1-\int_{\mathbb R^d}\psi_p(x)\sum_{q\in X}\psi_q(x)\,dx
       =-\int_{\mathbb R^d}\psi_p H_R,\\
 B_p&=\sum_{q\in X\setminus\{p\}}-f(p-q)\chi((p-q)/R),\qquad
 E_p=A_p-B_p,
\end{align*}
where $0\le\chi\le1$ is smooth, radial, one on $B_2(0)$ and zero
off $B_3(0)$. Introduce
\begin{equation}\label{eq:localparts}
 a_R(x)=H_R(x)^2+\sum_{p\in X} w(x-p)B_p,\qquad
 b_R(x)=\sum_{p\in X} w(x-p)E_p .
\end{equation}
The first expression is nonnegative. Direct integration over a period
cell gives $\int_T(a_R+b_R)=V-N$, since
$\int_T H_R^2+\sum_{p\bmod T} A_p=-\int_T H_R$.

We next show, for all $n$ and all sufficiently large $R$, that
\begin{equation}\label{eq:localerror}
 |b_R(x)|\le C_n R^{-n}\int_{B_{8R}(x)} a_R(y)\,dy .
\end{equation}
For this purpose write $E_p$ as the sum over all $q\in X$, including
$p$, of
\[
 f(p-q)\chi((p-q)/R)-\int\psi_p\psi_q.
\]
Each summand is zero beyond $3R$ and is $O_n(R^{-n})$, by the
Schwartz approximation and $\psi*\psi=f$. The same estimate
holds for its first derivatives in the relative displacement and
in the two rotation arguments treated as independent variables.
On a perfect lattice the sum is zero exactly. There are $O(R^d)$
summands, so $E_p=O_n(R^{-n})$ for every $n$ after increasing the
exponent used in the individual estimates.

Consider $p\in B_3(x)$. If $\Delta_m(X,y)\ge\delta_*$ somewhere in
$B_{4R}(p)$, the integral in \eqref{eq:localerror} is bounded below
by $a/2$ by \eqref{eq:localcompact}. Otherwise put
$G=g(X,B_{5R}(p))$. The same integral is at least $cG$ because
$-f(2+s)\ge cs$ for $0\le s\le h$ and $w$ has integral one.
If $R^2G$ exceeds a small fixed constant, the preceding absolute
bound on $E_p$ suffices. Otherwise every center in $B_{4R}(p)$ is regular
with star gaps at most $G$, taking $\delta_*\le\eta$.
Apply Lemma~\ref{lem:localcharts} with $r=3R+2$ and subtract
the zero sum on $p+Q_p\Lambda$. Each term changes by at most
$C_nR^{-n}R^2G$ by the first derivative estimates. The margin of
two in the matching covers all terms nonzero on either side.
The factor $O(R^{d+2})$ is absorbed by increasing the initial
exponent. Summing over the bounded number of $p$ proves
\eqref{eq:localerror}.

Let $J_R$ be the uniform probability density on $B_{8R}(0)$.
Now fix $R$ large enough that $|b_R|\le (J_R*a_R)/4$, and set
\begin{equation}\label{eq:localfinal}
 e_X=\tfrac12 a_R+\tfrac12 J_R*a_R+b_R .
\end{equation}
This is a bounded function of fixed range and its integral over
$T$ is unchanged. It dominates $a_R/2+(J_R*a_R)/4$.
When $\Delta_m(X,x)\ge\delta_*$ the latter convolution is bounded
below by a positive constant. In the complementary case
\eqref{eq:fixedgaps} and the near-contact contribution to $a_R$
give the required lower bound in \eqref{eq:localscore}.
The identity \eqref{eq:localchange} follows by putting both packings
in the same sufficiently large cube, cutting off both at its faces,
and repeating periodically with a common empty margin.
All changes lie farther than twice the range from the cut.
Finally, in a sufficiently large fixed patch with small discrepancy
all relevant stars are complete, and their fitted rotations differ
from the patch rotation by at most a constant times the discrepancy.
The kernels, the cutoff pair sums and their integrals change by at
most this order, by bounded derivatives on the fixed patch and the
matching with a margin. They give $e=0$ on the fitted perfect lattice.
This proves \eqref{eq:localupper} and completes the proof of
Theorem~\ref{thm:localscore}.

\subsection{Volumes of material cells}\label{sec:localvol}

Fix $L\ge20$ and apply Theorem~\ref{thm:localscore} with $L+1$.
In a periodic packing, for $0<\delta\le\delta_0$ let
\[
 D=\{p\in X:\Delta_L(X,p)>\delta\},\qquad d_p=\operatorname{dist}(p,D),
\]
using the periodic lift and setting $d_p=\infty$ for $D=\varnothing$.
We take $\delta_0$ small enough below, independently of the period.
Here and below counts and sums of centers are per period, with the
other endpoints of bonds taken in the lift.

For $p\notin D$ define a material cell $C_p$ using the labels of a
minimizing patch at $p$. In the ideal lattice use the barycentric
subdivision of its Voronoi tessellation. For definiteness take a face
center to be the mean of the vertices of the face, including for
the full cell, where this is its lattice center. Send the latter
center to its actual point. For every other subdivision vertex $z$
choose the affine representation
\[
 z=\sum_i c_{zi} i,\qquad \sum_i c_{zi}=1,
\]
of least squared coefficient norm among those using lattice sites
$i$ within distance four of $z$. These sites contain a full star
since the covering radius is less than two. The coefficients are
uniformly bounded by finiteness modulo translations. Replace each
$i$ by its actual position in the displayed sum and interpolate
affinely on the subdivided simplices. The image of the ideal cell
is $C_p$. This rule commutes with all isometries of the labeled
patch.

Here are details of the local consistency. In the minimizing lattice
coordinates the vertices of a cell move by at most $C\delta$.
Two such charts at centers within five of each other agree on
all labels needed for the two cells after an exact lattice change
of coordinates. Indeed their common fitted star fixes this change
by the finite permutation argument, and afterwards the two
isometries differ by $O(\delta)$ on the common patch. Unique
matching gives the same labels for all relevant points, which
are within six of the corresponding center. In a complete patch
of cells the interpolant differs from the identity by a map
with Lipschitz constant $C\delta$, on every convex subregion
covered by the patch. This follows first on each of the finitely
many simplex shapes by affine interpolation, then along segments.
For two good centers within five one can also interpolate all
intervening cells in the first chart, using its margin of $L\ge20$.
This proves that the good cells have disjoint interiors.
Each contains $B_{1/2}(p)$ and is contained in $B_{5/2}(p)$, by
the displacement bound and the ideal inradius and covering radius.
The first inclusion follows, for example, by solving for a preimage
by contraction on the unit ball. A cell also misses $B_{1/2}(q)$
for every other point $q$, even a bad one, since in a good chart
all other sites nearby are matched and the ideal cell is at distance
at least one from each. Put $C_p=B_{1/2}(p)$ for $p\in D$ and set
\[
 q_p=\int_{C_p} e_X(x)\,dx .
\]
With constants independent of $\delta$, we have
\begin{equation}\label{eq:localq}
 V-N\ge\sum_p q_p,\qquad
 q_p\ge c\left(\delta\mathbf 1_{\{p\in D\}}+
       \sum_{q:\,2\le |q-p|\le 2+h}(|q-p|-2)\right).
\end{equation}
Indeed on $B_{1/2}(p)$ we have
$\Delta_{L+1}(X,x)\ge\Delta_L(X,p)$. A pair in the indicated cutoff
has gap at most $C\Delta_L(X,p)$, since at small discrepancy it must
match a contact by the gap to $\sqrt6$. Separation bounds the number
of pairs per center.

We will also use the following variant of the defect test. Fix a
radius $L'>40$ at positive distance from the lattice shell radii.
Now call $p$ good when the sets $\Lambda\cap B_{L'}(0)$ and
$X\cap B_{L'}(p)$ have a bijection taking $0$ to $p$ and agreeing
with a rigid motion taking $0$ to $p$ to within $\delta$.
Take $D$ to be the remaining centers. For this version take
$L=L'+3$ in the score above. If $\Delta_L(X,p)\le\delta/3$,
recenter a minimizing lattice at $p$. The error is at most
$2\delta/3$ and no point crosses the shell cutoff, so $p$ is good.
Thus \eqref{eq:localq} still holds with a possibly smaller constant.
At good centers use the given bijection in constructing the cells.
The consistency and disjointness arguments use only the match in
a ball of radius twenty. The arguments below apply to either test,
since they use only these local charts at good centers and the
lower bound \eqref{eq:localq}.

In particular for each fixed $b$ a single chart covers $B_b(p)$
with a margin of ten whenever $d_p>k_b$, for a sufficiently large
fixed $k_b$ and sufficiently small $\delta_0$. Indeed either test
makes all the centers required by Lemma~\ref{lem:localcharts}
regular at $r=b+20$. Apply it with
$G=g(X,B_{k_b}(p))\le2\delta$, taking $k_b>r+c_0+5$.
The chart thus has error $O_b(G)$ and gives the same cells as
all the individual charts in its interior by star matching.
These cells cover $B_b(p)$ by the same contraction argument.

\begin{lemma}\label{lem:localflux}
There are fixed $k>b>0$ and transfers $F_{pq}=-F_{qp}$ for pairs
of nearby good cells such that whenever $d_p>k$,
\begin{equation}\label{eq:localflux}
 q_p=|C_p|-1+\sum_{q} F_{pq},\qquad
 F_{pq}=0\ \text{if }|p-q|>b,\qquad
 |F_{pq}|\le Cg(X,B_k(p)).
\end{equation}
In the same region $\big||C_p|-1\big|\le Cg(X,B_k(p))$.
\end{lemma}

\begin{proof}
Choose $b>10R+20$ and apply the preceding development fact on a
radius larger than $3b$, increasing $k$ if necessary.
Write $w_i(x)=w(x-i)$. Define three transfers accounting for
all the terms in \eqref{eq:localfinal} by
\begin{align*}
 F^{(1)}_{pq}
  &=\int_{C_p}\psi_q(H_R-1)-\int_{C_q}\psi_p(H_R-1),\\
 F^{(2)}_{pq}
  &=A_q\int_{C_p} w_q-A_p\int_{C_q}w_p,\\
 F^{(3)}_{pq}
  &=\tfrac12\int_{C_p}\int_{C_q} J_R(x-y)
                    \big(a_R(y)-a_R(x)\big)\,dy\,dx .
\end{align*}
Set $F_{pq}$ equal to their sum on good pairs and zero otherwise.
All three transfers are antisymmetric and vanish outside the
stated range. To check the first identity, use that the nearby
cells partition the supports and $\int\psi_p=1$. This gives
\[
 \sum_q F^{(1)}_{pq}
   =\int_{C_p}(H_R^2-1)+A_p+1 .
\]
The second sum replaces $A_p$ by $\int_{C_p}\sum_q w_q A_q$.
The third adds $\tfrac12\int_{C_p}(J_R*a_R-a_R)$. Together these
give $q_p-(|C_p|-1)$ as claimed.

Each transfer vanishes in the perfect chart. For the first this
uses central reflection about the midpoint of the two centers,
which interchanges their cells and kernels. For the other two,
$A_p=A_q=0$ and $a_R=0$ in that chart. All perturbed kernels
and integrands apart from $J_R$ differ by $O(g(X,B_k(p)))$
in the chart by the star fit and the fixed support sizes.
The symmetric differences of cells have volume of this same order,
by the finitely many affine simplices. For the term with $J_R$,
use its boundedness and the bound on $a_R$. This proves the
transfer estimate and the asserted volume bound.
\end{proof}

\begin{proposition}\label{prop:localbulk}
For all sufficiently small fixed $\lambda>0$ there are constants
$k<k_1$ independent of the period and of $0<\delta\le\delta_0$
such that the weights
\[
 w_p^*=\begin{cases}
 1-\exp[-\lambda(d_p-k)_+],&d_p\le k_1,\\
 1,&d_p>k_1
 \end{cases}
 \qquad\text{and}\qquad w_{pq}^*=\min(w_p^*,w_q^*)
\]
satisfy
\begin{equation}\label{eq:localbulk}
 V-N\ \ge\ c\delta\#D+\sum_{p\notin D} w_p^*(|C_p|-1)
       +c\sum_{p}\sum_{q:\,2\le |p-q|\le 2+h}
              (1-w_{pq}^*)(|p-q|-2).
\end{equation}
The weights may be taken with arbitrarily small Lipschitz
constant on the centers.
\end{proposition}

\begin{proof}
Take $k$ from Lemma~\ref{lem:localflux}. Initially put
$r_p=\exp[-\lambda(d_p-k)_+]$ and $v_p=1-r_p$, with $r_p=0$ at
infinite distance. Split $\sum_p q_p$ using $v_p+r_p=1$.
Wherever $v_p>0$, apply \eqref{eq:localflux}. The sum of transfers
weighted by $v_p$ has absolute value at most
\[
 \tfrac12\sum_{p,q}|v_p-v_q|\,|F_{pq}|
 \ \le\ C\lambda\sum_{p:\,d_p>k}r_p g(X,B_k(p))
 \ \le\ C'\lambda\sum_p r_p q_p .
\]
For the first inequality use the range $b$, antisymmetry, and
$|v_p-v_q|\le C_b\lambda r_p$ on that range for $\lambda\le1$.
For the second use \eqref{eq:localq} at a maximizing endpoint,
the comparability of $r$ within distance $k$, and bounded
multiplicity by separation. Choose $\lambda$ so small that at
least half of $\sum r_p q_p$ remains. By \eqref{eq:localq} this
covers $c_0\delta\#D$ and for the gap sum with weight
$\max(r_p,r_q)$, since both endpoint orders occur.

If $D$ is empty all weights are one already. Otherwise, for
$d_p>k$ the volume bound in Lemma~\ref{lem:localflux} is
$C\delta$ because the endpoints within distance $k$ are good.
Changing $v_p$ to one at $d_p>k_1$ therefore costs at most
\[
 C\delta\#D\sum_{j\ge\lfloor k_1\rfloor}
            (1+j)^d \exp[-\lambda(j-k)] .
\]
Indeed each site of distance in $[j,j+1)$ lies within $j+1$ of
a lifted defect, and separation bounds this count per defect
also after taking periods. Choose $k_1$ large enough that the cost
is at most $c_0\delta\#D/2$. The retained gap weights can only
decrease. The final jump is at most $\exp[-\lambda(k_1-k)]$ and
distinct centers are separated by at least two, proving the
Lipschitz assertion upon further increasing $k_1$.
\end{proof}

\section{The pressure and the distribution of unused volume}
\label{fv:sec}

We adapt the averaging of contact openings from \cite[Section~3]{fv:ha}.
Transitivity of the point group reduces the entire list of allowances
on a block to one scalar. A tilt by the unaccounted volume will bound
its expectation at the same time as the pressure.

Let $d=24$, let $\Lambda$ be the Leech lattice of covolume one, and write
$\mathcal V=\{v\in\Lambda:|v|=2\}$ and $K=|\mathcal V|$. Here $t$ is
the logarithm of the activity, with Lebesgue measure as the one-particle
reference measure. We use the following normalization of the pressure,
\[
 p(t)=\lim_{L\to\infty}\frac1{L^d}\log
 \sum_{N\ge0}\frac{e^{tN}}{N!}\int_{[0,L)^{dN}}
 {\bf1}_{\{|x_i-x_j|\ge2\ \forall i\ne j\}}\,dX .
\]
The limit is unchanged by periodic boundary conditions or by an arbitrary
exterior packing. Indeed, partitioning a large cube into cubes of side $l$
gives the free-boundary upper bound by the product of their partition
functions. Restricting each filling to the concentric cube of side $l-4$
gives the corresponding lower bound. The difference of the two logarithms
per small cube is at most $e^t(l^d-(l-4)^d)$ by dropping all exclusions in
the strip. The same argument bounds the effect of the remainder of the
large cube. Taking first $L\to\infty$ and then $l\to\infty$ proves the claim.
The argument also applies to tori of growing side lengths with fixed
parallelepiped shape, using all the small cubes contained in one
fundamental domain and treating the boundary remainder as a strip.

Fix a basis $a_1,\ldots,a_d$ of $\Lambda$. For an integer $R$ put
\[
 B_R=\Big\{\sum_i n_i a_i: 0\le n_i<R,\ n_i\in\mathbb Z\Big\}.
\]
Pin to zero the displacements at all sites for which some coordinate
$n_i$ is less than $k$ or at least $R-k$, with $k$ a fixed integer larger
than every absolute coordinate of every $v\in\mathcal V$.
There are $n_R=(R-2k)^d$ free sites for $R>2k$.
For each unordered edge $e=xy$ in $B_R$ with $v=y-x\in\mathcal V$ let
\[
 g_e(u)=\tfrac12 v\cdot(u_y-u_x).
\]
This is independent of the ordering of the endpoints. For a list of
allowances $b=(b_e)$ define
\[
 P_R(b)=\{u\in\mathbb R^{d n_R}: g_e(u)+b_e\ge0
                  \text{ for all such }e\},
 \qquad s_R=R^{-d}\log |P_R(2)|,
\]
where a scalar allowance means a constant list, and volume refers to
the free coordinates.

Let $f$ be the packing function in \eqref{eq:magiclocal}.
For a packing $X$ write
\[
 A_h(X)=\sum_{x\in X}\sum_{\substack{y\in X\\2\le |y-x|\le 2+h}}
                    -f(|y-x|).
\]
On a torus the outer sum is over one period and the inner sum is in the
periodic lift. For a stationary law $P$ let $a_h(P)$ be the expectation of
the same sum with the outer variable restricted to $[0,1)^d$.

\begin{theorem}\label{fv:pressure}
The limit $s=\lim_{R\to\infty}s_R$ exists and is independent of the
basis and the pin width. With $q=1/107$ and $h=t^{-58q}$, we have
\begin{align}
 |s_R-s|&\le C R^{-1}(\log R)^2,\label{fv:limit}\\
 p(t)&=t-d\log t+s-d+O\big(t^{-q}(\log t)^2\big).
 \label{fv:press}
\end{align}
Uniformly over stationary Gibbs laws $P$ at activity $e^t$, their
intensities $\rho$ satisfy
\begin{align}
 \rho&=1-\frac dt+O\big(t^{-1-q/2}\log t\big),\label{fv:rho}\\
 0\le 1-\rho-a_h(P)&\le C t^{-1-q}(\log t)^2.\label{fv:unused}
\end{align}
\end{theorem}

In particular, to the accuracy of \eqref{fv:unused}, the entire density
deficit is accounted for by contacts with gaps at most $h$. Since
$-f'(2)=d/(2K)$, one can replace $a_h(P)$ by $d/(2K)$ times the mean
sum of these gaps per unit volume, with an additional error $O(h/t)$.

\subsection{A lower bound from independent blocks}

First, $|s_R|\le C$. The lower bound follows by putting each free
displacement in a ball of radius $1/2$. For the upper bound choose
$d$ linearly independent steps $v_j\in\mathcal V$ and map $u$ to the
list
\[
 \Big(2+\tfrac12 v_j\cdot(u_{x+v_j}-u_x)\Big)_{x\ {\rm free},\ 1\le j\le d}.
\]
Order the sites by a linear functional positive on all $v_j$.
The map is triangular in blocks and its absolute Jacobian is
$|\det(v_1/2,\ldots,v_d/2)|^{n_R}$. The entries are nonnegative.
For each $j$, summing over all internal edges in that direction gives
at most $2R^d$, by telescoping along lines with pinned ends.
The simplex volume bound proves the assertion. The same argument
bounds $P_R(b)$ for every finite list of allowances, and telescoping
from a site in both directions along each $v_j$ gives
$\max_x|u_x|\le CR$ on $P_R(2)$.

Tile $\Lambda$ by translates of $B_R$. Use centers
$(1+1/t)x+t^{-1}u_x$ with free displacements independently chosen
in $P_R(2-1/R)$ in each block, and give each pin an independent
displacement in the ball of radius $1/(4R)$ in the $u$ coordinates.
For a minimal step $v$, the distance of the two centers is at least
$2+t^{-1}(2+g_e(u))$ by projection on $v/2$. This is at least two,
including across different blocks, where both endpoints are pins.
All other pairs are separated because their lattice distance is at
least $\sqrt6$ and $R/t$ can be made sufficiently small. Under this
same restriction each physical center identifies its label uniquely.
In a large container take only whole blocks with a fixed boundary
margin. The density of labels tends to $(1+1/t)^{-d}$. Thus, writing
$\kappa_d$ for the volume of the Euclidean unit ball, we obtain
\begin{align}
 p(t)&\ge (1+1/t)^{-d}\Big[
 t-d\log t+s_R+
 \frac{dn_R}{R^d}\log\big(1-1/(2R)\big)
 +\frac{R^d-n_R}{R^d}\log\big(\kappa_d(4R)^{-d}\big)\Big]
 \notag\\
 &\ge t-d\log t+s_R-d-C\Big(\frac{\log R}{R}
                                  +\frac{\log t}{t}\Big).
 \label{fv:lower}
\end{align}
The change of volume in the free coordinates follows by homogeneity.

\subsection{Regular cubes and their labels}

For the upper bound use a periodic cube of side $L$, volume $V=L^d$,
with $L$ a large integer multiple of $M$. Set
\[
 M=t^{2q},\qquad R=\lfloor t^q\rfloor,\qquad
 \delta=1-N/V,\qquad E_t=t^{-q}(\log t)^2 .
\]
The two errors balanced by these exponents are $M^d/(th)$
from discarding irregular cubes and $tM^4h^2$ from linearizing
contacts. Both equal $t^{-q}$. The packing bound
\eqref{eq:localLP} gives
\begin{equation}\label{fv:charge}
 0\le A_h(X)\le V-N,\qquad
 \sum_{x}\sum_{2\le |y-x|\le 2+h} (|y-x|-2)
       \le (2K/d+Ch) A_h(X).
\end{equation}
The second inequality is Taylor's formula at two.
Test $\Delta_{20}(X,x)\le\eta$ at each center $x$, where $\eta>0$
is fixed sufficiently small. At most $C(V-N)$ centers fail this
test, by integrating \eqref{eq:localscore} with radius $21$ on
their disjoint balls of radius $1/2$. At a passing center the $K$
nearest neighbors are exactly the partners of the labeled shortest
steps, with gaps at most $2\eta$. Declare a center exceptional if
it fails the test or if one of these $K$ incident gaps exceeds $h$.
There are at most $C(V-N)/h$ exceptional sites by \eqref{fv:charge}
applied at the fixed cutoff $2\eta$ and the simple zero of $f$ at two.

Partition the torus into half-open cubes of side $M$. Mark a cube
bad if an exceptional center lies within $C_0 M$ of it, for a large
fixed $C_0$. Their total volume is at most
\begin{equation}\label{fv:bad}
 C M^d (V-N)/h.
\end{equation}
In any other nonempty cube choose a center $w$. Every center
within $C_0 M$ of $w$ is regular in Lemma~\ref{lem:localcharts},
with all star gaps at most $h$. Here the star test uses the fixed
gap cutoff of Section~\ref{sec:local}, chosen above $2\eta$.
Apply the lemma with $r=\sqrt d M+4$, using
$M^2h=o(1)$. In an orthogonal frame $Q$ the centers have positions
\begin{equation}\label{fv:match}
 X_x=w+Qx+O(M^2 h),\qquad x\in\Lambda.
\end{equation}
All labels whose nominal positions lie more than one inside
the cube are present.

Round $w,Q$ on nets of mesh $t^{-2}$ relative to the cube, which preserves
\eqref{fv:match} with a changed constant. Record the status of each cube,
the rounded chart in each regular nonempty cube and the occupancy of
all its possible labels within distance one of its boundary. Choose
the first admissible record in a fixed ordering, requiring the displayed
error bound on all its labels. In bad cubes record
the occupied mesh boxes of a fixed side less than $1/\sqrt d$, cutting
the boxes at the cube boundary. There is at most one site in each.
The record labels every site uniquely, so the factor $1/N!$ is
canceled by the permutations of the coordinates.

Fix $N$ with $0\le\delta\le C_1\log t/t$, where $C_1$ is a large
constant. The logarithm of the number of records is at most
\begin{equation}\label{fv:records}
 CV\left(\frac{1+\log t}{M^d}+\frac1M+M^d\delta/h\right)
 \le CV E_t .
\end{equation}
Indeed there are polynomially many choices in $t$ of each rounded
chart relative to its cube, at most $CM^{d-1}$ boundary labels, and
a bounded number of bits per unit volume of bad cubes.
Here $M^d\delta/h\le Ct^{-q}\log t$.

\subsection{Averaging the allowances}

Fix a record at this $N$ and denote its set of configurations by $D$
in the scaled coordinates
\[
 U_x=t\big(Q^{-1}(X_x-w)-x\big)
\]
in each regular chart and $tX_x$ elsewhere. Each variable ranges over
a set of volume at most $(Ct)^d$, and the Jacobian for returning to
physical space is $t^{-dN}$. For a nearest edge inside a chart,
\begin{equation}\label{fv:linear}
 0\le t(|X_y-X_x|-2)-g_e(U)\le \lambda/2,
 \qquad \lambda=CtM^4h^2=O(t^{-q}),
\end{equation}
by Taylor expansion at $y-x$. These physical gaps are at most $h$.
Indeed \eqref{fv:match} puts such pairs inside the fixed star
cutoff, and the endpoints are nonexceptional.

Choose a symmetry $H$ uniformly from $\operatorname{Aut}(\Lambda)$
and $r$ uniformly from $\Lambda/R\Lambda$. Tile the material space
in each regular chart by
$H(r+Rz+B_R)$, $z\in\Lambda$. Keep only blocks all of whose nominal
sites are more than one inside the physical cube. Read a retained
block in the coordinates of $B_R$, applying $H^{-1}$ to displacements.
Let $J$ be the number of retained blocks and $\bar J$ its mean over
the tilings. Uniformly in the tiling,
\begin{equation}\label{fv:leftover}
 0\le N-n_R J\le CV\left(\frac1R+\frac RM+
                                     M^d\delta/h\right),
 \qquad \frac{R^d\bar J}{V}=1+O(t^{-q}\log t).
\end{equation}
The losses are the pins, the strips of width $CR$ in regular cubes,
and the bad cubes. The bound follows by separation and \eqref{fv:bad}.

Fix a tiling $\mathcal T$ and expose the coordinates outside the free
sites of its retained blocks, in particular all their pins.
For a realization $U\in D$ put
\begin{equation}\label{fv:allow}
 b_e=g_e(U)+\lambda\ge\lambda/2,\qquad
 W_{\mathcal T}(U)=\sum_{j=1}^J\log|P_R(b^{(j)})|,
\end{equation}
using the list $b^{(j)}$ of each block in its own coordinates.
Although the lists depend on $U$, their volumes depend only on the
pins. Indeed the region with the given pins and $g_e+\lambda\ge0$
on a block is exactly $U+P_R(b^{(j)})$ there. The actual fiber
of $D$ is contained in the product of these regions. Normalizing
by their volumes and integrating first over the free sites gives
\begin{equation}\label{fv:entropy}
 \int_D e^{-W_{\mathcal T}(U)}\,dU
 \le (Ct)^{d(N-n_R J)}\le e^{CV E_t}
\end{equation}
by \eqref{fv:leftover}.

Now hold $U$ fixed and average over tilings. Write
$\bar b=\mathbb E_{\mathcal T}\sum_{j=1}^J b^{(j)}/\bar J$ and
$m=t A_h(X)/V\le t\delta$. For a given oriented edge of $B_R$,
each possible starting site in a chart occurs with weight at
most $R^{-d}$ conditional on $H$, since it determines the residue
and tile uniquely. Averaging $H$ sends its step uniformly onto
$\mathcal V$ by transitivity \cite[Section~1]{leechCK}. Thus
\eqref{fv:linear} and \eqref{fv:charge} give
\begin{align}
 \bar b_e
 &\le \lambda+\frac{t}{K R^d\bar J}
       \sum_x\sum_{2\le |y-x|\le2+h}(|y-x|-2)
 \notag\\
 &\le \frac2d m+C E_t .\label{fv:average}
\end{align}
The first bound adds only nonnegative gaps. The second uses
\eqref{fv:leftover} and $m\le C_1\log t$.

The function $\log|P_R(b)|$ is increasing in each coordinate
and concave by Pr\'ekopa's theorem \cite{lin:prekopa}, since
$\{(u,b):u\in P_R(b)\}$ is convex.
Jensen's inequality with one term per retained block, homogeneity,
and $\log x\le x-1$ give
\begin{align}
 \mathbb E_{\mathcal T} W_{\mathcal T}
 &\le\bar J\log|P_R(\bar b)|
 \le\bar J\big[R^d s_R+dn_R\log(m/d+C E_t)\big]\notag\\
 &\le V(s_R+m-d+C'E_t).\label{fv:volume}
\end{align}
Here \eqref{fv:leftover} allows us to replace $R^d\bar J$ and
$n_R\bar J$ by $V$ after bounding the logarithm by its tangent.

\subsection{The tilt and the limiting pressure}

Give each packing the weight $\exp\{tN+\tfrac t2(V-N-A_h)\}$.
The resulting partition function $Z^+_L(t)$ dominates the original
one by \eqref{fv:charge}. On the fixed record above the exponent
is $V(t-\tfrac12(t\delta+m))\le V(t-m)$. In turn
\eqref{fv:volume} and convexity of the exponential imply pointwise
\[
 e^{-Vm}\le e^{V(s_R-d+C'E_t)}
                \mathbb E_{\mathcal T} e^{-W_{\mathcal T}}.
\]
Integrate by \eqref{fv:entropy} and restore the factor $t^{-dN}$.
Since $\delta\log t=O(E_t)$, summing over the records in
\eqref{fv:records} gives log weight per volume at most
$t-d\log t+s_R-d+CE_t$ for this $N$. There are at most $V+1$
particle counts. For the excluded counts $t\delta>C_1\log t$,
the exponent is at most $V(t-\tfrac12 C_1\log t)$ and the
unweighted packing volume summed over all counts is at most
$e^V$. Taking $C_1>2d+4$ and letting $L$ grow along the indicated
side lengths proves
\begin{equation}\label{fv:upper}
 p(t)\le\limsup_{L\to\infty} V^{-1}\log Z^+_L(t)
 \le t-d\log t+s_{\lfloor t^q\rfloor}-d+C E_t .
\end{equation}

For fixed $R$, \eqref{fv:lower} gives
$\liminf_{t\to\infty}(p(t)-t+d\log t+d)\ge s_R-C(\log R)/R$.
Taking a limsup in $R$, then using \eqref{fv:upper} along
$t=R^{1/q}$, gives
\[
 \limsup_{R\to\infty}s_R
 \le\liminf_{t\to\infty}(p(t)-t+d\log t+d)
 \le\liminf_{R\to\infty}s_R .
\]
This proves existence of $s$. Sending $t$ to infinity in the two
pressure bounds also shows that the pressure correction tends to
$s-d$ and that $s_R\le s+C(\log R)/R$.
For the opposite bound, take $t=R^{1/q}$ and use block size $2R$
in \eqref{fv:lower}. Comparison with \eqref{fv:upper} gives
$s_{2R}\le s_R+C(\log R)^2/R$. Summing over dyadic multiples of $R$
proves \eqref{fv:limit}. Using $R=\lfloor t^q\rfloor$ in both
pressure bounds proves \eqref{fv:press}. The pressure characterization
makes $s$ independent of the choices used to define $B_R$ and its pins.

\subsection{Consequences for Gibbs laws}

For a stationary Gibbs law $P$ of intensity $\rho$, Jensen's inequality
in a cube with the exterior fixed, followed by averaging over that
exterior and taking the thermodynamic limit, gives
$p(t+u)-p(t)\ge u\rho$ for every real $u$.
Use $u=\pm t\sqrt{E_t}$ and \eqref{fv:press} to obtain \eqref{fv:rho}.

For the tilt use the interior cube of side $L-4$ inside a periodic cube
of side $L$. Its original conditional partition function with exterior
$Y$ is denoted by $Z_{L-4}(Y,t)$. Every admissible filling $X$ can be
embedded by itself in the torus, and $A_h(X)$ then counts just its
internal pairs. Hence
\[
 \log Z^+_L(t)-\log Z_{L-4}(Y,t)\ge
 \frac t2\,\mathbb E_P\big[V-N(X)-A_h(X)\mid Y\big]
\]
by Jensen's inequality and the Gibbs property. The conditional
expectation is nonnegative by \eqref{fv:charge}. Average over $Y$ and
divide by $V$. Pairs omitted in the boundary strip contribute only
$O(L^{d-1})$ before division by separation and the fixed interaction
range. Thus \eqref{fv:upper}, \eqref{fv:limit} and \eqref{fv:press}
give $0\le\tfrac t2(1-\rho-a_h(P))\le C E_t$, proving
\eqref{fv:unused}.

\subsection{Large local errors}

The residual in \eqref{fv:unused} controls all errors above a multiple
of $h$ on each fixed patch. Specifically, set $D_l=\Delta_l(X,0)$
for $l\ge20$. With $q,h$ as in Theorem~\ref{fv:pressure}, every
stationary Gibbs law there satisfies
\begin{equation}\label{fv:large}
 \mathbb E D_l\le C_l/t,\qquad
 \mathbb E\big[D_l^2+D_l{\bf1}_{\{D_l>C_l h\}}\big]
       \le C_l t^{-1-q}(\log t)^2 .
\end{equation}

To see this, extend $a_h$ to $a_\infty$ by including all pairs
of distinct centers. For any stationary packing law one has
\begin{equation}\label{fv:hidentity}
 \mathbb E e_X(0)=1-\rho,\qquad
 \mathbb E H_X(0)^2=1-\rho-a_\infty(P),
\end{equation}
where $e_X$ is the score of radius parameter $l$ and $H_X$ the
untruncated field in \eqref{eq:localzero}. Both identities hold
for spatial averages on any periodic packing. The second follows
by expanding the square, using $\int\psi=1$, $\psi*\psi=f$, and
$f(0)=1$. Periodize a large cube after removing a fixed strip
along the faces. For the first identity boundedness and locality
make the error per unit volume tend to zero. For the second, first
restrict the field and the pair sums to a fixed distance, at an
error tending to zero uniformly in all packings as that distance
grows, by separation and Schwartz decay. The same boundary argument
then applies to these local quantities, proving \eqref{fv:hidentity}
on averaging and taking limits.

Take $m,\delta_*$ from Lemma~\ref{lem:localcharts} for this $l$.
By \eqref{eq:localcompact} and stationarity, the probability that
$\Delta_m(X,0)\ge\delta_*$ is at most $C_l\mathbb E H_X(0)^2$.
Otherwise $D_l$ is bounded by $C_l$ times the maximum gap in a
fixed near-contact interval $[0,h_0]$ within $B_m(0)$. If
$D_l>C_l h$ this maximum exceeds $h$, so it is bounded by the sum
of the gaps in $(h,h_0]$ in this ball. Since $-f(2+s)\ge cs$
for $0\le s\le h_0$, the expected sum is at most
$C_l(a_\infty(P)-a_h(P))$. Thus
\[
 \mathbb E\big[D_l{\bf1}_{\{D_l>C_l h\}}\big]
 \le C_l(1-\rho-a_h(P)).
\]
Now use \eqref{eq:localscore}, \eqref{fv:hidentity},
\eqref{fv:rho}, \eqref{fv:unused} and
$D_l^2\le C_l h D_l+3D_l{\bf1}_{\{D_l>C_l h\}}$
to get \eqref{fv:large}.

\section{Positional order for a crystal with prescribed neighbors}
\label{lin:sec}

The nearest contacts of the Leech lattice give a comparison model in
which one can take the infinite-volume limit at fixed dilation. In this
model we prove long-range positional order. We then compare its partition
function with that of the gas. The comparison gives a pressure lower bound
and also shows why the ordered law so obtained does not solve the
unconstrained Gibbs problem.

\subsection{The displacement law}

Let $d=24$, let $T$ have as columns a basis of the Leech lattice
$\Lambda$ of covolume one, and set
\[
 \mathcal{S}=\{b\in\Lambda: |b|=2\},\quad K=|\mathcal{S}|=196560,\qquad
 V_n=\Lambda/n\Lambda,\quad N=n^d.
\]
Let $\mathcal S_+$ contain one vector from each antipodal pair.
For $u:V_n\to\mathbb R^d$ and $e=(x,x+b)$ with $b\in\mathcal{S}_+$, write
\[
 \nabla_b u_x=u_{x+b}-u_x,\qquad
 (Bu)_e=(b/2)\cdot\nabla_b u_x,\qquad S_e=2+(Bu)_e.
\]
The formula for $S_e$ is unchanged on reversing the edge.
For $0<L\le\infty$ let
\[
 \mathcal{P}_n(L)=
 \left\{u:\ \sum_xu_x=0,\quad S_e\ge0,\quad
       |\nabla_b u_x|_\infty\le L\ \text{for every }e\right\}.
\]
Write $Z_n(L)$ for its Euclidean volume on the zero-mean subspace and
$\nu_{n,L}$ for its uniform probability measure. The cap is omitted
when $L=\infty$. We use orthonormal Cartesian coordinates in the
maximum norm.

\begin{theorem}\label{lin:main}
There are constants $n_0,L_0,c,C>0$ such that for $n\ge n_0$ and
$L_0\le L\le\infty$ the following estimates hold. With $E=\operatorname{ran} B$
and $y=Bu$, every Lipschitz function of $y$ satisfies
\begin{equation}\label{lin:pi}
 \operatorname{Var}_{\nu_{n,L}} f(y)
 \le C\mathbb E_{\nu_{n,L}}|\nabla_E f(y)|^2 .
\end{equation}
In particular
\begin{equation}\label{lin:tails}
 \sup_{x\in V_n}\mathbb E_{\nu_{n,L}}\exp(c|u_x|)\le C,\qquad
 0\le \frac1N\log\frac{Z_n(\infty)}{Z_n(L)}\le Ce^{-cL}.
\end{equation}
\end{theorem}

The local facet argument and the use of the Kannan--Lov\'asz--Simonovits
inequality are adapted from \cite[Section~6]{RD}. The main issue is
to bound the largest covariance eigenvalue of the contact openings.
Their individual second moments control all nearest increments by
Fourier analysis. This suffices to reach any given contact facet
by a local change with high probability, even in the presence of
caps. We use these facets to control the top eigenvalue.

\subsection{An estimate for the contact operator}

\begin{lemma}\label{lin:ell}
On the zero-mean subspace, $B$ is injective. Its Fourier symbol
$A(\theta)$ for $B^*B$, in coordinates $x=Tj$, satisfies
\[
 c|\theta|^2 I\ \preceq\ A(\theta)
 =\sum_{b\in\mathcal{S}_+}|e^{\mathrm i\theta\cdot T^{-1}b}-1|^2
                    \frac{bb^{\mathsf T}}4
 \ \preceq\ C|\theta|^2 I
 \qquad(\theta\in[-\pi,\pi]^d).
\]
\end{lemma}
\begin{proof}
If a nonzero real $v$ lies in the kernel of $A(\theta)$,
the character $b\mapsto e^{\mathrm i\theta\cdot T^{-1}b}$ is one
on every $b\in\mathcal{S}$ with $b\cdot v\ne0$. By
Lemma~\ref{star:gen} these generate $\Lambda$, so $\theta=0$.
Near zero use the fourth moment of the design. With
$w=T^{-\mathsf T}\theta$ the spherical average of
$(a\cdot v)^2(a\cdot w)^2$ on $|a|=2$ is
$16(|v|^2|w|^2+2(v\cdot w)^2)/(d(d+2))$.
Compactness and $|e^{\mathrm is}-1|\le |s|$ finish the proof.
\end{proof}

The region $\mathcal P_n(\infty)$ is bounded. A recession direction
would have $Bu\ge0$, hence $Bu=0$ by summing over all edges, so
the lemma applies. Put $\lambda=\|\operatorname{Cov}(Bu)\|_\mathrm{op}$.
By inverting $B$ on its range,
\begin{equation}\label{lin:site}
 \operatorname{Cov}(u)\preceq\lambda (B^*B)^{-1},\qquad
 \mathbb E|u_0|^2\le
 \frac{C\lambda}{N}\sum_{\theta\ne0}|\theta|^{-2}\le C'\lambda ,
\end{equation}
where the sum is on the torus frequency grid in $[-\pi,\pi)^d$.
Here $\mathbb E u_x=0$ by translation invariance on $V_n$.
The last bound uses $d>2$. Each scalar component has log-concave
tails by Pr\'ekopa's theorem \cite{lin:prekopa}. A second-moment bound
therefore gives an exponential tail with uniform constants. Indeed,
Chebyshev's inequality bounds the survival probabilities at the two
ends of a sufficiently large fixed interval by $1/4$ from above at the
right and $3/4$ from below at the left. Concavity of the logarithm
extends the resulting slope bound to the positive half-line beyond
the interval. Apply the same argument to the negative component.

\subsection{Reaching a contact with a local change}

We take $n$ large enough that all neighbors of a site are distinct
on the torus, and $2\le L\le\infty$.

\begin{lemma}\label{lin:short}
For every matching $J$ of contact edges and intervals $I_e$,
\[
 \nu_{n,L}\{S_e\in I_e\text{ for }e\in J\}
      \le C^{|J|}\prod_{e\in J}|I_e| .
\]
Also, uniformly over contact edges $e=(x,x+b)$ and $s\ge0$,
\[
 \nu_{n,L}(S_e>s)\le Ce^{-cs},\qquad
 \mathbb E_{\nu_{n,L}}|\nabla_b u_x|^2\le C .
\]
\end{lemma}
\begin{proof}
The survival function of $S_e$ is log concave, has value one at zero
and integral two. Its value at four is at most $1/2$, which gives
the tail bound. Lemma~\ref{lin:ell} and Parseval give
$\sum_x|\nabla_bu_x|^2\le C\|Bu\|_2^2$, since the multiplier of
$\nabla_b$ is $O(|\theta|)$. The expectation on the right is
$O(N)$ by the tail bound. Translation invariance proves the
increment estimate.

More generally, if a nonnegative random variable
has mean $m\ge2$ and log-concave survival function $G$ with
$G(0)=1$, then for $0<r\le1$ and $G(r)<1$,
\[
 m\le r+\int_r^\infty G(r)^{s/r}\,ds
       \le r+\frac{r}{-\log G(r)} .
\]
Thus $1-G(r)\le r/(m-r)\le r$, also when $G(r)=1$.
Each cap slack $L\pm(\nabla_bu_x)_i$ likewise has mean $L$ and
satisfies the same small-interval estimate for $2\le L<\infty$.

Moving one endpoint per matching edge by $z_e b/2$, with the
appropriate sign, changes its own slack by $z_e$ and leaves the other
matching slacks unchanged. Subtract the new spatial mean.
For $z_e\in[-1,1]$ all images lie in the region obtained by increasing
the supports of the affected inequalities by two. The number of
affected rows is at most $C|J|$. The enlarged region has volume at most
$e^{C|J|}Z_n(L)$. In fact, the logarithm of the volume when all these
supports are increased by $2s$ is concave in $s$ by Pr\'ekopa's theorem.
Its left derivative at zero is at most $C|J|$ by the union bound on the
slabs lost at $s<0$ and the preceding small-interval estimates.
Finally integrate the original event over independent uniform
$z_e\in[-1,1]$ and translate. At any image the admissible inverse
values of $z_e$ have length at most $|I_e|$, proving the claim.
\end{proof}

\begin{lemma}\label{lin:trace}
Given $p>0$ and a contact edge $e$, any scalar $W\in H^1$
on the image $B\mathcal{P}_n(L)$ with trace zero on $S_e=0$ satisfies
\begin{equation}\label{lin:tr}
 |\mathbb EW|^2\le C_p\mathbb E|\nabla_E W|^2+2p\mathbb E W^2 .
\end{equation}
Here $n\ge n_0(p)$ and $L\ge L_0(p)$, including $L=\infty$.
\end{lemma}
\begin{proof}
It suffices to treat $0<p<1/2$.
Assign to each contact edge $f$ the path length $\min(1,S_f)$.
For a small fixed $\eta>0$, the probability that a simple path of
$m$ edges from a fixed vertex has total length below $\eta m$
is at most $e^{-cm}$. At least half its edges would have
$S_f\le 2\eta$, and a matching of at least $m/4$ of these can be
selected. Apply Lemma~\ref{lin:short} and sum over at most
$(2K)^m$ paths with designated subsets.

Work in a fixed graph ball about the endpoints of $e=(i,j)$ lifted
to $\Lambda$, with $v=j-i$ and $o=(i+j)/2$. We specify the radius
below. For a sampled displacement $u$ put $s=S_e$ and define in
this lift
\[
 h_i=s v/4,\qquad h_j=-s v/4,\qquad
 h_x=s\,\operatorname{proj}_{\{|z|\le4\}}(x-o)
                      \quad (x\ne i,j).
\]
Then $(Bh)_e=-s$, while $(Bh)_f\ge0$ on every other edge in the lift.
Away from $i,j$ use monotonicity of metric projection onto a ball.
At $i$ a different step $w$ has $w\cdot v\le2$, and the scalar
product of $w$ with $h_{i+w}-h_i$ is
$s(4-3w\cdot v/4)>0$. The same check holds at $j$.
Let $\chi_x=(1-D_x/(8s))_+$, where $D_x$ is the path distance to
$\{i,j\}$ in the assigned lengths. We have $s>0$ almost surely.
The error in a contact increment due to changing $\chi$ across
$f$ is at most $4s|\nabla_f\chi|\le S_f/2$. Provided the support
of $\chi$ and all its incident edges fit inside the lift, we may
extend $\chi h$ by zero. Then $u+\chi h$ hits the desired facet
and keeps all other slacks at least half their initial values.

By the tail bound on $s$ and the path estimate, except on an event
of probability at most $p/3$, $s$ is bounded by a fixed constant
and the change vanishes outside a fixed graph ball. More explicitly,
first choose an upper bound on $s$, then a radius $m$ with
$\eta m>8s$ at that upper bound and $2e^{-cm}<p/6$.
No path of length less than $8s$ can leave that ball unless its
first $m$ edges after loop erasure violate the path estimate.
Take $n$ large enough to lift the radius-$m$ ball with two extra
layers. Put $D$ equal to the ball with one extra layer.
By Lemma~\ref{lin:short} we may further require the contact
slacks on all edges incident to $D$ to lie between two fixed
positive constants, at additional cost at most $p/3$ in probability.
With caps, require
all incident increments to have maximum norm at most $L/2$.
By the increment estimate in Lemma~\ref{lin:short} this costs
at most $C_D/L^2\le p/3$ for $L$ sufficiently large. Since the
change in each increment is at most $8s$, increasing $L_0(p)$
makes the final cap slacks at least one.

Fix a site outside $D$ to have displacement zero, thereby
choosing a different representative modulo common translations.
Condition on the exterior of $D$.
This linear change of coordinates has constant Jacobian, and each
conditional distribution is uniform on its convex fiber. For an
exterior admitting one of the preceding samples the fiber contains
an inward cylinder of fixed positive radius and height with
base in $S_e=0$. Indeed at the modified configuration the other
incident inequalities have fixed margins and bounded row norms.
In particular this contact is a genuine facet, since the unmodified
sample can be taken strictly inside all constraints.

The fiber has uniformly bounded diameter. Indeed for a variation
$w$ supported in $D$ relative to the sample, the incident
rows obey $Bw\ge-C$. On the unit sphere of such variations
$\|(Bw)_-\|$ has strictly positive minimum, since a nonnegative
variation of the slacks would give a recession direction after
projecting out the mean. The matrix on the fixed ball is independent
of $n$. The set of exteriors with these properties has probability
at least $1-p$.

On each such fiber the mean square of $W$ is bounded by $C_p$ times
the mean square of its fiber gradient. Indeed the cylinder has a
fixed positive volume fraction, and integration along its axis
bounds the integral there by the gradient integral using the zero trace.
To bound the variance on the whole fiber, integrate the squared
difference between two values along the joining segment and use
Cauchy--Schwarz. On each half segment changing variables in the nearer
endpoint costs at most $2^q$ in dimension $q$, fixed here.
To justify slicing the trace, approximate in $H^1(P)$, with
$P=B\mathcal{P}_n(L)$, by smooth functions on the closed polytope.
The traces converge in $L^2$ on the facet. Fubini in the anchored
coordinates gives, along a subsequence, both convergences on
almost every fiber, since $S_e$ uses only sites in $D$.
The fiber gradient is bounded by
$C|\nabla_E W|$ since $B$ has bounded operator norm. Integrate over
these exteriors and use Cauchy--Schwarz on the exceptional ones
to obtain \eqref{lin:tr}.
\end{proof}

\subsection{A uniform bound for the covariance}

\begin{proof}[Proof of Theorem~\ref{lin:main}]
Write $P=B\mathcal{P}_n(L)\subset E$. Its image law is uniform because
$B$ is a linear isomorphism onto $E$ on the chosen subspace.
By the Kannan--Lov\'asz--Simonovits inequality of Song and Zhang
\cite[Theorem~6.1]{lin:sz}, in the covariance formulation of
Bizeul, Klartag and Lehec \cite[Theorem~1.1, (6)]{lin:bkl},
the Poincar\'e constant of a
log-concave probability law on $E$ is at most $C_0$ times the
operator norm of its covariance. We show that $\lambda$ is bounded.

Let $q\in E$ be a unit top covariance eigenvector and put
$f=q\cdot(y-\mathbb E y)$. Take the mean-zero Neumann solution
$-\Delta_E g=f$ on $P$. Its gradient $W=\nabla_E g$ satisfies
\begin{equation}\label{lin:bochner}
 \mathbb E W=\lambda q,\qquad
 \mathbb E|W|^2\le C_0\lambda^2,\qquad
 \mathbb E|DW|^2\le\lambda .
\end{equation}
Indeed Poincar\'e gives existence by the Riesz theorem. Testing
against linear functions gives the first assertion. Testing
against $g$ gives
$\mathbb E|W|^2=\mathbb E fg\le
 \sqrt{C_0}\lambda(\mathbb E|W|^2)^{1/2}$.

For the third assertion we give the approximation at corners.
On any smooth bounded convex domain, Reilly's formula with zero
normal derivative gives
$\int |D^2g|^2\le\int(\Delta g)^2$ because the boundary second
fundamental form is nonnegative
\cite[Theorems~1.1 and~2.5]{lin:KM}. Write the inequalities of
$P$ as $\ell_j\ge0$ for $1\le j\le J$ and take the outer domains
\[
 P_m=\left\{y\in E:\ \sum_j e^{-m\ell_j(y)}<2J\right\}.
\]
Convexity and the strict inequality on $P$ make the level
regular. These domains lie between $P$ and
$\{\ell_j\ge-\log(2J)/m\ \forall j\}$. The latter polytopes
are bounded by the same recession argument and decrease to $P$.
Solve on $P_m$, centering $q\cdot y$ and the solution there.
The covariance norms converge to $\lambda$, so the same test
against the solution and Poincar\'e give a uniform $H^1$ bound.
The smooth-domain estimate bounds their squared Hessian integrals
by the integrals of the squared data, tending to $|P|\lambda$.
A weak $H^2(P)$ limit solves the original weak equation by testing
against smooth functions. The integrals over $P_m\setminus P$
vanish by Cauchy--Schwarz. This proves \eqref{lin:bochner} by
lower semicontinuity.

On $S_e=0$ the normal is proportional to the projection of the
$e$-th coordinate vector onto $E$. Thus $W_e$ has zero trace
there by the weak equation and integration by parts. Apply
\eqref{lin:tr} to these components and sum over edges to obtain
\[
 \lambda^2=|\mathbb E W|^2
 \le C_p\lambda+2p C_0\lambda^2 .
\]
Taking $p<1/(4C_0)$ gives $\lambda\le2C_p$ simultaneously for
all $n\ge n_0(p)$ and $L\ge L_0(p)$. This proves \eqref{lin:pi},
and \eqref{lin:site} gives the exponential moment in
\eqref{lin:tails}.

Finally $L\mapsto\log Z_n(L)$ is increasing and concave.
Every cap slack $H=L\pm(\nabla_b u_x)_i$ has log-concave survival
function $G$, with $G(0)=1$ and $G(1)\ge1-Ce^{-cL}$ by the
exponential moment. Hence $(\log G)'(0+)\ge-C'e^{-cL}$.
The union bound on slabs lost when tightening the caps gives
$(\log Z_n)'(L-)\le CN e^{-cL}$. Integration proves
the last estimate of \eqref{lin:tails}.
\end{proof}

\subsection{The infinite crystal}

For a finite set $D\subset\Lambda$, the displacement specification
is uniform Lebesgue measure on the values of $(u_x)_{x\in D}$
satisfying all the above inequalities on edges incident to $D$,
with the outside values held fixed. No mean condition is imposed
in this specification.

\begin{theorem}\label{lin:infinite}
For every $L\in[L_0,\infty]$ there is a stationary, ergodic
displacement Gibbs law $\nu_L$ satisfying
$\mathbb E\exp(c|u_0|)\le C$.
Choose a sufficiently small fixed $\delta>0$ and put
\[
 t>0,\qquad a_t=1+1/t,\qquad L=\delta t,\qquad
 X_x=a_t x+u_x/t .
\]
For sufficiently large finite $t$, $\{X_x:x\in\Lambda\}$ under
$\nu_{\delta t}$ is a packing of unit balls whose translation
symmetry group in law is precisely $a_t\Lambda$. Setting
$G_j=2\pi a_t^{-1}T^{-\mathsf T}e_j$ for $1\le j\le d$,
almost surely
\begin{equation}\label{lin:bragg}
 \lim_{r\to\infty}\frac{1}{r^d}
  \sum_{X_x\in a_tT[0,r)^d}\cos(G_j\cdot X_x)
   =\mathbb E_{\nu_{\delta t}}\cos(G_j\cdot u_0/t)
   \ge1-Ct^{-2}.
\end{equation}
\end{theorem}
\begin{proof}
Lift $\nu_{n,L}$ periodically and take a local weak limit, which
exists along a subsequence by \eqref{lin:tails}. This gives the
moment bound and stationarity. To check the specification, first
add a common independent centered Gaussian displacement of
covariance $I/N$ to the finite-volume field. This preserves the
limit and makes the joint density proportional to
\[
 \exp\left(-\frac1{2N}\left|\sum_{x\in V_n}u_x\right|^2\right)
\]
on the allowed fields, without the mean constraint.
For fixed $D$ and large $n$, condition on $V_n\setminus D$
on the torus, before lifting periodically. The coefficient
$N^{-1}\sum_{x\in V_n\setminus D}u_x$ in the conditional linear
term tends to zero in probability. It is the added Gaussian
minus $N^{-1}\sum_{x\in D}u_x$. Almost surely in the limit
every contact and every finite cap slack is strictly positive.
Indeed for each such slack $S$, the estimate $\Pr(S<r)\le r$
for $0<r\le1$ in the proof of Lemma~\ref{lin:short} passes to
this open event in the limit.

Consequently the limiting conditional polytope contains an interior
point for almost every exterior. It is bounded, locally uniformly
in the exterior values, since a recession direction supported in
$D$ would extend by zero to one on a large torus. Each boundary
hyperplane has zero Lebesgue measure in the varying coordinates.
The normalized conditional integrals against bounded continuous
local tests thus converge at these data by dominated convergence,
including the vanishing linear term and the quadratic term of
order $N^{-1}$. Each fixed local exterior test uses sites
distinct modulo $n\Lambda$ and disjoint from $D$ for large $n$.
Passing to the limit against such bounded continuous tests gives
the specification by a monotone class argument.

For ergodicity let $F$ be a bounded smooth cylinder function with
bounded derivatives, and average its translates over $T[0,r)^d\cap
\Lambda$ for integral $r$. On a much larger torus the gradient
$g$ of this average in the site variables, before projecting out
the zero mode, satisfies $\|g\|_1\le C_F$ and
$\|g\|_2^2\le C_F r^{-d}$. By \eqref{lin:pi} and
Lemma~\ref{lin:ell} the variance is at most
\[
 \frac C N \mathbb E\sum_{\theta\ne0}
   \frac{|\widehat g(\theta)|^2}{|\theta|^2}
 \le C_F r^{2-d},
\]
with the unnormalized Fourier transform. Use the first norm bound
below frequency $1/r$, and Parseval with the second one above it.
The estimate passes to the limit at fixed $r$. Such tests are
dense in $L^2$, so any invariant function is constant by pairing
it with these averages.

Since $\mathcal S$ generates $\Lambda$, a path of at most
$C|x-y|$ contact steps joins any two sites $x,y$. Thus the cap
gives $|u_x-u_y|/t\le C\delta|x-y|$. At noncontacts the distance
between centers is at least $(a_t-C\delta)\sqrt6>2$ for small
$\delta$. At contacts the projection on $b/2$ is
$2+S_e/t\ge2$. The centers therefore give a packing.

The variance estimate for the bounded cosine test, summed over
integer $r$, gives almost sure convergence of the averages over
labels by Chebyshev and Borel--Cantelli. For any label contributing
to the physical sum, $|x|\le C(r+|u_0|/t)$ by the preceding
lower Lipschitz bound. On $|x|\le C' r$ the maximum displacement
is almost surely $O(\log r)$ by the exponential moment and a union
bound. Hence the change from the label sum to the physical sum,
including nonintegral $r$, affects only $O(r^{d-1}\log r)$ terms.
This proves the equality in \eqref{lin:bragg}. The lower bound
follows from $1-\cos s\le s^2/2$. The same convergence holds with
the complex exponential. Any translation symmetry $h$ must preserve
the nonzero limiting coefficients and hence satisfy
$G_j\cdot h\in 2\pi\mathbb Z$ for every $j$. Conversely every element
of $a_t\Lambda$ is a symmetry by stationarity of the displacement law.
\end{proof}

\subsection{Comparison with the gas at fixed activity}

Write $\Xi_{n,t}$ for the grand partition function of the gas on
$\mathbb R^d/(na_t\Lambda)$ and $\Xi_{n,t}^\mathrm{lab}$ for its
restriction to images of $\mathcal P_n(\delta t)$ under
$X_x=a_t x+u_x/t+h$, with $h$ in a half-open fundamental cell of
$a_t\Lambda$. For all sufficiently large $n,t$,
\begin{align}
 \Xi_{n,t}^\mathrm{lab}
 &=e^{tN} a_t^d N^{d/2} t^{-d(N-1)} Z_n(\delta t),\label{lin:part}\\
 \frac1{N a_t^d}\log\frac{\Xi_{n,t}}{\Xi_{n,t}^\mathrm{lab}}
 &\ge c e^{-Ct} .\label{lin:gap}
\end{align}
For \eqref{lin:part}, make $\delta$ smaller if necessary. Each
center has exactly one neighbor with relative position in a fixed
small ball about $a_t b$ for each $b\in\mathcal{S}$. Indeed the
contact directions are separated, and all noncontacts are a
fixed distance farther than $2a_t$ by the same path bound as above.
These assertions hold in the periodic lift. Thus two labelings
giving the same configuration differ by a common shift of the labels.
On corresponding lifted edges their increments agree, so the
two displacement fields agree after reindexing, by the zero-mean
condition. The phases then differ by an element of $a_t\Lambda$.
The choice of fundamental cell fixes the phase and the label shift
modulo $n\Lambda$. The parameterization is injective. In the ordered
configuration integral its $N!$ permutations cancel the factorial.
The orthogonal splitting into common translation and zero-mean
coordinates gives the displayed Jacobian.

To see \eqref{lin:gap}, first note that all these packings have
covering radius bounded uniformly in $n,t$. The field $u_x/t$ is
$C\delta$-Lipschitz on $\Lambda$. Extend each component to
$\mathbb R^d$ with the same scalar Lipschitz constant by taking
the infimum of the cones based at the lattice values \cite{McShane}. The vector
extension $w$ has Lipschitz constant at most $\sqrt d\,C\delta<1$.
For every $y$ the equation $a_t x+w(x)+h=y$ has a solution by
contraction. Approximating this $x$ by a lattice site proves the
covering assertion, also on the torus.

Choose a ball $B$ of fixed radius larger than this bound.
A maximal disjoint family of translates on the torus has at least
$cNa_t^d$ members, since the doubled balls cover. Every ball
must contain a center in the restricted ensemble. In the gas, conditional on any exterior, the probability
of emptying one such ball is at least
\[
 \left(\sum_{k=0}^{k_*}\frac{e^{tk}|B|^k}{k!}\right)^{-1}
 \ge c'e^{-C't},
\]
where $k_*$ is a fixed packing bound. By successive conditioning,
\[
 \Xi_{n,t}^{\mathrm{lab}}/\Xi_{n,t}\le
       (1-c'e^{-C't})^{cNa_t^d},
\]
which proves \eqref{lin:gap}. The same empty-ball test in infinite volume rules
out the gas Gibbs specification for the ordered law of
Theorem~\ref{lin:infinite}.

In particular, by \eqref{lin:part} and \eqref{lin:tails}, the
unrestricted pressure has the lower bound
\[
 \frac{\log\Xi_{n,t}}{N a_t^d}\ \ge\
 a_t^{-d}\left(t-d\log t+\frac{\log Z_n(\infty)}{N}-Ce^{-ct}\right).
\]
Even an exponentially small discrepancy per unit volume matters
when using a variational principle at fixed $t$.

\subsection{Identification of the entropy constant}

The periodic and pinned contact volumes have the same entropy
per site. With the notation $P_n(2),s_n,s$ of
Section~\ref{fv:sec}, one has
\begin{equation}\label{lin:constant}
 \left|\frac{\log Z_n(\infty)}{N}-s_n\right|
       \le C\frac{\log n}{n},\qquad
 \lim_{n\to\infty}\frac{\log Z_n(\infty)}{N}=s .
\end{equation}
To prove the first bound, represent the torus by the block $B_n$
and choose one of its pins as an anchor. Set that displacement
to zero and use Lebesgue measure on the remaining sites. Subtracting
the spatial mean maps the resulting region to
$\mathcal P_n(\infty)$ with Jacobian $N^{-d/2}$. In each Cartesian
component the Gram matrix of the map is
$I_{N-1}-{\bf1}{\bf1}^{\mathsf T}/N$, with determinant $1/N$.

For a lower bound take $P_n(2-1/n)$ on the free sites and let the
remaining pins vary independently in balls of radius $1/(4n)$,
keeping the anchor fixed. Every edge crossing the seam has two
pinned endpoints. As in \eqref{fv:lower}, all slacks are nonnegative,
and the loss in log volume from the smaller allowances, the pins,
and the Jacobian is at most $C N(\log n)/n$.

For the upper bound sample the anchored region $D$ uniformly
and let $v$ be the vector of nonanchor pins. Given $v$ the free
sites range over a translate of $P_n(b)$ with $b_e=S_e$ on
internal edges, as in \eqref{fv:allow}. All seam constraints
involve only pins. Thus the marginal density at $v$ is
$|P_n(b)|/|D|$. Comparing this density with the standard Gaussian
density $\gamma$ by Jensen and using concavity in $b$ gives
\[
 \log |D|\le\mathbb E\log |P_n(b)|-\mathbb E\log\gamma(v)
 \le\log|P_n(2)|+CN/n .
\]
Indeed the slacks are unchanged by anchoring and have mean two.
Each of the $O(N/n)$ pin coordinates is a difference of two
centered coordinates, with bounded second moment by \eqref{lin:tails}.
This proves the upper bound in \eqref{lin:constant}.
The limit follows from \eqref{fv:limit}.

In particular, \eqref{lin:tails}, \eqref{lin:part},
\eqref{lin:gap} and Theorem~\ref{fv:pressure} imply for large $t$
\[
 c e^{-Ct}\le
 \liminf_{n\to\infty}\frac{\log(\Xi_{n,t}/\Xi_{n,t}^{\mathrm{lab}})}{N a_t^d}
 \le\limsup_{n\to\infty}\frac{\log(\Xi_{n,t}/\Xi_{n,t}^{\mathrm{lab}})}{N a_t^d}
 \le C t^{-1/107}(\log t)^2 .
\]
Thus the prescribed-neighbor law captures the constant term of
the pressure even though its covering property precludes the
empty regions forced by the hard-sphere Gibbs specification.

\section{Rigidity and displacement estimates in material coordinates}
\subsection{Rigidity of the Leech contact graph}\label{sec:leech-rigidity}

Let $\Lambda$ be the Leech lattice with minimum squared norm $4$,
$d=24$ and $S=\{b\in\Lambda:|b|=2\}$. Write $D_bu(x)=u(x+b)-u(x)$
and $B_bu=b\cdot D_bu$. Put
\[
 c_S=\frac{d}{4|S|},\qquad
 Au(x)=c_S\sum_{b\in S} D_bu(x)\otimes b .
\]
We use the spherical $11$-design property of $S/2$
\cite{leechCK}. In particular $c_S\sum_{b\in S}b\otimes b=I$.

\begin{lemma}\label{lem:leech-local-korn}
For $h,k\in\Lambda$ each component of
\[
 D_hD_k u,\qquad D_hu-(Au)h,\qquad \operatorname{sym}Au
\]
is a finite real linear combination of translates of the rows
$B_bu$ for $b\in S$. The coefficients and translates can be
fixed independently of $u$. In particular, for any fixed finite
set of steps, these identities hold in the interior of a chart
after discarding a fixed number of layers.
\end{lemma}

\begin{proof}
Work at the origin. By Lemma~\ref{star:gen} we can join it
to $h,k,h+k$ by fixed paths of minimal steps. We can include
paths to any other prescribed finite set as well. Let $F$ be the
union of the closed stars along these paths, including the
closed star at zero. We claim that if every contact row with
both endpoints in $F$ vanishes, then $u$ on $F$ is an
infinitesimal rigid motion.

Indeed, move each $x\in F$ to $x+s u(x)$ for small $s>0$.
On a contact the squared distance becomes exactly
$4+s^2|D_bu(x)|^2$. Every other distance stays bounded away
from two. Thus this finite configuration is a packing, and
each chosen star has all its gaps bounded by $O_u(s^2)$.
By the star estimate preceding Lemma~\ref{lem:localcharts},
there is an orthogonal matrix $Q_x(s)$ such that
\[
 b+sD_bu(x)=Q_x(s)b+O_u(s^2)\qquad(b\in S).
\]
We use the original labels here, as the matching for small $s$
can differ only by a symmetry of $S$. Summing the outer products
with $c_S b$ gives
$Q_x(s)=I+sAu(x)+O_u(s^2)$. Orthogonality makes $Au(x)$ skew,
and comparison of the linear terms gives $D_bu(x)=Au(x)b$.
The rigid motions on successive stars agree because their
intersection affinely spans by Lemma~\ref{star:gen}.
Thus $u(x)=u(0)+Au(0)x$ throughout $F$ and all three expressions
vanish at zero. Each component therefore annihilates the kernel
of the finite contact matrix on $F$ and belongs to its row space.
Translation gives the result at every site.
\end{proof}

\begin{corollary}\label{cor:leech-global-korn}
Consider a finite graph locally identified with the contact graph
of $\Lambda$, with changes of labels on overlaps given by lattice
isometries. Vectors in the local frames transform by the linear
parts of these isometries. Assume every free vertex has a complete
chart of a sufficiently large fixed radius. Set $u=0$ at all other
vertices. In a local chart compute both endpoints of an increment
in a single frame. Then
\[
 \sum_{x,b}|D_bu(x)|^2\le C\sum_{x,b}|B_bu(x)|^2 .
\]
Here and below it suffices to include terms in which the field can
be nonzero.
\end{corollary}

\begin{proof}
Take the chart radius large enough to contain the stencils of
Lemma~\ref{lem:leech-local-korn} at every neighbor of a free site.
Applying that lemma for $h\in S$ and summing with bounded overlap gives
\[
 \sum_{x,b}|D_bu(x)-Au(x)b|^2+\|\operatorname{sym}Au\|_2^2
 \le C\sum_{x,b}|B_bu(x)|^2 .
\]
All terms are frame independent, as $Au$ transforms by orthogonal
conjugation. To bound the full gradient write
$A_i=c_S\sum_b b_i D_b$ for the scalar derivative in a local frame.
For the contracted sums one has
\[
 \sum_{x,i,j} (A_i u_j)(x)(A_j u_i)(x)
 =-\sum_{x,i,j}u_j(x)(A_i A_j u_i)(x)
 =\sum_x\Big(\sum_i A_i u_i(x)\Big)^2 .
\]
Indeed $A_i$ is skew-adjoint under contraction. The central
coefficient vanishes by antipodality, and reversing an edge in a
common frame negates $b_i$. In the middle expression only free
$x$ occur, so the two derivatives commute in its two-step chart.
This proves the second equality by a second edge reversal. Hence
\[
 2\|\operatorname{sym}Au\|_2^2=\|Au\|_2^2+
 \|\operatorname{tr}Au\|_2^2 ,
\]
which proves the bound without a global choice of frames.
\end{proof}

\begin{remark}\label{rem:leech-perturbed-korn}
Suppose a row $B_b$ is replaced by a row $\widetilde B_b$ on the
same endpoints with coefficient error at most $a_e$ on the edge $e$.
Put $m_x^2=\sum_{e\ni x}a_e^2$. The squared norm of the row
errors on $u$ is at most $C\sum_xm_x^2|u(x)|^2$. Thus the
corollary and the triangle inequality give
\[
 \sum_{x,b}|D_bu(x)|^2+\sum_x m_x^2|u(x)|^2
 \asymp \sum_{x,b}|\widetilde B_bu(x)|^2+\sum_x m_x^2|u(x)|^2 .
\]
In particular the same comparison holds at every linear interpolation
of the rows. One may also vary the vector increments on the left
by coefficient errors bounded by $a_e$.
\end{remark}

\section{Local coordinates and the geometry of replacements}
\label{lg:section}

A replacement requires two geometric facts. The local lists must
exclude remote collisions even for displacements larger than a
lattice spacing. Also the possible reverse moves must be visible
from the new lists, although the particle number may have changed.
We adapt \cite[Sections 5--6]{OneWell} and \cite[Sections 3--5]{RD}
to round annuli. We keep the orientation of each numbering and
use collars wide enough for the cells that cross a round cut.

\subsection{Numbering a neighborhood}

Write $d=24$, let $\Lambda$ have covolume one, let
$S=\{b\in\Lambda:|b|=2\}$, and write
$P=\{U\in O(d):U\Lambda=\Lambda\}$. The set $S$ generates
$\Lambda$ \cite{localCS} and the covering radius is $\sqrt{2}$
\cite{slotCPS}.
In particular the orthogonal symmetries of $S$ are precisely $P$.
Choose a large constant $L>40$, separated from the lengths of
all lattice vectors. Here and only in this section $L$ denotes
the fixed list radius, i.e.\ $L'$ in the variant following
\eqref{eq:localq}. A particle $x$ is \emph{full} if there is a
bijection
\[
  j_x:\Lambda\cap B_L(0)\longrightarrow X\cap B_L(x),
 \qquad j_x(0)=x,\qquad
  \max_v |j_x(v)-x-Qv|\le\delta
\]
for some $Q\in O(d)$. Here $X$ is the packing and $B_L$ is an
open Euclidean ball. We call $j_x$ a numbering and its entries
ports. The other particles are deficient. The tolerance can be
$\delta=(\log t)^{-A}$ for any fixed $A>0$. We only need
$0<\delta\le\delta_0$ with $\delta_0$ sufficiently small.
If a packing in $B_{L+3}(x)$ agrees to within $\delta/3$
in both directions with a rigid copy of $\Lambda$, it is full
at $x$. Indeed, recenter the copy at the partner of $x$
and use the distance of $L$ from the shells.

There are exactly $|P|$ numberings, acted on simply transitively
by $P$. To see this, two numberings differ by a permutation
of a fixed finite set. At zero error the relative orthogonal
map realizes this permutation and takes $S$ onto $S$.
Compactness excludes all other permutations at small positive
error. We can use any fitted $Q$ when making estimates.
For a fixed numbering their differences are $O(\delta)$
in operator norm since $S$ spans.

Suppose $y=j_x(b)$ is full and $|b|\le L/2$. The numbering
at $x$ fixes a unique numbering at $y$ by the rule
\begin{equation}\label{lg:transport}
 j_y(c)=j_x(b+c)\qquad (c\in S).
\end{equation}
Indeed these common particles lie strictly inside both test
balls and their distances from $y$ are $2+O(\delta)$.
Their labels at $y$ form the entire set $S$. The matching of
these two copies of $S$ comes from $P$ by the same compactness
argument. This proves uniqueness and shows that the fitted
frames differ by $O(\delta)$ after transport. Whenever both
sides of \eqref{lg:transport} are defined the equality then
holds for the corresponding longer steps, by separation.
Along any bounded number $m$ of steps through full particles
the developed endpoint is $x+Qv+O_m(\delta)$, where $v$ is
the sum of the labels of the steps. For any fixed $m$ chosen
in advance, the final particle and its numbering are therefore
the same on two such paths with the same sum. Distinct sums
have distinct endpoints. The last step can end at a deficient
particle if no final numbering is required.

For the geometric tests alone we use an auxiliary interpolation.
The material Voronoi cells used in the volume identity retain
their own interpolation. The two constructions give the same
lattice labeling and need not give the same surfaces between
sites. Use the Delaunay polytopes of $\Lambda$ and their barycentric
subdivision. Each face barycenter is given the average of the
positions of its vertices, with the usual affine interpolation
on the resulting simplices. This commutes with $\Lambda\rtimes P$.
The full-dimensional cells have diameter at most $2\sqrt{2}$,
since the empty circumspheres have radius at most $\sqrt2$.
They have finitely many shapes modulo lattice translation,
as do their subdivisions. Every point of a cell has distance
at most $\sqrt2$ to a vertex of that cell. In fact if
$z=\sum_i\theta_i v_i$ is a convex combination, with $a$ and
$R$ the circumcenter and radius, then
$\sum_i\theta_i |v_i-z|^2=R^2-|z-a|^2$.
All these statements hold on any developed fixed patch,
with $O(\delta)$ errors in the length bounds. On its simplices
the interpolated map has gradient $Q+O(\delta)$ in the fitted
numbering. On a fixed ball with sufficiently many extra layers
the interpolation is injective, and its image contains a
slightly smaller ball about the corresponding particle.
This follows by integrating the gradient bound on segments
and using the degree on the boundary. In the covered part,
every particle belongs to the chart by the strict inequality
$\sqrt2<2$. Two local maps agree after a unique affine change
of labels on each sufficiently small overlap of their interiors.
Indeed the short paths joining their local patches fit inside
a common enlarged chart. For this and the following fixed
patch arguments one takes a fixed number of steps first and
then reduces $\delta_0$.

\begin{lemma}[Continuation]\label{lg:dev}
Let $U$ be a connected open set. Assume that all particles
within a sufficiently large fixed distance of $U$ are full.
Either there is no particle within distance four of any point
of $U$ or the entire set is covered by local inverse charts.
In the latter case a choice of chart germ determines a single
inverse development $F:U\to\mathbb R^d$ if $U$ is simply
connected. Its derivative has distance at most $C\delta$
from the component of $O(d)$ prescribed by the initial germ,
almost everywhere, and $F^{-1}(\Lambda)=X\cap U$.
\end{lemma}
\begin{proof}
The subset of $U$ with distance at most four from a particle
is relatively closed. Near each of its points the preceding
fixed patches give distance at most $\sqrt2+C\delta$, so that
it is open as well. On a path in this set continue the initial
chart using the affine overlaps. Small loops give the identity
because all the charts there can be compared with a common
larger one. Subdivide a homotopy of two paths into sufficiently
small squares to obtain path independence. The derivative and
lattice preimage assertions hold in each individual chart.
\end{proof}

\subsection{Changing all free coordinates}

Record the graph joining all pairs of particles at distance
less than $L$, the full or deficient status, and, at the full
vertices, the numberings up to $P$, with the orientation of
each reading. Include the local lift differences on a torus.
For a graph with a legal realization, pin all vertices within
a sufficiently large \emph{graph} distance of a deficiency, i.e.\
hold their coordinates fixed. In the presence
of a fixed cut pin a collar on both sides as described below.
Further vertices may be pinned. On a torus the period increments
of closed paths and the lift increments along paths joining pins
are fixed. Equivalently the changes of all local lifts come from
one displacement at each vertex, zero at pins. We assume the
periods large compared with the fixed neighborhoods.

For each fixed $M$ the graph collar width may be chosen to
include every vertex within physical distance $M$ of a deficiency,
simultaneously in all legal realizations of this graph. To see
this move from a full vertex towards the given deficiency along
a nearest step of projection at least $c>0$ in that direction.
Such a step exists since $S$ is symmetric and spans. For $L$
sufficiently large this decreases the distance by at least $c/2$
while the distance is at least $L$. Stop at any deficiency or
use the final graph edge at distance less than $L$. Likewise,
sites within a fixed distance of a boundary plane of a free
box are within bounded graph distance of a deficiency since
one can take steps of positive outward projection until forced to stop.

\begin{lemma}[Preservation of the graph]\label{lg:motion}
Start from a legal realization and keep the indicated pins.
Allow only the lift changes specified above. Assume the new
coordinates satisfy the following local tests.
At every original full vertex its \emph{listed} neighbors,
with their old numbering, fit some orthogonal frame to
accuracy $\delta$, with the recorded determinant sign.
On every listed nearest edge the new length is at least two.
Then the new positions are a legal packing, realize exactly
the original graph, and preserve all numberings and deficiency
tests. They stay in the same convex container if there is one.
For an interior placement with a pinned cut they stay on the
prescribed side. The assertion about absence of unlisted
neighbors and preservation of the material identifications
also holds with any sufficiently small enlarged tolerance
in the listed tests, provided that the exact threshold tests
are made separately when deciding fullness.
\end{lemma}

\begin{proof}
Choose first a fixed radius $M$ much larger than $L$.
In the old realization take the union of whole material
Delaunay cells meeting the material balls of radius $M$
about the free vertices. Use a larger fixed chart for each
such ball. This is possible by choosing the pin distance
large enough. Indeed every bounded material displacement is
the sum of a bounded number of steps of $S$, and full
continuation holds for all the paths in these fixed charts.
The resulting complex is well defined. Whenever two old cell
images meet, their vertices are at bounded distance and fit
into a common larger chart, by the coverage and exclusion
argument above. Indeed a larger patch developed from one free
center covers the other with a fixed margin. Hard exclusion
identifies all overlapping labels, and the common stars then
identify the two cell lists. Hence identical cells are taken once and all
others meet face to face. Every exposed face has only pinned
vertices. At a fixed cut the same construction can be done
separately on either side by taking the collar wider than these
fixed charts.

Orient each subdivided simplex positively in the old physical
coordinates. In the proposed placement successive fitted frames
on each of the fixed charts still differ by $O(\delta)$ in
their transported numberings. For this assertion just compare
the shared prescribed lists on $S$ in \eqref{lg:transport}.
Consequently all the simplices remain positive in the assigned
orientations. The sum of the indicators of their open images,
counted with multiplicity, has the same distributional gradient
in both realizations. To see this integrate by parts against a
smooth vector field. The fluxes cancel in pairs on internal faces
and the exposed faces have exactly the same values. In Euclidean
space compact support then gives equality almost everywhere.

On a torus the two multiplicities can differ by a constant.
To check their integrals, join the positions by linear
interpolation in the given lifts. The derivative of the sum
of \emph{signed} simplex volumes equals the total oriented flux
of the piecewise affine velocities through the faces. This
follows by differentiating each determinant, and the polynomial
identity holds at a degenerate simplex too. The interior
fluxes cancel and the exposed velocities vanish. Thus the two
endpoint multiplicities on the torus agree almost everywhere.

The old multiplicity is at most one. The new open simplex
images therefore have disjoint interiors and their closed
union is the original closed union, by taking closures of the
sets of full measure in each simplex. About every free vertex
the new fixed chart covers the entire physical ball of radius
$L+3$. Another vertex of the complex strictly inside this ball
must be one of the chart vertices. Otherwise an incident
simplex would overlap the chart in positive volume outside
its own combinatorial incidence. More precisely, the smaller
ball is covered by simplices all of whose vertices belong to
the fixed chart, and an incident simplex of an unlisted vertex
would be distinct from every one of these.
A vertex outside the complex is pinned. Its old position
could not belong to the closed union by the cell bound
$\sqrt2+C\delta<2$ and hard exclusion. It cannot enter that
union now.

Within the chart no shell crosses the cutoff $L$ and the
non-nearest steps are separated from distance two. All pairs
with at least one free endpoint have therefore been accounted
for. A deficient vertex has all its original neighbors pinned
and can acquire no new ones. The listed tests give the full
status of every other vertex including any pinned full vertex
whose test uses moving particles. These facts also verify the
pin rule on the new graph. Finally the old simplex images lie
in the convex hull of their vertices, and the equality of the
closed unions holds separately on the two sides of a cut.
\end{proof}

A useful variant permits an initial realization in which the
listed nearest lengths at full sites are only at least $2-\eta$,
for a sufficiently small fixed $\eta>0$. Assume the same lists,
tests, pins and orientations, separation $2-\eta$ everywhere
and the hard bound on pairs not covered by the new length tests.
The conclusion is the same for a proposed placement satisfying
the stated tests including the hard bound two. Indeed the
proof uses old separation only to identify vertices in the
covered region and exclude vertices outside the complex from
its closed union. For both uses
$\sqrt2+C\delta<2-\eta$ suffices. The fixed-patch continuation
and local coverage used in that proof have this same property.

The tolerance enlargement in the last assertion of the lemma
does not relax the threshold deciding fullness. At either edge
of a collar impose the original fits on every list affected by
a change. In a patch with prescribed frame $Q$ the fits follow
if the nearest increments along the fixed paths differ from
$Qb$ by at most $M_0/t$, with $CM_0/t<\delta$, by summation.
The tangent constraint
\[
             (Qb/2)\cdot(X_{v+b}-X_v)\ge2
\]
suffices for exclusion. Where we omit it we impose the true
length constraint.

\subsection{Round annuli and cuts}

Use $\mathcal B_s=\{|v|\le s\}$ and
$\mathcal A_{r,s}=\{r\le |v|\le s\}$ both for the solid regions
and for their lattice sites. We need paths inside their sets of
sites. For $s\ge4r$ and $r$ sufficiently large, any two sites of
an annulus can be joined there by nearest steps of total length
at most a constant times their distance. The same holds for
large balls, and for annuli of any fixed ratio strictly
larger than one after increasing the minimum radius. Here are
details. Round points at intervals of
length at most one on a continuous curve to nearest lattice
sites. Successive rounded points can be joined at a fixed cost,
since $S$ generates $\Lambda$. This stays within a fixed
distance $D$ of the curve. To start and end in the interior
with this margin, push a site near the outside inward by a
step $b\in S$ with $v\cdot b\le-c|v|$ and repeat a bounded
number of times. The step exists since $S$ is symmetric and
spans. Near the hole use outward steps. In the inset connect
by a segment, replacing any part crossing the inner ball by
a shorter spherical arc. The bounded additive costs are
absorbed by the lattice separation for distinct endpoints.

A chart on one of these regions means a labeling by its sites
with full particles, the prescribed steps and consistent
numberings. Test all pairs of labels within $L/2$ and all
overlaps of their listed neighborhoods needed for interpolation.
In particular the interpolation at the boundary uses extra
vertices of cells there, read from the full lists. Any point in
the solid region has a lattice site of the region within distance
six, by shifting radially into the interior before rounding.
All vertices of its incident cells are then within distance
nine of such a site. The short overlap checks in
\eqref{lg:transport} give the same values in intersecting cells.
We may increase $L$ once for these fixed checks. The same
verification works for the Voronoi interpolation used in
Section~\ref{sec:localvol}. In its case include also all
lattice sites used in the affine representations of subdivision
vertices. The interpolation in either convention is continuous,
and the two conventions coincide on all lattice sites.
The gradient of the interpolation $Y$ is within $C\delta$
of a single component of $O(d)$, by continuation along the
paths in the region.

\begin{lemma}\label{lg:rigid}
On a solid ball or a round annulus of ratio at least four, a
Lipschitz map $Y$ with $\operatorname{dist}(DY,SO(d))\le\epsilon$
almost everywhere satisfies
\begin{equation}\label{lg:metric}
 \big||Y(p)-Y(q)|-|p-q|\big|\le C\epsilon |p-q|.
\end{equation}
On a ball or any concentric subannulus of fixed ratio it
differs uniformly from one rigid motion by at most $C\epsilon$
times the outer radius. A reflection of the target gives the
same assertions for the other component.
\end{lemma}
\begin{proof}
On a ball or the annulus of ratio four use the geometric
rigidity theorem of Friesecke, James and M\"uller
\cite[Theorem 3.1]{frFJM} and Poincar\'e's inequality.
For a domain $D$ of diameter $a$ this gives an affine isometry
$T_D$ with
\[
 \frac{1}{|D|}\int_D |Y-T_D|^2\le C\epsilon^2 a^2.
\]
On two overlapping balls of comparable radius $h$ with
intersection containing a ball of radius $ch$, the isometries
therefore differ by at most $C\epsilon h$ throughout distance
$O(h)$ of that intersection, by equivalence of affine norms.
To obtain the pointwise bound on the unit domain, cover it
by finitely many interior balls and smooth boundary coordinate
neighborhoods. These neighborhoods are bi-Lipschitz images
of cubes with smaller concentric patches still covering
the closure, using half cubes at the boundary.
From any point in a smaller patch to a fixed interior point
of its coordinate cube take the image of a straight segment.
At fraction $2^{-j}$ of the segment its distance to the
boundary is at least $c2^{-j}$. The portion between fractions
$2^{-j-1}$ and $2^{-j}$ is covered by a bounded chain of
overlapping interior balls of radius comparable with $2^{-j}$.
Compare the largest ball to $T_D$ in mean square and telescope.
Continuity gives the bound at the endpoint. For two close points at distance $h$
in a fixed patch, take a common point of the coordinate cube a distance at
least $ch$ from its faces and within $Ch$ of both preimages.
Start the two chains with a common ball there and use radii
comparable with $2^{-j}h$. Their combined error is at most
$C\epsilon h$. This gives \eqref{lg:metric} at the boundary
as well as in the interior. The proof applies to any one
fixed ratio and to cubes.

For a wide annulus use overlapping bands of ratio four
with successive inner radii doubled, adding a final band
ending at the outer radius. Two points whose radii differ
by a factor at most two lie in a common band. On successive
bands of scale $a$ the fitted motions differ by $O(\epsilon)$
in their linear parts and $O(\epsilon a)$ at zero. The sum
of these discrepancies at a point of radius $u$ from its
band up to scale $w$ is bounded by
$C\epsilon(w+u\log(w/u))\le C'\epsilon w$. For radii differing
by more than a factor of two this proves \eqref{lg:metric}.
\end{proof}

For small $\delta_0$ this proves injectivity from local tests
alone. An embedded ball fills the bounded side of its boundary
sphere, by Jordan--Brouwer separation and invariance of domain
\cite[Section 2.B]{Top}. For an annulus,
its open image is a whole bounded component of the complement
of the two boundary spheres. Indeed it is open there and
relatively closed by compactness. Both spheres belong to its
boundary, so they are nested, the smaller diameter on the
inside. Every particle in the image at a fixed sufficient
distance from its boundary is a chart vertex, by the cell
covering bound and exclusion.

For a cut of integral radius $h$ take a fixed large integer
$H$ and use the actual separating surface
\[
                  Y(\partial\mathcal B_{h+H+1/2}) .
\]
Its coordinates depend only on the retained labels of radius
at least $h$. No lattice site is on this sphere in material
space. Pin the collar of labels from $h$ to $h+3H$.
The erased particles are all particles strictly inside the
surface except the retained labels there. A regular replacement
supplies exactly the labels of radius less than $h$.
The separating surface stays fixed throughout. Points inside
it lie in its convex hull, hence in the convex hull of its
defining vertices. An unlisted particle cannot lie on the
surface by the cell covering bound.

For a prescribed \emph{fixed} interaction range choose $H$ larger
than that range and the chart radii in Lemma~\ref{lg:motion},
with room for the distortions in \eqref{lg:metric}. Thus all
queries of this range crossing the cut use the pinned collar
on the retained side. Indeed the two layers at radii $h$ and
$h+3H$ are separated by order $H$, and deeper uncharted contents
are separated from both by the intervening annulus. Check all
lists at the inner join on the combined configuration.
For the interactions of growing range in Section~\ref{pass:sec}
we retain a wider trace. The extra labels of the trace stay
outside the erased part.

To glue the material complexes keep the old cells on the inner
side and change to lattice cells in the common collar, for
instance keeping every interface cell with a vertex of radius
less than $h$. The cells in the overlap are identical.
For the Voronoi volume calculation one can
instead assign each common cell to one side by its center.

\subsection{Competing replacements}

Call deficient particles and all particles occupied by an
active mark triggers. The occupied set of any mark includes
its determining paths, with the last available particle on
a failed query. Use $h=2{\mathcal K}r$ and $R=10^5 {\mathcal K}r$, ${\mathcal K}\ge100$,
where $\mathcal K$ denotes the geometric scale factor. Use large
integer $r,\mathcal K$.
A frame is a chart on $\mathcal A_{r,R}$ free of triggers.
On a torus take each of the fixed multiples of $R$ used below
smaller than its injectivity radius. Lift individual charts by
their paths from the anchor, comparing overlapping lifts by the
common sites. The bounded contact relations close in these
lifts, since a period shorter than the systole is zero.
Identify readings differing by a common element of $P$.
A frame is raw if there is no extension to a trigger-free
chart on $\mathcal B_R$. Any such extension is unique by
continuation. Fix a label $a$ with
$.099R<|a|<.101R$ as anchor for each numbered reading.
The physical center $z$ of the frame is the arithmetic mean of
$Y(v)$ for $1.4r\le |v|\le1.5r$. By symmetry the material
centroid is zero. Using the mean of the squared distances
to these points minus half the mean squared distance between
pairs, \eqref{lg:metric} gives
\begin{equation}\label{lg:radial}
       \big||Y(v)-z|-|v|\big|\le C\delta |v|,
                  \qquad r\le |v|\le R .
\end{equation}
A rigid motion on the band from $r$ to $4r$ shows by degree
that $z$ is inside the inner surface. Thus the physical band
$1.05r\le |x-z|\le .96R$ is covered with fixed buffers and
contains no triggers.

\begin{lemma}\label{lg:packets}
A raw frame has a nonempty set of triggers inside its surface
of radius $2r$. All of them are within $1.05r$ of its center.
Two raw frames with centers at distance at most $2.1r$ have
the same such set. This defines equivalence classes, and
distinct classes have center distances exceeding $.94R$.
Call the common inner trigger set the \emph{packet}.
From one numbered frame we can find all frames of its class
in common material coordinates using paths of length $O(R)$.
Neither the frame tests nor this enumeration require a search
among disconnected particles inside the packet surface.
Conversely, suppose a trigger $x$ has no triggers at distances
in $[r/100,10R]$ and the ball of radius $10R$ is in the
container. Then either the physical annulus of radii $r/10,5R$
is empty of particles or $x$ belongs to such a set.
\end{lemma}
\begin{proof}
If there were no inner trigger, the ball of radius $10r$
about $z$ would have a single inverse development by
Lemma~\ref{lg:dev}. This is injective by Lemma~\ref{lg:rigid}.
Choose the inverse germ in the overlap at radius $2r$.
Continuation gives agreement down to the boundary of radius
$r$ and on all the stencils through it. The bounded side
maps onto the entire missing material ball, by separation and
openness. Thus taking preimages of the lattice sites gives the
missing trigger-free extension, a contradiction. The clear
band of one frame and a near trigger of another exclude any
center distance in $(2.1r,.94R]$. This gap gives transitivity.
It also shows that the two nonempty inner trigger sets coincide
whenever the centers are close.

For a comparison use a site at radius between $20r$ and
$21r$ of the first frame. It occurs in every other frame
of the same class at a radius between $15r$ and $26r$, by
\eqref{lg:radial} and coverage. Conversely such a coincidence
implies membership by the gap. Try all these labels and
numberings, following the paths in the annulus to the proposed
anchor and verifying the frame, the coincidence and rawness.
All inverse developments in this class are defined on the
same connected physical annulus of radii $10r,.8R$ about
the first center. Their relative affine isometries there
are constant by local continuation and compose consistently.
The comparison points determine these maps. In particular
the material origins in the common coordinates are lattice
points. Identical origins give identical frames up to $P$,
by continuation throughout the material annulus.

For the converse, the presence of a particle in the indicated
annulus gives a single inverse development on the annulus
$r/50<|y-x|<9R$, by Lemma~\ref{lg:dev} and simple connectivity.
Apply Lemma~\ref{lg:rigid} between radii $r/20$ and $4R$.
Round the image of one point on the inner sphere to a lattice
point $c$ within $\sqrt2$. The developed inner surface is
within $r/8$ of $c$. The outer surface encloses $c$ and
is farther than $3R$ from it. Indeed compare on the band
of radii $R,4R$ with a rigid motion and telescope as in
Lemma~\ref{lg:rigid} to put $c$ within $r/20+C\delta R+\sqrt2$
of the center of that motion. The developed region therefore
contains $c+\mathcal A_{r,R}$ with a fixed buffer. Its inverse
gives a frame whose surface of material radius $2r$ encloses
$x$, by separation of the two boundaries. A trigger-free
extension is impossible. Indeed $x$ would be in the
buffered interior of its image, hence would be one of its
trigger-free labels by the covering assertion.
\end{proof}

Choose one of the $|P|$ common readings uniformly and select
the lexicographically least origin in that reading. Translating
the comparison coordinates preserves this order. Transport
and matching commute with every physical isometry, hence so
does the law of the selection. If proper rotations are needed
in an estimate for a negative reading, reflect the physical
chart and the forces together, then transform back.

On making a trigger-free replacement in the selected frame,
the new center particle is within $C\delta h$ of the old
center. Indeed use a common retained shell of radii $2h,3h$,
compare its centroid to each center by the rigid motions on
successive bands, and sum the errors as in
Lemma~\ref{lg:rigid}. In the output a possible reverse location
is a particle with a trigger-free chart on $\mathcal B_{R/2}$,
called a slot. Two slots conflict if either is in the other's
chart of radius $R/4$. Actual simultaneous replacements
leave their half balls intact and give nonconflicting slots
by class separation. Nonconflicting slots are at distance
greater than $.24R$ by coverage. In particular their collars
through $10{\mathcal K}r$ are disjoint.

\begin{lemma}[Reverse tests]\label{lg:locality}
In the output join slots at distance at most $C_0 R$ on the
graph of full particles with nearest steps. For $C_0$ sufficiently
large all conflicts are joined and the degree on nonconflicting
families is bounded by a constant. On such a family the following
tests and weights factor over connected components.
\begin{enumerate}
\item The restored frames are the selected numbered members of
distinct raw classes.
\item On this event, the product of the rejection probabilities
for the other classes after restoration, divided by the output
product over all classes.
\end{enumerate}
Assume these probabilities are positive and use only class
searches, numerical data through radius $10\mathcal K r$ in the
clear annulus, and fixed buffer and eligibility tests. All
queries must be accessible in $O(R)$ steps on the indicated
graph, with terminal lists and flags. Each component uses only
its own restorations and the output balls of radius $C_0 R$
about its slots.
\end{lemma}
\begin{proof}
Restore any subset, first checking just the individual interiors
and clear collars. Compare each restoration with its own
\emph{original output} half ball through the shared collar.
The shell from $2h$ to $3h$ is unchanged by all other
restorations, even if two half balls overlap. The center
estimate thus applies before the outer tests. Each changed
part, including its new triggers, lies within $5\mathcal K r$
of its slot. Unchanged triggers are farther than $.48R$ from
that slot and triggers of other restorations are farther than
$.24R-5\mathcal K r$. A raw anchor must be between $.09R$ and
$.11R$ from some trigger, so it is retained in every case.

Track a search from a retained anchor up to its first changed
answer. Each excursion through an old interior with two retained
endpoints can be rerouted in the output half ball. Its endpoints
lie in the shared trace and the cost is at most a constant
times the original length, by \eqref{lg:metric} and the ball
path bound. For a path ending inside, stop at the trace.
Even a terminal list reaching across the cut is within bounded
distance of that trace. Each changed slot on which this answer
can depend is therefore within $C'R$ output steps of the anchor.
This bound holds for every subset of restorations. To search a
frame or its extension take prescribed paths to each label
and check the overlaps, stopping each failed path on its first
obstruction. Competitors are compared directly to the first
frame by Lemma~\ref{lg:packets}. Thus the radius bound does
not grow with the number of competitors.

For $C_0>2C'$ all slots affecting one search belong to the
same component. This also decides coincidences of classes.
For the ratio distribute each log rejection equally among
the numbered raw anchors of its class, assigning zero at other
anchors. Subtract the output contributions anchor by anchor
and remove the log rejection of each accepted class once.
Each difference now uses only one component. Increase $C_0$
to cover the searches from the affected anchors and the paths
for all conflicts. Packing bounds the size of a graph ball
by $CR^d$, and separation by $.24R$ bounds the number of
nonconflicting slots in it by a constant.
\end{proof}

We will use a breadth-first enumeration in these graph balls.
Fix a port order at the root and transport the numbering down
the discovery tree. Compare a second visit with the assigned
reading by an element of $P$, allowing nontrivial transport
around loops. Thus a tree of $k$ nearby slots can be described
by at most $(CR)^{Ck}$ choices of ranks and readings. We give
the exact accounting of occupied paths and particle factorials
in Section~\ref{pass:sec}.

\subsection{Counting graphs near defects}\label{lg:countsec}

Here is a version of \cite[Lemma 6.1]{OneWell} for the enlarged
lists. Use bins of small fixed diameter and specify bins for
$J\ge1$ named particles, including every deficient one.
Write $D$ for the bin centers and $N_l(D)$ for the number of
dyadic cubes of side $l$ at distance at most $Cl$ from $D$.
An increase of the fixed $C$ changes this count by at most
a fixed factor. Consider either a finite free packing in a
convex box or a cavity with prescribed full chart from
material radius $s/2$ to $s$. In the second case assume all
interior particles beyond this chart on its inner side are
inside its inner surface, all names are within $.3s$ of a
specified named bin center $z_*$, and $z_*$ is within $.04s$
of the annular center of \eqref{lg:radial}. These conditions
apply to a packet by choosing $s\ge100r$ in the clear frame,
with names from its inner triggers. The prescribed chart
includes its full local data wherever an incidence outside the
region being counted is to be read. In applications one can
always end the count strictly inside that chart, retaining a
fixed-width outer collar.

\begin{lemma}\label{lg:count}
For fixed named bins the logarithm of the number of graphs
up to isomorphisms preserving names and prescribed labels
is at most
\[
         CJ+C\sum_{l\ {\rm dyadic}}\log(2+l)N_l(D).
\]
Use $1\le l\le C'(1+\text{diameter})$ in the free case
and $1\le l\le C'(1+s)$ for the cavity. The graph includes
the determinant signs of the readings, with port data up to
renumbering. No positions other than the named bins are
specified in this bound.
\end{lemma}
\begin{proof}
Choose large constants $A,B$ with $B$ sufficiently large
compared with $A$, and a large fixed minimum dyadic side $l_0$.
Use maximal dyadic cubes $Q$ of side $l\ge l_0$ with
$\operatorname{dist}(Q,D)\ge Bl$. The failed parent test gives
distance at most $(2B+C_d)l$ throughout $Q$. Cubes with
intersecting $4Q$ have comparable sides and the $4Q$ have
bounded overlap. Their $2Q$ cover the set at distance
greater than $2Bl_0$ from $D$. Retain those whose $4Q$
meet the test region, which is the box or the ball of
radius $.75s$ about $z_*$. In the cavity the band of radii
$.65s,.8s$ about $z_*$ lies in the prescribed annulus by
\eqref{lg:radial}. The enlarged cubes $AQ$ stay inside the
outer surface with room to spare, since $l\le C s/B$.
Bounded cavities can instead be recorded directly.

Record the occupied bins, names and local incidences within
distance $20Bl_0$ of $D$, adding a fixed buffer. The cost
is $O(J)$ in the logarithm by packing. For each retained
$Q$, Lemma~\ref{lg:dev} on $AQ$ gives the empty alternative
or an inverse development $F_Q$ on a large buffer of $4Q$.
In a free box the exterior is empty. Translate each filled
chart so that the image of its center $x_Q$ is within $\sqrt2$
of zero. Record which alternative holds and record a fitted
orthogonal matrix to a fixed accuracy $\epsilon$. By the
cube version of Lemma~\ref{lg:rigid} the development on $10Q$
differs from its centered linear approximation by $C\delta l$.
For each pair of filled cubes with intersecting $4Q,4Q'$
record the affine transition between their developments on
the enlarged overlap. Its translation is a lattice vector
of length $O(l)$ and the point group is finite. For cubes
with $l\le40l_0$ record also the label and bin of one particle
within distance two of $x_Q$. In the cavity record the
transition to the prescribed chart at cubes whose $4Q$ meet
the sphere of radius $.72s$ about $z_*$. Only boundedly many
such cubes occur as $l$ there is comparable with $s$. Their
cost is $O(\log(2+s))$ and is covered by the upper scales. The orthogonal net is fine enough to determine
the sign of each chart. The transitions, together with this
sign, also determine the signs in all transported numberings.
These records have the asserted total cost.

For clarity, two realizations with the same record are
identified on each filled $2Q$ by
$(F_Q^{(2)})^{-1}F_Q^{(1)}$. This map exists and moves points
by at most $\eta l$ for any fixed sufficiently small $\eta$.
Indeed the two developments differ there by at most
$2\sqrt2+C(\epsilon+\delta)l$, and the image of $4Q$ contains
the image of $2Q$ with a buffer of order $l$ by
\eqref{lg:metric}. Choose $\epsilon,\delta_0$ sufficiently
small and $l_0$ large. The transitions identify the maps on
overlaps. If an image point belongs to another $2Q'$, the
two $4Q$ meet there, and comparability puts the original
point in both larger cubes. Thus the reverse maps restore
all the original points. In particular the maps identify
particles and their local lists. At the bottom scales the
recorded label and bin improve the difference bound to
$C\,\text{diameter of a bin}+C(\epsilon+\delta)l$.
After fixing $l_0$ choose the bin size and tolerances still
smaller so that this is less than $1/10$. On the band
$3Bl_0\le\operatorname{dist}(x,D)\le10Bl_0$ the maps on
particles must consequently agree with bin matching by
hard separation. Use bin matching up to $5Bl_0$ and the
maps farther out. The overlap margins ensure inverse
matching in both directions and contain all the bounded
queries at the join. For example, for a particle near the
edge of a chosen $2Q$ the entire query still lies inside
$4Q$ with a margin. Any other cube used for a point of that
query has comparable size, so the transitions identify the
queried labels as well. In the bin region the recorded local
incidences include the statuses, ports and signs.

In a cavity the prescribed transitions identify the labels
on a band of width $c_Bs$ about the comparison sphere. For
points in this band use a cube meeting the sphere with $2Q$
containing the point and $4Q$ containing its image. Such a
cube is obtained from the covering cube of the nearest
sphere point, since the side lengths there are bounded
below by a fixed multiple of $s$. Use closed $Q$ to cover
the sphere itself, leaving a margin inside $2Q$. Farther
inside, follow paths of prescribed sites until they first
reach the band and transport the labels back from that band.
This identifies all prescribed labels on the inner side
because their site paths to the outer boundary have bounded
steps and eventually cross the band.

Here is a check at the join to the direct identification by
prescribed labels on the outer side. Each of the two chart
placements on the prescribed material annulus differs from
an affine isometry by at most $C\delta s$ by
Lemma~\ref{lg:rigid} for this fixed ratio. Choose $d+1$ points
on the comparison sphere forming a nondegenerate simplex of
scale $s$ and round to chart particles at bounded distance.
The first placement takes these labels to that simplex up
to $O(1)$. The second takes them to the same points up to
$O(\eta s+1)$ by the matching on the band. Their material
labels also span a nondegenerate simplex of scale $s$, by
the first isometry estimate. Comparison of affine maps at
these labels yields a bound $C(\delta+\eta)s+C$ on the movement
of \emph{every} prescribed label. Choose $\eta,\delta_0$ small
in terms of $c_B$ and take $s$ large. This movement and the
movement on the interior cubes are less than $c_Bs/4$.
Consequently any crossing of the comparison sphere, in
either direction, is inside the band where the two
identifications agree, also for all bounded queries.
This proves the claimed count.
\end{proof}

\section{Comparison of two deformations}
Two placements of the same material can be close to isometries
on every small patch and yet have quite different rotations.
To compare them we use one placement as the coordinate system
for the other. Their common boundary data will let us estimate
a gradient on the whole ambient space, independently of holes
in the material.

For scalars, vectors or matrices with the Euclidean norm put
\[
 \psi(v)=\min\{|v|^2,|v|\},\qquad
 \chi_h(v)=\min\{|v|^2,h^2\}.
\]
For $1/2\le a\le2$ and $t\ge2$ set
\[
 E_a(Y)=\int \psi\big(t\operatorname{dist}(DY,aO(d))\big)
\]
in material coordinates. Both $\psi$ and $\chi_h$ satisfy
$f(Cv)\le C^2 f(v)$ for $C\ge1$.
We will apply Jensen's inequality to $\psi$ up to a factor two,
using the convex function $|v|^2/(1+|v|)$ lying between
$\psi(v)/2$ and $\psi(v)$.

\begin{lemma}\label{fr:piola}
Let $Y,Z$ be continuous deformations, affine on the simplices of
a finite material complex of dimension $d$ with faces paired
or exposed. On each simplex their gradients have singular values
in $[1/2,2]$ and determinants of the same sign. Suppose $Z$ has
multiplicity one on the open simplex images in Euclidean space
or a flat torus. Assume $Y-Z$ is single valued in the specified
lifts, with matching traces on paired faces and zero trace on
exposed faces.
For every $h\ge1$,
\begin{align}
 \int \chi_h\big(t(DY-DZ)\big)&\le Ch\big(E_a(Y)+E_a(Z)\big),
       \label{fr:piolacap}\\
 \int \psi\big(t(DY-DZ)\big)&\le C\log t\big(E_a(Y)+E_a(Z)\big).
       \label{fr:piolalog}
\end{align}
The constants do not depend on the complex or periods.
For an affine reference $Z(x)=Ax$ on a torus with $Y-Ax$ periodic
and the same bounds and signs as above, both estimates also hold
with $E_a(Y)+E_a(Z)$ replaced by
\[
 E_A(Y)=\int \psi\big(t\operatorname{dist}(DY,O(d)A)\big).
\]
\end{lemma}

\begin{proof}
Put $u=t(Y-Z)\circ Z^{-1}$ on the open simplex images and
extend it by zero. In integration by parts the traces on a
paired face cancel, since the two images lie on opposite sides
by multiplicity one. The remaining traces vanish. Thus the
piecewise derivatives are weak derivatives, with no regularity
assumption on the union. Put $F=I+Du/t$, equal to $DY(DZ)^{-1}$
on open simplex images and $I$ elsewhere. The Piola identity
$\operatorname{div}\operatorname{cof} F=0$ holds row by row.
Indeed $(\operatorname{cof} F-I)n$ on a face with normal $n$
depends only on tangential derivatives of $u$. Its fluxes
therefore cancel or vanish just as above. Hence
\[
 \Delta u=\operatorname{div} W,\qquad W=t(F-\operatorname{cof} F).
\]
This use of the cofactor follows the rigidity argument of
Friesecke, James and M\"uller \cite{frFJM}.
The cofactor is Lipschitz on bounded sets and fixes $SO(d)$.
By the polar decompositions the closest orthogonal
factors of $DY$ and $DZ$ have the same determinant. Their quotient
belongs to $SO(d)$, so
\[
 |W|\le Ct\big(\operatorname{dist}(DY,aO(d))
                +\operatorname{dist}(DZ,aO(d))\big)
\]
at the corresponding material point. For $Z=Ax$ we have $\det F>0$, so
$\operatorname{dist}(F,SO(d))=\operatorname{dist}(F,O(d))
\le\|A^{-1}\|\operatorname{dist}(DY,O(d)A)$.
The Jacobians in these coordinate changes are uniformly bounded
above and below.

The operator $\mathcal R=D\Delta^{-1}\operatorname{div}$ taking
$W$ to $Du$ is bounded on $L^2$ by Plancherel. In Euclidean
space it is of weak type $(1,1)$ by the singular integral
theorem \cite[Chapters~II--III]{frStein}. Indeed, apart from
a multiple of the identity each entry has a principal value
kernel proportional to
$\delta_{ij}|x|^{-d}-d x_i x_j |x|^{-d-2}$, smooth away
from zero with vanishing spherical mean.

Here is a verification of uniformity
on all flat tori. Give its multiplier value zero at frequency zero
and first take a mean-zero trigonometric polynomial $v$. Multiply
its periodic lift by $\theta_s(x)=\theta(x/s)$ for a smooth compactly
supported cutoff equal to one on the unit ball. Plancherel gives
\[
 \|\mathcal R_{\mathbb R^d}(\theta_s v)
             -\theta_s\mathcal R_{\rm per}v\|_2^2=o(s^d).
\]
Indeed for a mode of frequency $k\ne0$, dividing by $s^d$ leaves
the integral of the squared multiplier difference at $k+\xi/s$
and $k$, against $|\widehat\theta(\xi)|^2\,d\xi$.
Use continuity at $k$, then sum over the finite list.
On $B_s$ the level set $|\mathcal R_{\rm per}v|>\alpha$
lies in the union of the Euclidean level set at $\alpha/2$
and an error set of volume $o(s^d)$ by Chebyshev's inequality.
Divide by $|B_s|$ and let $s\to\infty$. Periodic averaging and
the Euclidean weak estimate give the desired inequality for
normalized torus measure, since the cutoff has support in $B_{Cs}$.
Subtracting the mean costs at most a factor two in $L^1$.
Approximation in $L^2$ gives the claim for the bounded inputs
used here.

Split $W$ into $W_0$ on $|W|\le1$ and $W_1$ on its complement.
By the two bounds just proved,
\[
 \int\chi_h(Du)
 \le C\|W_0\|_2^2+C\int_0^h s\,|\{|\mathcal R W_1|>s\}|\,ds
 \le Ch\int\psi(W).
\]
Returning to material coordinates proves \eqref{fr:piolacap}.
For $|v|\le Ct$, $\psi(v)$ is bounded by a constant times
$\sum_{j=0}^{\lceil\log_2(Ct)\rceil}2^{-j}\chi_{2^j}(v)$.
Apply this with $v=t(DY-DZ)$ to get \eqref{fr:piolalog}.
\end{proof}

\subsection{Making a band affine}

We want a single frame throughout a test band. A cutoff of the
displacement can mix gradients at widely different rotations.
We first average at a radius that grows from zero near the
boundary. Write $\langle f\rangle_U=|U|^{-1}\int_U f$.

\begin{lemma}\label{fr:annulus}
Let $D$ be a ball or a connected Lipschitz annulus of fixed shape
and scale $r$, and let $D'$ be a fixed inset with
$\operatorname{dist}(D',\partial D)\ge c r$. Suppose $Z$ is
Lipschitz on $D$, $\det DZ$ has fixed sign and
\[
 e=\operatorname{dist}(DZ,aO(d))\le\delta
\]
almost everywhere, for $\delta$ sufficiently small. Choose
$Q$ as the orthogonal polar factor of $\int_D \rho_D DZ$,
where $\rho_D$ is a fixed smooth compactly supported probability
density rescaled with $D$. Set $P(x)=aQx+b$ with
$b=\langle Z-aQx\rangle_D$. Then
\begin{equation}\label{fr:fit}
 \langle |DZ-aQ|^2\rangle_D\le C\langle e^2\rangle_D,\qquad
 \langle |Z-P|\rangle_D\le Cr\langle e\rangle_D .
\end{equation}
There is a replacement $\widetilde Z$ equal to $Z$ on boundary
collars of width at least $c' r$ and to $P$ on $D'$, with the same
orientation and
\begin{equation}\label{fr:replace}
 \widetilde e=\operatorname{dist}(D\widetilde Z,aO(d))\le C\delta,
 \qquad
 \int_D\psi(t\widetilde e)\le C\int_D\psi(te).
\end{equation}
For large enough $r$ the same holds on the fixed material
triangulation, with only the original site positions as variables
and the affine interpolation rule of Section~\ref{sec:localvol}.
Here $Z$ is assumed to be given by this rule in the chart.
A fixed small enlargement on which the chart is defined suffices
to include simplices meeting the boundary. Constants depend on
the shapes, density, inset and interpolation rule.
\end{lemma}

\begin{proof}
By reflecting if needed and applying the geometric rigidity
theorem \cite[Theorem~3.1]{frFJM} to $Z/a$, the first estimate
in \eqref{fr:fit} holds for some orthogonal factor $Q_0$ of
the prescribed sign. The weighted average of $DZ$ differs from
$aQ_0$ by at most $C\langle e^2\rangle_D^{1/2}$.
Thus it is nonsingular and its polar factor $Q$ gives the
same estimate, by nearest orthogonal approximation.

Put $v(x)=Q^{\mathsf T}Z(x)-ax$. Expanding
$(DZ)^{\mathsf T}DZ-a^2 I$ gives
\[
 |\operatorname{sym}Dv|\le C(e+|DZ-aQ|^2),\qquad
 \langle|\operatorname{sym}Dv|\rangle_D\le C\langle e\rangle_D.
\]
The Poincar\'e inequality for functions of bounded deformation
\cite{frTS} (see also \cite[p.~402]{frDR}), rescaled from the
unit domain, gives a skew matrix $B$ and vector $b_0$
with $\langle|v-Bx-b_0|\rangle_D\le Cr\langle e\rangle_D$.
The skew part of $\int_D \rho_D Dv$ vanishes by the polar choice.
Integration by parts against $\rho_D$, whose gradient has size
at most $Cr^{-d-1}$, therefore gives
\[
 |B|\le C r^{-1}\langle|v-Bx-b_0|\rangle_D .
\]
Subtracting the mean of $v$ now proves the second bound in
\eqref{fr:fit}. The same estimates hold on every ball inside $D$
with its own fit, by rescaling a fixed smooth density.

Choose a smooth cutoff $0\le\beta\le1$ equal to one in a neighborhood
of $D'$ and zero near $\partial D$, with $|D\beta|\le C/r$.
Choose a smooth radius $\ell\ge0$, vanishing on smaller boundary
collars and equal to $\gamma r$ on a neighborhood of
$\operatorname{supp}\beta$. Both neighborhoods have margins
comparable to $r$. Taking $\gamma>0$ sufficiently small we may
arrange $|D\ell|\le1/20$ and $4\ell(x)\le\operatorname{dist}
(x,\partial D)$. For an even smooth probability kernel $\eta$
supported in the unit ball put
\[
 S(x)=\int\eta(z)Z(x+\ell(x)z)\,dz,\qquad
 \widetilde Z=(1-\beta)S+\beta P .
\]
This averaging reproduces all affine maps. Where $\ell(x)>0$
the kernel in material coordinates $y$ is
$\ell(x)^{-d}\eta((y-x)/\ell(x))$, whose derivative in $x$ is
bounded by $C\ell(x)^{-d-1}$. Subtract the fitted affine map
on $U=B_{2\ell(x)}(x)$ and use \eqref{fr:fit}. It follows that
\[
 |DS(x)-aQ_U|\le C\langle e\rangle_U.
\]
Where $\beta$ or its derivative is nonzero we may instead
subtract $P$ and obtain
$|DS-aQ|+r^{-1}|S-P|\le C\langle e\rangle_D$ since $\ell=\gamma r$.
The same derivative estimate then holds for $\widetilde Z$.
Where $\ell=0$ its derivative agrees with $DZ$ almost everywhere.
This proves the pointwise and orientation assertions.

For the integral bound use Jensen's inequality as above. The
variable averages have bounded total weight at each $y$ because
$|x-y|<2\ell(x)$ implies $\ell(y)$ and $\ell(x)$ are comparable,
by the Lipschitz bound on $\ell$. Thus the relevant $x$ lie in
a ball of radius $C\ell(y)$ and the density is at most
$C\ell(y)^{-d}$. If $\ell(y)=0$ there is no such $x$ with
positive radius. The estimate involving the mean over $D$ is
immediate after integration. This proves \eqref{fr:replace}.

For the discrete assertion, sample the replacement at the original
sites and use the prescribed affine combinations for all other
vertices before interpolating. On each simplex the new gradient
is a linear combination of the site values within fixed distance
$B$ of its center, with bounded coefficients, reproducing every
affine gradient. We take $B$ larger than the simplex diameters.
Collars and the region of exact agreement with $P$ persist for
large $r$ by the margins in the construction. Consider only
simplices whose site values may have changed, all a distance
comparable to $r$ from $\partial D$.
If the $B$-neighborhood meets $\operatorname{supp}\beta$,
the bound by $C\langle e\rangle_D$ on the derivative difference
from $aQ$ holds throughout that neighborhood. Subtracting $P$
and a constant in the interpolation gives the same bound for
the discrete gradient difference.

For the other simplices write $x$ for the simplex center.
When $\ell(x)>10B$ use the fit on the single ball
$U=B_{3\ell(x)}(x)$ for all points within $B$ of $x$.
Their averaging kernels are supported there and have comparable
radii. The derivative proof gives a uniform bound by
$C\langle e\rangle_U$ on the gradient difference from $aQ_U$.
It passes to the interpolant as before. When $\ell(x)\le10B$ take
$U=B_{20B}(x)$. On the smaller ball containing all sampling sites
and their averaging supports, the supremum of $|Z-P_U|$ is at most
$C_B\int_U|Z-P_U|$. Indeed this follows on each original simplex
from equivalence of norms on affine functions and the finite list
of simplex shapes. By \eqref{fr:fit} it is at most
$C_B'\langle e\rangle_U$. Averaging preserves the estimate since
it reproduces $P_U$, and the bounded interpolation coefficients
give the desired gradient bound. The balls of fixed radius have
bounded overlap, and those of varying radius have bounded total
weight as in the continuous proof, using the bounded number of
simplex centers per unit ball. Jensen's inequality and summation
over the simplices complete the proof.
\end{proof}

\section{The derivative of volume in a Leech chart}
\label{vol:sec}

Count every contact once. Write $b$ for a minimal step,
$n_b=b/2$ and $K=196560$. We take $\delta$ small and $t\delta$
large. We will use the volume twice. First, the derivative of
one cell is a linear combination of length derivatives. Second,
the sum of the volumes is unchanged when free sites move at
fixed boundary data. Together these facts allow us to express a
packing deficit in terms of the bond lengths of a trial mean.

For a placement $Y$ use the Voronoi subdivision and the affine
interpolation rule of Section~\ref{sec:localvol}, including the
site itself as a vertex. Let $V_p(Y)$ be the sum of the signed
simplex volumes in $C_p$ with signs chosen so each is positive
at the local reference isometry. Thus $V_p(Ax)=|\det A|$ on
the prescribed component.

Differentiate the sum over complete cells along a linear motion
of the sites, in fixed period lifts on a torus. Each derivative
is the total oriented flux of the interpolated velocity through
the simplex faces. This determinant identity extends to singular
simplices by polynomiality. On a shared face both cells use the
same stencil and the fluxes cancel. In particular a weighted
sum is constant if every cell affected by a moving site has
weight one and the exposed faces are fixed. This argument uses
no injectivity along the motion.

\subsection{The linear part}

For a fixed matrix $A$ within $C/t$ of the identity put
\[
 s^A_e=t\big(|D_bY(x)|-|A b|\big),\qquad
 e=(x,x+b).
\]
Use a fixed reference orientation of the labels if $A$ is
nonscalar. A scalar $A=aI$ requires no such choice and we
write $s_e=s_e^A$. Consider a patch on which the actual map
is $O(\delta)$ close in gradient to a single orthogonal map
of the prescribed determinant sign. These signs are taken in
the local labels, with coherent orientations at each overlap.
We allow fixed enlargements of such patches.
\begin{lemma}\label{vol:linear}
There are coefficients $c_{pe}(A)$ supported on edges within
fixed distance of $p$, smooth in $A$, such that
\begin{equation}\label{vol:lin}
 t\big(V_p(Y)-\det A\big)
   =\sum_e c_{pe}(A)s_e^A+O(t\,b_p^2).
\end{equation}
Here $b_p$ is the maximum error in nearest-step increments
on the enlarged patch from a single map $QA$, minimized over
$Q\in O(d)$. The enlargement includes contact paths from
the center to every site used by the interpolation.
For $A=aI$ the coefficients can be taken covariant under all
material isometries. On a complete patch they satisfy
\begin{equation}\label{vol:lincoef}
              \sum_p c_{pe}(aI)=\frac{d a^{d-1}}{K}.
\end{equation}
\end{lemma}

\begin{proof}
For the stencil of $V_p$ take the finite union $F$ of stars
from the proof of Lemma~\ref{lem:leech-local-korn}, with paths
to all stencil sites. The contact matrix on $F$ with rows
$n_b\cdot D_b$ has exactly the infinitesimal rigid motions
as its kernel. Thus every linear functional annihilating those
motions belongs to its row space.
At the affine map $A$ the contact differentials are
\[
           \frac{b\cdot D_b(A^{\mathsf T}u)}{|A b|}.
\]
A rigid motion of $A^{\mathsf T}u$ in the original coordinates
corresponds to a rigid motion of $u$ at the affine placement,
since $A^{-\mathsf T} W A^{-1}$ is skew for skew $W$.
Thus the same representation after this change of variables
works for the differential of $V_p^+$ at $A$, where $+$ denotes
the positive reference sign. Indeed it vanishes on translations
and infinitesimal rotations of the affine placement. A fixed
linear right inverse on the original row space gives coefficients
smooth in $A$.
Translate the formula and average the choices over the finite
point group, acting also on $A$ by conjugation. Since the
steps of a star span, a minimizing $Q$ in $b_p$ must have
the prescribed determinant sign for small $\delta$. Thus
$V_p(Y)=V_p^+(Q^{\mathsf T}Y)$ also for a negative reading.
Taylor expansion of the latter polynomial and of the lengths
about $A$ proves \eqref{vol:lin}. At $aI$ the sum in \eqref{vol:lincoef} is constant
by transitivity on minimal vectors. Uniform dilation has
derivative $d a^{d-1}$ in the volume per cell and
derivative two on each of the $K/2$ edges per cell. This determines
the sum. For the transitivity see \cite[Section~1]{leechCK}.
\end{proof}

We record the error bound needed for general trial means. For the
radii of \eqref{vol:lin} and any other fixed finite list of radii,
with bounded overlaps on complete patches,
\begin{equation}\label{vol:err}
 \sum_p\psi(t b_p)\le C\sum_e\psi(s^A_e)+Ct\delta D,\qquad
 t\sum_p b_p^2\le C\delta\sum_e\psi(s_e^A)+Ct\delta^2 D.
\end{equation}
Here $D$ counts the missing neighborhoods, and the first sum on
the right is over a fixed enlargement. To see this, enclose the
patch in a finite union $F$ of stars as in the proof of
Lemma~\ref{lem:leech-local-korn}. On this set minimize
$\eta=\max_{e\subset F}|D_bY-QAb|$ over $Q\in O(d)$, using
all contacts of $F$. Then $b_p\le\eta\le C\delta$. Set
$u(x)=Q^{\mathsf T}Y(x)-Ax$, subtracting also a constant
so that $u$ vanishes at the center. By expansion of squared
lengths,
\[
 \max_{e\subset F}|b\cdot D_b(A^{\mathsf T}u)|
       \le C\max_{e\subset F}|s_e^A|/t+C\eta^2 .
\]
The contact matrix of $F$ has just the rigid motions as kernel.
Its restriction to the orthogonal complement has a bounded
inverse on its image. Thus $A^{\mathsf T}u$ differs from an
infinitesimal rigid motion by at most a constant times this
bound. The skew part of that motion has norm $O(\eta)$ by
$\|u\|_\infty\le C\eta$ and orthogonal projection. Transforming
back as in the proof of \eqref{vol:lin} gives a skew $W$ of
norm $O(\eta)$ with this same error in $D_bu-WAb$.
Trying $Q\exp W$ in the minimum gives
$\eta\le C\max_{e\subset F}|s_e^A|/t+C\eta^2$.
Absorb the square for small $\delta$. Summing with bounded
overlap proves the first assertion, charging $Ct\delta$ at
each of the $O(D)$ centers where the larger patch is missing.
The second follows from $(t b_p)^2\le Ct\delta\psi(t b_p)$.
On a complete torus the boundary terms vanish.

\subsection{An exact cancellation at a cut}\label{vol:cut}

An artificial continuation to the comparison torus can violate
the length constraint in the transition. We apply the packing
inequality on the legal side of a cut and compute the boundary
term exactly. Even a small error per boundary cell would be
too expensive.

Let $X$ be a packing on the inside and in a complete annular
chart. Cut in the interior of this chart by assigning cells to
the inside according to a round material radius at their centers.
Let $U$ consist of the selected cells in this band together
with the entire region farther inside, and let $I=X\cap U$.
This construction is unambiguous up to null sets. The chart is
embedded by Lemma~\ref{lg:rigid}, the images of its bounding
spheres are nested, and all particles in a buffered subband are
its labeled sites. Leave a collar wider than all kernel supports,
the cutoff distance $k_1$ of Proposition~\ref{prop:localbulk}
and the fixed patches used below combined, on both sides of the cut.
We can discard particles beyond the outer collar.

With exactly the three transfers of Lemma~\ref{lem:localflux},
one has
\begin{equation}\label{vol:cross}
 \int_U e_X=|U|-\#I+\sum_{p\in I,\,q\notin I} F_{pq}.
\end{equation}
Here $q$ runs over the other centers. To verify this, abbreviate
$\int=\int_{\mathbb R^d}$ and keep the notation of that lemma,
so $\psi_i$ here denotes a compactly supported kernel.
The crossing sums of its three transfers are respectively
\begin{align*}
 &\int_U(H_R^2-1)+\sum_{p\in I}(1+A_p),\\
 &\int_U\sum_i w_i A_i-\sum_{p\in I}A_p,\\
 &\tfrac12\int_U(J_R*a_R-a_R).
\end{align*}
For instance, in the first line subtract
$\sum_{p\in I}\int \psi_p(H_R-1)$ from
$\int_U\sum_i\psi_i(H_R-1)$. Only kernels crossing the cut
remain. Split their integrals into cells on the two sides to get
the first transfer sum. The other two lines follow by the same
subtraction, using $\int w_i=1$ and $\int J_R=1$. The collar
is the only place where a partition into cells is required.
Adding the three lines gives \eqref{vol:cross}.

Every cell of a center in $I$ lies inside $U$. Points in $U$
at distance greater than four from $X$ miss all the cells and
have discrepancy at least one. Denoting their volume by
$V_\varnothing$, we obtain $\int_U e_X\ge\sum_{p\in I}q_p+
cV_\varnothing$.

Use the weights $w_p^*$ of Proposition~\ref{prop:localbulk}
with distances to the deficiencies in $I$ alone. Write
$D$ for their number. All weights near the cut are one.
Applying \eqref{eq:localflux} on the support of $w^*$ gives
\begin{align*}
 |U|-\# I \ \ge{}&
 cV_\varnothing+\sum_{p\in I} (1-w_p^*)q_p
 +\sum_{p\in I:\,w_p^*>0} w_p^*(|C_p|-1)\\
 &+\tfrac12\sum_{p,q\in I}(w_p^*-w_q^*)F_{pq}.
\end{align*}
The crossing sum has canceled by \eqref{vol:cross}. To bound the
last term, put $r_p=\exp[-\lambda(d_p-k)_+]$ and
\[
 T=\delta D\sum_{j\ge\lfloor k_1\rfloor-C}
              (1+j)^d e^{-\lambda(j-k)} .
\]
For each contributing pair choose the endpoint $p$ of larger weight.
Then $k<d_p\le k_1+b$, so $B_k(p)$ is inside $U$. The uncut
difference is bounded by $C\lambda r_p$. Charging the maximizing
gap in $B_k(p)$ to one of its endpoints as in the proposition
costs at most $C\lambda\sum_{p\in I} r_pq_p$ in total. Cutting
off $r_p$ at $k_1$ adds at most $CT$, by the packing count
around each deficiency and $|F_{pq}|\le C\delta$ in the tail.
Likewise $\sum_I (1-w_p^*)q_p\ge\sum_I r_pq_p-CT$ since
$q_p\le C\delta$ there by \eqref{eq:localflux}. Choose $\lambda$
small, then $k_1$ large. By \eqref{eq:localq} the remaining
reserve covers $c\delta D$ and the weighted gaps of
\eqref{eq:localbulk} inside $U$. For $D=0$ the last sum in
the inequality vanishes directly.

Keep the interpolation unchanged in a collar of the cut and
continue the chart to an affine exterior on a large torus
as in Section~\ref{fr:subchoice}. The exterior cells partition
the complement of $U$. Indeed they agree at the cut, the
transition is embedded on a larger round band by
Lemma~\ref{lg:rigid}, and the chart agrees with the affine
map before it reaches the boundary of a period cell. Thus the
exterior volume minus its site count is exactly the sum of
$V_p-1$ on these cells. Adding it gives \eqref{eq:localbulk}
on the comparison torus with unit exterior weights and the
extra term $cV_\varnothing$. Between this cut and the original
physical cut the buffered chart covers with radius less than
two, so all vacant volume in the original interior is retained.

\subsection{Volume up to the pinned layer}

Take $a=1+O(1/t)$ and write $D$ for the number of deficient
centers. Choose $k$ in Proposition~\ref{prop:localbulk} large
enough for all the stencils in \eqref{vol:lin} and
\eqref{vol:err}, then choose the Lipschitz constant of $w^*$
sufficiently small. Finally pin a fixed graph collar of the
deficiencies, wide enough to contain every cell where $w^*\ne1$
and all its fixed enlargements. This is possible by the argument
preceding Lemma~\ref{lg:motion}. Here the only pins are geometric.
They number $O(D)$, including in a free box.

Let $E_f$ be the contact edges incident to a free site and
$E_p$ the remaining edges with both endpoints full. Thus
$|E_p|\le CD$. Start with a packing, or with the packing and
its continued exterior just constructed. Let $Y$ agree at
the pins, with the same lifts and periods, and satisfy the
$O(\delta)$ chart bounds with the prescribed signs on every
fixed patch used above. The only hard constraints we need on
$Y$ are those inherited at the pins. For $N$ sites in a torus
of volume $V$ we claim
\begin{align}
 t(V-Na^d)\ \ge\ &
   c t\delta D+ct V_\varnothing
        +\frac{d a^{d-1}}{K}\sum_{e\in E_f}s_e
    + c\sum_{e\in E_p}\psi(s_e)\notag\\
 &\quad -C\delta\sum_{e\in E_f}\psi(s_e)-C D .
 \label{vol:full}
\end{align}
For a box allow an additional loss of $Ct$ times the volume of
a fixed boundary strip, by periodizing with an empty collar.

Apply \eqref{eq:localbulk} with the vacant integral retained,
or its version for a cut. Freeze the weights at this initial
placement. The weighted volume sum is unchanged on passing to
$Y$ by the flux identity. Expand by \eqref{vol:lin}. The missing
constant $t(a^d-1)$ costs $O(1)$ per omitted or partially
weighted cell. On $E_f$ the linear coefficient is exactly
$\alpha=d a^{d-1}/K$ by \eqref{vol:lincoef}.
On $E_p$ it is $\alpha w_e^*+O(\operatorname{Lip}(w^*))$ by
bounded incidence and fixed support. Indeed, whenever one
participating weight is positive, $k$ ensures the whole stencil
is available. At an incomplete stencil all weights, including
$w_e^*$, vanish. Retain also the gap term of \eqref{eq:localbulk}
on $E_p$. The total coefficient of $t(|D_bY|-2)\ge0$ there is
at least
\[
 \alpha w_e^*+c(1-w_e^*)-C\operatorname{Lip}(w^*)\ge c'>0 .
\]
Since this gap differs from $s_e$ by $O(1)$, we retain
$c'\psi(s_e)-C$ per pinned edge. The quadratic errors in
\eqref{vol:err} on $E_p$ and at deficient sites are absorbed
in the two positive terms for small $\delta$. This proves
\eqref{vol:full}.

\subsection{A nonscalar comparison in the torus}

Here the reference has gradient $A=I+O(1/t)$ in the chosen
orthogonal axes. Each torus period is unchanged by the
displacement, and every local gradient has the prescribed
positive sign and the preceding $O(\delta)$ tolerance. Write $p_e^A=
t(A b/|A b|)\cdot(D_bY-A b)$ and $E=\sum_e\psi(s^A_e)$.
By periodic telescoping, $\sum_{e\parallel b}p_e^A=0$ for
each choice of unoriented step.
We have
\begin{equation}\label{vol:torus}
 0\le\sum_{e\parallel b}s^A_e\le C\delta E,\qquad
 \sum_e\min(h^2,t^2|D_bY-A b|^2)\le C h E,\quad h\ge1 .
\end{equation}
Indeed $s^A_e\ge p_e^A$ by the supporting plane inequality for
the norm. On summing \eqref{vol:lin}, the left side vanishes by
the signed volume identity for periodic variations. The coefficients
after summation depend only on the step, and for each step are
bounded below by a constant by \eqref{vol:lincoef} and continuity.
The first estimate thus follows from \eqref{vol:err}.
For the second, on each simplex the distance to $O(d)A$ is
bounded by a fixed multiple of a nearby $b_p$. Apply
\eqref{vol:err} and Lemma~\ref{fr:piola}. Each minimal step
is a sum along a bounded path of interpolation edges, with
edge increments controlled by the gradient in an incident
simplex. The finite list of shapes, bounded multiplicity and
$\chi_h(\sum_{i=1}^m u_i)\le m\sum_{i=1}^m\chi_h(u_i)$
give the displayed discrete bound. In particular a change
of orientation by a large angle in part of the interior entails
no loss in either estimate.

\subsection{One reference for all choices of the marked bonds}
\label{fr:subchoice}

The reference must work for every set of marked bonds on a
given graph. In particular, it must already be fixed when their
endpoint coordinates are integrated. We first choose a placement
of nearly least energy using only the geometric pins. We then
make it affine where the tests require a constant frame.

\paragraph{Data for the choice.}
Use the Voronoi subdivision of Section~\ref{sec:localvol}.
Include all cells within a fixed material radius of any site
free of the geometric pins. Choose this radius larger than all
fixed patches used in the estimates below, and take a still
wider pin collar to supply their stencils. Every exposed face
then uses only pinned data, since any free site in its stencil
would put both incident cells in the complex. In a free box
use a legal realization for the initial embedding. As in
Lemma~\ref{lg:motion}, changes of the specified lifts are
single valued displacements vanishing on geometric pins.

Fix $a=1+O(1/t)$. For the earlier failed tests take disjoint
developed annuli $D_i$ of radii $r_i$ and costs $m_i$.
They miss the geometric pins and have insets $D_i'$ containing
the determining regions with proportional buffers, as verified
in Section~\ref{jo:sec}. In an insertion also fix the current
winning frame $Q_0$ and translation bin at radius $r$. Here we
will continue the graph through the current annulus to an affine
exterior on a torus. All earlier annuli are inside the cut.

\paragraph{Embedding for an insertion.}
A candidate and bin of positive weight admit a legal realization
with the prescribed graph and geometric pins attaining this
success. Indeed, run its isolated experiment with the constant
candidate frame, before any global choice of frames. Its local
moves glue back to the original graph by Lemma~\ref{lg:motion},
as shown in Proposition~\ref{jo:dom}. Only this one success
is needed.

Write $X$ for this witness and $P_0(v)=aQ_0v+b_0$, where the
bin fixes $b_0$ relative to the retained physical anchor. The
bin error in physical units is $O(r^{-d/2}/t)$. On the buffered
part of the observed band the caps give
$|D_b X-aQ_0 b|\le CL/t$. Paths of length $O(r)$ to the
sites used for centering therefore give
\[
                     |X(v)-P_0(v)|\le CrL/t .
\]
In the notation of Section~\ref{jo:sec} the windows end by
material radius $c_+s$, where $s\asymp r$. Cut as in
Section~\ref{vol:cut} near $1.1c_+s$. Between $1.2c_+s$ and
$1.35c_+s$ cut off $X-P_0$ to zero with a function of gradient
$O(1/r)$, and use $P_0$ out to the boundary of a torus of
sufficiently large fixed size relative to $r$. Use periods
$aQ_0$ times the material periods.

The product rule and the fixed stencils give gradients within
$CL/t$ of $aQ_0$ in the transition. A larger round band about
it is embedded by Lemma~\ref{lg:rigid} and lies in a single lift.
The old inner cells join it in the common chart and the outer
cells in its affine part. The nested surfaces therefore give
multiplicity one on the whole complex. Both interpolation rules in Section~\ref{lg:section}
give this conclusion and agree at the sites. The transition need not satisfy hard constraints. The
volume calculation of Section~\ref{vol:cut} uses only the legal
interior and its unchanged collar for the packing bound.

In fact the continued witness has separation at least $2-CL/t$.
A pair near either join at bounded physical distance lies in
a common bounded patch, by \eqref{lg:metric} on a larger band
with proportional buffers. More distant parts of the interior
or exterior are separated from the join by a surface at distance
of order $r$. Thus only nearest steps can be short. The changed
lists have the correct shell and sign and errors $O(L/t)=o(\delta)$.
Hence actual outputs with the prescribed lifts and pins passing
the listed fits and the nearest length tests are legal by the
variant of Lemma~\ref{lg:motion} following its proof.

If there are no deficiencies, the continued complex is the
full material torus. Indeed the inverse charts develop on the
physical universal cover by Lemma~\ref{lg:dev}, whose proof
uses only the relaxed separation above. Apply \eqref{lg:metric}
on arbitrarily large balls. The development is globally
bi-Lipschitz, hence has closed image. It is open by the local
inverse charts and therefore onto. Period generators can be
followed entirely in the affine exterior, so the period changes
are exactly the prescribed material translations. The preimages
of the lattice give all the labels.

\paragraph{Choice before marking.}
Allow placements in the given lifts, with the same geometric
pins and simplex signs, whose gradients have distance strictly
less than $C_0\delta$ from $aO(d)$. In a frame prescribe $P_0$
at all sites from radius $1.4c_+s$ outwards. Take $C_0$ large enough
for the witness and all trial means below, with slack for
a cutoff. Every such placement covers the same region with
multiplicity one almost everywhere, by the signed face argument
of Lemma~\ref{lg:motion} on these simplices. The exposed faces
and periods are fixed. The same conclusion holds at any fixed
multiple of this tolerance for small enough $\delta$. On a torus
with deficiencies a nonempty complex must have an exposed face.
Otherwise its multiplicity would be constant, contradicting the
open ball missed at a deficiency.

Choose $Z^*$ within one unit of the infimum of $E_a$ in this
class. This can be done measurably. In the remaining free site
coordinates the class is open, nonempty, and $E_a$ is continuous.
Take the first rational array in a fixed enumeration satisfying
the constraints and within one unit of the infimum over rational
arrays. These tests are Borel at each combinatorial type. The
choice is used only in upper bounds.

\paragraph{Imposing the test frames.}
For each earlier band choose the rotation $Q_i^*$ of
Lemma~\ref{fr:annulus} on $Z^*$. Replace it by a member $Q_i$
of a prescribed net with
\[
 t|Q_i-Q_i^*|\le C\sqrt{\xi m_i/r_i^d},
 \qquad \Xi=\sum_i \xi m_i.
\]
Apply the replacement in that lemma with this rounded rotation
about the center of the annulus. The extra gradient in the
transition is at most $C|Q_i-Q_i^*|$. Thus by
$\psi(v+w)\le C(\psi(v)+\psi(w))$ and $\psi(w)\le |w|^2$
the total cost on the earlier bands is at most
$C\sum_i\int_{D_i}\psi(t\operatorname{dist}(DZ^*,aO(d)))+C\Xi$.

On the success band use $P_0$ itself in Lemma~\ref{fr:annulus}.
To check the cost, take $D$ from the inner buffer of the
determining region to $1.9c_+s$ and the inset from before the
determining region through $1.6c_+s$. If $P$ is the fit on $D$,
then $Z^*=P_0$ throughout the subannulus from $1.5c_+s$ to
$1.8c_+s$. Norm equivalence for affine maps there and
\eqref{fr:fit} yield
\[
 |D(P-P_0)|+r^{-1}\sup_D|P-P_0|
   \le C r^{-1}\langle|Z^*-P|\rangle_D
   \le C\langle\operatorname{dist}(DZ^*,aO(d))\rangle_D .
\]
This is exactly the error allowed in the cutoff estimate.
Keep $P_0$ from $1.5c_+s$ on, joining within the inset.

The gradient errors from rounding are $o(\delta)$ by
\eqref{en:clock}. The new placement has tolerance $C\delta$,
the prescribed signs and the same exposed faces, so still has
multiplicity one. The resulting $Z$
has
\begin{equation}\label{fr:min}
 E_a(Z)\le C(E_a(Y)+1+\Xi)
\end{equation}
for any trial map $Y$ in the class. In applying this estimate,
one may allow a comparison mean differing in the entire exterior
by $O(r^{-d-2})$ in thermal position, with the same bound on a
transition band beyond the outermost exchange window. Indeed
cut off this error to zero through the same outer subannulus
as for the witness. On the fixed interpolation stencils the
thermal gradients change by $O(r^{-d-2})$, so the total extra
cost over $O(r^d)$ simplices is bounded, by the Lipschitz
bound for $\psi$. Choose $C_0$ with slack for this cutoff. The
Piola estimates are then applied directly
to the original comparison mean, since it has the correct periods.

\paragraph{Frames.}
At $v$ take the orthogonal polar factor $Q_v$ of the least
squares affine fit to the star in $Z$. Read adjacent frames
in common coordinates. On each prescribed band they equal
the chosen rotation. To see how they vary elsewhere, let
$aR_\sigma$ be the closest scaled orthogonal matrix on a
simplex $\sigma$, with error $e_\sigma$. For neighboring
simplices $\sigma,\tau$ the restrictions of $aR_\sigma,aR_\tau$
to the common tangent plane differ by at most $e_\sigma+e_\tau$.
Since their signs agree, their normal columns are determined
by the signed minors of the tangential columns in adapted
orthonormal bases. Thus
\[
 |R_\sigma-R_\tau|\le C(e_\sigma+e_\tau).
\]
On any fixed patch all fitted rotations consequently differ by
$O(\delta)$, using bounded chains and the local Lipschitz
continuity of the polar factor.
On $e=vw$ put $Q_e=Q_v\exp(\frac12\log(Q_v^{\mathsf T}Q_w))$.
It is independent of the order of the endpoints and is
equivariant under a common change of numbering. In a current insertion copy this assignment
to the original graph on the common labels and continue $Q_0$
from the determining region through the remaining exterior.

\begin{proposition}\label{fr:choice}
Use $E'=1+\Xi+t\delta D+\sum_{e\in E_f\cup E_p}\psi(s_e)$
and $q_e=t(Q_e^{\mathsf T}D_bY-a b)$. For all the trial
means just described and all $h\ge1$,
\begin{align}
 \sum_{e=vw}\big(\chi_h(q_e)+\chi_h(t(Q_v-Q_w))\big)
       &\le C h E',\label{fr:gauge}\\
 \sum_{e=vw}|Q_v-Q_w|^2&\le C\delta E'/t,\qquad
 \sum_e\psi(q_e)\le C\log(2+t)E'.\label{fr:gauge2}
\end{align}
The sums use edges with the fixed complete neighborhoods in
the material complex. There is no dependence of the frames
on the set of marked bonds or their additional pins.
\end{proposition}

\begin{proof}
By \eqref{vol:err}, $E_a(Y)\le C E'$. Apply \eqref{fr:min}.
The common face estimate along bounded paths shows that
$D_bZ-aQ_e b$ and $Q_v-Q_w$
are bounded by a fixed multiple of the maximum of the errors
on a fixed patch, using also the Lipschitz property of the polar
factor there. Thus these quantities multiplied by $t$ have
$\psi$ sums bounded by $CE_a(Z)$. In particular
$\sum_{v\sim w}\psi(t(Q_v-Q_w))\le CE'$. Now use $\chi_h\le h\psi$
and \eqref{fr:piolacap}--\eqref{fr:piolalog} for $Y-Z$,
summing the increments along bounded paths of interpolation
edges as in \eqref{vol:torus}. Rotation of a patch's material
coordinates does not change any of these norms.
The first inequality of \eqref{fr:gauge2} uses
$h=Ct\delta$ on the frame differences. Bounded paths of contact
steps allow any fixed enlargement of these estimates, taking
the initial collar wide enough. For the wall counts the
clipped sum at $h=1$ can include all remaining collar
edges on which frames are assigned, since there are only
$O(D)$ of these. Likewise if the clipped sum at $h=L$ in
\eqref{en:inputs} includes such edges, their cost is at most
$CL^2D\le CLt\delta D$. No frame is required on an unsplit
edge entirely outside the comparison complex.
\end{proof}

On a complete material torus without geometric pins take
$Z^*=Z=P_0$. Assign $Q_i$ on the buffered determining annuli
of the earlier tests and $Q_0$ elsewhere. Since $Q_i^*=Q_0$,
rounding and Lipschitz continuity of the midpoint give
\[
 t^2\sum_v|Q_v-Q_0|^2+t^2\sum_e|Q_e-Q_0|^2\le C\Xi .
\]
Combining this with \eqref{vol:torus} gives both frame estimates,
including at annular endpoints. For \eqref{fr:gauge2} use the
dyadic sum of the clipped estimates up to $Ct$ as in
Lemma~\ref{fr:piola}, and $1/t\le\delta$ for the frame differences.
This choice keeps the prescribed translation in the later
integration of the pins.

\subsection{Tests on the chosen bands}

Here and later a site whose coordinates are integrated after
conditioning on the marked endpoints sees only capped edges.
On a band with no remaining obstruction each $|q_e|\le CL$,
also for the mean, by convexity of the caps. Take the whole
fixed enlargement for computing $E_D$ inside this clear band.
In the coordinates of the physical candidate use
$p_e=b\cdot D_eu$ as in Section~\ref{ax:testsec}.
On the prescribed band $Q_e=Q_i$ in its material axes, so
\[
 D_eu=q_e+t(a-a_i)b,\qquad
 s_e=t\big(|a b+q_e/t|-2a\big).
\]
Suppose the candidate has dilation $a_i$ with
$t|a_i-a|\le C\sqrt{\xi m_i/r_i^d}$. Expansion of the norm gives
\[
 |p_e-2s_e|
   \le C\big(t|a_i-a|+|q_e|^2/t\big).
\]
Thus $\sum_D E_D\le C E'$ on disjoint bands using the notation
of Section~\ref{ax:testsec}. Indeed the sum of the squared
dilation errors is at most $C\Xi$, and \eqref{fr:gauge}
at $h=CL$ bounds the sum of the second error by $CL E'/t$.
Here one may use $\psi$ bounded by the square on the first
error and by the absolute value on the second.

The same estimate holds for the full scores
\begin{equation}\label{fr:tests}
                         \sum_D J_D\le C E' .
\end{equation}
For clarity, subtract the fitted infinitesimal rigid motion
on the band. The representation in Lemma~\ref{ax:kernel}
has kernel bounded by $C(1+|x-y|)^{1-d}$. Both its row and
column sums are $O(r)$ on a band of size $r$. Hence for the
residual $v$,
$\sum\psi(v/r)\le C E_D$ by Jensen. Multiply by a cutoff
of gradient $C/r$ equal to one on an inner band of comparable
size, and extend by zero. Its longitudinal increments have
$\psi$ sum at most $CE_D$ by the product rule. Interpolate on
the lattice. The linear identities of
Lemma~\ref{lem:leech-local-korn} give this bound for the
integrated symmetric gradient as well.
Use
$\Delta v=2\operatorname{div}\operatorname{sym}\nabla v
-\nabla\operatorname{div}v$ for the interpolated cutoff field.
The weak $(1,1)$ and $L^2$ argument for second order Riesz
transforms in Lemma~\ref{fr:piola} gives the bound $CE_D$
for the integral of $\chi_1$ of the full gradient.
Read the increments by fixed paths of interpolation edges
to obtain $\sum\chi_1(D_eu-F_Du\, b)\le CE_D$ on the inner
band. The cutoff is one with a fixed margin there.
Since the steps span the space,
\[
 r^d\chi_1(F_Du)\le C E_D+C\sum_{\rm inner}\chi_1(D_eu).
\]
Apply \eqref{fr:gauge} at one and use the dilation error
to prove \eqref{fr:tests}.

For auxiliary tests within a physical comparison, use the
candidate in its local anchor axes. On a clear band of radius
$r$ the transported frame differs from the anchor by at most
$Cr^{-1000}/t$, and the candidate affine gradient there differs
from $aI$ by at most $Cr^{-100}/t$ in these axes. Hence the
displayed formula for $D_eu$ becomes $D_eu=q_e+O(r^{-100})$,
since multiplying the frame error by $t|D_bY|$ still costs only
$O(r^{-1000})$. The bounds for $E_D$ and $r^d\chi_1(F_Du)$
then have an additional error $Cr^{d-200}$ on this test.

For auxiliary comparisons on a complete torus, replace $E'$
by $1+\sum_e\psi(s_e^A)$ and use \eqref{vol:torus} in place of
\eqref{fr:gauge}. The common reference is the winning affine
map $A=I+O(t^{-1})$ in the coordinates of the central frame.
For $q=t(D_bY-A b)$ in these axes,
\[
  |b\cdot q-2s_e^A|\le C(|q|+|q|^2)/t
\]
by expansion at $A b$, since $2A b/|A b|=b+O(t^{-1})$.
For $|q|\le1$ square the bound before summing. For larger
ones use the clipped estimate at $CL$ on the regular bands.
Rounding $A$ on each earlier test to accuracy $r^{-100}$
in thermal units, and using the anchor axes as above, adds
the same $Cr^{d-200}$ per test. In both auxiliary applications
the precise conclusion is the bound in \eqref{fr:tests}
with the additional term $C\sum_D r_D^{d-200}$ on the right,
where $r_D$ is the radius of the test. Absorb this error
separately in the cost of each such test. The arguments
also apply to any fixed number of families with bounded
overlap of the enlarged bands.

\section{Replacing a packet and integrating over its old contents}
\label{pass:sec}

A pass replaces several packets at once. We first compute its
reverse law by integrating the old contents of each cut. Then
we expand the logarithm of the resulting density. Its linear
terms give the next regular interaction. We record the higher
terms by random marks so that all later integrations use positive
measures. The one-cut estimate \eqref{pass:single} enters only
after the exact identity. Our starting points are
\cite[Lemmas 3.3--3.4 and Section 5]{RD} and
\cite[Lemmas 5.5--5.6 and Section 8]{OneWell}.
We write $\gamma_a,\gamma_p$ for the insertion exponents
(also called $d_a,d_p$ below).

\subsection{Two sequences of scales}

Use $d=24$. In this section $\mathcal K$ is the large geometric scale
factor of Section~\ref{lg:section}, and $L$ denotes the width
of a cap in thermal units. The radius in the definition of a
full vertex stays fixed. In each of two procedures, indexed by
$a$ and $p$, set
\[
 r_j=r_0B^j,\qquad h_j=2{\mathcal K}r_j,\qquad R_j=10^5{\mathcal K}r_j,\qquad
 m_j=m_0\tau^j,\qquad j\ge0 .
\]
Choose integers ${\mathcal K}\ge100$ and $B$ sufficiently large, and
$1<\tau<1.1$ sufficiently close to one. With $N_0,A$ fixed large,
use
\[
 L=(\log t)^{1/40},\qquad \delta=(\log t)^{-A},\qquad
 r_0^a=\lceil L^{N_0}\rceil,\qquad m_0^a=L^{20},\qquad m_0^p=t\delta^2.
\]
For small fixed $\zeta>0$ and large fixed integer $C_*$ put
\[
 h(i)=i+\min\{l\ge0:m_l^a\ge \zeta m_0^p\},\qquad
 r_0^p=C_* R_{h(0)}^a.
\]
Here $h(i)$ is an auxiliary level, whereas $h_j$ is a cut
radius. For large $t$,
$\zeta m_i^p\le m_{h(i)}^a<\tau\zeta m_i^p$.
In either sequence $\log R_j=o(m_j)$ uniformly in $j$.
Indeed $\log r_0^a=O(\log L)$ and $\log r_0^p=O(\log t)$,
and $j/\tau^j$ is bounded. Thus for fixed $C,c>0$,
\begin{equation}\label{pass:sum}
 \sum_{j\ge0}R_j^C e^{-c m_j}\le C' e^{-c m_0/2}.
\end{equation}
All statements concern finite numbers of passes, with uniform
bounds. Choose $B$ after the fixed multiples of the search radii.
For either sequence, the sum of the radii of a bounded number
of individual searches at each earlier level, including their
buffers, is then less than $r_j/1000$. On a torus require each
individual search to fit in one lift. Neither convention bounds
the extent of a connected mark, which may wind around the torus.

\subsection{The initial measures and the information kept}

In the physical procedure the points are unordered. The measure
for $n$ points is $\prod_{i=1}^n t^d\,dX_i/n!$, summed over $n$.
Use hard exclusion and the initial log activity
$\lambda_0^p=t-d\log t$. In the auxiliary procedure the sites,
pins, labeled graph, lift data and assigned frames are fixed. Use
$t^d\,dX_i$ on each free site. The number of sites is fixed,
so we can suppress the initial activity. We describe auxiliary
changes inside a legal chart with the exact tests of
Lemma~\ref{lg:motion}. Any additional restrictions here must be
fixed by the graph and pins, or local with the same range
bounds as the interactions. We retain each local restriction
with a free argument.

Here is the auxiliary split on a minimal edge $e=(i,j)$ of step
$b$ in common material coordinates. Let $Q_i,Q_j$ be the assigned
orthogonal frames in these coordinates. We assume that their
relative matrix is near the identity on the edges being split
and put
\[
 Q_e=Q_i\exp\big(\tfrac12\log(Q_i^{\mathsf T}Q_j)\big),\qquad
 z_e=t\big(Q_e^{\mathsf T}(X_j-X_i)-b\big),\qquad
 s_e=(b/2)\cdot z_e .
\]
In particular $s_e=t[(Q_e b/2)\cdot(X_j-X_i)-2]$.
The same midpoint results upon interchanging the endpoints.
For the material point group $P$ and a fixed orthonormal basis
write
\[
 C_L(z)=\frac1{|P|}\sum_{U\in P}\sum_{k=1}^d
                    b_*\big((Uz)_k/L\big),\qquad
 c_e=e^{-C_L(z_e)}\phi(s_e/\varepsilon),\qquad
 \varepsilon=t^{-1/4}.
\]
Here $b_*$ is the even convex cap of \cite[Section 2]{RD},
zero for $|x|\le1/2$ and infinite for $|x|\ge1$, and $\phi$
is the distribution function of the probability density proportional
to $\exp(-1/x-1/(1-x))$ on $(0,1)$. More precisely we take
\[
 b_*''(x)=\vartheta(4x-2)(1-x)^{-102},
                  \qquad 1/2<x<1,
\]
with zero initial value and slope at $1/2$. Here
$\vartheta(x)=v(x)/(v(x)+v(1-x))$, with $v(x)=e^{-1/x}$
for $x>0$ and $v(x)=0$ otherwise. Thus $b_*(x)$
diverges as a constant times $(1-x)^{-100}$ at the right wall.
Equivalently one can repeat
the scalar cap rows with the indicated fixed weights. The two
choices on an edge have weights
\begin{equation}\label{pass:edge}
 \mathbf1_{\{|X_j-X_i|\ge2\}}=
 c_e+\mathbf1_{\{|X_j-X_i|\ge2\}}(1-c_e).
\end{equation}
The first is regular. The second puts an occupied label on both
endpoints. The identity holds because $c_e>0$ implies the tangent
projection exceeds two. The second choice can occur either near
a tangent wall or at a large increment. The remaining graph tests
are kept on both sides. Edges at the prescribed permanent boundary
can be left unsplit. Under a change of physical coordinates $O$
and material axes $U$, $Q_e$ becomes $OQ_e U^{-1}$, $z_e$
becomes $Uz_e$, and both weights are unchanged. All graph tests
and numerical decisions below are required to have this equivariance.
A reading with negative determinant uses its actual component of
$O(d)$.

\paragraph{States and marks.}
The state consists of the current positions, graph and surviving
marks. Each mark occupies a connected set of vertices, called
its certificate, including the paths and terminal lists on
which it depends. We sum discrete data with counting measure.
In the physical procedure a trigger is a deficiency or an
occupied vertex. In the auxiliary procedure marked edges and
surviving certificates give triggers on the fixed graph.

There is one more source of auxiliary triggers. At the start
of that procedure expand each included regular physical factor
as $e^{-W_i^p}=1+U_i^p$. Absence has weight one and presence
has weight $U_i^p\ge0$, as proved below. A present index first
acts as a wall and becomes a trigger at its activation time
(Section~\ref{pass:walls}). A dormant index cannot be erased.
We allow a fixed sublist. At a boundary where a missing index
could first have been erased, prohibit moves meeting its patch
from that time on. Thus the homogeneous formulas always use
the full list of erasable indices on their patches. They are
independent of future activations.

At auxiliary level $j$, put $r=r_j$ and $R=R_j$. Form all
complete numbered material balls of radius $R$ with an occupied
site at radius $<r$ and a clear annulus from $r$ to $R$.
These are the auxiliary raw frames. By Lemma~\ref{lg:rigid},
in any legal witness each ball covers the physical ball of
radius $.96R$ with room to spare and the core lies within
$1.05r$. Thus the separation and comparison arguments of
Lemma~\ref{lg:packets} apply even on graphs with no global
numbering. Use the full nearest-step searches of
Lemma~\ref{lg:locality}. Test a required buffer by developing
its full chart first, stopping at any missing port or deficient
site. Read wall flags on the developed patch. For range bounds
and for enlarging a footprint on the fixed graph one may
use the distance with all listed edges, since it only shortens
paths. A wall flag is supplied at the queried site, without
a search for the address of the wall that set it.

Form the classes before imposing walls, pins, buffers or
numerical tests. If a representative fails, reject that reading
without trying a second center. The wall test covers the whole
determining neighborhood of the move (searches, trial tests
and draw). Codes issued after the moves are separate choices.
Detection is used only away from prohibitions.

In either procedure the particle at the prescribed nonzero
anchor label and its numbering identify a numbered frame.
Each frame of a class has one numbering for each common choice
of axes. The anchor may change when the axes change. The
reverse slot has label zero in every reading.

On any state, its prefix at level $i$ keeps the \emph{present}
positions and the surviving tags of birth strictly before $i$.
It also uses the surviving edge labels and the physical marks with
their status prescribed at $i$. Read the occupancy flags in order
of birth. In particular, this prefix is generally different from the
historical state at time $i$. Pass $j$ uses the activations due
at time $j$. Its output for the reverse formula precedes the new
tags and the activations due at $j+1$. Activation is a
deterministic change of flags. It leaves earlier prefixes
and their weights intact.

The unnormalized density $\omega_j$ before pass $j$ contains
the initial interactions and surviving raw mark weights, the
log activity $\lambda_j$ per site, and for each $i<j$ the
following product evaluated at the level-$i$ prefix,
\begin{equation}\label{pass:prefix}
 \mathcal L_i\,\exp\!\left(-\sum_v W_i[v]+E_i\right)
                     \prod_{\sigma\in F_i} T_{i\sigma}.
\end{equation}
Here $\mathcal L_i$ is the product of rejection probabilities,
$W_i[v]$ is the regular term at a complete patch about $v$,
$E_i$ is a sum of local corrections near obstructions or walls,
and $F_i$ lists the present tags of birth $i$. The formula
is empty at $j=0$. The induction below defines these factors.
In the auxiliary procedure the graph restrictions are those checked
by local lists in Lemma~\ref{lg:motion}. In particular the tests
of fullness of retained vertices whose lists have changed are
included. Additional geometric pins are fixed wherever the
preservation lemma requires them. The lifts are changed by
displacements on the free patch, zero on the retained collar.

\subsection{A simultaneous replacement}

Abbreviate $r=r_j$, $h=h_j$, $R=R_j$, $m=m_j$ in either
procedure. For each class $A$ in an input state $G$, choose
one of its $|P|$ common readings $a$ uniformly and take the
least center in this reading as in Section~\ref{lg:section}.
At that center take an acceptance probability
\[
 s_{A,a}(G)=(1-e^{-\rho m})\chi_{A,a}(G),\qquad
 0\le\chi_{A,a}\le1.
\]
The rejection probabilities and their product are
\[
 d_A(G)=1-\frac1{|P|}\sum_a s_{A,a}(G),\qquad
 \mathcal L_j(G)=\prod_A d_A(G).
\]
Here $\rho>0$ may differ between procedures. In particular
$d_A\ge e^{-\rho m}$. Average over \emph{all} readings even
when several choose the same center. The decisions are independent
given $G$ and use the original input throughout. We permit an
auxiliary random parameter $u$ chosen at acceptance, with joint
measure $q_{A,a}(G,du)$ of total mass $s_{A,a}(G)$ conditional
on the reading. This permits an internal sampling experiment in
a physical decision. A deterministic decision rule requires only
a one-point parameter space.

Use Borel kernels on standard Borel spaces with the following
locality and support properties.
\begin{enumerate}
\item Apart from the class and wall tests, the acceptance and draw
at a center use its own old contents and local data through radius
$10{\mathcal K}r$. Parameters on the assigned graph may use the prescribed
fixed frame patch. A rejection test in the auxiliary procedure
reads the old obstructions only through occupancy and wall flags.
Its numerical position data are confined to clear bands and traces
with the required fixed buffers. In particular any feasibility test
is for a hypothetical filling with the given exterior.
\item At each accepted center erase the contents specified by the
cut of Section~\ref{lg:section}, including the marks there.
Write $Y_v$ for the new labeled positions at radii less than $h$.
The retained trace $z_v$ includes the reading and enough exterior
layers for \emph{all} crossing terms. Take, for example, the
labels from $h$ through $h+r/10$ with their retained data.
The fixed collar of Section~\ref{lg:section} determines the
surface. The additional width covers both a center at distance
$O(R_{j-1})$ from the cut and its entire patch, by the scale
choice (at level zero only fixed stencils are needed).
Lists meeting the erased region are completed anew on each
side of the identity. On a fixed graph retain the prescribed
graph, lift and frame data as well.
With respect to labeled thermal measure the filling density is
\begin{equation}\label{pass:draw}
       \frac{G_{v,a,u}(Y_v,z_v) w_{0,v}(Y_v\mid z_v)}
            {Z_{0,v,a,u}(z_v)},\qquad
 Z_{0,v,a,u}=\int G_{v,a,u} w_{0,v}\,dY_v,\qquad 0\le G_{v,a,u}\le1 .
\end{equation}
Here $w_{0,v}$ includes the activity of all new sites, the
original interactions, the chart tests with a free argument
and every earlier regular term of this procedure meeting the
filling, even at exterior centers. In the auxiliary procedure
all changed edges are regular. Previously split physical indices
are absent on the new side and contribute one. In the physical
procedure one can take $G=1$ to sample the full regular integral.
\item The draws are independent given the retained data for the
\emph{whole} family of cuts, the readings and the parameters.
They have support on legal full trigger-free fillings, with the
retained lists and lifts respected. Use zero acceptance at $Z_0=0$.
To use a numerical formula without this check in the density,
prove that its total accepted mass on those data is zero.
\end{enumerate}

In the auxiliary example of Section~\ref{diff:sec},
$\alpha=e^{-\rho m}$, $\beta=\alpha/4$ and
\[
       G=\prod_{e\ {\rm crossing}}\vartheta(s_e/\beta-1).
\]
Include the same factor in the old acceptance. A filling with
all tangent and cap margins at least $\alpha$ has $G=1$ and
positive regular edge weights. The frame mask gives a strict
margin in the listed fits through the collar. Indeed the
positive caps imply $|\Delta X-Q_e b|\le CL/t$, and the
transported frames have oscillation $o(\delta)$ on every fixed
patch, with the prescribed signs. Use the retained regular
layers too in applying Lemma~\ref{lg:motion}. A small open
neighborhood then contributes positive mass. The integral
is finite since paths to the trace bound all free positions.

\subsection{The reverse density}

Given the output $H$ immediately after the draws, before adding
the new tags, take an unordered set $I$ of nonconflicting slots
as defined in Section~\ref{lg:section}. Choose a reading $a_v$
at each slot. Put back old interiors $X_v$ with their marks and
the required clear chart from radius $r$ to the trace. In the
physical case include all old particle numbers and components
disconnected from the collar. In the auxiliary case keep the graph,
require all earlier fixed constraints, and disallow insertion of a
still dormant physical label. On the resulting joint input $G$
let $J_I$ indicate that the proposed numbered frames are precisely
the winners for their specified readings in distinct raw classes.
Check the entire radius $R$ in $G$, using the retained anchors.
Write $\mathcal C(I)$ for these accepted classes and
\[
 D_I=\frac{\prod_{A\notin\mathcal C(I)} d_A(G)}
              {\mathcal L_j(H)},
\]
with numerator over the classes of $G$. Include in $J_I$ the
discrete eligibility and wall checks. On this discrete event
evaluate the quotient even at a numerical zero of acceptance,
using the positive floors. For physical rejections use the numerical version justified
in Section~\ref{jo:sec}. Give forbidden draws zero weight.
The auxiliary quotient is needed only on the neighborhood
of the gate support in \eqref{diff:den}, so $J_I$ contains
no numerical support test when differentiating on a fixed graph.
By Lemma~\ref{lg:locality},
\begin{equation}\label{pass:ratio}
 D_I\le \exp(C_3\rho m |I|).
\end{equation}
Indeed every changed denominator class has an anchor within
$CR$ of a changed slot. Only $C_3|I|$ such classes occur by
separation. Each contributes at most $e^{\rho m}$ to the ratio
after cancellation. Each accepted class is omitted once.

\paragraph{Which factors change?}
Earlier regular terms can cross one cut but cannot meet two.
An earlier rejection needs a trigger, and each earlier exceptional
term needs a trigger or a wall within its determining range.
If such a term changes, the responsible obstruction and its
whole search lie inside the cut. Indeed the intervening clear
annulus at this level is wider than all these ranges together.
Earlier fixed prohibitions persist, hence miss the change.
An earlier temporary wall now active occupies an enlargement
containing its former determining patch. A still dormant wall
meeting the move precludes it.

For terms of unbounded order we use connectedness instead of
a range estimate. No present certificate can cross the clear
annulus in bounded steps. Thus every mark meeting the erased
region is wholly inside, and erasing its local flags suffices.
This statement applies at every earlier prefix, since a
surviving mark then occupied at most its current set, counting
a temporary wall on its original patch. An exterior certificate
is unchanged. In order of birth, a first differing query would
have to reach a changed position, port or earlier flag, and
its path would meet the clear annulus first.

Conversely sum over finite subsets of the countable code lists
rooted inside, including any disconnected physical components.
Check each proposed certificate at its birth prefix, stopping
and rejecting the configuration at its first visit to the
clear annulus. This rule includes the prescribed searches of
invalid codes. It decides admissibility without reading a
distant tag's weight or continuing a path outside the cut.
Absent marks have factor one, with the universal constants
accounted for in the activity.
Consequently there is a common exterior factor such that
\begin{equation}\label{pass:compare}
 \omega_j(H)=\omega_{\rm ext}\prod_{v\in I}w_{0,v}(Y_v\mid z_v),
 \qquad
 \omega_j(G)=\omega_{\rm ext}\prod_{v\in I}w_{1,v}(X_v\mid z_v).
\end{equation}
The old weight $w_1$ includes every internal factor and all
crossings, with the same convention for purely retained
arguments as in $w_0$. No distant numerical tag weight is needed.

\begin{proposition}\label{pass:law}
The output density before introducing tags of this level is
$\omega_j(H)\mathcal L_j(H)\Xi(H)$, where
\begin{equation}\label{pass:gas}
\begin{aligned}
 \Xi(H)&=\sum_{I} A(I),\qquad A(\varnothing)=1,\\
 A(I)&=\frac1{|P|^{|I|}}\sum_{(a_v)}
 \int J_I D_I
 \prod_{v\in I}\left[
 \frac{G_{v,a_v,u_v}(Y_v,z_v)}{Z_{0,v,a_v,u_v}(z_v)}
       q_{v,a_v}(G,du_v)\,w_{1,v}(X_v\mid z_v)\,dX_v\right].
\end{aligned}
\end{equation}
Here $dX_v$ includes all old discrete data and the original thermal
measure. Failed tests, conflicts and forbidden draws have zero
contribution. Given $H$, the reverse set has probabilities
$A(I)/\Xi(H)$ and the summands and integrands divided by $\Xi(H)$
give the joint reverse law. Moreover $A(I)$ factors over the
components of the slot graph in Lemma~\ref{lg:locality}.
\end{proposition}
\begin{proof}
Expand the class choices with masses $d_A$ and
$q_{A,a}/|P|$. The retained anchor, trace and slot reading
recover each accepted frame in the input. Conversely a family
passing $J_I$ specifies that choice of classes and readings.
Apply this correspondence in the integral of a nonnegative
test function, ordering the cuts by their retained anchors in
a fixed measurable order.

For $n_*$ retained particles and $n_v$ erased at each cut, the
number of ordered partitions of the $n$ input labels is
$n!/(n_*!\prod_v n_v!)$. This leaves a retained factorial
and one factorial for each old interior. Conditional on the
retained list, sum over the possible numbered traces. Each
trace fixes its physical separating surface. Continuation from
the trace labels the entire regular filling uniquely, so the
output permutation sum cancels its interior factorial. The
same anchors order the cuts on both sides. This calculation
uses only permutations of coordinates with domain indicators,
and introduces no surface Jacobian or factorial for $I$.
On a fixed graph the coordinates already have labels.

Multiply and divide by $\mathcal L_j(H)>0$ and
use \eqref{pass:compare} in \eqref{pass:draw}. This yields
\eqref{pass:gas} by multiplication of densities even when
$\omega_j(H)=0$. More precisely multiply the common factor
inside each nonnegative integral first, taking a zero multiple
of an infinite integral to be zero. If the vanishing comes
from a new filling itself, the corresponding draw has zero
density there. Tonelli's theorem gives the integrated identity,
finite almost everywhere since the total mass is finite.
There is no division by the raw weights of individual marks.
Normalizing on the set of positive finite density proves the
reverse law. All state and parameter spaces here may be taken
standard Borel. For example, use sorted representatives of
finite packings, finite graphs with discrete lift data, and
finite subsets of countable lists. Fits use minima over compact
orthogonal groups. Membership inside a cut can be checked by
the degree of the interpolated surface, locally constant off
incidence. Searches are countable combinations of Borel tests.
The integral formulas give Borel functions by induction and
Tonelli's theorem, with a fixed default at unused parameters.
Thus one may sample the kernels with independent uniforms and
disintegrate the joint measures \cite[Chapters 4 and 8]{Kal}.

The selection tests and $D_I$ factor by
Lemma~\ref{lg:locality}. The remaining integrals are local to
the separate cuts by the certificate check just made. This
proves the last assertion.
\end{proof}

\paragraph{The single insertion hypothesis.}
Let $\mathcal D_v$ retain the inner trigger and clear annulus
through $R/2$ at this slot. Omit the continuation test from
$R/2$ to $R$ and the competitor and representative tests.
Keep all numerical gates, including the auxiliary outer cutoff.
In the auxiliary case retain eligibility of the fixed graph
and walls on the determining neighborhood, absence of every
dormant mark capable of blocking the move, and the mask using
prescribed frame data through $3R/4$. Dormant flags outside
the shortened chart are fixed data, since none can be changed
by any simultaneous replacement. This leaves a full buffer
for the earlier queries in the interior and at the cut.
Assume for every allowed reading and retained data,
in the indicated procedure, that
\begin{equation}\label{pass:single}
 \int_{\mathcal D_v}
  \frac{G_{v,a,u}(Y_v,z_v)}{Z_{0,v,a,u}(z_v)}
    q_{v,a}(G,du)\,w_{1,v}(X_v\mid z_v)\,dX_v
                  \le e^{-.90\,\gamma m},
\end{equation}
where $\gamma>0$ is fixed, possibly different for the two
procedures. The numerical rule on the left is evaluated
without the representative test. A condition needed for this
one-site estimate must involve only this shortened chart,
its own contents and prescribed fixed parameters.
Choose $C_3\rho<.01\gamma$. On $J_I=1$, the original centers
are farther apart than $.94R$ and their movements are at most
$C\delta h$. Thus each shortened chart misses all other cuts.
Only now enlarge to the product of the individual domains and
use \eqref{pass:ratio} and \eqref{pass:single}. Averaging the
readings gives
\begin{equation}\label{pass:small}
             0\le A(I)\le e^{-.89\,\gamma m|I|}.
\end{equation}
Nonconflict of the output slots alone would not ensure the
required separation of the shortened charts.

\subsection{A positive representation of the new density}

The following recursion is the occupation expansion of
\cite[Section 5.3, (12)--(13)]{RD}, related to the site deletion formulas
of \cite[(2.42), (3.3)]{passFP}. For $V$ a subset of slots and
$v\in V$ set
\[
 \Xi_V(\xi)=\sum_{I\subseteq V}\xi^{|I|}A(I),\qquad
 p_v(V;\xi)=1-\frac{\Xi_{V\setminus\{v\}}(\xi)}{\Xi_V(\xi)} .
\]
If $D$ is a connected set of slots containing $v$, write
$N_V[D]$ for its closed neighborhood in $V$. By factoring over
the occupied components and then deleting $N_V[D]$ in any order,
\begin{align}
 p_v(V;\xi)&=\sum_{\substack{D\subset V,\ v\in D\\D\ {\rm connected}}}
       \xi^{|D|} A(D)\frac{\Xi_{V\setminus N_V[D]}(\xi)}{\Xi_V(\xi)}
       \notag\\
 &=\sum_{\substack{D\subset V,\ v\in D\\D\ {\rm connected}}}
       \xi^{|D|} A(D)\prod_{x\in N_V[D]}(1-p_x(V_x;\xi)),
       \label{pass:rec}
\end{align}
where subset includes equality and $V_x$ omits the predecessors
of $x$ in the chosen order. The quotient in the first line is
at most one at $\xi=1$. The degree bound $H_j^*=CR_j^d$ gives
at most $(4H_j^*)^{k-1}$ connected sets of size $k$ through $v$,
by recording a plane spanning tree and its neighbor ranks.
Consequently
\begin{equation}\label{pass:prob}
 p_v(V;1)\le 2e^{-.89\gamma m_j}
\end{equation}
for large $t$, uniformly in $V$. This bounds the probability of
a specified reverse slot, conditionally on the output.

For $V$ the full slot set,
$\xi(\log\Xi_V)'=\sum_v p_v(V;\xi)$.
Expand the product in \eqref{pass:rec} formally about zero.
Every new call contributes positive degree. A term of total
degree $k$ gives a product of the $A(D)$ divided by $k$,
with a minus sign for each recursive call. The same slot may
occur in several calls.

Here are explicit rules for indexing the terms. Give every root
the same list of codes, including unsuccessful ones. At a full
root average the expansion over its $|P|$ readings. With a
chosen reading, rank the vertices in each graph ball by the
breadth-first search of Section~\ref{lg:section}, using the
discovery tree to transport the numbering. At a deficient root
there are $|P|$ formal choices with coefficient zero.
For the connected set in a call, use a breadth-first tree from
its distinguished vertex, in neighbor rank order. Scan the
closed neighborhoods in this tree's search order and list
first occurrences in $V$ in rank order within each neighborhood.
This gives the deletion order in \eqref{pass:rec}. Attach any
recursive call at $x$ to the first vertex listing $x$.
The resulting plane tree on $k$ occurrences has two kinds of
edges, internal and recursive. Place internal children before
recursive ones, with rank order within each kind. An edge label
records the rank of the child in the ball of its parent in the
full graph search, independent of $V$. A recursive child may
repeat its parent. Use the induced reading at each child.

Conversely follow the ranks, separate the component trees by
removing recursive edges, and reconstruct each deletion list
from the corresponding tree and its ancestors. Keep the term
only if these prescribed searches reproduce the code, including
the first-occurrence choices. This decodes one summand. Even
when distinct discovery paths disagree on a reading, only the
designated discovery tree is used. Averaging at the root
therefore preserves the series and commutes with changes of
axes. Codes at a full root are indexed by actual readings of
its ports. The action of a physical isometry carries these
readings and their attached codes with it.

The list of codes of order $k$ per vertex has size at most
$(CR_j)^{Ck}$, since there are at most $4^{k-1}$ plane tree
shapes and the ranks are bounded by $CR_j^d$. Denote by
$\Phi_{j\sigma}$ the contribution at $\xi=1$ of one code,
including the reading average. By \eqref{pass:small}
\begin{equation}\label{pass:term}
   |\Phi_{j\sigma}|\le k^{-1} e^{-.89\gamma k m_j}.
\end{equation}
Invalid codes have value zero. The series converges absolutely
even at $|\xi|=2$ by \eqref{pass:sum}. Exponentiating the
convergent series agrees with the formal identity and thus
gives $\Xi$ at $\xi=1$.

\paragraph{Certificates.}
For every code first trace its ranks on the port graph,
independently of occupancy, validity and positions. Use full
vertices only, repeat the parent on a missing rank, and repeat
a deficient root throughout. On a torus rank vertices modulo
periods and transport along the discovery paths. Occupy the
balls of radius $C_2R_j$ at \emph{all} occurrences, their
joining paths and terminal lists with the requisite fixed
layers. Use just the root and its terminal list at a deficient
root. Even an invalid code thus has a predetermined connected
certificate, of diameter at most $CkR_j$. On a fixed graph
the certificate is determined by the code and root reading
alone.

Choose $C_2$ larger than the following bounds. Membership in
$V$ is queried only at occurrences and their closed slot
neighborhoods. The deleted predecessors are found in the
corresponding ancestor balls. All tests in $A(D)$ are covered
by Lemma~\ref{lg:locality} and the interior check preceding
\eqref{pass:compare}. In particular an old marking of arbitrary
order in this integral either stops the test on reaching the
clear annulus or uses no data beyond it. Earlier marks on the
retained graph are read only through local flags. One must
also include the earlier individual queries in local terms.
Each descent to such a query decreases the level and the
additional radii sum to $O(R_{j-1})$ for $j>0$. This proves the
claimed bound on the data needed for the coefficient, without
any bound on the order of an earlier mark.

\paragraph{The terms of order one.}
Write $A_v=A(\{v\})$, zero off slots. On an unobstructed
complete determining patch of radius $C_1R_j$ about $v$,
the singleton is a function of the local relative positions
and, for the auxiliary procedure, prescribed frame data.
In this case $D_{\{v\}}=1$ on the contributing domain.
Indeed all affected old raw frames see a trigger in the
restored core, so belong to the winner's class by
Lemma~\ref{lg:packets}. That class is omitted, and all
unaffected rejections cancel. Choose $C_1$ large enough for
these searches and enlarge $C_2$ afterwards.

Define $W_j[v]$ as the negative of this singleton formula,
evaluated on a complete patch without regard to older marks.
Use zero off complete patches. For physical terms check legality
locally on the numbered patch, including all lists in the
interior and the requisite outer stencils, and use zero at
failure. This prescription requires no global extension test.
For example, treat the finite patch with its extra layers as
a packing in a larger free box. Any deficiencies created at
its outer edge lie beyond every search from the center by
the choice of $C_1$. The singleton is thus independent of the
continuation outside these layers. In particular
\begin{equation}\label{pass:physical}
       0\le U_j^p[v]=e^{-W_j^p[v]}-1\le e^{-.85\gamma_p m_j^p}.
\end{equation}
For auxiliary terms any extension to independent increments
must agree on the regular data. When needed for the analytical
estimates, assume the extension has size and derivatives through
order two bounded by $e^{-.85\gamma_a m_j^a}$.
The size bound \eqref{pass:small} on legal data alone does not
give this derivative assertion. Use the same equivariance on
extended arguments, averaging over $P$ if necessary. Put
\[
 E_j=\sum_v(A_v+W_j[v]).
\]
Every summand is then at most $2e^{-.85\gamma m_j}$ in absolute
value and vanishes unless the determining neighborhood meets
a deficiency, an older obstruction or a wall. In the physical
case this follows from local continuation on a ball of a fixed
larger radius with all vertices full. In the auxiliary case
fixed prohibitions also count as walls.

\paragraph{Higher orders.}
At every site, for every code of order $k\ge2$, put
\[
 a_{jk}=e^{-.87\gamma k m_j},\qquad
 T_{j\sigma}=e^{2a_{jk}+\Phi_{j\sigma}}-1.
\]
Then for large $t$,
\begin{equation}\label{pass:coin}
 e^{\Phi_{j\sigma}}=e^{-2a_{jk}}(1+T_{j\sigma}),\quad
 a_{jk}\le T_{j\sigma}\le4a_{jk},\qquad
 |\Phi_{j\sigma}|\le a_{jk} e^{-.02\gamma k m_j}.
\end{equation}
Introduce a tag independently at each code conditional on $H$,
with probability $T_{j\sigma}/(1+T_{j\sigma})$, occupying its
certificate. This applies even to every unsuccessful code.
Summability gives only finitely many present tags almost surely
in finite volume. Counting the same full list at each site gives
\[
        \lambda_{j+1}=\lambda_j-2\sum_{\sigma:\,k\ge2}a_{jk},
\]
where the sum is per site. Multiplying the density of
Proposition~\ref{pass:law} by the probability of a specified
finite set $F_j$ of tags cancels the entire product of the
$1+T_{j\sigma}$. The factors left are exactly the activity
change, $\mathcal L_j$, $\exp(-\sum_v W_j[v]+E_j)$ and
$\prod_{\sigma\in F_j}T_{j\sigma}$. This proves
\eqref{pass:prefix} inductively with total mass preserved.
The reverse law is unchanged on conditioning also on the new
tags or on any later history sampled from the state just produced.
Indeed every fresh choice, including the split
\eqref{pass:edge} at a terminal physical chart, uses only the
present state. All identities are finite-volume identities on
Borel state spaces, with the conditional statements interpreted
almost everywhere.

\section{Removing temporary walls in the auxiliary procedure}
\label{pass:walls}

This comparison follows \cite[Section 19, in particular Lemma 19.1
and (130)]{RD}. It is necessary because a physical label can block
many earlier auxiliary moves. Estimating the resulting change by
its volume times the error at the first auxiliary level need not
give a summable cost. Throughout this section unadorned $m_l,R_l$
are the auxiliary sequences. All graph neighborhoods are on the
fixed labeled graph with ball cardinalities bounded by
$C(1+r)^d$.

\subsection{Activation and protection}

At physical level $i$ give each possible singleton its fixed
index $\alpha$ consisting of its center and birth level. On a
fixed graph the list is independent of the coordinates. Undefined
terms have weight zero for presence. The weights $U_\alpha$
use only physical data and are independent of all other presence
flags. Write
\[
 u_\alpha=e^{-.85\gamma_p m_i^p},\qquad
 h_\alpha=h(i)+1,\qquad
 D_\alpha=\text{the full determining patch of the factor}.
\]
Take $D_\alpha$ connected, with all test buffers, of diameter
at most $C_pR_{h_\alpha-1}$ by the choice of scales.
If present, the label blocks all moves whose determining
neighborhoods meet $D_\alpha$ at levels $l<h_\alpha$.
The determining neighborhood includes the whole proposed change.
The label itself cannot trigger a replacement during these levels.
Its weight is unchanged. Beginning at level $h_\alpha$,
it is an ordinary obstruction on the enlarged connected set
\[
                V_\alpha=D_\alpha^{+C_{\rm prop}R_{h_\alpha-1}},
\]
where the superscript denotes a closed graph neighborhood.
This enlargement is used in the actual decisions and can be
erased only as a whole. It covers the earlier single searches
that could have seen this wall. Choose the enlargement constant
as in the proof below, then $B$ sufficiently large. Use the
same permanent walls and deterministic schedule of additional
prohibitions in every run. Each scheduled prohibition specifies
a fixed set of vertices and a starting time. At that time and
all later times it excludes every move whose determining
neighborhood meets the set. The only walls released during
the procedure are the temporary walls explicitly converted
into enlarged occupations. Thus eligibility of a cut excludes
all earlier fixed prohibitions in its determining neighborhood.

Maintain separate wall and occupation flags. Every decision uses
their unions, without multiplicities or identities of objects
hidden under another occupation. The discrete choices are
determined by these flags, fixed graph data and the readings.
The numerical arguments of a rejection involving positions must
be read only in its clear annulus and buffers. The same convention
holds in evaluating earlier prefixes. These hypotheses concern
rejections used in densities. An accepted move may integrate
over all the covered old objects. No forward decision or draw
looks up an old tag's numerical weight. Each label of later
activation remains protected in its original location.
For an ordinary tag of order $k\ge2$ at level $l$ and either
outcome $b$, let $p_x(b)$ denote its probability in a legal state
$x$. For arbitrary $x,y$, \eqref{pass:coin} implies
\begin{equation}\label{pass:stable}
 |\log p_x(b)-\log p_y(b)|+
 |\log T(x)-\log T(y)|\le C e^{-b' k m_l},\qquad b'=.02\gamma_a .
\end{equation}
Indeed $T\ge a_{lk}$ and its variation is at most
$Ca_{lk}e^{-b'km_l}$. The bound includes dummy codes.

\subsection{Comparison at the time of activation}

Fix a specified finite set $G$ of present physical labels of one
activation time $h$, with $D=\bigcup_{\alpha\in G}D_\alpha$
and $V=\bigcup_{\alpha\in G}V_\alpha$. Start two runs from identical
positions and identical remaining marks. The first includes these
walls, the second omits them. Stop immediately before activation
at $h$. As \emph{remote data} keep positions and edge data
outside $V$ and in a fixed buffer inside its boundary, all
surviving labels meeting this region with their codes, and all
other physical labels still dormant. Exclude $G$ itself.
Record presence and code even for a label with hidden arguments,
but exclude its numerical weight.

\begin{lemma}\label{pass:remote}
There is a coupling with the correct first law and with second
law dominated by the ordinary second law times
$\exp(C e^{-c m_{h-1}}|G|)$, in which the remote data agree
almost surely. The constants are uniform in $h$, the volume
and the overlaps of the walls.
\end{lemma}
\begin{proof}
At level $l<h$ put $n=h-1-l$ and
$K_l=(B/2)^n$. Locate a differing label on its whole current
footprint. Compare labels by presence and address. A common
code has the same certificate even when its weight differs,
and the next decision never reads that weight. If the
differences lie in $D^{+q_l}$, use identical
randomness for class readings, decisions and fillings whenever
their local data agree. Index these draws by the class and its
available readings on the fixed graph. A class and its choices
are obtained from a search of bounded range $CR_l$. Changes in
decisions, fillings and all prefix flags consequently stay
in $D^{+q_l+CR_l}$. In particular any old connected label erased
in just one run lies entirely in a differing move, since it
cannot cross that move's clear collar. A common later activation
of a still dormant label enlarges the same set in both runs.

At each ordinary tag of order $k\ge K_l$, $k\ge2$, whose
deterministic certificate meets the last enlarged set, prescribe
the same coin outcome in both runs, using the first conditional
probability. Use identical correct draws at all agreeing data.
At the other differing coins use any coupling with both correct
marginals. These draws are independent across indices given
the post-move states. The new differences are contained in
$D^{+q_{l+1}}$, where
\[
 q_0=0,\qquad q_{l+1}=q_l+C(1+K_l)R_l .
\]
This conclusion uses the fixed maximal certificates, including
those of invalid codes. Since $K_l R_l=2^{-n}R_{h-1}$,
$q_h\le C'R_{h-1}$. Choose $C_{\rm prop}$ larger than $2C'$
with enough additional room for the fixed buffer.
The remote data then agree, including the identities of all
crossing tags.

These choices of constants are consistent. Decisions see active
sets only through their flags. When an old interior sum inspects
a whole erasable physical index at level $l$, its diameter is
at most $(C_p+2C_{\rm prop})R_{l-1}$, and there are no such
indices at zero. Budget $r_l/1000$ for this operation. The
search constants and hence $C_{\rm prop}$ can then be chosen
first and $B$ increased to enforce that budget. The physical
singleton searches have fixed reach in physical scale units,
since the local experiments of Section~\ref{jo:sec} stay in
their prescribed annuli.

By \eqref{pass:stable}, the logarithmic cost in the second conditional
transition at level $l$ is at most
\[
 C|G|\sum_{k\ge\max(2,K_l)}
       (R_{h-1}+kR_l)^C(CR_l)^{Ck}e^{-b' k m_l}.
\]
Indeed a certificate of order $k$ has diameter at most $CkR_l$,
so the possible roots lie in the indicated enlarged neighborhoods.
For $k\ge K_l$ one has $n\le\log k/\log(B/2)$.
The polynomial and list factors can thus be absorbed into
$\exp(b'km_l/2)$ by $\log R_l=o(m_l)$ uniformly in $l$.
As $K_l m_l=m_{h-1}(B/(2\tau))^n$, summing the costs proves
the bound. Finite cylinder probabilities give the estimate for
the countable product by the monotone class theorem.
Conditioning on both pasts, the moves have the correct second
marginal and the subsequent coin law has the stated uniform
domination. Integrating the last transition first and repeating
proves domination of the entire second path law.
\end{proof}

Integrate this comparison against the initial measure for all
remaining variables. Retain the factors $\prod_{\alpha\in G}U_\alpha$
on the common initial state and use $U_\alpha\le u_\alpha$ on
the second marginal. If $\mu_h^G$ and $\mu_h^0$ are the exact
unnormalized outputs with the specified labels respectively
present and absent, then for every nonnegative remote test $f$,
\begin{equation}\label{pass:unblock}
 \int f\,d\mu_h^G\le
   e^{o(1)|G|}\prod_{\alpha\in G}u_\alpha\int f\,d\mu_h^0 .
\end{equation}
Other indices of the same grade may be prescribed absent in
both runs. All unspecified indices stay in the common initial
measure. We use the joint measure in this proof, whose first
marginal is $\mu_h^G$ and whose second is dominated by the
right hand measure in \eqref{pass:unblock}. The comparison
permits a common initial multiplier. The density identity below
requires the original input, apart from prescribed absences
of indices still protected up to $h$.

\subsection{Restoring the remaining factors}

Let $J$ be a terminal time and assume $h\le J$. For a terminal
state $x$ let $x_{<l}$ remove the ordinary tags born at or after
$l$ and retain the other labels with their prescribed status.
If the fixed graph has $M$ sites, \eqref{pass:prefix} gives
\begin{equation}\label{pass:later}
 \omega_J(x)=\omega_h(x_{<h})\prod_{l=h}^{J-1}
 \left[
 \mathcal L_l
 \exp\left(M(\lambda_{l+1}-\lambda_l)-\sum_v W_l[v]+E_l\right)
 \prod_{\sigma\in F_l(x)}T_{l\sigma}
 \right],
\end{equation}
with level $l$ factors evaluated at $x_{<l}$. This identity
splits a density at the \emph{terminal} positions. In particular
a physical index absent in $x_{<h}$ may well have been present
and subsequently erased in the actual history. Such histories
are counted in later reverse integrals. We never condition those
integrals on the absence just imposed in the first factor.

Fix the pattern $G$ of surviving physical labels of this grade
in the portion being compared. Use the joint measure after
\eqref{pass:unblock} at time $h$. In the second product insert
an artificial occupation $V_\alpha$ for each $\alpha\in G$
at every prefix $l\ge h$, without any weight $U_\alpha$ on the
new positions. Keep the same later ordinary tag choices.
At every such prefix the occupied union agrees inside $V$
because these sets cover $V$, and outside it by equality of
the remote data. Subsequent wall flags also agree, since all
remaining dormant labels are common. Thus class choices and
rejections in \eqref{pass:later} are identical. Their numerical
arguments only use clear sites outside $V$ and the common
buffer. In particular there is no comparison of two different
small rejection probabilities.

Use the following conventions in the later product of the
upper bound. Retain regular terms on their bounded extensions.
Set each exceptional summand whose determining patch meets
$V$ to zero and each $\Phi_{l\sigma}$ whose certificate meets
$V$ to zero. This leaves $e^{2a_{lk}}-1>0$ at a present tag
of order $k$. In particular we never ask for the weight of
a fictitious presence at a point where it is undefined.
The remaining exceptional and tag terms have only remote
arguments. The bounds on the singletons and \eqref{pass:stable}
bound the total logarithmic loss on passing to this product by
\[
 C|G|\sum_{l\ge h}\left[
 (R_{h-1}+R_l)^C e^{-c m_l}+
 \sum_{k\ge2}(R_{h-1}+kR_l)^C(CR_l)^{Ck}e^{-b'km_l}
 \right]=o(1)|G|.
\]
Indeed these polynomials count the roots that can reach $V$,
including roots of invalid codes. The estimate follows from
\eqref{pass:sum} and is independent of the terminal time.
Activity shifts agree. All earlier edge and cap weights occur
in the exact measure through $h$.

Multiply by any additional nonnegative tests depending only on
the common remote data, the later tag choices and the prescribed
occupied unions. A numerical test in a clear buffer disjoint
from $V$ is allowed. An observation stopped before activation
requires a prior exclusion of later surviving enlarged footprints
from its determining buffer, or a separate comparison.
To state the resulting estimate let $B_h$ be the fixed subset
of indices being processed and $S_h(x)$ the members of $B_h$
present in $x$. Write $\mathcal T_G(x,F)$ for the modified
later product and allowed tests, with ordinary tag sets
$F=(F_l)_{h\le l<J}$. The upper bound after summation over
this grade is
\[
 \sum_{G\subseteq B_h} e^{o(1)|G|}\prod_{\alpha\in G}u_\alpha
 \int {\bf1}_{\{S_h(x)=\varnothing\}}
                \sum_F\mathcal T_G(x,F)\,\omega_h(x)\,dx .
\]
In fact fix the terminal pattern $G$ in \eqref{pass:later}.
In the first factor $\omega_h$ all members of $B_h$ remained
protected up to this time. Hence $S_h=G$ there is exactly a
restriction of the initial presences. Prescribe absence of
$B_h\setminus G$ in both laws of \eqref{pass:unblock}, compare
the later products for each $F$ in their joint measure and
sum by positivity. The second law has all of $B_h$ absent
and the same initial restrictions on later grades.

Repeat in decreasing order of activation time, including empty
patterns. At the next earlier time $h'<h$, absence at $h$ of a
processed label implies absence at the original input, since
the label could not have been erased before $h$. Factoring at
$h'$ therefore still gives the exact earlier law with these
initial absences. The factors from $h'$ to $h-1$ join the later
product. Already replaced terms keep their constant values.
Here one uses the same maximal query sets at each stage, including
the prefix flags and the layers inspected in a failed search.
For each later factor the test for setting a log summand to zero
uses the union of all processed footprints active at that factor.
The old artificial occupations are used only from their own
activation times on. The estimates compose with logarithmic loss
$o(1)$ per removed physical label, independently of overlaps.
Only after this descent can one impose arbitrary further sectors
on the regenerated coordinates to bound the resulting integral.
A label of time $h$ now has diameter at most $CR_{h-1}$ and
cost at least $.85\gamma_p m_i^p-o(1)$. Taking $\zeta$ small
enough leaves at least $2m_{h-1}$ in any fixed auxiliary cost
units while reserving a fixed part of its original cost.

\subsection{Cuts and prescribed observations}

For an exterior specified at the output, apply the descent only
to the indices inside the observed clear collar, separating
them by their deterministic enlarged footprints. A present
footprint cannot cross that collar. Exterior positions, surviving
exterior labels and absence of crossing labels are remote.
All exterior weights remain in the exact earlier law.
An arbitrary nonnegative multiplier of these outside data
is thus allowed in \eqref{pass:unblock} and the later comparison.

For a local auxiliary old integral $w_1$ at level $J$ we need
a version with the trace prescribed \emph{before} integration.
Keep the fixed graph and the same code lists. Freeze the
exterior from the beginning, prohibiting all earlier moves
whose determining sets meet it. Keep all raw constraints and
weights with a free argument, including crossings, omitting
purely fixed ones. Include the physical indices with activation
at most $J$ whose enlarged footprints are internal. Indices
of later activation capable of blocking the current move must
be absent. Impose the clear band only at the output, take no
surviving exterior tags and strip off the universal activity
shifts on the additional fixed vertices.

The raw factors now agree with $w_1$. On this event all
surviving internal codes have the same weights under both
rules. Their certificates stop before the clear band and no
prefix query can see the frozen boundary. A physical index
straddling the boundary cannot be present either. For the
remaining factors of grade $l<J$ only centers in a strip of
width $CR_l$ about the cut can differ, including centers on
the fixed side. To see this compare the two singleton formulas
inductively. At grade $l$ every omitted index eligible for
erasure has diameter at most $CR_{l-1}$ and, if relevant, lies
within this distance of the boundary. At zero none are eligible.
An absent dormant index affects neither formula.
Old interiors are checked up to the
first hit of their own clear annulus, even for unbounded codes.
The additional radius from earlier single queries is at most
$C\sum_{i<l}R_i$, so a fixed choice of strip constant works at
every level. The strip and its determining patches lie inside
the current clear annulus.

Write $B_l$ and $B_l^{\rm fix}$ for the affected products
of single-patch factors at grade $l$ in this strip under the
original and frozen-wall rules, respectively. Use the same
convention for retained arguments and include regular terms
centered just outside the cut that have a free argument.
On the clear event, after the activity adjustment above, the
multiplier restoring $w_1$ from the frozen measure is exactly
\[
                        \prod_{l<J} B_l/B_l^{\rm fix}.
\]
All terms in this ratio are positive exponentials or rejections
with a positive floor. No raw edge weight or presence weight is
divided out. The multiplier has only remote arguments at every
step of the descent, so carry it throughout. This recovers the
desired factors on the new coordinates without estimating a
surface-sized error. At $J=0$ there is no correction.

\section{A logarithmic Sobolev estimate with a small curvature loss}
\label{ls:sec}

For a probability $\pi$ on Euclidean space write $R(\pi)$ for the
optimal constant in
\[
 \operatorname{Ent}_\pi(f^2)\le 2 R(\pi)\int |Df|^2\,d\pi
 \qquad(f\in C_c^\infty).
\]
For centered $\pi$ put
$B(\pi)=\sup_{v\ne0}|v|^{-2}\log\int e^{v\cdot x}\,d\pi(x)$.

\begin{lemma}\label{ls:semi}
There are absolute $c,C>0$ with the following property in every
finite dimension. Let $\mu=e^{-V}\,dx$ be a centered compactly
supported probability, $0<R(\mu)<\infty$, and let
$V+\kappa |x|^2/2$ be lower semicontinuous and convex as an
extended-valued function, with $\kappa\ge0$. Then
\[
 \kappa R(\mu)\le c\quad\Longrightarrow\quad
 R(\mu)\le C B(\mu).
\]
\end{lemma}

This is the quantitative form of \cite[Lemma 7.1]{RD}. We follow
the critical field and information argument of \cite{contactLSI}
(September 23, 2026). We condition on an extra Gaussian
observation to make the reference posterior log-concave,
track the curvature loss along
the heat flow, and rescale the posterior covariance to a contraction
in the final matrix estimate.

We will use two elementary consequences of these definitions.
For $R(\pi)<\infty$ and integrable Lipschitz $g$,
\[
 \log\mathbb E_\pi e^{t(g-\mathbb E_\pi g)}
       \le R(\pi)t^2\operatorname{Lip}(g)^2/2 .
\]
For bounded $g$ apply the inequality to $e^{tg/2}$ by cutoff
and mollification, obtaining
$(t^{-1}\log\mathbb E e^{tg})'\le R(\pi)\operatorname{Lip}(g)^2/2$,
and integrate from zero for $t>0$. Use $-g$ for $t<0$, then
truncate and use Fatou for unbounded $g$. Linearizing the defining
inequality at $1+\delta f$ gives the Poincar\'e bound with constant
$R(\pi)$.

\subsection{The observation comparison}

Write $H(p\mid q)$ for relative entropy and
$\mathcal I(p\mid q)=4\int |D\sqrt{dp/dq}|^2\,dq$ for relative
Fisher information, with the usual infinite value outside the
domain. Let $\gamma_r$ be Gaussian measure of covariance $rI_d$.
If $Y\sim p$, write $U_r=Y+\sqrt r G$, where every fresh $G$
is standard Gaussian independent of the input. For smooth
strictly positive densities $p,q$ suppose that
\[
 \begin{gathered}
 H(p\mid q)<\infty,\qquad w=D\log(p/q)\in L^2(p),\\
 \mathbb E_p e^{c'|Y|^2}<\infty\ \text{for some }c'>0,\qquad
 D^2(-\log q)\succeq-\rho I_d,\quad \rho\ge0.
 \end{gathered}
\]
Put $H_r=H(p*\gamma_r\mid q*\gamma_r)$. For $\rho z<1$,
\begin{equation}\label{ls:observe}
 2(H_0-H_z)\le\int_0^z
   \frac{\mathbb E_p|\mathbb E_p[w(Y)\mid U_r]|^2}{(1-\rho r)^2}\,dr .
\end{equation}
For $\rho=0$ this is \cite[Lemma 4.2]{contactLSI}. For general
$\rho$, observe $S=\sqrt{\rho}\,Y+G_0$ in both experiments.
The posterior of $q$ is log-concave because the likelihood adds
curvature $\rho I_d$. The posterior score difference is exactly
$w$, since the common likelihood cancels. Conditional finiteness
of the entropy, information and exponential moment holds for
almost every $S$ under the first law, by the chain rule and
integration. Apply the $\rho=0$ result conditionally with upper
integration limit $u_*=z/(1-\rho z)$ and average over $S$.

An orthogonal change of coordinates turns
$(S,Y/\sqrt u+G_1)$ into $U_r/\sqrt r$ and independent pure
noise, where $1/r=\rho+1/u$. Hence the two observations give
the same prediction as $U_r$. By the entropy chain rule the
averaged conditional input and output entropies equal $H_0$
and $H_z$ respectively minus the same relative entropy of $S$.
Substitution of $du=dr/(1-\rho r)^2$ proves \eqref{ls:observe}.

When $q$ also has a Gaussian square moment, linearization gives,
for $Y\sim q$ and $f\in H^1(q)$,
\begin{equation}\label{ls:linear}
 \|f\|_2^2-\|\mathbb E[f(Y)\mid U_z]\|_2^2
 \le\int_0^z\frac{\|\mathbb E[Df(Y)\mid U_r]\|_2^2}{(1-\rho r)^2}\,dr .
\end{equation}
Subtract the mean and take $p=(1+\delta f)q$ for bounded smooth
$f$ with bounded derivative. The output density ratio is
$1+\delta\mathbb E[f\mid U_r]$ and the predicted score under $p$
is $\delta\mathbb E[Df\mid U_r]$ divided by this ratio, where
the displayed expectations use $q$. Divide by $\delta^2$,
expand the two entropies and use dominated convergence with the
ratio bounded away from zero. The extension follows by form
approximation and conditional contraction.

\subsection{Regularization and the critical fields}

Suppose Lemma~\ref{ls:semi} fails. Choose examples with
$\kappa R\to0$ and $B/R\to0$, and divide the input by $\sqrt R$.
Suppress indices henceforth. We have
\[
 R(\mu)=1,\quad B(\mu)=a^2\longrightarrow0,\qquad
 V+\epsilon |x|^2/2\ \text{convex},\quad
 \epsilon\longrightarrow0 .
\]
In particular $\mathbb E XX^*\preceq 2a^2 I_d$ for $X\sim\mu$.
All estimates below refer to this sequence, with fixed auxiliary
parameters unless otherwise indicated.

For $0<s<1/2$ put $\mu_s=\mu*\gamma_s$, $V_s=-\log\mu_s$ and
$R_s=R(\mu_s)$. Gaussian differentiation gives
\[
 \begin{aligned}
 b_s(y)&=\mathbb E[X\mid X+\sqrt sG=y],&
 DV_s&=(y-b_s)/s,\\
 M_s&=Db_s=s^{-1}\operatorname{Cov}(X\mid y),&
 K_s&=D^2V_s=(I_d-M_s)/s.
 \end{aligned}
\]
By the positive curvature inequality
\cite[Lemma 2.1]{contactLSI} at posterior curvature $1/s-\epsilon$,
\begin{equation}\label{ls:heat}
 0\preceq M_s\preceq(1-s\epsilon)^{-1}I_d,\qquad
 -\rho_s I_d\preceq K_s\preceq s^{-1}I_d,\qquad
 \rho_s=\epsilon/(1-s\epsilon).
\end{equation}
We discard finitely many initial terms to ensure $\epsilon<1/2$.
Since $\partial_t\mu_t=-\operatorname{div}(\mu_t DV_t/2)$, the
flow of $DV_t/2$ carries $\mu_s$ to $\mu_t$. On compact positive
time intervals the velocity is globally Lipschitz by \eqref{ls:heat}.
The flow Jacobian satisfies $\dot J=K_tJ/2$ and hence
$|Jv|^2\ge(1-t\epsilon)|v|^2/(1-s\epsilon)$ for $t\ge s$.
Transporting tests by the inverse flow for the lower bound
and using Gaussian addition and tensorization for the upper
bound, as in \cite[Lemma 3.2]{contactLSI}, gives
\begin{equation}\label{ls:path}
 R_s\frac{1-t\epsilon}{1-s\epsilon}\le R_t\le R_s+t-s,
 \qquad 1-s\epsilon\le R_s\le1+s .
\end{equation}
The second pair uses $R_s\to1$ at zero for each law, by testing
on compact smooth functions and the upper bound. In particular
$R_s$ is locally Lipschitz.

For a smooth positive probability density $\pi$ we use
$A_\pi=-\Delta-D\log\pi\cdot D$ with the self-adjoint realization
of \cite[Lemma 2.2]{contactLSI}. A function in $L^2(\pi)$ whose
distributional image lies in $L^2(\pi)$ belongs to its operator
domain. We use the stationary diffusion of generator $-A_\pi$
with noise $\sqrt2\,dB_t$, the corresponding form integration by
parts and the operator-domain It\^o formula of that lemma. We
write $\|\cdot\|_2$ for $L^2$ field norms, using full
Euclidean coefficient norms, including all ordered tensor indices.

Fix $s$, put $\lambda=1/R_s$, and use
\cite[Lemmas 3.3--3.4]{contactLSI} for the convolution of a
compact law. Since $R_s>s$ by \eqref{ls:path}, we have the
following alternatives.
\begin{itemize}
\item If $R_s$ exceeds the Poincar\'e constant, there is a
smooth positive nonconstant optimizer $f$ of unit $L^2(\mu_s)$
norm satisfying $A_{\mu_s}f=\lambda f\log f$. Set
$\eta=f^2\mu_s$, $h=\log f^2$, $w=Dh$ and
$I=\mathbb E_\eta|w|^2=2\lambda H(\eta\mid\mu_s)>0$.
\item In case of equality, compact embedding from
\cite[Lemma 3.3]{contactLSI} gives a centered gap eigenfunction
$A_{\mu_s}\varphi=\lambda\varphi$, smooth by interior regularity.
Put $\eta=\mu_s$, $w=D\varphi$,
$I=\mathbb E_\eta|w|^2=\lambda\mathbb E_\eta\varphi^2>0$.
\end{itemize}

Write $A=A_\eta$ and $\omega=w$ in the first case, $\omega=0$
in the second. We have
\begin{equation}\label{ls:identities}
 R(\eta)\le\lambda^{-1},\qquad
 Aw=(\lambda I_d-K_s)w,\qquad
 Ay=(y-b_s)/s-\omega,\qquad
 \mathbb E_\eta\langle w,K_sw\rangle\le\lambda|\mathbb E_\eta w|^2 .
\end{equation}
To check \cite[Lemma 3.5]{contactLSI} for signed $K_s$, first
consider the optimizer. Its equation gives
$A_{\mu_s}h=\lambda h+|w|^2/2$. Differentiation gives the
displayed equation for $w$, since $A=A_{\mu_s}-w\cdot D$.
For $p=g^2\eta$ of unit mass, $g$ compact smooth, expanding the
information and integrating by parts yields
\[
 \mathcal I(p\mid\mu_s)-\mathcal I(p\mid\eta)
   =\int (|w|^2+2Ah)\,dp=2\lambda\int h\,dp .
\]
The entropy difference is $\int h\,dp$, proving the bound for
$R(\eta)$ by applying the inequality for $\mu_s$ to $gf$.
In the gap case commuting one derivative gives the equation for
$w$ directly. In both cases $K_s$ is bounded and $w\in L^2$,
so the operator-domain assertion above applies. Coordinates are
also in the domain since $\eta$ has finite second moments by
entropy duality against the Gaussian tails of $\mu_s$, and $b_s$
is bounded at fixed law. The energy identity for $w$ and Poincar\'e
under $\eta$ give the last inequality of \eqref{ls:identities}.

\paragraph{Translation estimate.}
We give the change to \cite[Lemma 3.6]{contactLSI}, including
the version for nonoptimizing densities needed later. All
constants are uniform on each compact $J\subset(0,1/2)$. For
$\sigma$ with $D_0=H(\sigma\mid\mu_s)$ and
$F_0=\mathcal I(\sigma\mid\mu_s)$ finite let $p=\mathbb E_\sigma Y$.
Then
\begin{equation}\label{ls:translation}
 F_0-2\lambda D_0\ge(s^{-2}-\lambda/s)|p|^2
              -C_J\sqrt a\,(F_0+D_0).
\end{equation}
Indeed entropy duality and the moment generating function bounds
under $\mu_s$ give $|p|\le C_J\sqrt{D_0}$ and
$|\mathbb E_\sigma b_s|\le2a\sqrt{D_0}$, the latter by conditional
Jensen applied to $X$. Write $D_u,F_u$ for the corresponding
quantities after translating $\sigma$ by $-up$, $0\le u\le1$.
The identity
\[
 D_u-D_0=\mathbb E_\sigma[V_s(Y-up)-V_s(Y)]
\]
and $K_s\preceq s^{-1}I_d$ imply $D_u\le C_J D_0$. Thus
$|\mathbb E_\sigma b_s(Y-up)|\le C_J a\sqrt{D_0}$. Integrating
the derivative of this entropy identity gives
$D_1=D_0-|p|^2/(2s)+O_J(aD_0)$.

The relative score $v$ of $\sigma$ has mean
$(p-\mathbb E_\sigma b_s)/s$. Indeed its Lebesgue density has
weak derivative equal to the density times $v-DV_s$, integrable
by finite information and the second moment from entropy
duality. Integrate against cutoffs tending to one. In the
translated coordinates the new relative score is $v-p/s+d/s$
with $d=b_s(Y)-b_s(Y-p)$. The average of $M_s$ over this segment
takes $p$ to $d$, so \eqref{ls:heat} gives
$|d|^2\le (1-s\epsilon)^{-1}p\cdot d$. Taking expectations and
using the two endpoint estimates gives
$\mathbb E_\sigma|d|^2\le C_J aD_0$. Expanding the square gives
\[
 F_1=F_0-|p|^2/s^2+O_J(\sqrt a\,(F_0+D_0)).
\]
Now use $F_1\ge2\lambda D_1$ to get \eqref{ls:translation}.

Since $s^{-2}-\lambda/s$ is bounded away from zero on $J$,
in the optimizer case $\sigma=\eta$ this proves
$|\mathbb E_\eta Y|^2\le C_J\sqrt a\,I$, and the score mean
formula gives $|\mathbb E_\eta w|^2\le C_J\sqrt a\,I$.
In the gap case testing the eigenfunction equation on coordinates
gives
\[
 \mathbb E_\eta w=\lambda\mathbb E_\eta[\varphi Y],\qquad
 (1-s\lambda)\mathbb E_\eta[\varphi Y]=\mathbb E_\eta[\varphi b_s].
\]
Since $\mathbb E_{\mu_s}b_s b_s^*\preceq2a^2 I_d$, testing the
second identity against all unit vectors gives the same estimate.
By \eqref{ls:heat}, $K_s^2\preceq s^{-1}K_s+C_J\epsilon I_d$.
Thus \eqref{ls:identities} yields
\begin{equation}\label{ls:small}
 |\mathbb E_\eta w|^2+\mathbb E_\eta|K_s w|^2
       \le C_J(\sqrt a+\epsilon)I .
\end{equation}

To determine $R_s$, at a differentiability point use the heat
flow from $s$ in both directions on the extremizing test $g=f$
or $g=\varphi$. Its entropy or variance stays fixed. The derivative
at $s$ of its transported energy is
$-\mathbb E_{\mu_s}\langle Dg,K_s Dg\rangle$ by differentiating
the inverse-transpose Jacobian. For a form-domain test use
approximation and the bounded flow derivatives and inverse
derivatives on compact time intervals. The transported quotient
for entropy or variance is bounded by $R_t$ on both sides and
equals it at $s$. Therefore, as in
\cite[Proposition 3.8]{contactLSI},
\[
 R_s'=R_s\,\mathbb E_\eta\langle w,K_sw\rangle/I .
\]
The lower spectral bound in \eqref{ls:heat} and the last bound
in \eqref{ls:identities} give $-R_s\rho_s\le R_s'\le C_J\sqrt a$
at these points. Integrating from a
positive time and then letting that time decrease to zero,
\eqref{ls:path} shows that $R_s\to1$ locally uniformly.

Fix $s=1/8$ from now on and take a subsequence in one case.
In the gap case scale $\varphi$ so that $I\to0$.
Equations \eqref{ls:identities} and \eqref{ls:small} imply
\begin{equation}\label{ls:gap}
 \lambda\to1,\quad R(\eta)\le\lambda^{-1},\quad
 \|(A-1)w\|_2+|\mathbb E_\eta w|=o(\sqrt I),\quad
 \|Dw\|_2^2=(1+o(1))I .
\end{equation}
The coordinate exponential bounds from $R(\eta)$ give
$\mathbb E_\eta e^{c'|Y|^2}<\infty$ with $c'>0$ allowed to depend
on the law, by Gaussian tails and H\"older in the finite dimension.

\subsection{Gaussian prediction for the two cases}

For $Y\sim\eta$ and $U_r=Y+\sqrt rG$ write
$h_r(U_r)=\mathbb E[w(Y)\mid U_r]$ and
$m(r)=\mathbb E|h_r(U_r)|^2/I$. We show
\begin{equation}\label{ls:prediction}
 m(r)\longrightarrow e^{-r}\qquad (0<r<1/4).
\end{equation}
Put $\theta(r)=\exp(-\int_0^r R_{s+v}^{-1}\,dv)\to e^{-r}$.
Heat entropy dissipation \cite[Lemma 2.3]{contactLSI} gives
$-dH_v\ge\mathcal I(p*\gamma_v\mid\mu_{s+v})\,dv/2
\ge R_{s+v}^{-1}H_v\,dv$ when $q=\mu_s$. Thus
$H_r\le\theta(r)H_0$ for any input $p$ of finite entropy,
also conditionally on labels independent of the added noise.
Linearizing on bounded centered perturbations as in
\eqref{ls:linear} and taking $L^2$ limits gives
\[
 \mathbb E|\mathbb E[g(Y)\mid U_r]|^2
       \le\theta(r)\mathbb E|g|^2
 \quad (Y\sim\mu_s,\ \mathbb E g=0).
\]
Thus in the gap case $m(r)\le\theta(r)+o(1)$ by taking
$g=w-\mathbb E w$. Taking $g=\varphi$ and using
\eqref{ls:linear} gives
\begin{equation}\label{ls:int}
 \int_0^z\frac{m(r)}{(1-\rho_s r)^2}\,dr
       \ge(1-\theta(z))/\lambda,\qquad 0<z<1/4 .
\end{equation}
In the optimizer case this same lower bound follows from
\eqref{ls:observe} with $p=\eta$, $q=\mu_s$ and initial entropy
$I/(2\lambda)$. The upper bound there requires one more argument.

\paragraph{An extra observation of the optimizer score.}
In this case let $L_T=\sqrt T\,w(Y)+G'$ with fresh noise and
$d(T)=H(\mathcal L(L_T)\mid\gamma_1)$. We check the argument of
\cite[Lemma 4.1]{contactLSI} with \eqref{ls:translation}, uniformly
for $T$ in each fixed bounded interval. For the stationary diffusion
$Y_u$ of $\eta$ starting at $Y$, write $J_u$ for the mutual
information of $L_T,Y_u$, and $F_u$ for the average Fisher
information of $Y_u$ given $L_T$ relative to $\eta$. Then
$J_0=TI/2-d(T)$ and $-dJ_u\ge F_u\,du$ by the chain rule and
\cite[Lemma 2.3]{contactLSI}. Relative to $\mu_s$, the corresponding
averaged entropy and information are $J_u+I/(2\lambda)$ and
$F_u+I$. Indeed the conditional scores relative to $\eta$
average to zero given $Y_u$, by weak differentiation of the
average density ratio one, justified by Cauchy--Schwarz for
$F_u<\infty$. Thus \eqref{ls:translation} gives
\[
 -dJ_u\ge\big(2\lambda J_u+c_s
 \|\mathbb E[Y_u\mid L_T]\|_2^2\big)du-dE_u,\qquad
 E([0,1])=o(I)
\]
with a nonnegative error measure, since
$\int_0^1 F_u\,du\le J_0$ and $J_u\le J_0=O(I)$.

By \eqref{ls:gap}, $P_u w=e^{-uA}w=e^{-u}w+o_{L^2}(\sqrt I)$
uniformly on $[0,1]$. Reversibility and Gaussian entropy duality
on linear tests give
\[
 J_u+d(T)\ge\tfrac12\|\mathbb E[L_T\mid Y_u]\|_2^2
      =\tfrac T2 e^{-2u}I+o(I).
\]
Using this at $u=1$ after integration with factor $e^{2\lambda u}$
gives $\int_0^1\|\mathbb E[Y_u\mid L_T]\|_2^2\,du\le C d(T)+o(I)$.
Also $\|\mathbb E[b_s(Y_u)\mid L_T]\|_2^2
\le 4a^2(J_u+I/(2\lambda))=o(I)$ by entropy duality.
Solving the coordinate equation \eqref{ls:identities} for $P_u y$
and conditioning gives, uniformly on the same interval,
\[
 \mathbb E[Y_u\mid L_T]=
 e^{-u/s}\mathbb E[Y\mid L_T]
 +\frac{e^{-u}-e^{-u/s}}{1/s-1}\mathbb E[w\mid L_T]
 +o_{L^2}(\sqrt I).
\]
The scalar coefficients have a positive definite Gram matrix.
Hence $2d'(T)=\|\mathbb E[w\mid L_T]\|_2^2\le C d(T)+o(I)$
almost everywhere by the Gaussian signal identity
\cite[Lemma 2.4]{contactLSI}, which also gives absolute continuity.
Gronwall from $d(0)=0$ yields $d(T)=o(I)$.

Now put $p_T(r)=I^{-1}\mathbb E|\mathbb E[w\mid U_r,L_T]|^2$.
By the same signal identity with side information $U_r$, $p_T(r)$
is nondecreasing in $T$ and
\[
 \frac I2\int_0^T p_v(r)\,dv
 =\mathbb E H(\mathcal L(L_T\mid U_r)\mid\gamma_1)
 \le d(T)+\theta(r)(I/(2\lambda)+TI/2).
\]
Here the mutual information of the two observations is at most
the averaged conditional entropy of $U_r$ given $L_T$ relative
to $\mu_{s+r}$, bounded by heat contraction from time zero.
For $v<T$ take the sequence limit to obtain
$(T-v)\limsup p_v(r)\le e^{-r}(1+T)$. Then send $T$ to infinity,
obtaining $\limsup p_v(r)\le e^{-r}$ for each fixed $v\ge0$.
In particular this is the desired upper bound for $m(r)=p_0(r)$.

In both cases $0\le m\le1$ and $\rho_s\to0$. Reverse Fatou
and \eqref{ls:int} now give convergence of $\int_0^z m(r)\,dr$
to $1-e^{-z}$. Since adding noise decreases predicted squared
norm, $m$ is nonincreasing. Taking averages immediately to each
side gives \eqref{ls:prediction}. In the optimizer case
$p_T(r)\to e^{-r}$ for all fixed $T$ as well.

\paragraph{Projection estimates.}
The following deductions as in \cite[Lemma 4.4]{contactLSI}
are useful because there is no lower bound on $I$.
First, uniformly in deterministic orthogonal projections $P$
of rank at most $c I$, for any fixed $c$,
\begin{equation}\label{ls:proj}
 \|P w\|_2^2=o(I).
\end{equation}
This is automatic in the gap case. In the optimizer case the
signal identity gives
$\|\mathbb E[w\mid L_1]\|_2^2\le 2d(2)=o(I)$.
For a random vector of covariance $C$, affine prediction from
itself plus independent standard Gaussian noise explains at
least $\operatorname{tr}(C^2(I_d+C)^{-1})$ of its variance, by
using the linear coefficient $C(I_d+C)^{-1}$. Thus the trace of
$C=\operatorname{Cov}_\eta(w)$ on eigenvalues above any fixed
$\delta>0$ is $o(I)$. The smaller eigenvalues contribute at most
$c\delta I$ on $P$. Use \eqref{ls:gap} and then let $\delta$
decrease to zero. The same affine bound conditionally on $U_r$
in the optimizer case gives, writing $C_r=\operatorname{Cov}(w\mid U_r)$,
\begin{equation}\label{ls:posttail}
 \mathbb E\operatorname{tr}(C_r{\bf1}_{C_r>\delta})=o(I)
 \quad(0<r<1/4,\ \delta>0).
\end{equation}
Indeed the added prediction has energy $I(p_1(r)-m(r))=o(I)$.
Matrix indicators denote spectral projections.

Second, for every $\delta>0$ there is a deterministic projection
$P_\delta$ of rank $O_\delta(I)$ such that the compressions to
its orthogonal complement of
\[
 \mathbb E_\eta b_s b_s^*,\qquad \mathbb E_\eta M_s,\qquad
 \mathbb E_\eta\omega\omega^*
\]
all have operator norm $\le\delta$ eventually. The third bound
uses the trace. For the first two draw $Y\sim\eta$, then draw
$X$ conditionally by the original posterior of $X$ given
$X+\sqrt sG=Y$. The resulting $X$ law has entropy relative to
$\mu$ at most $H(\eta\mid\mu_s)\le I/(2\lambda)$. Its second
moment matrix $D_0$ dominates both $\mathbb E_\eta b_s b_s^*$
and $s\mathbb E_\eta M_s$. For a rank-$j$ projection $P$,
integrating the original moment generating function bound over a
Gaussian vector on its range gives
$\log\mathbb E_\mu\exp(|PX|^2/(8a^2))\le Cj$. Hence
$\operatorname{tr}(P D_0)\le Ca^2(I+j)$ by entropy duality.
Taking $P$ to be the projection above $s\delta$ in $D_0$ gives
$j=O_\delta(I)$. Use the span of the two exceptional subspaces.

\subsection{Tensor estimates with a signed curvature matrix}

Proposition 5.1 of \cite{contactLSI} is stated for a nonnegative
matrix $K_s$. We prove the needed version here with
\eqref{ls:heat}. Retain $s=1/8$ and write $K=K_s$, $b=b_s$.
For each fixed integer $j\ge0$ we construct a symmetric tensor
field $T_j$ with $j+1$ slots, starting with $T_0=w$, such that
\begin{align}
 \|T_j\|_2^2&=(1+o(1))I,\qquad
 \|(A-1)T_j\|_2+\|DT_j-T_{j+1}\|_2=o(\sqrt I),
       \label{ls:tower}\\
 \|P_1T_j\|_2^2&=o(I),\qquad
 \mathbb E_\eta\langle T_j,K_1T_j\rangle=o(I).
       \label{ls:projectK}
\end{align}
Subscript one means action in the first slot and $P$ ranges
uniformly over the projections of \eqref{ls:proj}. All fields
lie componentwise in the operator domain. We first construct them
without the $K$ assertion.

\paragraph{Induction on the order.}
For fixed $r>0$ below $1/4$ set
$g_r(y)=\mathbb E_G h_r(y+\sqrt rG)$. Orthogonality and the
Gaussian Hermite expansion give
\begin{equation}\label{ls:bessel}
 \langle w,g_r\rangle_{L^2(\eta)}=I m(r),\qquad
 \sum_{i\ge0}\frac{r^i}{i!}\|D^ig_r\|_2^2\le I m(r).
\end{equation}
Indeed condition on $y$ and apply Bessel to $h_r(y+\sqrt rG)$
in $G$. The order $i$ coefficient against the Hermite tensor
is $r^{i/2}D^ig_r(y)$, by differentiating the Gaussian kernel.
The squared norm of this chaos is the squared coefficient norm
divided by $i!$ using ordered slots. This argument holds for
$L^2$ data by bounded approximation, giving weak derivatives
of every fixed order, as in \cite[Lemma 5.2]{contactLSI}.

Suppose we have constructed through $T_j$. Set $l=j+1$ and
$V=DT_j$. By the energy identity $\|V\|_2^2=(1+o(1))I$,
and its projections in any old slot have energy $o(I)$ since
$\|P_1DT_j\|_2^2=\langle P_1 T_j,P_1 AT_j\rangle_2$.
Write $V_i=T_i$ for $i<l$, $V_l=V$. Then
\[
 \langle D^i g_r,V_i\rangle_2/I\longrightarrow e^{-r}
 \qquad(0\le i\le l).
\]
In fact each induction step tests $AT_i$ against $D^ig_r$,
using the derivative coupling at earlier levels. All errors
are $o(I)$ by \eqref{ls:bessel} at fixed $r$.
It follows by Cauchy--Schwarz that
$\liminf e^{2r}\|D^ig_r\|_2^2/I\ge1$ for each $i\le l$.
In \eqref{ls:bessel} after multiplication by $e^{2r}/I$ the
remaining allowance is at most
$E_l(r)=e^r-\sum_{i=0}^l r^i/i!$. Thus
\[
 \limsup\frac{\|e^rD^l g_r-V\|_2^2}{I}
      \le l!r^{-l}E_l(r),\qquad
 \limsup\frac{\|e^rD^{l+1}g_r\|_2^2}{I}
      \le(l+1)!r^{-l-1} E_l(r).
\]
The first bound is $O_l(r)$ and the second $1+O_l(r)$.
Choose $r\downarrow0$ sufficiently slowly along the sequence.
The first field $e^r D^l g_r$ is symmetric in its last $l$
slots while $V$ is symmetric in its first $l$ slots. For $l\ge2$
these two permutation groups generate all permutations. At $l=1$
use the symmetry of $Dw$. Thus the full symmetrization $S$ of
$e^r D^l g_r$ satisfies
$\|S-V\|_2=o(\sqrt I)$ and $\|DS\|_2^2\le(1+o(1))I$.
In particular the projection bound for $V$ now holds on its
last slot too.

To center $V$, set $C_f=\operatorname{Cov}_\eta(T_j,f)$ with
$f$ in the new slot. The two coordinate tests, using
\eqref{ls:identities}, give
\[
 \mathbb E_\eta V=C_y+o(\sqrt I)
       =s^{-1}(C_y-C_b)-C_\omega.
\]
For the first, test $AT_j$ against centered $y$. Its replacement
by $T_j$ costs at most
$\|(A-1)T_j\|_2\|\operatorname{Cov}_\eta y\|_{\rm op}^{1/2}$
by applying scalar Cauchy--Schwarz in the maximizing direction
of each row. Poincar\'e bounds the operator norm by $1/\lambda$.
For the second test use $Ay$. Off the subspace $P_\delta$ the
same cross-covariance estimate bounds $C_b,C_\omega$ by
$O(\sqrt{\delta I})$. Since $s\ne1$, this bounds the corresponding
part of $\mathbb E_\eta V$ up to $o(\sqrt I)$. The part on
$P_\delta$ is $o(\sqrt I)$ by the projection estimate on the last
slot. Sending $\delta$ to zero gives $|\mathbb E_\eta S|=o(\sqrt I)$.

Take $T_{j+1}=e^{1-A}S$. The spectral measure of $S$ divided by
$I$ has mass $1+o(1)$, mass $o(1)$ at zero, support otherwise in
$[\lambda,\infty)$ and first moment at most $1+o(1)$. It therefore
concentrates at one. The bounded multipliers $e^{1-x}-1$ and
$(x-1)e^{1-x}$ show that the new tensor is $o(\sqrt I)$ from $V$
and satisfies the asserted operator estimate. It is in all powers
of the operator domain. The projection bound follows by closeness
to $V$. This proves the induction, corresponding to
\cite[Lemmas 5.3--5.4]{contactLSI}.

\paragraph{Small singular values in the optimizer case.}
To justify the commuted equation in the presence of $D\omega$ we
need one further argument, following
\cite[Lemmas 5.5--5.6]{contactLSI}. In the optimizer case put
$Q=Dw$. For any fixed $\delta>0$ we show that clipping its singular
values to $\delta$ changes $Q$ by $o(\sqrt I)$ in $L^2$. Couple
the observations by $U_v=Y+B_v$ with an independent Brownian
motion. Write $H_v=Dh_v(U_v)$. Then
\begin{equation}\label{ls:bracket}
 C_r=\int_0^r\mathbb E[H_vH_v^*\mid U_r]\,dv,\qquad
 \int_0^r\mathbb E|H_v|^2\,dv=I(1-m(r)).
\end{equation}
Indeed if $p_v$ denotes the density of $U_v$ then both $p_v$
and $p_v h_v$ solve the heat equation, and
$(\partial_v-\Delta/2)(p_v h_vh_v^*)=-p_v Dh_v(Dh_v)^*$.
Integrate against the later heat kernel and divide by $p_r$.
For bounded initial data use spatial cutoffs, testing first
against a bounded smooth terminal function propagated backward,
then polarize. The time-zero limit follows in $L^2$ by predicting
a bounded continuous approximation of $w(Y)$ by its value at
$U_v$. For general $L^2$ data the integrated trace formula
on differences of bounded approximations makes the gradients
Cauchy in the space-time $L^2$ norm, so the matrix identity
passes in $L^1$.

For almost every $v$,
$\mathbb E\langle Q(Y),H_v\rangle=\langle Aw,g_v\rangle_2
=I m(v)+o(I)$, since $Dg_v$ averages the shifted $Dh_v$.
The differentiation follows by convolution with bounded cutoffs
and then form approximation under the finite derivative integral
in \eqref{ls:bracket}. The error is uniform by
$\|g_v\|_2\le\sqrt I$. Therefore at each fixed $0<z<1/8$,
\begin{equation}\label{ls:disc}
 I^{-1}\int_0^{2z}\mathbb E|Q(Y)-H_v|^2\,dv
 \longrightarrow 2z-1+e^{-2z}=O(z^2).
\end{equation}
Here we used the trace formula and dominated convergence in
\eqref{ls:prediction}. For clipping, fix $z$ and set
\[
 \bar H_z=\frac1z\int_0^z\mathbb E[H_v\mid U_z]\,dv,\qquad
 \bar H_z\bar H_z^*\preceq C_z/z
\]
by conditional Jensen and \eqref{ls:bracket}. By \eqref{ls:disc},
$\|\mathbb E[Q\mid U_z]-\bar H_z\|_2^2\le O(z)I+o(I)$.
Moreover $U_v$ for $v\ge z$ is obtained from $U_z$ by adding
independent noise, so
\[
 \|Q-\mathbb E[Q\mid U_z]\|_2^2
 \le z^{-1}\int_z^{2z}\mathbb E|Q-H_v|^2\,dv
 \le O(z)I+o(I).
\]
Project $\bar H_z$ off the spectral subspace $C_z>z\delta^2$ on
the left. The result has operator norm at most $\delta$, and
the squared cost is at most
$z^{-1}\mathbb E\operatorname{tr}(C_z{\bf1}_{C_z>z\delta^2})
=o(I)$ by \eqref{ls:posttail}. Clipping minimizes this distance
since in the singular bases every diagonal entry is bounded
by $\delta$, and off-diagonal entries can only add to the cost.
Thus the normalized squared clipping cost for $Q$ has limsup
$O(z)$. Let $z\downarrow0$ and use \eqref{ls:tower} to obtain
the same conclusion for $T_1$.

For a tensor $T_j$ with $j\ge1$, regard one slot as the row
index and all others as the column. To transfer the clipping
claim use \cite[Lemma 5.5]{contactLSI}, whose hypothesis is
the symmetric operator and derivative estimates \eqref{ls:tower}.
For the stationary diffusion, $N=B_t/\sqrt t$ and fixed $t>0$,
it gives
\begin{equation}\label{ls:hermite}
 T_l(Y_t)=e^{-t}\sum_{a=0}^m \frac{(2t)^{a/2}}{a!}
 T_{l+a}(Y_0):\mathfrak h_a(N)+\mathcal E,\qquad
 \limsup\frac{\|\mathcal E\|_2}{\sqrt I}
 \le\frac{(2t)^{(m+1)/2}}{\sqrt{(m+1)!}}.
\end{equation}
Here $\mathfrak h_a$ is the standard Gaussian Hermite tensor and
the contraction uses the last $a$ slots. The Brownian motion
is the driving noise of this stationary diffusion. The bound
holds uniformly on bounded time intervals using the upper endpoint
on the right. For $l=1$ project the first slot onto the left singular
space of $T_j(Y_0)$ above $\delta$. The expected rank is at most
$(1+o(1))I/\delta^2$. By stationarity and the clipping claim
for $T_1$ at arbitrarily small fixed cutoffs, the projected
$T_1(Y_t)$ has squared norm $o(I)$ in expectation. On the right
the chaoses remain orthogonal conditionally on $Y_0$. The term
$a=j-1$ contributes $e^{-2t}(2t)^{j-1}/(j-1)!$ times the expected
projected energy of $T_j(Y_0)$. Taking the sequence limit and
then $m\to\infty$ shows this energy is $o(I)$. Hence all the
one-slot matrices of $T_j$ satisfy the clipping claim.

\paragraph{Curvature on each tensor.}
Write $Q=D\omega$, which is zero in the gap case. For $F=T_j$,
make the derivative slot of $DF$ the row index. There is a matrix
field $P$ in the domain of $A$ with
\[
 \|P-DF\|_2+\|(A-1)P\|_2+\|QP\|_2=o(\sqrt I),
 \qquad \|DP\|_2=O(\sqrt I).
\]
In the gap case take $P=T_{j+1}$ with this slot convention.
Otherwise clip $T_{j+1}$ at a cutoff tending sufficiently slowly
to zero and apply $e^{1-A}$ to the clipped matrix to define $P$.
The bounded spectral multipliers used above and
\eqref{ls:tower} give the first two estimates. The operator norm
of $P$ is uniformly $o(1)$ by Markov averaging, so use
$\|Q\|_2=O(\sqrt I)$ for the third. The last follows by the
energy identity.

Here $D^2(-\log\eta)=K-Q$, so $(K-Q)P\in L^2$.
The weighted divergence $D^*P$ satisfies
$\|D^*P\|_2^2\le\|DP\|_2^2+\langle P,(K-Q)P\rangle_2=O(I)$.
Using the differentiated operator identity of
\cite[Lemma 5.7]{contactLSI}, valid precisely under the stated
domain and integrability assumptions, gives
\[
 \langle DF,KP\rangle_2=
 \langle (A-1)F,D^*P\rangle_2-
 \langle DF,(A-1)P\rangle_2+\langle DF,QP\rangle_2=o(I).
\]
The identity does not require $(K-Q)DF\in L^2$. Since $\|K\|_{\rm op}$
is uniformly bounded, replace $DF,P$ by $T_{j+1}$ at cost $o(I)$.
This proves the curvature assertion in \eqref{ls:projectK} by
symmetry, with level zero supplied by \eqref{ls:small}.

\subsection{Reduction to the matrix and information estimates}

For clarity we check the precise inputs to
\cite[Sections 6--7]{contactLSI}. Choose integers $k\to\infty$
sufficiently slowly that \eqref{ls:tower}--\eqref{ls:projectK}
hold uniformly through level $3k$ with rank coefficients up to
$k$, and the normalized remainder bounds in \eqref{ls:hermite}
hold up to $o(1)$ for starting levels below $2k$, orders at most
$k$ and bounded time intervals with integer endpoints up to $k$.
This is a diagonal choice over finite lists. Formula
\eqref{ls:hermite} holds in both cases by the same cited lemma.
Define
\[
 \Psi=\bigoplus_{k\le j<2k}\frac{T_j}{\sqrt{kI}},\qquad
 Z=(\Psi\Psi^*)^{1/2}
\]
by making the first slot the row index. Thus
$\mathbb E_\eta\operatorname{tr}Z^2\to1$ and
$\|D\Psi\|_2^2\to1$. The map $X\mapsto(XX^*)^{1/2}$ is
$\sqrt2$-Lipschitz in Hilbert--Schmidt norm, by applying the
scalar absolute value to the self-adjoint dilation with blocks
$X,X^*$. Indeed the corresponding bound for self-adjoint
matrices follows by expanding in the two eigenbases. Thus
$Z$ is in the form domain with $\|DZ\|_2^2=O(1)$.

The one place where posterior positivity as a contraction is
essential is the centering step of
\cite[Lemma 6.1]{contactLSI}. Use
$N_s=(1-s\epsilon)M_s$, so $0\preceq N_s\preceq I_d$.
By \eqref{ls:projectK} and $I_d-M_s=sK$,
\[
 \mathbb E_\eta\operatorname{tr}((I_d-N_s)Z^2)=o(1).
\]
Indeed replacing $M_s$ by $N_s$ changes the expression by at most
$C\epsilon\mathbb E_\eta\operatorname{tr}Z^2$. By the min--max
principle applied off $P_\delta$,
the spectral projection of $\mathbb E_\eta N_s$ above $\delta>0$
has rank $O_\delta(I)$. Hence
$\operatorname{tr}((\mathbb E_\eta N_s)(\mathbb E_\eta Z^2))=o(1)$
by \eqref{ls:projectK}, first taking the sequence limit and then
letting $\delta\downarrow0$. For an independent copy $Z'$ insert
$(I_d-N_s)+N_s$ between $Z$ and $Z'$ in
$\mathbb E\operatorname{tr}(ZZ')$. By Hilbert--Schmidt
Cauchy--Schwarz the two terms are bounded respectively by
\[
 \left(\mathbb E\operatorname{tr}((I_d-N_s)Z^2)\,
              \mathbb E\operatorname{tr}Z^2\right)^{1/2},
 \qquad
 \left(\mathbb E\operatorname{tr}(N_sZ^2)\,
              \operatorname{tr}((\mathbb E N_s)(\mathbb E Z^2))\right)^{1/2}.
\]
Both vanish in the limit. Thus $\|\mathbb E Z\|_{\rm HS}=o(1)$
and Poincar\'e gives $\liminf\|DZ\|_2^2\ge1$.

We now apply Sections 6--7 of \cite{contactLSI}, with their
matrix $R$ equal to $Z$. For fixed $t>0$, $L\ge1$, take fresh
Gaussian noise $G$ and write
\[
 f_L(x)=x/(1+x/L),\quad Z_T=(I_d+f_L(TZ(Y_t)^2))^{1/2}G,\quad
 J(t,L)=\int_0^\infty\operatorname{MI}(Y_t,Z_T)\frac{dT}{T^2},
\]
where $\operatorname{MI}$ denotes mutual information.

\begin{itemize}
\item By symmetry, the increasing tensor orders, the norm and
energy limits for $\Psi$ and the lower energy bound for $Z$,
Lemmas 6.2--6.3 give $\|DZ\|_2^2\to1$ and symmetric $H_i$ with
\[
 2D_iZ=H_iZ+ZH_i,\qquad
 \sum_i\big(\|[H_i,Z]\|_2^2+
 \|D_i\Psi-(H_i)_1\Psi\|_2^2\big)=o(1).
\]
With $R(\eta)\le1/\lambda\to1$, Proposition 7.2 gives
$\limsup J(t,L)\le9/4$.
\item The lower estimate uses different matrices. The derivative
coupling \eqref{ls:tower}, symmetry and the preceding action on
$\Psi$ give the block construction of Lemmas 6.4--6.6. A fixed
shift of the averaged band costs $O(1/k)$ in endpoint energies.
The modified matrices in each block satisfy $\sum_i H_i^2\preceq4I_\beta$
and $\|H[v]\|_{\rm HS}\le2|v|$, $H[v]=\sum_i v_iH_i$.
Lemma 6.6 also gives vanishing squared defects of the column
sum from the identity, of commutation and of exchange of the
input and row indices. The convergence is in the averaged trace
$\tau(B)=\mathbb E\sum_\beta\beta^2\operatorname{tr}_\beta B_\beta$,
with $\tau(I)\to1$.
By the moment law of Lemma 6.7 and \eqref{ls:hermite},
Proposition 6.8 gives
\[
 \mathbb E\left\|Z(Y_t)-
 \left(\bigoplus_\beta\beta^2
   \exp\left(\sqrt{8t}\,H[B_t/\sqrt t]-4t I_\beta\right)
 \right)^{1/2}\right\|_{\rm HS}^2\to0 .
\]
The block frames are chosen at $Y_0$ using independent randomization,
with zero on the omitted kernel. This is precisely the approximation
in Proposition 7.9. For independent standard scalar Gaussians $n,g$
it gives
\[
 \liminf J(t,L)\ge \frac14\int_0^\infty
 \operatorname{MI}\left(n,\sqrt{1+f_L(xe^{\sqrt{8t}n-4t})}\,g\right)
 \frac{dx}{x^2}.
\]
The factor $4$ is the squared input norm bound above. Lemma 7.3
integrates the approximation error over all scales before the
block substitution $x=T\beta^2$, $dT/T^2=\beta^2 dx/x^2$.
Thus no lower bound on a positive block eigenvalue enters.
\end{itemize}
By \cite[Lemma 7.10]{contactLSI} the scalar integral with $L=t$
is bounded below by $c\log(t/h_0)$ for $t\ge h_0$ with absolute
constants. Choosing a sufficiently large fixed $t$ contradicts
the upper bound, since the sequence limits hold for every fixed
$t=L$. This proves Lemma~\ref{ls:semi}.

\section{The centered contact law with rounded walls}
\label{reg:sec}

We adapt Sections 6--8 of the parallel rhombic dodecahedra draft
(RD) \cite{RD} to the Leech lattice, variable directions and rounded
lower walls. Exposing a contact on a set of fibers of high probability
will control the covariance in the convex case. We then use
Lemma~\ref{ls:semi} to admit a small negative curvature, and a
Gaussian observation to recover a uniform Poincar\'e constant.
Our log-concave input is the dimension-free Poincar\'e theorem
of Song and Zhang \cite[Theorem 6.1]{lin:sz} in the covariance
formulation of Bizeul, Klartag and Lehec
\cite[Theorem 1.1, (6)]{lin:bkl}.

Set
\[
 \varepsilon=t^{-1/4},\qquad L=(\log t)^{1/40},\qquad V(s)=-\log\phi(s/\varepsilon),\]
where
\[
 \phi(s)=\frac{\int_0^1{\bf1}_{x\le s}\exp[-1/x-1/(1-x)]\,dx}
                 {\int_0^1\exp[-1/x-1/(1-x)]\,dx}.
\]
Thus $V$ is infinite on $s\le0$, zero on $s\ge\varepsilon$,
and convex by Pr\'ekopa's inequality \cite{lin:prekopa}. On $I=[\varepsilon/3,\varepsilon/2]$
one has $V''\ge c\varepsilon^{-2}$. Indeed writing $f=\phi'$ on
$(0,1)$, the derivative of $\log f$ is strictly decreasing,
so $f>\phi(\log f)'$ by integration. At $0<x<1/4$ one has
$\phi(x)=x^2f(x)(1+O(x))$ by integration by parts using the
derivative of $\exp(-1/x)$. Substitution gives
\begin{equation}\label{reg:wall}
 |V^{(j)}(s)|\le C\varepsilon^{-j}(1+V(s))^{2j},\quad j=1,2,
 \qquad V''(s)\le C\varepsilon s^{-3}\quad(0<s<\varepsilon).
\end{equation}
In particular $\ell(s)=\min(1,s,s^{3/2}/\sqrt\varepsilon)$ on
$s>0$ has Lipschitz constant at most two and
$\ell(s)^2\sup_{|y-s|\le\ell(s)/2} V''(y)\le C$.

\subsection{Hypotheses and estimates}

Use the Leech lattice of minimum length two in local material
coordinates. Each free site has its complete star. We require a
fixed collar wide enough that each ball used below, with its
incident edges and interpolation simplices, develops into one
lattice chart. Set the displacement at pins to zero. Each pin
adjacent to a free site has a nondegenerate simplex of pinned
sites within bounded distance, with uniformly bounded shape.
Keep one lower row per unoriented nearest edge with a free
endpoint. All independence tests are on the free variables.
Terms depending only on pins are separate constants.

On a complete unpinned torus use flat transports, $S=0$, and
work off translations. A quadratic form positive on the constant
modes allows one to integrate them out by a Schur complement
as explained after \eqref{pm:sob}. Assume the scalar point
evaluation bound in the gradient norm for pinned fields and
mean-zero periodic fields, as verified there.

Write $D_eu=U_{ij}u_j-u_i$ on edge $e=ij$ with orthogonal
transport, $B_eu=n_e\cdot D_eu$, and let $S$ be a bounded
nonnegative diagonal operator with a scalar entry at each site.
One may also express $D_e$ in a rotated edge frame, rotating the
normal and the scalar test directions accordingly.
In any fixed developed patch suppose the errors of $U_{ij}$
from the identity and of $n_e$ from the unit direction $b_e/2$
are $O(\zeta_{\rm ch})$, $\zeta_{\rm ch} L=o(1)$. Require $D$ injective on
the indicated space and
\begin{equation}\label{reg:metric}
 y=Ju=(Bu,Su),\qquad
 \|D u\|_2^2+\|S u\|_2^2\asymp\|J u\|_2^2 .
\end{equation}
For example, along $U^{(a)}=\exp(aG)U^{(0)}$, $0\le a\le1$, if
both endpoints satisfy the Korn estimate, take
$S_i^2=C a(1-a)\sum_{e\ni i}|G_e|^2$.
In fact comparison with the nearer endpoint costs at most
$C\min(a,1-a)^2\sum_{e=ij}|G_e|^2(|u_i|^2+|u_j|^2)$ in squared
increments. The normal changes cost $C\zeta_{\rm ch}^2\|Du\|^2$ in addition,
which can be absorbed. The same argument from just one endpoint
works if $S_i^2$ dominates the sum of squared transport errors at $i$.
At pins the zero values permit the choice of frames of adjacent edges.

In site coordinates define the centered pressure by
\begin{align*}
 F(c,q,w)&=\inf_{\alpha}\log\int e^{\alpha\cdot u-H(u)}\,du,\\
 H(u)&=\tfrac12\|Su\|^2+\tfrac12\langle u,Mu\rangle+
 \sum_e V(c_e+B_eu)+\sum_i C_i(q_i+D_i u)+\mathcal W(w+D u).
\end{align*}
Here $0\le M\le CI$, $D_i$ are the scalar components of the full
transported differences, and $C_i(x)=\beta_i b_*(x/L_i)$ are the convex
upper caps of RD, Section 2, with $L\le L_i\le25L$ and $c\le\beta_i\le C$.
Use all scalar components in at least one and at most a bounded
number of orthonormal frames on every edge with a free endpoint.
The caps give $|D_eu|\le CL$ on the support. The even function
$b_*$ is infinite for $|z|\ge1$, smooth inside $(-1,1)$,
zero on $[-1/2,1/2]$,
has positive second derivative on $1/2<|z|<1$,
and has $b_*''(z)=(1-|z|)^{-102}$ near $|z|=1$. A number
$\omega\le c_0L^{-7}$ bounds the first coordinate derivatives and
Hessian operator norm of the $C^2$ function $\mathcal W$ in its
independent variables. We take this bound on the whole space,
also in the interpolations.
Additional parameters may be included by adjoining zero entries
to $Du$. Write $s_e=c_e+B_eu$. Locally suppose $|q_i|\le L/8$
and $|c_e-c_*|\le a c_*$ for sufficiently small fixed $a>0$,
where $c_*=2$. A common rescaling of contacts and allowances is
harmless. The domain is bounded at each fixed graph and contains
zero in its interior. A ball there gives coercivity in the tilt.
Strict convexity follows from positive definite covariance.
The unique minimizer therefore gives a centered law $\mu$.
All constants below may depend on the fixed geometric and operator
bounds. For each finite list of moment orders and error exponents
we choose the chart and collar radii once, independently of $t$
and the graph size.

\begin{proposition}\label{reg:main}
For sufficiently large $t$ the logarithmic Sobolev constant in
Euclidean coordinates $y=Ju$ on their range is at most $CL$, and
the Poincar\'e constant is at most $C$. For $K=J^*J+M$ one has
\[
 \operatorname{Var}_\mu f\le C\mathbb E_\mu|K^{-1/2}\nabla f|^2,
 \qquad W_{2,K}^2(\nu,\mu)\le CL H(\nu\mid\mu).
\]
Let $J_0$ be a matching, possibly augmented by at most three
rows linearly independent in a flat chart on the free variables.
The added rows share no free endpoint with any matching edge.
Then
\begin{equation}\label{reg:tiny}
 \mu(s_e\in I_e,\ e\in J_0)\le
     \prod_{e\in J_0}(C_\rho |I_e|)^{1-\rho}
\end{equation}
for intervals $I_e$ and any required fixed $0<\rho<1$.
For $j=1,2$ and fixed $1\le k<\infty$, at the indicated wall arguments,
\begin{equation}\label{reg:jets}
 \|V^{(j)}\|_{L^k(\mu)}\le C_{k,\rho}\varepsilon^{-j+(1-\rho)/k},
 \qquad \|C_i^{(j)}\|_{L^k(\mu)}\le C_k e^{-c_k L}.
\end{equation}
Write $\lambda=F_c,\tau=F_q,\sigma=F_w$. Then
$\lambda_0\le\lambda_e\le C$, $|\tau_i|\le C e^{-cL}$,
$|\sigma_i|\le\omega$ with fixed $\lambda_0>0$. In the local box,
\begin{equation}\label{reg:hess}
 c|h|^2-C\omega|l|^2\le -F''[(h,k,l),(h,k,l)]
   \le C\big(|h|^2+e^{-cL}|k|^2+\omega|l|^2\big).
\end{equation}
The upper bound controls also the squared distance in $W_{2,K}$
for the corresponding parameter displacement within this box.
All the preceding estimates hold also with the local box enlarged
to $|q_i|\le L/4$, $|c_e-c_*|\le 2a c_*$.
For base data in the original local box and arbitrary target data
with nonempty centered chamber,
$c'=c+h>0$, $|q_i+k_i|<L_i$, and some large fixed $A_0$,
\begin{align}
 &F(c,q,w)+\lambda\cdot h+\tau\cdot k+\sigma\cdot l
       -F(c+h,q+k,w+l)\nonumber\\
 &\qquad \ge c\sum_e\min(h_e^2,|h_e|)\nonumber\\
 &\qquad\quad+\sum_e(\lambda_e-\lambda_0/2)(c'_e-A_0)_+
               -C\omega(|k|^2+|l|^2).
 \label{reg:tangent}
\end{align}
\end{proposition}

\subsection{Fixed patches and exposure of a wall}

For the functional inequalities, fiber and small-gap estimates
we allow arbitrary lower rows to be replaced by $P(s)=m(s_-)^2/2$
with individual $m\ge L^2$, and
cap widths through $125L$. The extra factor five will be used
only in the proof of \eqref{reg:tangent}.

Fix $p>0$ and an edge $e$. A fiber varies the free sites in a
fixed ball about $e$ at fixed exterior. On a complete torus take
one exterior site as origin and evaluate the energy on the
mean-zero representative. Restrict the fiber to points where
all incident rounded slacks are at least $\varepsilon/3$ and
all incident relaxed slacks are nonnegative. We will use fibers
with the following properties.
\begin{itemize}
\item The restricted part is convex, has bounded diameter and
contains a ball of fixed positive radius. The density ratio on it
is bounded.
\item There is a cylinder of fixed cross section and fixed
positive height starting on $s_e=0$, with axis transverse to
this hyperplane and other incident slacks bounded away from zero.
Its portion $s_e\ge\varepsilon/3$ lies in the restricted part.
For a relaxed row extend through $s_e=-2/\sqrt m$ with comparable
density, allowing only this slack to become negative.
\end{itemize}
With constants depending on $p$, the restricted parts of these
good fibers have total probability at least $1-p$.

We prove this assertion and \eqref{reg:tiny} provisionally along
sequences with $t\to\infty$, $\zeta_{\rm ch}L\to0$ and chart
radii tending to infinity. In the convex case $\mathcal W=0$
assume $\|\operatorname{Cov}(Ju)\|_{\rm op}=o(L^2)$.
Otherwise assume $R=R(\mu)$ satisfies $R=o(L^2)$ and
$\omega R=o(1)$. In either case \eqref{reg:metric} and centering
give $\mathbb E|D_eu|^2=o(L^2)$, so caps on any fixed patch are
flat with room to spare with probability tending to one.
The same bound for $\mathbb E|u_i|^2$ follows by scalar point
evaluation, using $|d|u||\le|Du|$ for pinned fields.
The provisional assumptions are discharged below by continuity.

\paragraph{Transport in the capped chamber.}
Let $E=\operatorname{ran} J$ and let $p_0$ be the density in $E$.
Write $\kappa=C\omega$ for the curvature loss in this metric.
It may be set to zero in the convex case. For any
$\nu$ with $D_0=H(\nu\mid\mu)<\infty$, let $T$ be the quadratic
optimal map to $\nu$ and put $U=T-y$, $A=D_{\rm ac}T-I_E$.
Let $\mathcal B_P=P(T)-P(y)-\nabla P(y)\cdot U$ for each convex
summand of the energy, including the quadratics. Then
\begin{equation}\label{reg:ot}
\begin{split}
 &\mathbb E\operatorname{tr}\{A-\log(I_E+A)\}
       +\int p_0\,d\operatorname{tr}(D^sT)+\sum_P\mathbb E\mathcal B_P\\
 &\hspace{13mm}\le D_0+\tfrac12\kappa W_2^2(\mu,\nu)
                \le (1+\kappa R)D_0.
\end{split}
\end{equation}
The last inequality is Otto--Villani \cite{contactOV} in the form
\cite[Proposition 1(i), Theorem 5.2]{contactGL} with $\alpha=1/R$.
Indeed for a nonnegative Lipschitz density $f$ apply the log Sobolev
inequality to $\sqrt{f+\delta}$ by mollification and let $\delta\downarrow0$.
On the interior, which has full probability, the metric slope
equals $|\nabla f|$ almost everywhere. When $\kappa=0$ the last
inequality is immediate.

For the first inequality apply the convex-gradient change of variables as in
\cite[formula (24)]{RD}, with $V_0=-\log p_0$. We use Brenier's
theorem \cite{Brenier} and the almost everywhere change of variables
for convex gradients \cite[Theorem 4.4 and Remark 4.5]{axMcCann}.
The entropy equals
$\mathbb E[V_0(T)-V_0(y)-\log\det(I_E+A)]$.
The potential is bounded below at fixed graph and
$\mathbb E\exp(V_0/2)<\infty$, so all terms are integrable by
entropy duality and the Jacobian identity. Restricting slopes in
the dual representation of the transport potential to the closed
convex hull of the target support gives a Lipschitz convex
extension with the same gradient almost everywhere in the chamber.
The matrix derivative of $T$ is locally a positive matrix measure.
Here $p_0$ extends by zero as a compactly supported $C^1$
function. In particular a relaxed lower wall has no boundary
and an actual rounded wall has vanishing density.
Integration by parts thus gives
\[
 \mathbb E\nabla V_0\cdot U
   =\mathbb E\operatorname{tr} A+
      \int p_0\,d\operatorname{tr}(D^sT),
\]
which proves \eqref{reg:ot}. A linear change of coordinates of
bounded norm and inverse permits the corresponding optimal map,
with $C\kappa R$ in place of $\kappa R$.

The midpoint inequality of \cite[formula (25)]{RD} reads
\[
 \mu((A_1+A_2)/2)\ge
       (\mu(A_1)\mu(A_2))^{(1+\kappa R)/2}.
\]
Indeed the midpoint interpolant of the two conditional laws
has entropy at most the mean of their entropies plus
$\kappa W_2^2/8$ by displacement convexity \cite[Theorem 2.2]{axMcCann}, and the latter
squared distance is at most $4R$ times the sum of those entropies.
The inequality passes to affine projections by taking preimages.
Apply it on open neighborhoods of two compact sets and bound
the left side by the measure of a closed neighborhood of the
midpoint set. Taking any fixed-dimensional weak limit, shrinking
the neighborhoods and iterating gives log-concavity, since
$\kappa R\to0$.

\paragraph{Tightness.}
A scalar affine projection with mass at least $b>0$ in $[-1,1]$
has uniformly bounded moments of every fixed order along the
sequence. In fact its right tail $p(r)$ satisfies
$p(2r+1)\le b^{-1}p(r)^{2/(1+\kappa R)}$,
and likewise on the left. The exponent eventually exceeds $3/2$.
Once the tails are below $b^2/2$ this gives decay faster than every
power. If the projections were not tight, divide by a diverging
$(1-\alpha)$-quantile of their absolute values with
$0<\alpha<b^2/2$. The normalized projections are tight by the
same iteration at one. The limit has an atom of mass at least $b$
at zero and mass at least $\alpha$ on $\{|x|\ge1\}$, impossible
for a log-concave probability on the line.

At a relaxed wall, conditioning on $s_e\ge c_e/2$ costs at most
$C\log L$ by centering and the caps. On $s_e<0$ the Taylor
remainder in \eqref{reg:ot} is at least $mc_e(s_e)_-/2$.
Thus $\mathbb E(s_e)_-\le C\log L/m$, so all slacks have bounded
first absolute moments. The preceding argument after a fixed
rescaling yields all fixed moments. The limiting slacks are
nonnegative with strictly positive means, hence have no atom at
zero. The affine forces $g_i=\alpha_i-((S^*S+M)u)_i$ at free sites
are tight as well, with $\alpha$ the optimizing tilt. On a complete torus
use the mean-zero representatives of the tilt and of the output
of the compressed matrix. A small fixed neighborhood of the
incident mean slacks has probability uniformly bounded below.
Otherwise pass to a limit of this finite list. The limit is
log-concave, has the limiting means by uniform integrability,
and contains its barycenter in its support. On this neighborhood,
with room in the flat part of the caps, translate one site
in a signed coordinate direction by
a small fixed amount, projecting off translations when necessary.
All touched lower walls remain flat. One of the $2d$ choices
increases the log density by at least $c|g_i|-C$, by the bounds
on the quadratic operator and weak derivatives. Integrating these
translations bounds the probability of the event with $|g_i|>A$
by $2d e^{-cA+C}$. Each force coordinate therefore has fixed
positive probability in a fixed bounded interval, sufficient by
the scalar argument.

\paragraph{Simultaneous small gaps.}
For \eqref{reg:tiny} take a right inverse on the selected endpoints
as in RD, Section 7, paragraph on simultaneous small gaps. For an
independent triple its bounded norm follows by continuity from the
finitely many flat systems. For a matching the endpoint maps have
disjoint supports. Let $P$ select the indicated coordinates in
$E$ and let $R_0$ be this right inverse of $PJ$. In the periodic
case project its output off translations, which does not affect
$J R_0$. Since $J$ has bounded norm by the degree bound,
\[
 x=c_{J_0}+Py,\qquad z=y-JR_0Py,\qquad
 y=JR_0(x-c_{J_0})+z
\]
give inverse affine maps between $E$ and the product of the
selected coordinate space with $\ker P$ in $E$, with uniformly
bounded linear parts. Each coordinate direction in $x$ moves
only a bounded number of sites before removing translations. For
each selected coordinate, on a set of lines of probability at least
$1-\rho/4$, the conditional density on its line is bounded by $C_\rho$.
Indeed a typical witness has a fixed positive lower margin, flat
caps and bounded affine forces. On a short fixed segment around the witness the logarithmic
derivative is bounded. Its outward value anywhere farther on
either side is bounded above, by semiconvexity and the line length
$O(L)$ in the selected coordinate. Each such point therefore has
a preceding short interval of density comparable from below,
giving the claimed conditional density bound by normalization.

Transport in these coordinates to the law conditioned on the
selected intervals. On almost every source line the corresponding
component of $T$ is nondecreasing and lies in $I_e$ almost
everywhere. Its variation inside the chamber is at most $|I_e|$.
Thus the conditional integral of its absolutely continuous
derivative on a good line is at most $C_\rho |I_e|$. Hadamard's
determinant inequality in \eqref{reg:ot} and Jensen's inequality
for $x-1-\log x$ on each good line give an entropy
contribution of at least
$(1-\rho/4)\log(1/(C'_\rho |I_e|))$ per row with positive
right hand side. Sum and use $\kappa R=o(1)$. Rows whose factor
exceeds one can be discarded. The good lines are used separately
for each coordinate. Their intersection need not be large.
This proves \eqref{reg:tiny} uniformly in the number of rows.

\paragraph{Interior and near-pin constructions.}
From a fixed vertex the probability of a simple path of $n$
edges through free sites, with nonnegative slacks and average
$\min(1,s_e)$ below a sufficiently small $\eta$, is at most
$e^{-cn}$. Indeed at least half the edges then have
slacks in $[0,2\eta]$. Extract a matching of size at least $cn$,
use \eqref{reg:tiny} with $\rho=1/8$, and count at most $C^n$
paths with designated subsets. Discarding negative relaxed slacks on any prescribed
fixed patch costs $o(1)$ by weak convergence and absence of atoms at
zero. Choose all fixed radii before taking the limit.

If no pin is close, use the displacement in the fiber lemma of RD,
Section 6. Put $o=(i+j)/2$ in material coordinates, $b=j-i$. Add
$s_e b/|b|^2$ at $i$, its opposite at $j$, and
$C s_e\operatorname{proj}_{B_6}(x-o)$ at other vertices, attenuating
this field to zero in the path metric of the preceding paragraph.
Before attenuation the flat normal increments on all other edges are
nonnegative by monotonicity of projection and the inequality
$v\cdot(v-b/2)\ge3$ for a step $v\ne b$ from $i$.
Take the cutoff one on the two endpoints and their neighbors,
decreasing linearly to zero at distance $C's_e$ from this set in
the path metric. The displacement has norm at most $C''s_e$, so the
cutoff error on any other edge $l$ is at most
$(C''/C')\min(1,s_l)\le s_l/2$ for $C'$ sufficiently large. With probability at
least $1-p/10$ a sufficiently large fixed ball suffices by the path
and moment bounds.  On this fixed ball the original gaps are bounded
above and away from zero with arbitrarily high fixed probability.
The perturbed increments of this bounded displacement differ from
the flat ones by $o(1)$. Rescale the displacement by $1+O(\zeta_{\rm ch})$
to hit the chosen row exactly.

Use the radius just obtained, with a fixed extra layer, as the
distance cutoff for a nearby pin. When one is present, take the
associated pinned simplex and center balls at one of its vertices.
We first obtain
\[
 \mathbb E\sup_{B_r}|u|\le Cr(1+\log r)
\]
on all required radii about the nearby pinned simplex.
Interpolate on a fixed simplicial subdivision of primitive cubes.
By Lemma~\ref{lem:leech-local-korn} the symmetric derivative on each
simplex is bounded by a constant times the sum of the absolute flat
normal increments in a fixed enlargement. Indeed each step differs
from the same affine prediction by such a linear combination, and
the symmetric part of the prediction is controlled by the same rows.
The flat normal increments have bounded moments of every
required fixed order. The error of replacing actual rows by flat ones in this
patch anchored by a pin is at most $C_{R_0}\zeta_{\rm ch} L=o(1)$
up to any fixed largest radius $R_0$, by the caps and paths from
the pin. As soon as this error is below one, the moment bound
per flat row has a constant independent of $R_0$.
Thus for $p_1>d$ the expected $p_1$-th power of the $L^{p_1}$
norm of the symmetric derivative is at most $Cr^d$.

We give the scale estimate for approximation by a rigid motion.
On the unit ball write $\langle\cdot\rangle$ for averaging in $y$,
$\langle yy^*\rangle=\gamma I$ and $E=\operatorname{sym}\nabla u$.
The identity
\[
 \gamma u(x)-\langle yy^*u(y)\rangle+
       \langle yu(y)^*\rangle x
 =\langle y(y-x)^*(u(x)-u(y))\rangle
\]
bounds the left side uniformly by
$C\|E\|_{p_1}\int_0^1 t^{-d/p_1}dt$. Indeed integrate along
$[x,y]$, where the scalar difference uses only $E$, then
change variables to $(1-t)x+ty$ and apply H\"older.
Thus $u(x)=a-Bx+O(\|E\|_{p_1})$ with
$B=\gamma^{-1}\langle yu(y)^*\rangle$. Substitution into this
formula for $B$ gives $B+B^*=O(\|E\|_{p_1})$, so we may take
its skew part. Rescaling gives uniform error at most
$Cr^{1-d/p_1}\|E\|_{L^{p_1}(B_r)}$, of expectation at most $Cr$.
The pinned simplex bounds the motion at the
first radius. On doubling, the expected change in skew is at most
$C$ and the expected change in translation at the center is at most
$Cr$. This proves the estimate.

Interpolate with the field vanishing except at the free endpoints
of $e$, where its intended normal increment is $-c_e$ split equally
among the free endpoints. Other slacks are bounded below since
nonopposite distinct directions have normalized inner products at
most $1/2$ in absolute value and opposite directions increase the
slack. The worst other margin is at least
$c_*(1/2-3a)-o(1)$, even for only one free endpoint.
Adjust the target by a factor $1+O(\zeta_{\rm ch})$ to hit the
perturbed row. To interpolate back to the witness use edge lengths
$c\min(1,(s_l)_+)/(1+|u_x|+|u_y|)$ on edge $l=xy$.
Let $\chi$ decrease from one at the free endpoints to zero at
path distance one, using only paths through free vertices. If
$f$ is the indicated trial, the new field is $(1-\chi)u+\chi f$.
On an edge to a pin use the free endpoint's weight at both ends.
On any other edge the error relative to using one common weight is
at most $C|\chi_y-\chi_x|(1+|u_x|+|u_y|)$ by the product rule
for transported differences, so each other slack retains at least
a fixed multiple of $\min(1,s_l)$ by choosing $c$ small. The
probability of any short-cost crossing of the middle part of the
annulus of radii $2^k,2^{k+1}$ is at most
$C2^{kd}e^{-c2^k}$, using costs $\min(1,s_l)$ and threshold
$c'2^k$. Indeed a simple crossing has at least $c''2^k$ edges,
and the bound follows by summing the path estimate over lengths
and starting sites. Take $k_0$ large enough to enclose the selected
edge and make the sum of these probabilities sufficiently small.
Then use the weighted
costs above. Crossing disjoint dyadic annuli then costs at least $c\sum_{k=k_0}^{k_1}1/(kX_k)$ on the path event, with
$X_k=(1+\sup_{B_{2^{k+2}}}|u|)/(k2^k)$. Put
$H=\sum_{k=k_0}^{k_1}1/k$. By Cauchy--Schwarz,
$\sum 1/(kX_k)\ge H^2/\sum(X_k/k)$. Since $\mathbb E X_k\le C$,
the probability that this lower bound is below $1/c$ is at most
$C/(cH)$. Choose $k_1$ large but fixed, then take $R_0$ to
cover these balls and the required extra layers.

In either construction require at the witness all incident
slacks of the resulting fixed ball to be bounded above and
away from zero, the caps flat with room to spare and the affine
forces bounded, at arbitrarily small further fixed probability cost.
The fixed ball with zero boundary has no
nonzero flat recession direction. Summation of the flat normal
increments cancels, so a recession direction has zero increments
and vanishes by Corollary~\ref{cor:leech-global-korn} after extension
by zero. Compactness on the unit sphere and the finite list of flat
systems give $\max_l(-B_l v)\ge c|v|$ on displacements supported
on the ball, also under small perturbations. Here $v$ uses the
moving site coordinates before any projection off translations.
For a displacement from the witness to a point of the restricted
fiber the maximum is bounded by the largest incident slack at the
witness. This proves the diameter bound. The affine forces at the
witness and the bounded quadratic operator control the quadratic
and tilt oscillation, even for nonlocal $M$. The weak term uses
only bounded changes in a fixed number of increment coordinates.
The caps stay flat, and $V(\varepsilon/3)$ is bounded. This gives
the density ratio. The original witness gives a fixed interior ball and the
displaced witness a disk on $s_e=0$ and a short transversal
cylinder, since all other incident slacks are bounded away from
zero. These statements use the bounded, nonvanishing derivative
of $s_e$ on the moving sites. For a relaxed wall the energy
added on the negative extension is at most two. All fiber
properties are determined by the exterior data. We apply them
only to points in the restricted convex parts, an event of
probability at least $1-p$ since the witness belongs to this
part except for the failures already counted.

\subsection{The transport and Poincar\'e estimates}

Write $\mathcal D_V(s,z)=V(z)-V(s)-V'(s)(z-s)$.
For $s\in I$ and $z>0$ one has
\begin{equation}\label{reg:remainder}
 \varepsilon^{-1}|z-s|\le C\left(
          \sqrt{\mathcal D_V(s,z)}+\mathcal D_V(s,z)\right).
\end{equation}
After rescaling this follows by positive curvature near the compact
interval, strict convexity up to the flat part, and the positive
linear growth of the remainder as $z$ tends to infinity. The same bound holds with $V$
replaced by $P$ and $\varepsilon$ by $m^{-1/2}$ on
$-2m^{-1/2}\le s\le-m^{-1/2}$, with arbitrary $z$. This follows
from the quadratic formula for $z\le0$, and the linear growth in
$z$ for $z>0$.

\paragraph{Trace estimates.}
For $W_e\in H^1(\mu)$ we have
\begin{equation}\label{reg:trace}
 |\mathbb E W_e|^2
 \le C_p\mathbb E\big(|\nabla_y W_e|^2+V_e''(s_e)W_e^2\big)
                  +2p\mathbb E W_e^2 ,
\end{equation}
where $V_e$ denotes $V$ or $P$. On a good fiber compare the mean
of $|W_e|$ on the restricted part with its mean on a fixed subcylinder.
The squared difference is controlled by the integral of squared
derivatives, by Poincar\'e on the bounded convex body and the
positive lower volume bound for the subcylinder. One may
equivalently integrate differences over pairs by changing variables
on each half segment, since dimension is fixed. Integrating
parallel to the cylinder axis now compares to the strip of
\eqref{reg:remainder} or its relaxed version at the same cost,
including derivatives on the extension in the latter case.
The squared strip average costs at most $C_p$ times the strip
integral of $W_e^2$ divided by the strip width. This is controlled
by the $V_e''$ term. All these estimates with Lebesgue integrals
multiply by the same density up to bounded factors. Use
unnormalized densities and the constant Jacobian from fiber and
exterior sites to $E$ on both sides. Fiber directions in $y$ have
bounded norm. Integration and Cauchy--Schwarz on the complement
give \eqref{reg:trace}. This argument also works after any linear
change of metric with bounded forward norm on the moving directions,
using the gradient in the new coordinates.

For the vector $U$ of \eqref{reg:ot} one has
\begin{equation}\label{reg:bary}
 |\mathbb E_\nu y|^2\le [C_p L(1+C\kappa R)+4pR]D_0.
\end{equation}
Here are the details for this $L^1$ variant of the same comparison.
Extend matrices on $E$ by zero on its orthogonal complement,
and split $A=A_0+A_1$ with $A_1$ retaining only the eigenvalues
above one. Then
\[
 \mathbb E\|A_0\|_{\rm HS}^2+\mathbb E\operatorname{tr} A_1+
 \int p_0\,d\operatorname{tr}(D^s T)\le C(1+\kappa R)D_0.
\]
On the good part for $e$, estimate the integral of $|U_e|$ by
the integral of the derivative variation and the strip average
of $|U_e|$ as above, now integrating absolute differences.
We detail the approximation for bounded variation
\cite{contactAFP}, adapting \cite[proof of (27)]{RD}. Extend
$T$ as in \eqref{reg:ot} and convolve $U$ on $E$ with a smooth
compactly supported approximate identity $\rho_h$. Apply the
comparison to the smooth functions. Enlarge each absolute
derivative integral to the entire chamber with weight $p_0$.
For a moving direction $v=J\mathbf e_i$, the resulting integral
is bounded by
\[
 \int (p_0*\check\rho_h)\,d|(DU_e)v|
       \ \longrightarrow\ \int p_0\,d|(DU_e)v| ,
 \qquad \check\rho_h(x)=\rho_h(-x).
\]
This follows by uniform convergence of the density convolutions
on a fixed compact set and local finiteness of the variation.
The undifferentiated terms, including the strip averages,
converge by local $L^1$ convergence at fixed graph and positive
strip width. Apply \eqref{reg:remainder} only after this limit.
The terms give
\[
 \int_{\rm good}|U_e|\,d\mu\le C_p(\alpha_e+\beta_e),
 \qquad
 \sum_e(\alpha_e^2+\beta_e)\le C_p(1+\kappa R)D_0
\]
with nonnegative $\alpha_e,\beta_e$. Indeed each moving direction
is a column of $J$ supported on finitely many neighboring
coordinates, including the $S$ rows. On the periodic chart
projection off translations leaves these columns unchanged. Include
$\mathbb E\sum_{f\sim e}|(A_0)_{ef}|$ in $\alpha_e$.
For $A_1$ and $D^sT$ use twice an absolute entry bounded by
the sum of its two diagonal entries, taking densities with
respect to trace for the singular measure. Include the resulting
weighted integrals in $\beta_e$. The sums have the stated bounds
by bounded incidence. For the strip, division by its width in
the fiber is up to a constant division by the slack width, since
the derivative on moving sites is bounded above and below.
By \eqref{reg:remainder} include
$(\mathbb E\mathcal B_{V_e})^{1/2}$ in $\alpha_e$ and
$\mathbb E\mathcal B_{V_e}$ in $\beta_e$.
Using $|U_e|\le CL$ bounds the square of the good integral by
$C_p(\alpha_e^2+L\beta_e)$. On the complement use
$p\mathbb E U_e^2$, and for the $S$ block use directly
$\mathbb E|U_S|^2\le2(1+\kappa R)D_0$ from the quadratic in
\eqref{reg:ot}. This proves \eqref{reg:bary} by
$\mathbb E|U|^2\le2RD_0$.

\paragraph{Bochner estimates at a fixed graph.}
We give the limiting argument to specify the analytic meaning of
the wall curvatures used below. Write $P_\mu$ for the Poincar\'e
constant, and $\mathcal L=-\Delta+\nabla V_0\cdot\nabla$ on
$E$. If $\mathcal L g=f$ weakly with mean-zero $f\in L^2(\mu)$,
put $W=\nabla g$, $X=J^{-1}W$. Then
\begin{equation}\label{reg:bochner}
\begin{split}
 &\mathbb E\bigg[|D_y W|^2+|SX|^2+\langle X,MX\rangle\\
 &\qquad+\sum_e V_e''(s_e) W_e^2
 +\sum_i C_i''(q_i+D_i u)(D_iX)^2\bigg]\\
 &\quad\le \mathbb E f^2+\kappa\mathbb E|W|^2,\qquad
 \mathbb E|W|^2\le P_\mu\mathbb E f^2.
\end{split}
\end{equation}
In other linear coordinates $\xi=Hy$ use the ordinary Bochner
estimate in $\xi$, so $W=H^{-1}\nabla_\xi g$ and the derivative
term becomes $|D_\xi(HW)|^2$. Its accompanying energy bound is
$\mathbb E|HW|^2\le P_{\mu_\xi}\mathbb E f^2$, with the
Poincar\'e constant of the transformed law. Additional positive quadratic
terms are retained and tilts have no second derivative.

To justify this, continue $V$ quadratically to the left of
$1/n$ for large $n$, matching the first two derivatives there.
Continue each cap quadratically at distance $1/n$ from its ends.
At fixed graph the derivatives through order two are bounded by
a fixed polynomial in one plus the respective continued potential,
independent of $n$, by \eqref{reg:wall} and the cap profile. Beyond
the cutoffs this follows also from monotonicity and the quadratic
formula. Relaxed rows have bounded weak second derivatives and
may be smoothed by convolution first. The caps yield an integrable
Gaussian upper bound, since $D$ is injective here. Centering
tilts converge by coercivity on a fixed interior ball and dominated
convergence. The same argument works at prescribed fixed tilt.
The densities converge locally uniformly inside and in total
variation, with convergence of all moments and of the integrals
with the indicated differentiated factors at fixed graph.

The approximants and the limiting law have a common finite
logarithmic Sobolev bound at each fixed graph. Indeed add a bounded
smooth correction to each normalized cap, a sufficiently small
positive multiple of a function equal to $x^2$ on $[-3/4,3/4]$
and zero outside $(-7/8,7/8)$. This gives curvature at least
$c/L^2$ in each scalar increment even on the continued tails,
since the uncorrected cap has uniformly positive normalized
curvature outside the central interval. Together with the $S$
block this controls the squared $y$ norm times $c/L^2$, absorbing
the weak curvature. Apply Bakry--\'Emery \cite{contactBE} in the
extended-potential form \cite[Lemma 2.1]{contactLSI}, then
the bounded perturbation inequality of Holley and Stroock
\cite{contactHS}. The cost of undoing the correction may depend on
the graph, but is independent of $n$.

At fixed graph the limiting form embeds compactly in $L^2$.
Indeed on bounded sets in the form norm, entropy duality and
the log Sobolev bound give uniform integrability of the squares.
Apply interior compactness and exhaust the chamber. Smooth
whole-space tests are dense in the weighted $H^1$. First contract
the argument toward zero. By semiconvexity, bounded support and
the interior origin, the density divided by its value at the
contracted point is uniformly bounded for factors near one.
Thus contractions act boundedly on functions and gradients in
$L^2$ and converge strongly by continuous approximation there.
After contraction mollify on the interior.

For the Poisson equation start with a smooth compact test minus
its respective mean. On each whole-space approximant the
mean-zero solution exists by Poincar\'e and satisfies
\[
 \mathbb E_n|D^2g_n|^2+
 \mathbb E_n D^2V_{0,n}[\nabla g_n,\nabla g_n]=\mathbb E_n f_n^2 ,
\]
where $V_{0,n}$ is the negative log density. Indeed local $H^2$
regularity permits differentiating the equation weakly. Test
against $\chi_R^2\nabla g_n$, with cutoffs equal to one on the
radius-$R$ ball and $|\nabla\chi_R|\le C/R$.
The cross term costs at most half the cutoff Hessian energy
plus $CR^{-2}\mathbb E_n|\nabla g_n|^2$. Since $D^2V_{0,n}$ is
bounded at fixed $n$, this first proves finite Hessian energy.
Retesting and letting $R\to\infty$ gives the identity, using
$\mathbb E_n\nabla f_n\cdot\nabla g_n=\mathbb E_n f_n^2$
as in \cite[formula (18)]{RD}.

The solutions are uniformly bounded in the respective form norms.
Interior compactness and Cauchy--Schwarz on omitted layers pass
the weak equation to smooth tests, including those meeting the
boundary. Density and uniqueness identify the limit. The energies
converge by $\mathbb E_n|\nabla g_n|^2=\mathbb E_n f_n g_n$.
Move the curvature loss to the right before lower semicontinuity
on compact subsets. This proves \eqref{reg:bochner} by exhaustion,
and approximation in $L^2$ extends it to all centered $f$.

\paragraph{A common covariance estimate.}
We give the argument once for the convex law and the posteriors used
below. Let $\Pi$ be the diagonal projection onto the $S$ rows and
some contact rows on which \eqref{reg:trace} holds for the law in
question. Let $P_E$ be projection onto $E$ and set
\[
 G=b I_E+P_E \Pi|_E,\qquad 0\le b\le 1,\qquad G\succ0.
\]
Suppose the law is log-concave and the sum of the additional
quadratic and weak Hessians is bounded below by $b I_E$. Its Poincar\'e
constant in $\xi=G^{1/2}y$ is bounded uniformly for sufficiently
small fixed $p$, even if the smallest eigenvalue of $G$ tends to zero.

Indeed let $\Lambda$ be the top covariance eigenvalue in $\xi$,
with unit eigenvector $v$. Solve the Poisson equation there with
right side $v\cdot(\xi-\mathbb E\xi)$ and put
$W=G^{-1/2}\nabla_\xi g$. Testing on linear functions and using
KLS \cite[Theorem 1.1, (6)]{lin:bkl} gives
\[
 G^{1/2}\mathbb E W=\Lambda v,\qquad
 \mathbb E|G^{1/2}W|^2\le C_{\rm KLS}\Lambda^2 .
\]
In these coordinates \eqref{reg:bochner} gives
\[
 \mathbb E\bigg[
 |D_\xi(G^{1/2}W)|^2+b|W|^2+|W_S|^2+
         \sum_e V_e''(s_e)W_e^2\bigg]\le\Lambda .
\]
The fiber directions stay bounded since $\|G^{1/2}\|\le\sqrt2$.
Apply \eqref{reg:trace} in $\xi$ on selected contact rows. Their
summed squared gradients are at most $|D_\xi(G^{1/2}W)|^2$
because $|\Pi x|^2\le x^*Gx$ on $E$. Bound the $b$ and $S$
terms directly. Thus
\[
 \Lambda^2=|G^{1/2}\mathbb E W|^2
 \le C_p\Lambda+2p C_{\rm KLS}\Lambda^2 .
\]
Choose $2pC_{\rm KLS}<1/2$ and apply KLS again.

\paragraph{The two continuity arguments.}
For $\mathcal W=0$ add $\gamma|Ju|^2/2$ and decrease $\gamma$
from one to zero. This is a bounded additional quadratic form
in site coordinates. The starting covariance in $y$ is at most
the identity by Brascamp--Lieb \cite{BL}. If the final top
eigenvalues diverged along a sequence, by continuity take a
crossing of the smaller of this final eigenvalue and $L$.
The provisional covariance assumption holds there, so every
contact has \eqref{reg:trace}. The common estimate with $\Pi$
the identity and $b=0$ bounds this crossing level, a contradiction.

Apply Lemma~\ref{ls:semi} in the Euclidean space $E$.
The centered law has compact support, its extended potential
$V_0+\kappa|y|^2/2$ is lower semicontinuous and convex by
\eqref{reg:metric}, and $R$ is finite by the fixed-graph bound.
The zero-dimensional case is trivial. Whenever the provisional
estimates hold, set $A_p=C_p L(1+C\kappa R)+4pR$ in
\eqref{reg:bary}. Entropy duality gives, for every $v\in E$,
\[
 \log\mathbb E_\mu e^{v\cdot y}
 =\sup_\nu\big(v\cdot\mathbb E_\nu y-H(\nu\mid\mu)\big)
 \le \sup_{b\ge0}\big(|v|\sqrt{A_p b}-b\big)=A_p|v|^2/4 .
\]
Thus when $\kappa R\le c_{\rm LS}$ the lemma gives
$R\le C_{\rm LS}A_p/4$. Fix $p$ with $C_{\rm LS}p<1/2$.
In the convex case $\kappa=0$ and the covariance estimate just
proved supplies the provisional estimates independently of $R$.
Absorption gives $R\le C L$.

Use the path $\theta\mathcal W$, $0\le\theta\le1$. At fixed graph
$R$ is continuous by bounded density comparison, since the
centering tilt is continuous and the support fixed and compact.
If the final ratios $b=R/L$ were unbounded on a sequence,
take the first crossing of $\min(\sqrt b,\sqrt L)$ by $R/L$
along the path, passing to a subsequence with $b\to\infty$.
At these crossings $R/L^2\to0$, $\kappa R=o(1)$, so all
provisional estimates hold. The same absorption gives $R\le CL$,
contradicting divergence of the crossing levels.

If no fixed chart radius and uniform constants worked, choose
counterexamples with radii tending to infinity, $t\to\infty$,
$\zeta_{\rm ch} L\to0$ and the disputed ratio diverging. Then each fixed
$p$ is available eventually. The same reasoning after the bound
on $R$ gives fixed radii for any prescribed finite list of error
probabilities and moment orders.

\subsection{Gaussian observation and uniform Poincar\'e}

We detail the argument of \cite[formulas (34)--(39)]{RD} with
the extra $S$ block. Here take $R=\max(1,R(\mu))\le CL$ and
$\kappa=C\omega+L^{-8}>0$ as an upper bound on the curvature loss.
Let $Y=\sqrt{2\kappa}\,y+G$ with an independent standard Gaussian
on $E$. Denote its law by $\pi$, the posterior by $\mu_Y$, and
the law of $Y$ for input $\nu$ by $\nu^{\rm obs}$. We use
\begin{align}
 H(\mathcal L(y\mid Y\in B)\mid\mu)
       &\le 2\kappa R\log(1/\pi(B)),\label{reg:forward}\\
 H(\nu^{\rm obs}\mid\pi)
       &\le \kappa W_2^2(\nu,\mu)
        \le 2\kappa R H(\nu\mid\mu).\label{reg:reverse}
\end{align}
For the first let $q(y)=\Pr(Y\in B\mid y)$. Its logarithmic
gradient equals $\sqrt{2\kappa}\mathbb E(G\mid y,Y\in B)$, with
squared norm at most $4\kappa\log(1/q)$ by Gaussian exponential
moments. Apply the logarithmic Sobolev inequality to
$\sqrt{q/\pi(B)}$, using that the conditional mean of
$\log(1/q)$ is at most $\log(1/\pi(B))$. The second follows
from joint convexity of entropy applied to Gaussian translates
over an optimal coupling and then Otto--Villani.

Fix small $p>0$. For each $e$ take the event of good fibers and
their restricted parts with $\mu$-probability at least $1-p/2$.
Ensure also that all moving $S$ coordinates on these fibers are
bounded by $CL$. Indeed at the witness this costs $o(1)$ by
centering and the bound on $R$, and the moving diameter is fixed.
Let $B_e$ be the bad event in observation space that the posterior
probability of this event falls below $1-p$, or
$\sqrt{2\kappa}|Y_j|>1$ for any of the finitely many moving
coordinates, including $S$ coordinates. Then
\begin{equation}\label{reg:postbad}
 \pi(B_e)\le C_p e^{-c_p/(\kappa R)}.
\end{equation}
Indeed conditioning on the first type of failure changes the
input law by at least $p/2$ in total variation. Use Pinsker and
\eqref{reg:forward}. For the second use Gaussian tails and
the subgaussian bound from $R$ on each centered input coordinate.
Off $B_e$, the posterior log likelihood
$\sqrt{2\kappa}Y\cdot y-\kappa |y|^2$ has bounded oscillation
on the stated fiber portions and their indicated extensions.
Thus \eqref{reg:trace} holds at this contact for the posterior,
with the same loss $2p$ and an adjusted $C_p$.

Let $D_Y$ project onto all $S$ coordinates and the contact
coordinates with $Y\notin B_e$. Put
$K_Y=\kappa I_E+P_E D_Y|_E$. The posterior adds $2\kappa I_E$
to the curvature, leaving at least $\kappa I_E$ after the weak
term. It is log-concave. The common estimate with $\Pi=D_Y$
and $b=\kappa$ gives
\begin{equation}\label{reg:postp}
 \operatorname{Var}_{\mu_Y}(f)
 \le C\mathbb E_{\mu_Y}\langle\nabla_y f,K_Y^{-1}\nabla_y f\rangle .
\end{equation}

Write $P=P_\mu\le R$. Take a mean-zero first eigenfunction $f$
of variance one, available by the compactness above. Applying
\eqref{reg:bochner} with right side $f/P$ gives
\[
 \mathbb E|\nabla f|^2=P^{-1},\qquad
 \mathbb E|D_y^2 f|^2\le P^{-2}+\kappa/P .
\]
For a centered unit-variance test $a(Y)$, differentiation of the
Gaussian convolution and Bessel's inequality against the Gaussian
coordinates conditional on $y$ give
\[
 \operatorname{Var}\mathbb E(a(Y)\mid y)
 \le P\mathbb E|\nabla_y\mathbb E(a(Y)\mid y)|^2
 \le 2\kappa P .
\]
This holds first for bounded tests, then by approximation.
By duality $\operatorname{Var}\mathbb E(f\mid Y)\le2\kappa P$.
Use \eqref{reg:postp} and the compression bound
$K_Y^{-1}\preceq P_E(\kappa I+D_Y)^{-1}|_E$ obtained by enlarging
the space in the quadratic dual formula. With
$f_e=(\nabla_E f)_e$ this gives
\[
 1-2\kappa P\le C/P+
        (C/\kappa)\sum_e\mathbb E[f_e^2{\bf1}_{B_e}].
\]
For each nonzero coordinate apply \eqref{reg:reverse} to
$f_e^2\,d\mu/\mathbb E f_e^2$. Test the entropy by
$s{\bf1}_{B_e}$ with $s=c_p/(2\kappa R)$ using \eqref{reg:postbad}.
The result is
\[
 s\,\mathbb E[f_e^2{\bf1}_{B_e}]
 \le 2\kappa R\operatorname{Ent}_\mu(f_e^2)+C_p e^{-s}\mathbb E f_e^2
 \le 4\kappa R^2\mathbb E|\nabla f_e|^2+C_p e^{-s}\mathbb E f_e^2.
\]
The total exceptional term is at most
\[
 C\kappa R^3(P^{-2}+\kappa/P)+CR e^{-s}/P.
\]
For $P\ge1$ it is
$o(1)$, as is $2\kappa P$, since $R\le CL$ and $\kappa\le CL^{-7}$.
This proves $P\le C$.

Finally solve $\mathcal Lg=f$ for any smooth mean-zero $f$,
and write $X=J^{-1}\nabla_y g$. By \eqref{reg:bochner},
$\mathbb E|K^{1/2} X|^2\le C\mathbb E f^2$ for $K=J^*J+M$.
Cauchy--Schwarz in
$\mathbb E f^2=\mathbb E\langle\nabla_u f,X\rangle$
gives the stated Poincar\'e estimate. The $y$-optimal coupling
costs at most $CL H(\nu\mid\mu)$ also in the $K$ metric by
retaining the $M$ remainder in \eqref{reg:ot}.
These arguments do not require $M$ to be local.

\subsection{Wall derivatives}

For an upper cap, $\Pr(|q_i+D_i u|\ge L_i/2)\le Ce^{-cL}$
by the logarithmic Sobolev exponential moment bound, centering
and \eqref{reg:metric}. For the event of simultaneous cap
costs $C_i\ge b_i$ on any specified list, transport to the
conditional law. The remainder of cap $i$ is at least $b_i$ on
its flat source part of mass at least $1/2$. Sum in
\eqref{reg:ot} to bound the probability by
$\exp(-c\sum_i b_i)$. The first two derivatives grow at most
polynomially in one plus the cap, so Cauchy--Schwarz proves the
cap part of \eqref{reg:jets}.
For a lower wall the probability of its flat part tends to one
by \eqref{reg:tiny}. Transport to the conditional law on
$\{V(s_e)\ge a\}$. On the flat source part the Taylor remainder
is at least $a$, giving $\Pr(V(s_e)\ge a)\le C e^{-ca}$.
Equation \eqref{reg:wall}, H\"older's inequality with arbitrarily
large fixed powers, and \eqref{reg:tiny} applied on
$(0,\varepsilon)$ now give \eqref{reg:jets}.
For $s>0$ and $z\ge\varepsilon$, convexity gives
\[
 \mathcal D_V(s,z)\ge (-V'(s))(z-\varepsilon).
\]
Thus transport to the law conditioned on $s_e\ge b\ge\varepsilon$
gives
$\Pr(s_e\ge b)\le
\exp[-\lambda_e(b-\varepsilon)/(1+C\omega R)]$,
where $\lambda_e=\mathbb E[-V'(s_e)]$. Integrating gives
$\lambda_e\le(1+C\omega R)/(c_e-\varepsilon)$.
On the strip $I$ the derivative $-V'$ is at least
$c/\varepsilon$. On each good fiber the mass in the strip is at
least $c\varepsilon$ times the mass of the restricted part by the
volume and density ratio bounds. Integrate over the exterior and
use the probability $1-p$ of these parts to get the lower bound.
These derivative formulas follow by differentiation under the
integral and centering. The same estimates for a rounded row
hold with arbitrary other lower rows relaxed.

\subsection{A trial using only pairs of rows}

For the rounded law the centered Hessian identity
\cite[formula (32)]{RD} can be used directly without moving-boundary
terms. Here is the proof. Let $a$ denote the line parameter in
direction $(h,k,l)$, let $H(a,y)$ omit the tilt, and express the
optimizing tilt as $\gamma(a)\cdot y$. At fixed graph the caps
and injectivity of $D$ keep the supports in a common bounded set
on a compact parameter segment. The wall factors and their first
two derivatives extend by zero and vanish faster than every power
of the distance to their excluded endpoints. The remaining factors
are $C^2$. Thus the integral is twice continuously differentiable
in the data and tilt, including when the walls move.
The tilt is continuously
differentiable by strict positivity of the covariance. Write
$f=H_a-\dot\gamma\cdot y-\mathbb E H_a$. Then
$\mathbb E yf=0$ by differentiating the centering condition, and
$-F''=\mathbb E H_{aa}-\mathbb E f^2$. Solve $\mathcal L g=f$
and take $U_*=-\nabla g$. In particular $\mathbb E U_*=0$.
One has
\begin{equation}\label{reg:var}
 -F''=\min_{\mathbb E U=0}\mathbb E\left[
 |D_y U|^2+H''[(1,U),(1,U)]\right]
\end{equation}
over $E$-valued Sobolev fields of finite quadratic energy,
with $U_*$ a minimizer. Indeed commuting an interior derivative
through the Poisson equation gives
\[
 \mathbb E\left[D_y U_*:D_y U+
        H_{yy}[U_*,U]\right]=-\mathbb E \nabla_y f\cdot U.
\]
Initially use smooth interior tests. Both $\nabla_y f\in L^2$
and finiteness of the positive Hessian terms of $U_*$ follow
from the wall bounds at fixed graph and \eqref{reg:bochner}.
To pass to all finite-energy tests truncate a vector field radially,
then cut off within distance $r$ of all faces and mollify inside.
Radial truncation converges in the form norm by dominated
convergence, as the radial projection is $1$-Lipschitz and
multiplies the field by a scalar between zero and one.
The cutoff costs $o(1)$ on bounded fields because the
density vanishes faster than any power of $r$ there. Thus the
identity holds also at $U_*$, where its right hand side equals
$\mathbb E f^2$ by the weak Poisson equation, and on mean-zero
fields the term with $\dot\gamma$ vanishes. This proves
\eqref{reg:var} by expansion and coercivity of its quadratic
part on mean-zero fields. Indeed the only negative curvature
there costs at most $\kappa\mathbb E|U|^2$, absorbed into the
derivative term by the uniform Poincar\'e bound.

In $y$ coordinates the objective at a mean-zero field
$U=JX$ contains
\[
 \mathbb E\left[|D_yU|^2+|SX|^2+\langle X,MX\rangle+
                \sum_e V''(s_e)(h_e+B_e X)^2\right] ,
\]
the nonnegative cap terms and the weak Hessian on $l+DX$.
Since $\mathbb E DX=0$, the last is bounded below by
$-\omega(|l|^2+\mathbb E|DX|^2)\ge -\omega |l|^2-C\omega\mathbb E|U|^2$.
Uniform Poincar\'e absorbs the field part.  Use \eqref{reg:trace}
on $h_e+B_eX$ and sum. Since $X$ has zero mean, the remainder
is at most $2p(|h|^2+C\mathbb E|D_y U|^2)$, proving the lower
bound in \eqref{reg:hess}.

For the upper bound there is a rank issue when directions vary.
It suffices to solve systems with at most two rows. Join edges
when they share a free endpoint. Choose a small fixed $\eta>0$.
All connected sets of at most three rows with $s_e\le 6\eta$
are independent in the flat system and have uniformly bounded
right inverses in the actual system. Here is the verification.
A minimal dependent set of at most three flat rows has no free
endpoint of degree one. A free endpoint of degree two requires
opposite directions and equal coefficients. Thus a chain between
pins gives a relation with positive coefficients. A cycle of
three collinear steps is impossible. If a vertex has degree
three then no other free vertex can occur because the graph is
simple. In that case discard any already dependent pair. The
directions are then noncollinear in pairs, with absolute normalized
inner products at most $1/2$. The Gram determinant of three
such vectors can vanish only for equality in every bound and
negative product of the three inner products. The coefficients
of the relation are then signs up to a common multiple. The
sum of three signed allowances has absolute value at least
$c_*(1-6a)$ even in the enlarged box. Thus any of the possible
dependencies involving pins is incompatible with the three small
slacks. On this bounded connected set the displacement from a pin is at most
$CL$ by the caps, so the difference from the flat slacks is
$O(\zeta_{\rm ch} L)=o(1)$. This proves the claim for small $\eta,a$,
including the cases of one or two rows. There are only finitely
many possible flat systems of this size.

Independently on each edge draw $U_e',V_e'$ uniform on $[1,2]$.
Put $r_e=\max(\varepsilon,s_e)$ and visit the candidates
$r_e\le\eta U_e'$ in increasing order of $r_eV_e'$.
Accept an edge exactly when adjoining it to the accepted rows
leaves every connected component of accepted rows of size at
most two. On each final accepted component $C$ solve
$B_C X=-h_C$ by minimum norm on its free endpoints. Give other
sites value zero. Average over the auxiliary uniforms before
using the field in the variational formula. Different accepted
components have disjoint sets of free endpoints. On a complete
torus project out the mean after these operations, which does
not affect any differences.

Here are derivative bounds for the averaged field. Use the
connected components $A$ of the larger graph
$\{e:s_e\le2\eta\}$, with $m=|A|$.
The solution on this block has norm at most $C|h_A|$.
Selection probabilities are Lipschitz with constant $1/\eta$.
The uniform law of the priority on $[r_e,2r_e]$ changes at
total variation rate at most $C/r_e$. This last cost occurs
only if the graph of rows with $r_f\le3r_e$ inside $A$ contains
a connected triple. Otherwise every earlier candidate is
accepted regardless of its order within this initial part of the
list. Thus the squared Hilbert--Schmidt norm of the derivative
on a block is at most
\[
 C^m |h_A|^2
  \left[\eta^{-2}+\sum_{e\in A}r_e^{-2}
      {\bf1}_{\{\text{a connected triple in }A
                           \text{ has all }r_f\le3r_e\}}\right].
\]
Indeed the preceding difference quotients give the estimate first
in independent slack coordinates and then in strain coordinates
by restriction. At equality with $2\eta$ include the row in the
block, so the block cannot grow under small changes. Output norm
and any dimension factors in this argument cost at most a fixed
polynomial in $m$, absorbed in $C^m$.

For any specified connected set of $m$ rows the probability
of all slacks at most $2\eta$ is at most $(C\eta)^{cm}$ by
matching extraction and \eqref{reg:tiny}. If in addition a
specified connected triple has slacks at most $a_1\le6\eta$,
the probability is at most
\[
 C a_1^{21/8}(C\eta)^{\max(0,cm-C_1)} .
\]
Remove rows touching this triple before extracting the matching
and take $\rho=1/8$. There are at most $C^m$ connected sets
of size $m$ through a fixed edge by a tree traversal. The
dyadic series for the displayed derivative bound converges
since $21/8>2$. Summing over blocks and over the entries of
$|h_A|^2$, choosing $\eta$ sufficiently small, therefore gives
$\mathbb E(|X|^2+|D_y(JX)|^2)\le C|h|^2$.

If $V''(s_e)\ne0$, then $r_e=\varepsilon$ and the row is a
candidate. Rejection requires a connected triple containing
that row, with all slacks at most $2\varepsilon$.  The averaging
cannot change the equation on an always accepted row. Otherwise
the error in that equation is at most $C$ times the Euclidean
norm of $h$ on the rows at graph distance at most two from $e$,
since each accepted component has size at most two.
By \eqref{reg:jets} without its small improvement, H\"older with
exponent eight, and the triple probability bound, the cost at
such a row is bounded by
\[
 C\varepsilon^{-2+(21/8)(7/8)}
       \sum_{\operatorname{dist}(e,l)\le2}|h_l|^2.
\]
The exponent is positive. To center $X$ subtract at each free
site $i$ its mean times $f_i/\mathbb E f_i$, where $f_i$ is a
smooth cutoff vanishing if an incident slack is below $\eta$,
equal to one when all exceed $2\eta$. Its expectation exceeds
$1/2$ by \eqref{reg:tiny} and small $\eta$.
Do this before projection in the periodic case. This preserves
all the preceding estimates. In particular the correction is
zero at both ends of an active lower wall. The local bounded
solutions give $|X_i|\le C(\sum_{e\ {\rm near}\ i}|h_e|^2)^{1/2}$
before projection, so the cap contribution is at most
$Ce^{-cL}(|h|^2+|k|^2)$ by \eqref{reg:jets}.
The $M$ cost uses its operator norm only. This proves the upper
bound of \eqref{reg:hess}.

Finally the minimizing field $U_*$ solves the continuity equation
along the parameter segment. The density extended by zero has
derivative $-f$ times the density in $L^1$ by the same
fixed-graph domination used above, with no measure on the moving
faces. Thus for every smooth test $\psi$,
\[
 \frac{d}{da}\mathbb E\psi=-\mathbb E\psi f
                    =\mathbb E\nabla\psi\cdot U_* .
\]
Choose measurable solutions by
Galerkin approximation on a countable dense family of smooth
whole-space tests modulo constants. For example one can use
polynomials on a fixed box containing the supports, by $C^1$
approximation and the density proved above. The finite systems
depend continuously on the parameters. Galerkin gradients converge
in energy at each parameter and are bounded in that norm by
the exact solution, by orthogonal projection. The latter norm
is bounded on the segment by \eqref{reg:bochner} and the bounded
second moment of $f$ at fixed graph. Indeed the wall derivative
moments are bounded by \eqref{reg:jets} and $\dot\gamma$ is
continuous on the compact segment. Dominated convergence gives
a measurable velocity in $L^2$ of the joint measure $da\,d\mu_a$.
The squared velocity in the $K$ metric is bounded by
$C(-F''+\omega|l|^2)$ by the nonnegative squares in
\eqref{reg:var}, retaining the mass term. The fixed-graph domination gives narrow continuity.
The dynamic bound of Benamou and Brenier \cite{contactBB},
in the continuity-equation formulation
\cite[Theorem 3.29(B), Proposition 3.30]{contactAG} applied after
the linear change by $K^{1/2}$, gives the Wasserstein estimate.

If the normals vary affinely as ambient vectors, with fixed $D,S$ and
velocity $p=(p_e)$, freeze the $y$ coordinates at the
differentiation point, so no parameter derivative is taken of a
volume Jacobian. The metrics along such a segment are uniformly
equivalent by \eqref{reg:metric}. For the continuity equation
use the test $\psi(J^{-1}y)$ with $J$ frozen at the point of
differentiation, so the site velocity is $J^{-1}U_*$. Galerkin
approximation with fixed polynomials in the site coordinates
again gives a measurable velocity. One has the additional terms
$p_e\cdot D_eu$ inside the wall squares and
$2V'(s_e)p_e\cdot D_eX$ in the objective. Cauchy--Schwarz,
\eqref{reg:jets} and \eqref{reg:metric} bound the mixed term by
a small fraction of the field cost and $C\varepsilon^{-2}|p|^2$.
Use half of the original contact square minus the new square for
the lower bound, twice their sum for the upper bound. Thus both
sides of \eqref{reg:hess} and the velocity bound hold with
an additional error $CL^2\varepsilon^{-2}|p|^2$.
These normal estimates assume that the segment stays in the
specified parameter range.

\subsection{Arbitrary target allowances}

Write $\Delta$ for the left side of \eqref{reg:tangent}. As
in \cite[Sections 7--8]{RD}, we first compare both laws to
a single relaxed law. Increasing a cap width by a factor five
costs $O(e^{-cL})$ in pressure by \eqref{reg:jets} applied to
the log-width derivative $\mathbb E[xC_i'(x)]$. Replacing a lower wall by
$P(s)=L^2(s_-)^2/2$ costs $O(1)$ uniformly in the other relaxations.
Indeed with strength $m\ge L^2$, the uniform second moment and
the mean $c_e$ give $\Pr(s\ge c_e/2)\ge c$. Transport to this
event gives $\mathbb E m s_-\le C$ as before. Transport instead
to $s_->x$ and use the flat source part to obtain
$\Pr(s_->x)\le e^{-cmx^2}$. Splitting at $m^{-1/4}$ gives
$\mathbb E m s_-^2\le C m^{-1/4}$. The pressure derivative in
$\log m$ is $-\mathbb E m s_-^2/2$, hence integrable up to
$m=\infty$. The limit is the pressure with $s\ge0$, by monotone
decrease at each tilt and commutation of infima. Now
$\mathbf 1_{s\ge0}\le e^{-V(s+\varepsilon)}$, and this last
shift costs $O(\varepsilon)$ by the upper slope bound.

Let $J_c=\{e:|h_e|>a c_*/2\}$ and $J_q=\{i:|k_i|>L/8\}$.
Apply the changes outside these sets and the entire weak change,
giving $F_*,\mu_*$. Relax the rows of $J_c$ and widen the caps
of $J_q$ by five, giving $\widetilde F,\widetilde\mu$ with
widths at most $125L$. The single-row comparisons stay inside
the enlarged local box, including the shift by $\varepsilon$.
Write $\nu,F'$ for the target law and pressure. Centering cancels
all linear tilts, so
\[
 \begin{aligned}
 H(\mu_*\mid\widetilde\mu)&\le \widetilde F-F_*
                  \le C|J_c|+Ce^{-cL}|J_q|,\\
 H(\nu\mid\widetilde\mu)&\le \widetilde F-F'+CL^4|J_c| .
 \end{aligned}
\]
Indeed $|D_eu|\le CL$ on the target, so each relaxed penalty is
at most $CL^4$, and $|D_i u+q_i|<2L_i+L/8$ makes each widened
cap flat. Expand $F_*$ by \eqref{reg:hess}. The omitted linear
terms are bounded by $C|h|^2+Ce^{-cL}|k|^2/L$, while
$|J_c|\le C|h|^2$ and $|J_q|\le64|k|^2/L^2$. Using the local
transport bound from $\mu$ to $\mu_*$ and the transport inequality
from $\widetilde\mu$ to both $\mu_*$ and $\nu$ yields
\[
 W_{2,y}^2(\mu,\nu)+L H(\nu\mid\widetilde\mu)
 \le CL\big[\Delta+C(L^4|h|^2+L^{-2}|k|^2+\omega|l|^2)\big].
\]

For bounded $c'_e\le A_0$ choose a fixed fraction
$\theta=\theta(A_0)>0$ putting the interpolated data in the
enlarged local box, possible since $L_i\le25L$. Interpolate
the original and target laws by optimal transport in $y$.
The interpolant has mean zero and satisfies the interpolated
constraints. Any centered trial density $p$ gives the pressure lower
bound $-\int p(\log p+H(u))\,du$ by entropy duality.
For this trial, displacement convexity of negative differential
entropy, joint convexity of the wall and cap energies and the
weak Hessian bound give the upper inequality below.
\[
 c\theta^2 |h|^2-C\omega\theta^2|l|^2
 \le \Delta_\theta\le \theta\Delta+
 C\omega\theta(1-\theta)(W_{2,y}^2(\mu,\nu)+|l|^2).
\]
Here $\Delta_\theta$ denotes the deficit of the optimized pressure at
the intermediate parameters. The lower bound uses \eqref{reg:hess}.
Inserting the preceding transport bound and absorbing since
$\omega L^5=o(1)$ gives
\[
 \Delta\ge c(A_0)|h|^2-C(A_0)\omega(L^{-1}|k|^2+|l|^2).
\]

Above $C_1L$ all allowances are redundant by the upper caps,
for a sufficiently large fixed $C_1$. Increase the truncation level from $A_0$
to $C_1L$ along $A_0 e^s$, writing $c'_e(s)$ for the truncated
values and $J_s$ for the rows still to be restored. On these
rows condition the target law $\nu_s$ on the integer parts $N_e$
of the slacks as in RD, Section 8. For $N_e\ge1$ the transport
Taylor remainder is at least $(-V'(s_e))(N_e-\varepsilon)$.
For $N_e=0$ use zero. Averaging over the conditioned values gives
at least $\lambda_{s,e}(c'_e(s)-1-\varepsilon)$ because source
and target are coupled separately for each value, always using
the same source law $\nu_s$. This is at least
$\lambda_{s,e} c'_e(s)/2$. Write $I_s$ for the discrete entropy
of $N$ under $\nu_s$ and $\lambda_{s,e}$ for the allowance slope
of the pressure for $\nu_s$. Apply the first inequality of
\eqref{reg:ot} with source $\nu_s$ and target
$\nu_{s,n}=\nu_s(\cdot\mid N=n)$. Its proof needs only the
curvature loss $C\omega$ on this chamber, independent of the
allowances. The relative entropy averages to $I_s$. For the
distance term use the triangle inequality through the relaxed
law $\widetilde\mu_s$ above, whose transport constant is $CL$,
and the identity
\[
 \mathbb E_n H(\nu_{s,n}\mid\widetilde\mu_s)
  = I_s + H(\nu_s\mid\widetilde\mu_s).
\]
Consequently
\[
 \begin{aligned}\sum_{e\in J_s}\lambda_{s,e} c'_e(s)
 &\le C\sum_{e\in J_s}(1+\log(1+c'_e(s)))\\
 &\quad+C\omega L\big[\Delta_s+C(L^4|h_s|^2+L^{-2}|k|^2+\omega|l|^2)\big].\end{aligned}
\]
Here $h_s=c'(s)-c$ and $\Delta_s$ is the corresponding deficit.
For the first sum compare $N$ to independent geometric laws
with means $c'_e(s)\ge\mathbb E N_e$. Nonnegativity of relative
entropy gives $I_s\le\sum_{e\in J_s}(1+\log(1+c'_e(s)))$.
The remaining term uses the relaxed transport bound.
The law $\nu_s$ needs no functional inequality of its own.
Choose $A_0$ so large that the first term is bounded by
$(\lambda_0/8)\sum_{J_s} c'_e(s)$. On this fixed graph the
target pressures are differentiable between the finitely many
truncation points, by the moving support argument above. It follows
that $\Delta_s'=\sum_{e\in J_s}(\lambda_e-\lambda_{s,e})c'_e(s)$
there. Thus for some $b=C\omega L$,
\[
 \Delta_s'+b \Delta_s\ge
 \sum_{e\in J_s}(\lambda_e-\lambda_0/8)c'_e(s)
   -C b\big(L^4|h_s|^2+L^{-2}|k|^2+\omega|l|^2\big).
\]
Use the integrating factor $\exp(bs)$, which is $1+o(1)$
throughout this interval of length $O(\log L)$. Since
$|h_s|^2\le CL\sum_e\min(h_e^2,|h_e|)$,
the resulting loss in the Huber term is
$O(\omega L^6\log L)=o(1)$ and the other errors cost at most
$C\omega(|k|^2+|l|^2)$. The slopes $\lambda_e$ are uniformly
bounded, so the restored contributions give at least
$\lambda_e-\lambda_0/4$ per unit. Reserve $\lambda_0/4$ per
unit for the Huber term, which grows at unit speed on this range,
and use the bounded-target estimate at $s=0$ for the rest.
Above $C_1 L$ the entire slope $\lambda_e$ is recovered. This
proves \eqref{reg:tangent}.

\section{Transport on an annulus}\label{ax:sec}

We couple two fields on an annulus and exchange their interiors.
The field on the annulus must pass from one sample to the other
without crossing a wall, even when one input has arbitrarily small
clearances. The fraction exchanged at each site will therefore
depend on the clearances of the \emph{regular} input. We must
control both its spatial differences, for the energy, and its
derivatives in the sample, for the entropy. We follow
\cite[Sections 11, 12 and 18]{RD}. Here averaging on blocks of
relative side $1/N$ costs $O(N^{22})$ in the comparison and
$O(N^{24}\log r)$ in the log count of observations at radius $r$.

\subsection{The common region}

Use material coordinates in a basis of minimal vectors
\cite[Theorem 3]{axVoskuil}. Thus ordinary nearest steps of the
coordinate grid are contact steps. Every contact step crosses at
most $c_*$ coordinate layers for a fixed $c_*$. We work on a complete
cube or cubical annulus of diameter comparable to $r$, with all
widths comparable to $r$. Use ordinary free site coordinates there. When an
average is fixed, take it on a set disjoint from every region
of changes, using an orthonormal basis on the corresponding
constraint space in the remaining exterior variables. The
charts agree on an additional buffer of width comparable to $r$.
A fixed common boundary may replace the outer buffer, with identical
pins in both charts.

The applications in Section~\ref{jo:sec} use cubical cuts even
in a round band, with the ratio of the two radii chosen to fit
the coordinate cubes. More generally one can fit cuts into any
round annulus of fixed proportions. Choose two well separated
interior radii and cover each ball by the closed coordinate cubes
of mesh $c_0r$ meeting it, using grids shifted by half a mesh from
one another in every coordinate. Enlarge each union by an
independent sup distance in $[c_0r/100,c_0r/50]$. For small fixed
$c_0$ the two cuts have proportional buffers. The planes of the
resulting faces partition the intervening region into boundedly
many rectangles of sides comparable to $r$. Indeed even opposite
offsets of the same grid plane are separated by $c_0r/50$.
Use half-open conventions at the cuts. The depth from a cut is
the absolute difference of the sup distance to its original
union and the chosen offset. For coordinate cubes simply take
the depth in coordinate layers. Dividing these depths by $c_*$
makes them one-Lipschitz on edges. The choice of axes can be
averaged over the finite point group or retained in the record.

Write $D_e v=v_j-v_i$ on an edge $ij$ and $g_e,z_{e,h}$ for the
affine functions of $D_ev$ giving the tangent clearance and the
scalar cap arguments, respectively, in the common frame.
All their linear parts have bounded norm, and that of $g_e$ has
norm one. The energies are $V_\varepsilon(g_e)=-\log
\phi(g_e/\varepsilon)$ and positive constant multiples of
$b_*(z_{e,h}/L)$, with a bounded number of terms per edge. The
bound may depend on the size of the lattice symmetry group. Put
$P_*=100$ for the power of divergence of the caps. A quadratic mass
$\sum_i m_i^2 |v_i|^2/2$, $0\le m_i\le1$, is allowed in comparisons
without exchanging the interiors. The smooth interactions on patches
$A$ have absolute value, gradient and Hessian norms in their edge
arguments bounded by $w_A$, where
\begin{equation}\label{ax:weak}
 \sup_i\sum_{A\ni i}w_A\le\omega,\quad L\omega=o(1),\qquad
 \sup_i\sum_{A\ni i}(1+\operatorname{diam}A)^H w_A\le C_H
\end{equation}
for each fixed power needed below. The patches contain the sites
used to determine the interactions. Take the bounds after collecting
repeated occurrences of each edge in a common increment variable.

Use $|v|_{g,Q}^2=\sum_{e\subset Q}|D_ev|^2+
\sum_{i\in Q} m_i^2 |v_i|^2$. Write $W_{g,Q}$ for quadratic
transport distance in this seminorm on the restricted arrays.
For the regular law $\mu$ we assume all the hypotheses of
Proposition~\ref{reg:main}. In particular, its weak energy has
first coordinate derivatives and Hessian norm at most $c_0L^{-7}$.
This stronger bound follows in our applications from
\eqref{pass:sum} and the derivative estimates in
Section~\ref{diff:sec}. The proposition gives the transportation
bound below for any trial $\nu$.
The second estimate below also requires a choice of translation.
For tests $f$ supported in the common region we use
\begin{equation}\label{ax:inp}
 W_{g,Q}^2(\nu,\mu)\le CL\,\mathcal D(\nu\Vert\mu),\qquad
 \mathbb E_\mu|\langle f,v\rangle|^2\le C\|f\|_{2d/(d+2)}^2 .
\end{equation}
Here $\mathcal D$ is relative entropy on the full chart. The
second bound follows by duality from Poincar\'e in the gradient
metric and Sobolev for the field, in a Dirichlet box or on a
mean-zero torus. A block average on side $l$ thus has second
moment at most $Cl^{2-d}$. Subtracting an average on a remote
set of positive relative size subtracts from $f$ its total sum
spread uniformly over that set, increasing the dual norm by
at most a fixed factor by H\"older. An independent Gaussian
translation of variance $r^{2-d}$ adds at most
$r^{2-d}|\sum_i f_i|^2\le C\|f\|_{2d/(d+2)}^2$ on $O(r^d)$ sites.

A single pin on a large torus does not suffice for this block
bound. A field constant outside a fixed neighborhood of the pin
has bounded gradient norm but may have order-one averages.
There we use only the first bound and individual site moments
from point evaluation and Poincar\'e applied to powers. Use the
diagonal metric of \eqref{pm:equiv} for the projected masses.
On a positive-mass comparison with common orthogonal transports
one may take $D_e v=U_{ij}v_j-v_i$ throughout the matched region.
Indeed $D_e(\lambda v)=\lambda_i D_ev+
(\lambda_j-\lambda_i)U_{ij}v_j$, and $|U_{ij}v_j|=|v_j|$.
All estimates until the use of ordinary block averages use only
this identity, bounded degree and the stated regular estimates.
At positive mass the direct bound following
\eqref{ax:transfer} avoids those averages.

\subsection{A fraction depending on one input}

The fields being coupled are denoted by $X,Y$ in thermal coordinates.
In this subsection $Y$ is the regular input, possibly restricted to a
high probability set. Define the edge length
\[
 \ell_e=\min\left\{1,g_e(Y)^2,
        \min_h[2(1-|z_{e,h}(Y)|/L)]^{3+P_*/2}\right\}.
\]
These lengths are uniformly Lipschitz in the differences. For any
one scalar energy $V$ on an edge, argument $y$ in $Y$ and distance
$a$ from the nearest wall,
\begin{equation}\label{ax:curv}
 \ell_e\le C a,\qquad
 \ell_e^2\sup_{|u-y|\le a/2}|V''(u)|\le C.
\end{equation}
For the tangent row use $|V_\varepsilon^{(j)}(u)|\le C_j u^{-1-j}$
on $u>0$, $j=1,2$, from the bump estimates \eqref{reg:wall}.
For a cap use $C L^{-2}(a/L)^{-P_*-2}$ for the curvature.

Fix a large constant $A_0$. Let $k_i$ be one plus the largest
number of steps of a simple path starting at $i$ of average length
at most $2/A_0$, with maximum zero for an empty list.
Given $P>0$, outside a set of regular probability $O(r^{-P})$,
\begin{equation}\label{ax:paths}
 \max_i k_i\le C_P\log r,\qquad
 \sum_{i\in B\cap Q} k_i^2\le C |B|
\end{equation}
for each coordinate cube $B$ of side at least $r^{1/2}$.
Here and below one intersects the good events for all polynomially
many domains used together, increasing the initial power $P$.
By \eqref{reg:tiny} and the simultaneous cap bound proved
with \eqref{reg:jets}, on a matching of $a$ edges the probability all
$\ell_e\le4/A_0$ is at most $\beta^a$, with $\beta$ arbitrarily
small for large $A_0$. Assign a responsible row to each edge,
retain either the tangent or the cap alternative on at least half,
and sum over the bounded number of choices. For a cap the threshold on its value tends
to infinity with $A_0$, so the simultaneous exponential bound
applies even after the union over choices.

At least half the edges of a short path have length at most $4/A_0$.
Extract a matching of a fixed positive fraction and count paths and
subsets. The probability that each of $u$ specified starting sites at
mutual graph distances greater than $5n$ has such a path of length
between $n$ and $2n$ is at most $e^{-cnu}$. This proves the maximum
bound. For dyadic $n\le C_P\log r$ partition the sites by coordinate
residues modulo $\lceil 10c_* n\rceil$. In each of $O(n^d)$
classes inside $B$ apply the bound with
$u=\lceil |B|n^{-d-5}\rceil$, allowing $\binom{|B|}u$ choices.
For $n$ above a fixed constant this costs at most $e^{-cnu/2}$.
After a union bound over classes and boxes, the contribution divided
by $|B|$ is bounded by $Cn^{-3}$ per dyadic length. Small $n$
cost a constant. This proves \eqref{ax:paths}, as in
\cite[Lemma 11.1]{RD}.

For a transition width $s$ between $cr/(1+\log r)^2$ and $r$, choose
$p$ sufficiently large and set $d_0=s/(1+p\log r)$. Let $t_i^+,t_i^-$
be layer depths from the inner and outer cuts divided by $c_*$.
Set
\begin{align*}
 h_i&=(s-\max(d_0,t_i^+))_+-(s-\max(d_0,t_i^-))_+,\\
 d_i&=s-|h_i|,\qquad D_i=d_i^2/s,\qquad u_i=\exp(1-s/d_i),\\
 \widetilde h_i&=\min_j\{h_j+A_0\operatorname{dist}_{\ell}(i,j)\}.
\end{align*}
The transitions are disjoint and the path distance is internal to $Q$.
For a return to zero at both cuts use $-|h_i|$ before the minimum.
For a cube omit the inner transition. Let $b=1/100$ and
\[
 \lambda_i=
 \begin{cases}
 (1-b)\exp(1-s/(s+\widetilde h_i)),&\widetilde h_i\le0,\\
 1-b\exp(1-s/(s-\widetilde h_i)),&\widetilde h_i>0 .
 \end{cases}
\]
The transition width in the original coordinates is $c_*s$.
Every minimizing path can be taken simple and then has length in
steps at most $k_i$ by comparison with the constant path and
$|h_i-h_j|\le1$ on edges. In particular,
$0\le h_i-\widetilde h_i\le k_i$. Differentiating the two scalar
branches and comparing neighboring paths yields
\begin{align}
 D_i&\ge cr/(1+\log r)^4,\qquad
 \sup_i u_iD_i^{-2}\le C/s^2,\notag\\
 \min(\lambda_i,1-\lambda_i)&\asymp u_i,\qquad
 |\lambda_i-\lambda_j|\le C u_i\ell_{ij}/D_i .
 \label{ax:fraction}
\end{align}
On every region of diameter $O(r^{1-\xi})$, $\xi>0$ fixed,
the ratios of $D_i$ and of $u_i$ tend uniformly to one, by their
logarithmic slopes. The fraction equals $1-b$ on the middle plateau
after removing a further $O(\log r)$ layers. At either cut it differs
by $O(r^{-p})$ from the required value zero or one.
The differential of $\lambda_i$ is a linear combination of differences
along a minimizing path with absolute coefficient sum at most
$C u_i k_i/D_i$. For finite differences between two good inputs,
test both minimizing paths to obtain the corresponding bound using
$k_i+k_i'$ and the maximum difference of the increments on the two
paths. This is the construction of \cite[(48)--(49)]{RD}.

\subsection{The entropy and energy change}

Use the positive quadratic form
\[
 |v|_K^2=\sum_{e=ij\subset Q}u_e |D_ev|^2+
     \sum_{i\in Q}u_i(M D_i^{-2}+m_i^2)|v_i|^2,\qquad
 u_e=\min(u_i,u_j)
\]
with $M$ a large fixed number. Use $|v|_{K,u}$ for the norm with
one more factor $u$ in each term. Couple the marginals on $Q$
optimally for $K$, then draw the remaining two arrays independently
given these marginals. Write
\[
 w=Y-X,\qquad V_i=\lambda_i w_i-a_i f_i(Y),\qquad
 X'=X+V,\quad Y'=Y-V\quad\text{in }Q .
\]
Here $f_i$ is a smooth product of incident internal clearance cutoffs,
zero if one length is below $\ell_0$, one if all exceed $2\ell_0$,
with uniformly bounded derivatives. One may use separate cutoffs on
each argument of the minimum. For $\ell_0$ sufficiently small,
$\mathbb E f_i\ge1/2$ by the one-edge bounds.
For an exchange take $a_i=0$, swap the entire interiors, and
leave the far exteriors fixed. In a comparison of centered regular
laws with the fraction returning to zero, use
$a_i=\mathbb E(\lambda_i w_i)/\mathbb E f_i$. Then
$\mathbb E V_i=0$. For inputs restricted to good events of
probability $1-O(r^{-P})$ this gives
\begin{equation}\label{ax:corr}
 |a_i|\le C u_iD_i^{-1}(\mathbb E|w_i|^2)^{1/2}
              +C u_i r^{-P/2}.
\end{equation}
Indeed the fraction computed at $h_i$ is deterministic and $O(u_i)$,
its change is at most $C u_i k_i/D_i$, and $k_i$ has bounded second
moment by the path proof. When no adjustment of the mean is
needed we use $a_i=0$ also for a return to zero.

Let $\Phi$ denote differential entropy minus expected energy, without
the optimizing source, and set
\[
 A(Q)=\mathbb E|w|_K^2,\qquad
 B(Q)=\mathbb E\sum_{i\in Q}u_iD_i^{-2} k_i^2|w_i|^2 .
\]
In the following lemma assume finite entropies, second moments and
expected energies. In $Q$ assume $|X_i|,|Y_i|\le Cr^{.04}$,
\eqref{ax:paths} for $Y$, and clearances of both inputs at least
$c r^{-P_0}$ on crossing edges. Changes affect at most $Cr^d$ sites,
and each short interaction reaching a changed site is among
the matched terms or is carried unchanged with its interior.
On the common region and the buffers match all affine scalar
rows and short weak formulas. A long weak interaction may
instead be paid in absolute value by \eqref{ax:weak}. Any
constraints imposed separately on the interior or the exterior
are required to travel with that entire part, with every
crossing constraint included in the matched rows. The two interiors
may have different dimensions. Take $r\ge L$ whenever using
absolute cap clearances at a cut.
\begin{lemma}\label{ax:taper}
For any fixed $n\ge1$, with sufficiently large $P,P_0,p,H$,
the outputs are admissible and
\begin{equation}\label{ax:cost}
 \Phi(X)+\Phi(Y)-\Phi(X')-\Phi(Y')
 \le C\omega A(Q)+C B(Q)+C_n r^{-n-10}.
\end{equation}
\end{lemma}
\begin{proof}
For an internal scalar row with values $x,y$ at the two inputs,
the outputs are $(1-\lambda_i)x+\lambda_i y+e$ and
$\lambda_i x+(1-\lambda_i)y-e$. The product rule gives
\[
 |e|\le C u_iD_i^{-1}\ell_{ij}|w_j|
             +C(|a_i|f_i+|a_j|f_j)=o(1)u_i\ell_{ij}
\]
by \eqref{ax:corr} and the cutoff support. Both convex combinations
have clearance at least $c u_i$ times that in $Y$, so the rows
remain admissible. Convexity gives no energy increase if both outputs
lie between $x$ and $y$. Otherwise $|x-y|\le C|e|/u_i$ and all four
values are within half the clearance of $y$ from $y$. Comparing by
Taylor's formula to the convex combinations costs at most
$C|e|^2/(u_i\ell_{ij}^2)$ by \eqref{ax:curv}. Summing and using
\eqref{ax:corr} gives $CB(Q)+Cr^{d-P}$.

At a crossing the output differs from the appropriate original
value by $O(r^{-p+.04})$. A cap at half the required absolute
margin has derivative at most $Cr^{100+101P_0}$, using $L\le r$.
The tangent derivative there is at most $Cr^{2P_0}$. Take,
for instance, $p>110(1+P_0)+2d+n+30$. The sum over crossing
edges is then $O(r^{-n-10})$.

The mass change is bounded by $C\sum_i|a_i|^2/u_i$ by absorbing
the cross terms against $m_i^2\lambda_i(1-\lambda_i)|w_i|^2$.
For a weak term of diameter at most $r^{1/2}$ inside $Q$, order
the outputs so that the fraction at a chosen site is at most
$1/2$ after possible reversal. This same order makes the
fraction of change $O(u_i)$ everywhere on the patch. Indeed
if the preferred order differs between two sites of the patch,
all $u_i$ there are bounded below by a fixed positive constant.
A change of sign of the adaptive depth makes the deterministic
depth $o(s)$ throughout by the logarithmic path bound and the
diameter assumption. If the adaptive depths are nonpositive,
a fraction at least $1/2$ gives the claim by comparability of
the weights. Positive depths all have fraction above $1/2$.
If the increments change by $z,-z$, the product rule gives
\[
 |z|^2\le C\sum_{ij\text{ on patch}}
 [u_i^2(|D_ew|^2+D_i^{-2}|w_j|^2)+|a_i|^2+|a_j|^2].
\]
The increment of the pair energy is at most
$w_A |z|(|z|+\|Dw\|_{2,A})$ by integrating the derivative difference.
Apply Young's inequality with weights $u_i^{-1},u_i$ and then
\eqref{ax:weak}. Small patches crossing a cut are estimated by
the small change throughout the crossing patch in the appropriate
ordering. Their diameter is less than the constant-depth strip
at the cut, so the change there is $O(r^{-p+.04})$.
Long patches cost $C_H r^{d-H/2}$ by their suprema, so
$H>2(n+10+d)+10$ suffices.
These estimates give the asserted energy bounds.

For clarity we detail the entropy calculation of
\cite[Lemma 12.1]{RD}, since the fraction depends on $Y$.
In $K$-orthonormal coordinates write $P_\lambda$ for multiplication
by $\lambda_i$ and $G$ for the matrix of the squared $K,u$ norm.
Thus $0<G\le I$. We have
\[
 \|(I-2P_\lambda)v\|_K^2\le\|v\|_K^2-c\|v\|_{K,u}^2,
 \qquad \|(I-2P_\lambda)v\|_{K,u}\le C\|v\|_{K,u}.
\]
Indeed $(1-2\lambda_i)^2\le1-cu_i$.
Terms involving $D_e\lambda$ are bounded by a small fraction of
the gain in the gradients and $C\sum u_i^2D_i^{-2}|v_i|^2$,
absorbed by taking $M$ large. The estimates hold with adjusted
constants upon addition of any $F$ satisfying
\begin{equation}\label{ax:small}
 |\langle z,Fv\rangle_K|\le o(1)\|z\|_{K,u}\|v\|_{K,u}.
\end{equation}
The adjoint of such a contraction $S$ satisfies the first bound
as well. Indeed
\[
 \|v\|_K^2-\|S^*v\|_K^2
 =\inf_z(\|v-Sz\|_K^2+\|z\|_K^2-\|Sz\|_K^2)
 \ge c'\|v\|_{K,u}^2
\]
since $\|v\|_{K,u}\le\|v-Sz\|_K+C\|z\|_{K,u}$.

Write $dV=-B\,dX+A\,dY$, where $B=P_\lambda$, $A=B+F$ and
$(Fv)_i=w_i D\lambda_i[v]-a_i D f_i[v]$. Then
\begin{equation}\label{ax:trace}
 \operatorname{tr}(F^*G^{-1}F)\le
 C\sum_i (u_i D_i^{-2} k_i^2 |w_i|^2+|a_i|^2/u_i).
\end{equation}
Indeed $\|G^{-1/2}Fv\|_K\le C(\sum_i|(Fv)_i|^2)^{1/2}$
by weighted Cauchy--Schwarz and bounded degree. Each row of $F$
uses gradients at distance $O(\log r)$ with coefficient sum at
most $C(u_iD_i^{-1}k_i |w_i|+|a_i|)$, and these gradients have
dual $K$ norm at most $Cu_i^{-1/2}$. Sum the squared row norms to
obtain \eqref{ax:trace}. The same estimate before taking the trace,
using overlap $O((1+\log r)^d)$, the site bounds and
\eqref{ax:fraction}, gives \eqref{ax:small}. For finite differences between
good pairs write $\Delta V=P_\lambda\Delta w+F\Delta Y$ with the
first fraction. Each change of fraction is a linear functional
of the increment changes on the two minimizing paths with the
same coefficient bound using $k_i+k'_i$. Indeed one can select
a single increment with largest change and project onto its
direction, using the zero functional if all changes vanish.
The smooth cutoff uses the mean value formula. This gives
\eqref{ax:small} also for these finite differences.

On the monotone graph of optimal transport \cite{Brenier}
each output on $Q$
recovers the input pair there. For if two $X'$ values coincide,
\[
 \Delta X+\Delta Y=(I-2P_\lambda)\Delta w-2F\Delta Y .
\]
By \eqref{ax:small} and $G\le I$,
$\|Fv\|_{K,u}\le\|Fv\|_K\le o(1)\|v\|_{K,u}$. Thus
\[
 \|\Delta X+\Delta Y\|_{K,u}
   \le C\|\Delta w\|_{K,u}+o(1)\|\Delta Y\|_{K,u}.
\]
Since $2\Delta Y=\Delta X+\Delta Y+\Delta w$, this gives
$\|\Delta Y\|_{K,u}\le C\|\Delta w\|_{K,u}$.
Squaring the coincidence identity in $K$, using the contraction
and pairing \eqref{ax:small} with $(I-2P_\lambda)\Delta w$,
gives
\[
 \|\Delta X+\Delta Y\|_K^2\le
 \|\Delta w\|_K^2-(c-o(1))\|\Delta w\|_{K,u}^2 .
\]
Monotonicity gives the reverse inequality without the last
term, so $\Delta w=0$ and both inputs coincide. Coincident
$Y'$ values reverse the right side of the coincidence identity
with the same conclusion.

For the derivative $D$ of the Brenier map set
$T=(D-I)(D+I)^{-1}$, $E=(A-B)/2$ and
$R=(I-A-B)T-2E$. Almost everywhere $D$ is positive definite
and the inverse map has derivative $D^{-1}$ at the image
\cite[Theorem 4.4 and Proposition A.1]{axMcCann}. Factoring the
Jacobians by
\[
 (I-B+AD)(I-T)=I-R,\qquad
 (I-A+BD^{-1})(I+T)=I+R
\]
gives determinant product $\det(I-R^2)/\det(I-T^2)$.
In an orthonormal complex Schur
basis $v_i$ for $R$ put $q_i=\langle v_i,Gv_i\rangle$,
$t_i=|Tv_i|$, $e_i=2|\langle v_i,Ev_i\rangle|$.
The adjoint bound gives
$|\langle v_i,Rv_i\rangle|\le(1-cq_i)t_i+e_i$,
$e_i=o(q_i)$. For $0\le t<1$ and $0\le e\le h/4$, $0<h<1$,
\[
 \log(1-((1-h)t+e)^2)\ge\log(1-t^2)-Ce^2/h .
\]
For $ht\ge e$ use monotonicity, otherwise use $t\le1/4$.
The Schur diagonal entries are the eigenvalues of $R$ and
have modulus less than one. Since $T=T^*$ and $\|T\|<1$,
Hadamard's inequality gives
$\det(I-T^2)\le\prod_i(1-t_i^2)$. The log of the absolute
determinant product is therefore bounded below by
$-C\sum_i e_i^2/q_i\ge-C'\operatorname{tr}(F^*G^{-1}F)$,
using $e_i^2\le q_i\|G^{-1/2}Fv_i\|_K^2$.

The change of variables applies on countably many Lipschitz pieces
of the optimal map and its inverse, using approximate derivatives
and the area formula \cite{contactAFP}, as in
\cite[proof of Lemma 12.1]{RD}.
At ties the active derivatives coincide almost everywhere on the
equality set. Work on an injective Borel set of full input measure.
Each output map has a measurable inverse on its image,
and the outputs have densities by injectivity and
nonvanishing Jacobians. For each input marginal density $q$ on
$Q$ and absolute Jacobian $J$, the integral of $J/q$ against the
input is at most the volume of the bounded output box by the
area formula. Hence $\log^+ J$ is integrable by splitting off
$\log^+q$. Finiteness of the marginal entropy follows from that
of the joint entropy and the second moments, by projection of
relative entropy against a product Gaussian. The
determinant estimate then handles both negative parts. Conditional
on either output array on $Q$ the original arrays there are known.
For each copy $Z=X,Y$ let $I_Z,O_Z$ be the free coordinates
in its interior and exterior, respectively. The two original
copies were sampled independently given the annular arrays.
In an exchange the sum of the two output conditional entropies
therefore equals
\[
 \sum_{Z=X,Y}
  \big(\mathsf h(I_Z\mid Z_Q)+\mathsf h(O_Z\mid Z_Q)\big)
 \ \ge\ \sum_{Z=X,Y}\mathsf h(I_Z,O_Z\mid Z_Q).
\]
Here $\mathsf h$ denotes differential entropy. The inequality
is subadditivity, and without exchange the joint conditional
entropies stay unchanged. This computation uses only the two
marginal Jacobians, even if the interior dimensions differ.
The chain rule, \eqref{ax:trace} and \eqref{ax:corr} yield total
entropy loss at most $CB(Q)+Cr^{d-P}$. This proves the lemma.
\end{proof}

\subsection{Iteration for regular laws}

Partition $Q$ into coordinate rectangles of bounded aspect ratio and
side comparable to $l=r/N$, first splitting the annulus along the
inner face planes. Write $P_l$ for repeating the averages within
each block. Take $r^\eta\le N\le r^{1/3}$ with a fixed $\eta>0$.
If
$r^{-2}\mathbb E(\|P_lX\|_2^2+\|P_lY\|_2^2)\le T_0$, then
\begin{align}
 B(Q)&\le C N^{-2}(1+\log r)^C A(Q)+C(r/s)^2T_0,
 \label{ax:block}\\
 A(Q)&\le(1+o(1)) W_{g,Q}^2(X,Y)+C(r/s)^2T_0 .
 \label{ax:transfer}
\end{align}
For the average part use \eqref{ax:paths} on a containing cube
and $u_iD_i^{-2}\le C/s^2$. For the residual apply block
Poincar\'e on the coordinate steps with constant $Cl^2$ and use
$k_i\le C\log r$ and comparable weights. In the second inequality
start with an optimal coupling for $g$ and use block Poincar\'e
on the extra site term with $l^2/s^2=o(1)$. These are (62)--(63)
of \cite{RD}. In dimension $d$ the regular input contributes
\[
 C r^{-2}r^d l^{2-d}=C N^{d-2}
\]
to $T_0$, even after restriction. If $m_i\ge r^{-1+\kappa}$
throughout the match, the mass term itself gives
$B(Q)\le Cr^{-2\kappa}(1+\log r)^C A(Q)$ and
$A(Q)\le(1+o(1)) W_{g,Q}^2(X,Y)$.

\begin{proposition}\label{ax:regular}
Suppose two regular centered laws agree on the common region
and the stated buffers. They may have different optimizing sources.
Assume both bounds of \eqref{ax:inp} for the block comparison,
using full coordinates on the match. For the rapid estimate at
positive mass below, the first bound and uniform site moments
of every required fixed order suffice.
On a smaller concentric region $Q_*$ leaving a fixed proportional
buffer, there is a coupling with
\[
 \mathbb E\big[|w|_{g,Q_*}^2+r^{-2}\sum_{i\in Q_*}|w_i|^2\big]
 \le CL N^{d-2},
\]
provided $r\ge L^3$ and $L N^{-2}(1+\log r)^C$ is sufficiently
small.
For every $0<\kappa<1/4$ the right side can be replaced by
$C_\kappa r^\kappa$ when $r\ge L^{C_d/\kappa}$.
For identical local scalar and mass rows, identical local weak
functions, and masses at least $r^{-1+\kappa}$ the bound is
$C_{n,\kappa}r^{-n}$ for any fixed $n$, with the latter size
condition. Long weak terms reaching beyond the buffers may
be charged by the corresponding high power of \eqref{ax:weak}.
\end{proposition}
\begin{proof}
Take $J=\lceil(2n+100)\log_2 r\rceil$ nested regions
$Q_0,\ldots,Q_J$ enlarging $Q_*$, with gaps comparable to
$s_j=c r/(j+1)^2$ chosen so the middle plateau of $Q_j$ contains
$Q_{j-1}$. Leave a proportional buffer between $Q_*$ and the cuts
of $Q_0$. When rapid decay is not needed take $n=1$.
For each regular law intersect the good events on all regions
before coupling any marginals. In the bounded-error case take
$P=80$ and for rapid decay take $P>2(n+d+5)$. Use a site moment
of order greater than $25(P+d+5)$ for the cutoff at $r^{.04}$, take
$P_0(1-\rho)>P+d+5$ at the crossings and use a sufficiently
increased power in \eqref{ax:paths}. These bounds hold for
the fixed data and the common list of annuli under comparison.
There is no simultaneous requirement over parameter choices.
Each removed probability and each restricted relative entropy
is $O(r^{-P})$.
Write $A_j=A(Q_j)$ and $B_j=B(Q_j)$.
Use the returning profile with the mean correction, so each
optimizing source pairs to zero with the expected change of field.
The sum of relative entropies of the outputs with respect to the
original laws is at most $C\omega A_j+C B_j+C_n r^{-n-10}$
by \eqref{ax:cost} and the entropy of restriction.
On the plateau $Y'-X=bw+a f(Y)$. Compare $X$ with $Y$ through
$Y'$ and the second unconditioned law, using \eqref{ax:inp} and
\eqref{ax:transfer}. By \eqref{ax:block} this gives
\[
 A_{j-1}\le\tfrac14 A_j+C L(j+1)^4 N^{d-2},
\]
since the coefficient before absorption is at most
$4(1+o(1))b^2+C L(\omega+N^{-2}(1+\log r)^C)$.
For the rapid estimate replace the final error by $C_n L r^{-n-10}$
using the two mass estimates above. The terminal cost is
$O(r^{d+1})$ by the site cutoffs. Iteration proves the bounds
on $Q_*$ since $u=1$ on the plateau. Remove the restrictions by
coupling in total variation and using fourth moments, at cost
$O(r^{d+1-P/2})$. Take $N=\lceil r^{\kappa/(2(d-2))}\rceil$
for the small-power estimate.

For an exterior annulus extending to a common fixed boundary
in a region of diameter $O(r)$, omit the outer transition in
every comparison. Keep the plateau all the way to the pins.
For every incident row use the fraction and weights of its free
endpoint at both ends and include the row in both costs and
in the cutoff product. Pin differences vanish, so these rows
interpolate exactly except for the mean correction. For blocks
cut by a common Dirichlet collar extend the fields by zero
through that collar and beyond, using full rectangles in the
ambient grid. Every additional nonzero gradient of the
extension is then an incident row. The block test in
\eqref{ax:inp} uses only the free sites with denominator the
full volume of the block, hence costs at most the same bound.
Use the inner-cut depth on the whole grid when comparing weights
within such rectangles. The arguments of \eqref{ax:block} and
\eqref{ax:transfer} apply with these conventions. This proves
the analogue of \cite[Proposition 12.2]{RD}.
\end{proof}

\subsection{The exchange with a prescribed exterior}

Take $r\ge L^3$ and $N=\lceil L^{.65}r^\eta\rceil$ with
$0<\eta<1/100$ sufficiently small. Then $N\le r^{1/3}$ for
large $r$, and $L N^{-2}(1+\log r)^C=o(1)$ for every fixed $C$.
Use the nested annuli just constructed with $n=1$. For each inner
and outer cut allow a window of $\lfloor r^{.1}\rfloor$ consecutive
radii, reserving the same buffers for all choices. For each
individual annulus fix its deterministic rectangular partition.

The two interiors are called old and ideal. Either can be joined
to the actual exterior or to a regular exterior. They have the
same annular rules in the four combinations, including identical
affine rows. The matching includes the buffers. Every hard
constraint affected by varying the matched sites is checked by
the local rules there. Singular conditions, marks, pins and
observations kept inside the inner cut travel with that entire
interior. Factors kept exterior depend only on the unchanged
exterior. The only allowed exceptions to this locality are the
smooth terms with the summable tails in \eqref{ax:weak}. Use
one convention for coordinate measure and additive constants
on the four charts, assigning each such constant to its side.
On the ideal choice with regular exterior take
the centered regular law $\mu_*$, its centered log integral $F_*$
and optimizing source $h_*$. No mass is used on the annulus.
The regular exterior can be a Dirichlet box of size $O(r)$ or a
periodic chart of side a sufficiently large multiple of $r$.
For the latter include $a|\bar v_{\rm far}|^2/2$, $a=r^{d-2}$,
in both choices of interior, using an average on a remote region
of positive relative volume. In the zero-average representation
subtract this remote average and add an independent Gaussian
translation of covariance $a^{-1}I$. This changes the integral
by a factor $n_*^{d/2}(2\pi/a)^{d/2}$ for $n_*$ sites,
with log of order $\log r$. It preserves the gradient bound
and the block estimate in \eqref{ax:inp}. The Gaussian term is
unchanged in the comparisons. In the exchange assume
$\|h_*\|_\infty\le Cr^{-100}$. The physical reference has zero
source. We verify the bound for the auxiliary reference below.

\paragraph{Matching the physical and auxiliary frames.}
Use a single set of physical displacement coordinates in an
orthogonal basis $Q_0$, relative to the prescribed affine map
$Q_0 A$. A change of the common origin or orthogonal basis has
absolute Jacobian one. For a contact $b$ the vector and scalar
arguments in these coordinates are
\[
 z_e(v)=Q_e^{\mathsf T}Q_0(t A b+D_ev)-t b,\qquad
 g_e(v)=(b/2)\cdot z_e(v).
\]
For a physical insertion use the winning $Q_0$ on the whole
comparison band and its regular continuation. For an auxiliary
insertion take the anchor for $Q_0$, and prescribe the original
vertex frames throughout the determining patch on all four
charts, continuing them by $Q_0$ on the regular exterior.
The frame mask guarantees $t|Q_i-Q_0|\le Cr^{-1000}$ on that
patch. Thus every nearest row and every regular weak term in
the matched band uses exactly the same frame data in the two
inputs and two outputs of the exchange. The old interior need
not have any positive uniform lower bound on its clearances.

On the changed band $g_e>0$ implies the actual length bound by
projection onto the unit vector $Q_e b/2$. The caps give
$|z_e|\le CL$. On any fixed patch at either join the resulting
physical differences are therefore within $CL/t$ of the
prescribed orthogonal steps. This estimate uses the same
constant frame or the frame mask on a buffered patch and also
holds across each cut. By bounded paths all affected local fits
pass the original threshold since $CL/t=o(\delta)$, with their
recorded orientation. On the fixed auxiliary graph apply
Lemma~\ref{lg:motion} with its original pins and lift convention.
For an ideal filling at the actual physical exterior, the
complete interior extends the retained labeled collar. The
piecewise affine map there has positive oriented simplices and
agrees on the separating surface, so the cut and covering
argument of Section~\ref{lg:section} gives a legal filling.
For the trial with old interior and regular exterior one only
needs the comparison complex of Section~\ref{fr:subchoice}.
It is formed by gluing along the common labeled collar, keeping
the old pins and using the prescribed affine periods outside.
These arguments use no control on the accumulated displacement
over paths of length $r$.

\paragraph{Pressure and tilt of the exact auxiliary reference.}
Let $F_{\rm hom}$ be the centered log integral with the same
affine map, weak formulas and remote Gaussian, but all frames $Q_0$.
Its source vanishes by site translation invariance on the quotient
and the independent Gaussian translation. We claim
\begin{equation}\label{ax:framepressure}
 |F_*-F_{\rm hom}|\le Cr^{d-1000},\qquad
 \|h_*\|_\infty\le C r^{(d-1000)/2}.
\end{equation}
This lets us use two copies of the exact regular law in the
exchange. We never change the tangent wall of a trial sample.

In fact the first bound holds also with a common prescribed mean
$\sigma e$ for any site coordinate vector $e$ and sufficiently small
$|\sigma|$. Write $F_*(\sigma),F_{\rm hom}(\sigma)$ for these optima, i.e., the
infima over tilts $h$ of the log integral minus $\sigma h\cdot e$.
Translate by $\sigma e$ to center the variables. This shifts the incident
offsets by $O(|\sigma|)$, keeping them in the regular box. The
Gaussian contributes the same deterministic quadratic at both
ends, since the centered variables have zero expectation.

Join $Q_0$ to the prescribed frames along shortest arcs. The
vertex and midpoint matrices have speeds at most $Cr^{-1000}/t$.
The metric comparison \eqref{reg:metric} persists by the flat
Korn bound and the small perturbation in gradient norm. On the
support, $|t A b+D_ev|\le 2t+CL$ in the original coordinates,
so the scalar arguments have speeds $O(r^{-1000})$. This holds
also for relative frame inputs in thermal units, allowing fixed
range powers under the summable derivative bounds of the weak
terms. Differentiate the centered log integral along the path.
At fixed volume the wall weights extend smoothly by zero,
increments are bounded, the translation is Gaussian and the
tilt derivative drops out by centering. The expected absolute
tangent force is $\mathbb E|V_\varepsilon'(g_e)|=\lambda_e\le C$
by monotonicity and Proposition~\ref{reg:main}, even if
$\varepsilon\ll r^{-1000}$. Use \eqref{reg:jets} for the caps.
Summing over $O(r^d)$ sites and integrating proves the first
bound uniformly in $a$.

The homogeneous optimum has zero derivative at $\sigma=0$ by the
tilt formula and bounded second derivative by \eqref{reg:hess}.
The shift changes the allowances, cap arguments and shared
weak increments only on incident edges, and the remote quadratic
has bounded diagonal. Using $h_*$ as a trial tilt at prescribed mean $\sigma e$ gives
\[
 F_* - \sigma h_*\cdot e\ \ge\ F_*(\sigma)
 \ \ge\ F_{\rm hom}(0)-C\sigma^2-Cr^{d-1000}.
\]
Taking $\sigma=\pm r^{(d-1000)/2}$ proves the source bound.

\paragraph{Tests on the actual input.}
Subtract one fixed translation and require the following.
\begin{enumerate}
\item The field has $|X_i|\le Cr^{.04}$ throughout the annulus.
\item For every individual partition,
$r^{-2}\|P_lX\|_2^2\le T$.
\item Each window has a cut on which all crossing clearances
are at least $c r^{-P_0}$.
\end{enumerate}
There are polynomially many individual partitions. Specifying the
whole list of successful cuts costs $O((1+\log r)^2)$ in log count.
When the translation is a sample average in a box of polynomial
size, bin it to mesh $r^{-d/2}$. This costs $O(\log r)$ and changes
the second bound to $2T+O(1)$, since a coordinate change of
size $r^{-d/2}$ has squared score $O(r^{-2})$. Translate the
old pins, actual trace and field on a part together, undoing
this translation on the actual output. This is a fixed translation
on each part. Only differences are used in the affected local
energies. Conditions imposed only on the old input need not
be imposed on the ideal output.

\begin{proposition}\label{ax:exchange}
Let $X$ be a trial law with finite entropy and expected energy and
bounded support satisfying the tests on a fixed part. If $Z_{\rm id}$
is the ideal integral at the actual exterior, then $Z_{\rm id}>0$.
There is a trial law $\Pi$ on the old interior with regular exterior
having the original old marginal inside the inner cut of $Q_J$
and the regular marginal beyond the outer cut of $Q_J$, up
to restriction of the regular input to one event of probability
$1-O(r^{-80})$, such that
\begin{equation}\label{ax:final}
 \Phi(X)-\log Z_{\rm id}\le
       \Phi(\Pi)-F_*+C T+C N^{d-2}.
\end{equation}
The constant multiplying $T$ is independent of $\eta,L,r$.
Here $Q_0\subset\cdots\subset Q_J$, so the inner radius
decreases as $j$ increases. The two marginal assertions concern
the regions common to all the choices of $j$. They do not
assert preservation of a joint law across the annulus. The
pins, earlier failure records and observations to be retained
on the old side are inside every allowed inner cut, with buffers
for their determining sets. The pins of the old interior are
fixed throughout. In particular, if $X$ is obtained by
normalizing the old weight
times an additional measurable factor $0\le f\le1$, its log
normalizer is bounded above by $\Phi(X)$.
\end{proposition}
\begin{proof}
Use the argument of \cite[Proposition 12.3]{RD}. The statement
about normalization follows by writing the log normalizer as
$\Phi(X)+\mathbb E_X\log f$. This permits restrictions or
fractional acceptance in a Gibbs integral at fixed exterior,
without a relative entropy estimate on the old law. Any common
retained factors in the ideal denominator must still be kept in
the actual exterior energies of the two charts. For instance the
crossing factor $G$ of Section~\ref{diff:sec} is included once
in each actual energy. Its arguments are beyond the outermost
exchange cut. The feasibility cutoff and the numerical success
restriction are included in $f$. At fixed pins and marks on a
bounded coordinate domain the entropy and energy hypotheses
for this use hold whenever the remaining energy is bounded
below and the normalizer is positive. Indeed $x e^{-x}$ is
bounded for $x\ge0$ and $-f\log f\le1/e$.

Restrict the regular input once for all comparisons, as in
Proposition~\ref{ax:regular}, with $P=80$. Write $Y$ for the
restricted sample. We do not restrict $X$. The entropy of
restriction is $O(r^{-80})$, and each site mean of $Y$ is
$O(r^{-40})$ by Cauchy--Schwarz. Hence $F_*-\Phi(Y)=O(r^{-10})$
including the source pairing. Put $U_0=T+N^{d-2}$ and
$\sigma=C\omega+C N^{-2}(1+\log r)^C$.

For $1\le j\le J$ couple $X,Y$ on $Q_j$, with costs $A_j,B_j$.
Exchange the interiors, obtaining $X'_j,Y'_j$.
The first output is an admissible density at the ideal interior
with the actual exterior, proving positivity. The variational
bound on its entropy minus energy together with
\eqref{ax:cost} and \eqref{ax:block} gives
\begin{equation}\label{ax:first}
 \Phi(X)-\log Z_{\rm id}
 \le\Phi(Y'_j)-F_*+C(j+1)^4 U_0+\sigma A_j .
\end{equation}
Now couple $Y'_j$ optimally on the same $Q_j$ with a second
sample $Z$ of the restricted law of $Y$. Its squared cost
$\widetilde A_j$ is at most $A_j$. Indeed the first coupling is a
competitor since $Y'_j-Y=-P_\lambda w$ and
$\|P_\lambda\|_{K\to K}\le1$ by the contraction of $I-2P_\lambda$.
Apply the returning profile $\gamma$ without mean correction.
The outputs are $\Pi_j=Y'_j+\gamma(Z-Y'_j)$ and
$Z'_j=Z-\gamma(Z-Y'_j)$. The first change preserved at least
half the crossing margins. Both $\Pi_j$ and $Y'_j$ have the
unchanged inner and outer marginals required in the proposition.

For the second change,
\[
 r^{-2}\mathbb E\|P_l Y'_j\|_2^2
 \le C U_0+C N^{-2} B_j .
\]
Indeed on each block replace $\lambda_i$ in $Y-\lambda w$ by a
single value. Coordinate paths inside the block have length
$O(l)$ and the weights are comparable there. The oscillation
is at most $Clu_i/D_i$, so Jensen's inequality and
$u_i^2\le u_i k_i^2$ bound the expected squared residual
summed over blocks by $Cl^2 B_j$. In particular the cost
$\widetilde B_j$ on the second coupling satisfies
\[
 \widetilde B_j\le
 C N^{-2}(1+\log r)^C\widetilde A_j
 +C(j+1)^4(U_0+N^{-2}B_j)
\]
by \eqref{ax:block}. Let $U$ be the maximum of $\Phi$ over these $2J$
trial laws $Y'_j,\Pi_j$, and $D_j'=U-\Phi(Y'_j)\ge0$.
By \eqref{ax:cost},
\[
 \mathcal D(Z'_j\Vert\mu_*)
 \le D'_j+C(j+1)^4 U_0+C\sigma A_j .
\]
Indeed $\Phi(\Pi_j)-\Phi(Y'_j)\le D'_j$, and the source paired
with the change from $Z$ to $Z'_j$ costs at most
$Cr^{d+.04-100}$. Absorb $C(j+1)^4 N^{-2} B_j$ using
\eqref{ax:block} and $j\le C\log r$. On $Q_{j-1}$ both profiles
are constant, so $Y'_j-X=b(Y-X)$ and $Z'_j-Y'_j=b(Z-Y'_j)$
in their respective couplings. The triangle inequality along
$X,Y'_j,Z'_j,\mu_*,Y$ in $W_g$ and \eqref{ax:inp} bound the
squared distance from $X$ to $Y$ there by
$8b^2 A_j+CL(\mathcal D(Z'_j\Vert\mu_*)+r^{-80})$.
Using \eqref{ax:transfer} and $L\sigma=o(1)$ gives
\[
 A_{j-1}\le\tfrac18 A_j+C L\big[D'_j+(j+1)^4 U_0\big].
\]
Put $S=\sum_{j=1}^J 2^{-j}A_j$.
Multiply the recursion by $2^{-j}$ and sum. Its left side is
$(A_0+S-2^{-J}A_J)/2$, and $A_J\le Cr^{d+1}$. Thus
$S\le CL(\sum_{j=1}^J 2^{-j}D'_j+U_0)$.
In the weighted sum of \eqref{ax:first} substitute
$\Phi(Y'_j)=U-D'_j$. The negative deficits absorb the
corresponding cost in $\sigma S$ because $L\sigma=o(1)$.
Divide by $1-2^{-J}$. A maximizing trial gives
\eqref{ax:final}.
\end{proof}

\section{The cost of a failed test}\label{ax:testsec}

Take $L=(\log t)^{1/40}$ and $m_0^a=L^{20}$. With the geometric
radii and level costs of the construction choose the initial
auxiliary radius $\lceil L^{N_0}\rceil$ with $N_0\ge10^4$,
and choose $\eta$ after fixing $N_0$ and the two scale ratios
$B,\tau$. The needed bounds for a radius $r$ and its cost $m$ are
\begin{equation}\label{ax:clocks}
 m\le C r^{.005},\qquad
 N^{24}\log^3(2r)=o(m),\qquad
 N=\lceil L^{.65}r^\eta\rceil .
\end{equation}
Indeed take $\tau<B^{.005}$, then impose $24\eta N_0<1$
and $B^{24\eta}<\tau^{1/2}$.
At the first auxiliary radius the power of $L$ is at most
$15.6+1$ before logarithms. At subsequent levels the ratio to
$m$ decreases geometrically up to logarithmic factors.
The physical procedure inherits the estimate from the auxiliary
level of comparable radius and cost. In particular $N^{22}=o(m)$.

\subsection{Displacements from strains}

On a developed test band $D$ of size $r$, subtract the candidate
affine field and use its constant frame. Write $u$ for the resulting
thermal displacement, $F_Du$ for the skew part of the least squares
affine gradient, and $p_e=b_e\cdot D_eu$ for the reference radial
increment. Use a fixed enlargement $D^+$ for these increments
so that Lemma~\ref{lem:leech-local-korn} applies at all simplices
meeting $D$. Define
\[
 \psi(x)=\min(|x|^2,|x|),\qquad
 E_D=\sum_{e\subset D^+}\psi(p_e),\qquad
 J_D=E_D+r^d\min(1,|F_Du|^2).
\]
Such enlargements are taken inside the clear bands. The projection
onto translations can use any prescribed positive-volume fraction
of $D$, with the same centering for material positions. Write
$\bar u$ for this average and $v=u-\bar u$.

\begin{lemma}\label{ax:kernel}
For a cube, rectangle of bounded aspect ratio, or cubical or round
annulus of fixed proportions, one has
\begin{align}
 \|v\|_\infty&\le C(\sqrt{E_D}+E_D+r|F_Du|),\label{ax:sup}\\
 r^{-2}\|P_l v\|_2^2&\le C(E_D+r^{-2}l^{2-d}E_D^2+r^d|F_Du|^2).
 \label{ax:aver}
\end{align}
\end{lemma}
\begin{proof}
Following \cite[Lemma 18.1]{RD}, the residual
$u_x-\bar u-(F_Du)(x-\bar x)$ has the representation
$\sum_e K(x,e)p_e$ with
$|K(x,e)|\le C(1+\operatorname{dist}(x,e))^{1-d}$.
Here are the details for the present lattice. Interpolate affinely
on a fixed simplicial subdivision of the primitive cubes.
By Lemma~\ref{lem:leech-local-korn} the symmetric gradient on
each simplex is a bounded linear combination of the radial
increments on a fixed neighborhood. On a solid block average
Taylor's formula from $y$ to $x$ against a smooth probability
density $\phi$ supported in an interior ball of comparable radius,
with $|\phi|+r|\nabla\phi|\le Cr^{-d}$. Remove the rigid field
\[
 \int\phi(y)\big[u(y)+\operatorname{skew}\nabla u(y)(x-y)\big]dy .
\]
For the remainder use
$\partial_{jk}u_i=\partial_j E_{ik}+\partial_k E_{ij}
-\partial_i E_{jk}$ for $E=\operatorname{sym}\nabla u$.
At $z=tx+(1-t)y$ integrate by parts in $y$, canceling the
factor $1-t$ in Taylor's remainder. The resulting kernel is bounded by
\[
 Cr^{1-d}\int_0^1 (1-t)^{-d}
                {\bf1}_{\{|x-z|\le Cr(1-t)\}}dt
 \le C |x-z|^{1-d}.
\]
The omitted first-order symmetric term has kernel $O(r^{1-d})$.
Mollifying the interpolant on its collar justifies the calculation
by bounded convergence against these integrable kernels. Integration
over unit simplices gives the discrete estimate. For an annulus
use a bounded number of overlapping face slabs. Differences of
their rigid fields are recovered by projection on the overlaps,
which have volume comparable to $r^d$. The resulting additional
kernel entries are at most
$Cr^{-d}\sum_x(1+\operatorname{dist}(x,e))^{1-d}\le Cr^{1-d}$
by scaling the rigid fit. Finally the stated centering and skew fit
fix every rigid field, with projection entries $O(r^{-d})$,
so subtracting the fit has the same cost.

For a round test band take a fixed finite cover by coordinate
rectangles inside a slightly larger concentric band, all sides
comparable to $r$ and successive overlaps of volume at least $cr^d$.
Such a cover follows by scaling a sufficiently fine fixed grid of
overlapping boxes on the unit band. Use this enlargement in $D^+$
and apply the same projection argument on the overlaps, keeping
the tested set and the fit on $D$.

The rows have bounded Euclidean norm since $d>2$, and row and
column absolute sums are at most $Cr$. An averaged column
$P_l K(\cdot,e)$ has norm at most $Cl^{1-d/2}$, by bounding
the average on blocks within $Cl$ by $Cl^{1-d}$ and summing
squares on the remaining dyadic shells. Split $p_e$ at one.
The small part has squared norm at most $E_D$ and the large part
has absolute sum at most $E_D$. Applying these bounds and adding
back the skew proves both assertions.
\end{proof}

\begin{proposition}\label{ax:witness}
For a fixed small $\epsilon>0$ use the site and block tests above
at thresholds $r^{.04}$ and $T=\epsilon m$. Failures admit a joint
record with the following properties.
\begin{enumerate}
\item A site or block failure costs $o(m)$ in log count and implies
$J_D(\mathbb E u)\ge c\epsilon m$ after any further restriction of
positive mass. A site failure alone implies a lower bound $cr^{.04}$.
\item A failed cut window gives $\lceil m/\log r\rceil$ separated
rows with scalar clearances at most $Cr^{-P_0}$ at log count at most
$C\lceil m/\log r\rceil\log r$ independent of $P_0$.
\end{enumerate}
These claims persist for fixed-factor changes in the tests.
\end{proposition}
\begin{proof}
Record the site, component and sign of a site violation. Its mean
still violates a fixed multiple of the threshold, so \eqref{ax:sup}
gives the assertion since $r|F_Du|\le r^{1-d/2}\sqrt{J_D}$
when $J_D<r^d$. For a block failure, assuming the site bound,
record the partition and all block averages to mesh $r^{-d/2}$.
There are $O(N^d)$ blocks and polynomially many individual
partitions, giving $O((1+N^d)\log r)=o(m)$ in log count by
\eqref{ax:clocks}. The change in $r^{-1}\|P_l v\|_2$ at any
subsequent mean is at most $C/r$. If $J_D$ at this mean is below
$c\epsilon m$, the quadratic term in \eqref{ax:aver} is $o(E_D)$
when $E_D>0$, contradicting the violation for small $c$.
Finally a failed window gives a short row in each of
$\lfloor r^{.1}\rfloor$ layers. Retain a fixed fraction of layers
so the corresponding neighborhoods are disjoint and separated.
This more than supplies the indicated number by \eqref{ax:clocks}.
Specifying locations and scalar rows costs $C\log r$ each.
For a cap include the sign of the face in the record, so
that its absolute thermal clearance is affine with a unit
direction of variation at a free endpoint.
Here the clearance may be measured in the same units as in
the test. In the entropy estimate below always use an absolute
thermal width. Thus a normalized cap interval of size $w$
gives width $Lw$, losing at most $\log r$ per recorded row.
On a successful cut a lower bound in normalized cap units
is also a lower bound in absolute units.
\end{proof}

\subsection{The outer gate and the entropy of short rows}

In the outer gate let $\alpha=\exp(-\rho m)$, with $\rho>0$
fixed. Suppose the candidate affine filling has clearances at least
$a_0>0$ on the shell and throughout the filling, and the feasibility
gate is one if some filling has all clearances at least $4\alpha$.
As in \cite[Lemma 18.3]{RD}, if the outer sample has
$\|v\|_\infty\le r^{.04}$ and clearances at least $16\alpha$,
this gate is one. In fact interpolate from the old positions to
the affine filling translated by $\bar u$ using inward fraction
$\theta$ from zero to one in a fixed proportional width. Take
$\theta+\alpha$ exponential in depth, clipped at its endpoint
values, so
\[
 |D_e\theta|\le C(1+\rho m)r^{-1}
                        (\min_e\theta+\alpha).
\]
The row error from varying the fraction is bounded by
$Cr^{.04}|D_e\theta|=o(1)(\min_e\theta+\alpha)$.
Before the row error the margin is at least
$(1-\min_e\theta)16\alpha+a_0\min_e\theta$, so the actual
margin exceeds $4\alpha$. Start with a fixed strip of fraction
zero to include the crossing rows and finish the transition
inside the clear band. The same thresholds make $G=1$ in
Section~\ref{diff:sec}. Failure of the outer test therefore gives a site
failure or one margin of size at most $16\alpha$.

\begin{lemma}\label{ax:short}
Suppose that the centered pressure comparison retains the losses
of \eqref{reg:tangent} and that $I$ is a separated list of observed
scalar margins $0\le z_i\le w_i<1$ in regular unpinned portions.
Allow the weighted squared changes of cap and weak offsets
as comparison errors, as in \eqref{ab:offset} and
\eqref{ab:width}.
At the same trial means one can deduct
$\sum_{i\in I}\log(1/w_i)-C|I|$ while retaining a fixed fraction
of the strain loss.
\end{lemma}
\begin{proof}
At a free endpoint of each row add an independent uniform
displacement in $[-1,1]$ along the unit direction giving speed
one in that row. Distinct chosen endpoints and their incident stars
are separated so none of the other chosen margins changes.
Use the margins as coordinates together with a linear complement
annihilating the added directions. Conditional on that complement
the old entropy of the margins is at most $\sum_i\log w_i$.
The new one is at least $|I|\log2$ by concavity for mixtures of
translations of the noise. The Jacobian is unchanged. The means
are unchanged as well. Use the full coordinate laws with any
remote Gaussian restored. The chain rule follows by comparison
with a product Gaussian for finite-entropy inputs of finite
second moment. The observations and geometric estimates are
made at the old samples or their means. The translated samples
are trials for the modified centered comparison only.

Raise every touched tangent allowance at the target by a large
fixed constant and use cap widths $5L$ at the reference and
target on touched edges (original widths $L$). The translated
rows are then flat. Bounded quadratic and smooth terms cost at
most $C|I|$ in expectation by independence and the incidence
bounds. For the remote Gaussian the cost per translated site
is at most $Cr^{d-2}/(cr^d)^2$.

The width change costs $Ce^{-cL}|I|$ at the reference, also
in squared norm of the normalized stress difference. This is
\eqref{ab:width}, whose proof uses only \eqref{reg:jets} and
\eqref{reg:hess}. Briefly, integrate the log-width derivatives
$\mathbb E[x C_i'(x)]$ and Taylor-expand the pressure difference
along a small multiple of its normalized gradient. The Hessian
is bounded, and each unscaled step stays in the enlarged box.
Young's inequality absorbs the change of tangent slope against
the quadratic loss on bounded increments. On $(c'_e-A_0)_+$
the subtraction in \eqref{reg:tangent} leaves slope
$\lambda_0/2$, below the reference slope. Adding a fixed amount
to a touched allowance uses $\psi(x+C)\ge c\psi(x)-C'$.
The cap and weak pairings cost their weighted squared changes
and $O(|I|)$ by the same Young bound. This proves the claim,
following \cite[Lemma 18.4]{RD}.
\end{proof}

Use each numerical band with a proportional buffer in the
clear observation, including the enlargement of
Lemma~\ref{ax:kernel}. For the outer gate the numerical
band straddles the cut and includes every crossing argument
of $G$ and every old row used while the fraction varies.
Record all failures before normalizing to trial laws. In
the fixed candidate axes the site component and the centered
block averages used in the records are linear functions of
the placement up to fixed offsets. Their recorded inequalities
or bins persist on taking further restrictions and means.
A later exchange keeps the full relevant old marginal because
the recorded sites and their buffers are inside every inner cut.
Use only short rows with a free endpoint after the additional
pins have been specified. The buffered clear tests avoid the
surviving marked bonds and the permanent pins. For disjoint tested
bands combine Proposition~\ref{ax:witness} with Lemma~\ref{ax:short}.
On a failed cut window the entropy gain before counting is at least
$\lceil m/\log r\rceil((P_0-1)\log r-C)$, allowing for
normalized cap tests. Choose $P_0$ larger than
the fixed coefficient in the log count and then choose the
taper exponent $p$. A single short margin at the outer gate
gains $\rho m-C$ at cost $O(\log r)$. With bounded overlap, color
the short rows by proximity and use the color of maximal total
$\sum\log(1/w_i)$, increasing $P_0$ by a fixed factor. A fixed-radius neighborhood meets only boundedly many enlarged
bands, with boundedly many selected rows per band by separation.
Thus the number of colors is bounded, and this procedure retains
a fixed fraction of the total gain against the count of all records.
If the pressure bound retains a fixed fraction of the sum of
$J_D$ on the tested bands, site and block failures cost at least
$c\epsilon m$ after counting, by \eqref{ax:clocks}. Thus each
failed inner test supplies $c\epsilon m$ and each failed outer
gate supplies $c\rho m$, up to the separate errors of the pressure
comparison. In particular only the entropy of one joint record
has been charged.

\section{Mass on averages}

We compare the centered log integral and its derivatives on a
defective graph with their homogeneous limits. At length $r$ we
penalize an average of the field over distance about $r$. This has
two useful features. The extra quadratic form, together with the
gradient, controls an ordinary mass $r^{-2}I$, so the local comparison
is accurate well beyond distance $r$. Changing one average costs
only $O(r^{-d})$. Thus even near defects the cost on a cube of
side $r^{1+\lambda}$ is at most $O(r^{d\lambda})$. We use the
summation over scales of \cite[Sections 10.6--10.7]{OneWell}
and \cite[Section 16]{RD}, with a finite-range polynomial for
the averages.

\subsection{Graphs and quadratic forms}

Write $D$ for the difference operator on a finite material graph,
possibly with orthogonal edge transports.  The values at pins are zero.  Use
$A=D^*D$ on the free sites.  Assume bounded degree, graph balls of
radius $r\ge1$ containing at most $Cr^d$ vertices, and the scalar inequality
\begin{equation}\label{pm:sob}
 \|f\|_{2d/(d-2)}^2\le C(\|df\|_2^2+n^{-2}\|f\|_2^2).
\end{equation}
Here $n$ is a dyadic upper bound comparable to the side of the
ambient box or torus. We use contact directions $n_b=b/2$ and
base lower allowance two, with independent small changes of the
allowances. On bounded subsets of Euclidean space one can omit
the last term of \eqref{pm:sob} after extension by zero. The flat
massless metric is equivalent to $A$ by
Corollary~\ref{cor:leech-global-korn}.

We specify the geometry used below. The pins in this section are
geometric pins. All variables at the additional marked bonds have
been restored before using a regular estimate. The free vertices
are realized in an ambient box or bounded-shape torus by the
original placement. At the boundary of a graph-distance collar
the pinned simplex condition of Section~\ref{reg:sec} follows by
taking one step toward the deficient set, since all neighbors of the
new vertex lie in the collar. The vertex is still full since
the collar depth is a sufficiently large fixed number. Its star
contains the required simplex, and the whole construction is
within a bounded number of contact steps in the local chart.
Use the same graph enlargement at a fixed boundary. Separation of the sites
and the bounded physical lengths of the edges give the
upper bound on graph balls, with
no assumption on the distance along the graph between nearby
physical sites. The cell complex of Section~\ref{lg:section}
gives \eqref{pm:sob}. Interpolate on the realized simplices with
pinned values zero, average at subdivision vertices and extend
by zero. Use the realized complex from Lemma~\ref{lg:motion},
including the embedding continued through the regular exterior
in a framed comparison, if present. Norm equivalence on each of the finitely many reference
shapes gives the lower bound on the interpolated $L^{2d/(d-2)}$
norm by the site norm. Its gradient norm is bounded by the
contact-step differences since the finitely many interpolation
steps are bounded words of contacts inside the fixed collar.
The continuum Sobolev inequality \cite[Section~5.6]{Evans} gives \eqref{pm:sob}.
If the complex covers the torus and has pins, there is a pinned
vertex belonging to it. Otherwise there is a pinned boundary or
the whole field is zero. In either case the interpolant has a
zero vertex in a full-size simplex, or vanishes on a set of fixed
positive volume in the complement. Applying the mean-zero
Sobolev inequality on the ambient torus and evaluating the
mean-subtracted interpolant on this simplex or set bounds the
absolute mean by $C\|df\|_2$. The same argument on any simplex
gives $\|f\|_\infty\le C\|df\|_2$ for pinned fields. The
diamagnetic inequality $|d|u||\le |Du|$ and the vertex count
therefore imply $A\succeq c n^{-d}I$. On a complete flat torus
we use the ordinary gap $c n^{-2}$ off constants and the point
evaluation bound there.

Let $\mathcal D_0$ consist of the geometric deficiencies and the
free boundary, if present. Add one point on a torus so all scales
are represented. Write $N_b$ for the number of ambient dyadic
cubes of side $b$ meeting a fixed $C b$ neighborhood of
$\mathcal D_0$, and
$\mathcal B_\nu=\sum_{1\le b\le n}b^\nu N_b$ over dyadic $b$.
Changing the fixed constant costs at most a fixed factor, by
covering each original cube by a bounded number of neighbors.
A vertex at distance $R$ from this set, $1\ll R\le c n$,
has a complete flat material neighborhood of radius $c'R$.
Indeed in the original placement the physical ball about it has
no deficiency. By Lemma~\ref{lg:dev} the inverse charts can be
developed on this simply connected ball. To be precise about the
radius, the developed map is a local homeomorphism. Its local
inverses have uniformly bounded Lipschitz constants by the simplex
bounds. Lift each straight segment of length $c'R$ from the
developed center through this local inverse. Such a lift stays
within $R/2$ of the original center for small $c'$, so it
continues to the endpoint by compactness. The lifts vary
continuously by the local homeomorphism property, covering each
fixed lift by finitely many successive inverse neighborhoods.
Their endpoints define one inverse branch on the material ball.
Uniqueness in the local charts makes all steps in its interior
consistent. Shrink by a fixed factor for the pinned collar.
Accordingly all rules of range $o(R)$ rooted in this smaller
ball match the complete homogeneous rules in a common numbering.
We cap distances by a sufficiently small multiple of $n$.

We use Proposition~\ref{reg:main} with extra energy
$\langle u,Mu\rangle/2$, $M\ge0$ of bounded norm. The
covariance is bounded by $C(A+M)^{-1}$ and the transportation
bound in $A+M$ has constant $CL$. These bounds and the
parameter estimates require no locality of $M$. Work on the
free sites of a pinned graph. On a complete torus restrict the
form to the mean-zero space, or use the full space when $M$ is
positive on constants.

For the full-space version on a complete torus let $J$ denote
inclusion of constants and write $u=v+Jz$ with $v$ mean zero.
Completing the square gives the compression to the mean-zero
space of the Schur complement
$M-MJ(J^*MJ)^{-1}J^*M$, between zero and $M$.
Then $z+(J^*MJ)^{-1}J^*Mv$ is an independent centered Gaussian of
precision $J^*MJ$ at the optimizing tilt. The same linear change
splits the metric $A+M$ into the metric for $v$ and the Gaussian
precision for the second coordinate. Gaussian tensorization gives
the full-space Poincar\'e, covariance and transportation estimates.
For changes
of offsets with $M$ fixed, couple this independent Gaussian
identically at both endpoints. The centered parameter response
bound therefore holds also in the full metric. Thus the coordinates
on a matched patch are free in the massive torus comparisons.
On all projected mass
rounds the covariance in site coordinates is bounded by
$C(A+r^{-2}I)^{-1}$ by \eqref{pm:equiv} below, with uniformly
bounded diagonal blocks. Indeed on a complete torus split off the
constant mode of size $O(r^2/n^d)$ and use point evaluation off
constants. On a pinned graph use the point evaluation bound above.
Poincar\'e applied to powers gives all fixed moments.

\subsection{Finite propagation and the energy estimate}

Fix small $\eta>0$, independently of the block exponent in
Section~\ref{ax:sec}. Choose $a>0$ so that $P=I-a A$ has spectrum
in $[0,1]$, with $a$ at most the reciprocal of twice the maximum
degree.  Every block of $P^k$ is bounded in operator norm by the
corresponding entry of the scalar killed lazy walk $P_0^k$.
For dyadic $1<r\le n$ put $k=r^2$ and $b_r=\lceil r^{1+\eta}\rceil$.
Use Carne's expansion in Chebyshev polynomials \cite{pm:Carne}.
If $S_k$ is a sum of independent fair signs and $T_j$ is the
Chebyshev polynomial of the first kind, then
$\mathbb E T_{|S_k|}(P)=P^k$ by the scalar identity
$\mathbb E\cos(\vartheta S_k)=(\cos\vartheta)^k$. Set
\[
 K_r=\mathbb E[T_{|S_k|}(P)\mid |S_k|\le b_r],\qquad K_1=I .
\]
These polynomials equal one at eigenvalue one. Their graph
range is at most $b_r$. Applying Markov's inequality to the
exponential and using $\cosh x\le e^{x^2/2}$ gives
\[
 \|K_r-P^{r^2}\|\le 2\Pr(|S_k|>b_r)\le 4e^{-r^{2\eta}/2}
 \qquad(r>1).
\]
For every fixed $N$ this error is bounded by $C_{N,\eta}r^{-N}$.
In particular each matrix row and each column has sum of block
norms at most $C$, since $K_r-P^{r^2}$ has range at most
$\max(b_r,r^2)$.  Also
\begin{equation}\label{pm:rows}
 \sup_i\sum_j\|(K_r)_{ij}\|^2\le Cr^{-d}.
\end{equation}
Indeed scalar domination bounds the analogous sum for $P^{r^2}$
by $P_0^{2r^2}(i,i)$. Use Nash's heat kernel argument
\cite{pm:Nash}. Interpolate
\eqref{pm:sob} with the $\ell^1$ norm to obtain the Nash inequality
$\|f\|_2^{2+4/d}\le C(\|df\|_2^2+n^{-2}\|f\|_2^2)\|f\|_1^{4/d}$.
For $f_j=P_0^j\delta_i$, $x_j=\|f_j\|_2^2$ it gives
$x_{j+1}\le(1+C n^{-2})x_j-c x_j^{1+2/d}$ since $I-P_0^2\ge I-P_0$.
For $y_j=x_j/(1+C n^{-2})^j$ this gives
$y_{j+1}^{-2/d}\ge y_j^{-2/d}+c'$ as long as $y_{j+1}>0$.
Thus $x_j\le C(1+j)^{-d/2}$ up to time $n^2$, proving
\eqref{pm:rows}.

Use the quadratic mass
\[
 M_r=r^{-2}K_r^*K_r .
\]
For a round changing $r$ to $2r\le n$, one can switch the rows in
any order and make a convex mixture in each row.  Explicitly let
\[
 \langle u,Mu\rangle=
 \sum_i\left((1-\theta_i)r^{-2}|(K_ru)_i|^2+
                 \theta_i(2r)^{-2}|(K_{2r}u)_i|^2\right),
 \qquad 0\le\theta_i\le1 .
\]
Uniformly over these choices,
\begin{equation}\label{pm:equiv}
 c(A+r^{-2}I)\le A+M\le C(A+r^{-2}I).
\end{equation}
The upper bound follows from $\|K_s\|\le1$ for $s=r,2r$.
For $x=\cos\vartheta$ in $[0,1]$,
$|1-T_j(x)|\le C|j|\sqrt{1-x}$.  Since
$\mathbb E[S_k^2\mid |S_k|\le b_r]\le k$, the spectral theorem
gives $\|(I-K_r)u\|_2^2\le Cr^2\|Du\|_2^2$. At site $i$ take
the weighted average with weights $1-\theta_i,\theta_i$ of
$|u_i|^2\le2|(K_su)_i|^2+2|((I-K_s)u)_i|^2$ for $s=r,2r$.
Discard the weights only on the errors and sum. This proves
\eqref{pm:equiv}.
By \eqref{pm:rows}, the covariance bound and \eqref{pm:equiv},
\begin{equation}\label{pm:cost}
 \mathbb E |(K_s u)_i|^2\le C r^{2-d},\qquad s=r,2r.
\end{equation}
The cost in centered pressure of switching any specified set $J$
of rows is consequently at most $C r^{-d}|J|$, by differentiating
in its common interpolation parameter.  Equivalently, use the two
centered optimizers as trials in opposite directions.

\subsection{The comparison with positive mass}

Fix $\lambda>0$ small and $0<\eta<\lambda/3$. In this section
a rapid bound in $R$ means $C_{N,\lambda}L^{C_{N,\lambda}}R^{-N}$
for any prescribed $N$, using sufficiently many range moments.
Suppose two laws agree on a complete ball of radius $R$ with
matching mass profile, and $R\ge C r^{1+\lambda}$. For fixed $\xi>0$ small enough, $b_{2r}\le
C R^{1-\xi}$.  We explain the modification to the annular comparison.
Use the same transport metric as for diagonal mass $1/r$ on the
matched sites. Its transport inequality for the full laws follows
from \eqref{pm:equiv}. Keep the restrictions on the sizes of both
input fields on an additional $2 b_{2r}$ buffer of the cuts.  This
has the same arbitrarily small polynomial error as before by site
moments and polynomial volume growth.

Write $w=Y-X$, $X'=X+V$, $Y'=Y-V$, with
$V_i=\lambda_i w_i-a_i f_i(Y)$ and $0\le f_i\le1$ as in the annular
comparison.  Denote the deterministic weight by $u_i^*$ here to
distinguish it from the field.  We use
\[
 \lambda_i(1-\lambda_i)\ge c u_i^*,\quad
 |\lambda_i-\lambda_j|\le C u_i^*/D_i\quad(i\sim j),\quad
 D_i\ge c R/(1+\log R)^4,
\]
with $u^*,D$ comparable throughout distance $O(b_{2r})$. For a row
$S=(K_s)_{x,\cdot}$ whose determining ball is entirely inside the
comparison region, set $p_j=\|S_j\|$. Then
\[
 SV=\lambda_x Sw+e,\qquad
 |e|^2\le C\sum_j p_j\left[(u_x^*)^2 b_{2r}^2D_x^{-2}|w_j|^2
                                                   +|a_j|^2\right].
\]
This uses paths in the determining ball of length at most $b_{2r}$.
The increase of the two corresponding half-square energies, before
the factor $s^{-2}$, is
\[
 |SV|^2-\langle Sw,SV\rangle
 \le C|e|^2/u_x^*
\]
by completing the square.  After summing, the column bounds show
that the additional cost is at most
\[
 C r^{2\eta}\mathbb E\sum_j u_j^*D_j^{-2}|w_j|^2
          +C r^{-2}\sum_j |a_j|^2/u_j^* .
\]
On rows meeting the cut the changed entries are arbitrarily small
inverse powers of $R$ by choosing the taper exponent large, since
$b_{2r}\ll R/(1+\log R)^4$. Use the input size bounds in the added
buffer.  The sum of these crossing errors is $O_N(R^{-N})$.
The mean correction bound therefore gives the same contraction
as for diagonal mass, with the factor multiplying the optimal
annular cost now bounded by
\[
 C L\left(\omega+ r^{2+2\eta} R^{-2}(1+\log R)^C\right)
\]
in addition to the fixed small plateau error. Here $\omega$ bounds
the weak smooth terms. Since $L\omega=o(1)$, contraction holds
for $R\ge L^{C_\lambda}$ with $C_\lambda$ sufficiently large.
Iterate over $C_N\log R$ nested regions. The terminal cost is
$O(R^{d+1})$ by the restricted sizes or site moments. Take the
number of iterations and the cut exponents large depending on
$d,N$. Thus the coupling on the central quarter has expected cost
in the restricted gradient and diagonal mass metric at most
$C_{N,\lambda} L^{C_{N,\lambda}}R^{-N}$. At smaller $R$ use independent
samples and increase the fixed power of $L$.  All conclusions also
hold on complete matches of fixed comparable shapes. In particular
the difference of expectations in \eqref{pm:cost} for a central row
has the same rapid decay by Cauchy--Schwarz and \eqref{pm:rows},
after increasing $N$.

We need this positive-mass comparison also when the two laws
have the same graph near the comparison set but that graph contains
pins or defects there. In this application the graph itself is
fixed and the two lists of row weights being compared agree within
ambient distance $R$ of that set. The set is contained in an
ambient cube of side $O(R)$.
To justify it take nested neighborhoods of the set in the distance
on the free graph, with gaps $C s_j$, $s_j=cR/(1+j)^2$.
Fix $c$ so small that all the neighborhoods, together with buffers
of $3b_{2r}$ steps, lie inside the ambient match. On each such
neighborhood use only the transition to the outside. Take the
depth to be distance from the complement in the free graph minus
one, truncated at the transition width. For a component with no
complement take the plateau throughout. An edge to a pin uses
the fraction of its free endpoint on both ends, since the pin is
zero. Include its scalar margins in $f_i$ and count the
edge in all internal gradient costs with the weight of that
endpoint. This makes the
interpolation error from the fraction identically zero on such
a row. The length minimum uses internal free paths only.

Specifically, the maximum bound in \eqref{ax:paths} uses matching
extraction and bounded degree, and applies by a union bound over
$O(R^d)$ vertices. No block average or second bound in
\eqref{ax:paths} is used in this comparison. The depth is
one-Lipschitz on free edges, so \eqref{ax:fraction} and the
plateau and derivative conclusions hold unchanged. The overlap in
\eqref{ax:small} is $O((1+\log R)^d)$ by the graph growth bound.
For weak terms take connected determining patches in the free
graph, of radius at most a fixed multiple of their range.
In defining the homogeneous chart pressure omit terms whose
determining patch, enlarged by the fixed factor for connecting
paths, reaches a geometric pin or deficiency. To see that this
choice costs only $C\mathcal B_\nu$, a term of dyadic range
$h$ can be affected only at $C h^d N_h$ roots for $h\le n$.
Use \eqref{ax:weak} with power $d+2$, and $C n^d$ roots for
$h>n$. This convention also allows the corresponding stress
components to be set to zero, with the analogous squared-norm
bound under the incidence estimates below. The regular terms
farther away have connected determining patches by the inverse
branch construction and bounded words of contact steps. A term of shorter
range crossing the boundary then has the small fraction estimate
throughout its changed sites. The proof of Lemma~\ref{ax:taper}
now applies, with the mass estimate above replacing the diagonal
mass calculation. The correction makes each mean change zero.
The triangle inequality of Proposition~\ref{ax:regular} needs
only the estimate with positive mass, namely
$B\le C r^2 R^{-2}(1+\log R)^C A$ and
$A\le(1+o(1))W_g^2$, using the diagonal mass $1/r$ in that
metric. The block Poincar\'e assertion for complete rectangles
is never needed here. This proves the same rapid estimate on
the inner set including all its free vertices. An empty set or
one containing only pins makes no contribution.

\subsection{Pressure at homogeneous parameters}

From here through the end of this section use the flat material
connection and only geometric pins in the counted fixed collars.
On every developed patch all transports are the identity in a
common numbering, although transport around a hole can have
nontrivial holonomy. This assumption gives the common mass rows
on the matched patches. For the physical connection we will
also need \eqref{cn:pressure}.

For each fixed $\nu>0$ the homogeneous centered pressure satisfies
\begin{equation}\label{pm:bulk}
 |F(0)-N_{\rm free}f|\le C_\nu L^{C_\nu}\mathcal B_\nu .
\end{equation}
Here $F(0)$ denotes zero mass and $f$ the complete lattice pressure
per site. For a graph with nontrivial holonomy the homogeneous
data must be covariant under each change of numbering. In the
application these are scalar dilation, zero relative frame
offsets and the equivariant rules. We take derivatives in
arbitrary homogeneous directions only on complete tori in
one numbering. We use the corresponding comparison at mass one, proved in
the subsection on initialization below using only positive mass.
For the low mass rounds interpolate simultaneously in all rows.
At a fixed dyadic $r$ the contribution at site $i$ is
\[
 J_i=\frac12\int_0^1
 \mathbb E_\theta\big[r^{-2}|(K_r u)_i|^2-
                     (2r)^{-2}|(K_{2r}u)_i|^2\big]d\theta.
\]
It is $O(r^{-d})$.  On any sequence of complete tori the local
comparison proves that it has a common limit $j_r$, and
$|J_i-j_r|\le C_N L^{C_N}R^{-N}$ at distance $R>C r^{1+\lambda}$
from the defects.  Summing that bound in dyadic distance layers
over the $O(\log(2+R))$ relevant rounds costs
$C L^C\mathcal B_\nu$ by taking $N>d+1$.
The remaining sites lie in $O(N_b)$ cubes with
$b\asymp r^{1+\lambda}$, clamped at $n$.
Their total error in this round is at most
$C(b/r)^d N_b$.  The sum is $O(\mathcal B_\nu)$ if
$d\lambda<\nu/2$. For all top rounds with $b=n$ use a geometric sum
in $r^{-d}$.  The omitted homogeneous tail beyond $r\asymp n$
costs $O(1)$ on the whole chart.

We justify removal of the last mass $M_r$ at $r\asymp n$.
On a pinned chart put $T=A^{-1/2} M_r A^{-1/2}$. Differentiation
in $sM_r$ and the covariance bound give
\[
 0\le F(0)-F(M_r)\le C\int_0^1\!
   \operatorname{tr}\big(T(I+sT)^{-1}\big)\,ds
   = C\log\det(I+T).
\]
In fact $\operatorname{tr}M_r\le C n^{-2}$ by \eqref{pm:rows}
and the vertex count. Hence $\operatorname{tr}(T(I+T)^{-1})
=\operatorname{tr}(M_r(A+M_r)^{-1})\le C$ by \eqref{pm:equiv}. The largest eigenvalue
of $T$ is at most $Cn^{d-2}$ by the pinned gap.  Eigenvalues at most
one contribute $O(1)$ in the logarithm and there are $O(1)$ others.
The error is thus $O(\log(2+n))$. On an unpinned complete torus
the operator preserves constants. On their orthogonal complement
the same calculation gives bounded error by the stronger gap,
and the removed Gaussian mode contributes $O(\log(2+n))$.
This proves \eqref{pm:bulk} and the pressure limit, since the
error divided by the number of vertices tends to zero on large
complete tori.

\subsection{Matching the flat stresses}

Write $P$ for the regular offsets, using a fixed number of
scalar or vector coordinates per edge for the tangent and cap
arguments. A weak offset can be shared among occurrences or
assigned independently at every occurrence in a rule. Assign each
coordinate to a site of its determining patch. Missing terms carry
zero derivatives at all their arguments. Use weight one for a
tangent allowance, $e^{-c'L}$ for a cap with $c'>0$ sufficiently
small, and $w_A^{1/4}$ for an independent weak argument of a term
bounded by $w_A$ as in \eqref{ax:weak}. Thus a physical increment
is multiplied by its weight to form a normalized increment and the
stress is divided by the weight. Omit identically zero terms.
For weak terms impose the additional hypothesis that the incidence
sums with $w_A^{1/2}$ in place of $w_A$, including the fixed
range powers needed below, are $o(L^{-7})$. This holds for the
regular terms of the passes by \eqref{pass:sum}, since each
term is exponentially small in the cost and has at most
polynomial multiplicity in the radius. Dividing one parameter
derivative by the weight costs at most $w_A^{-1/4}$, and dividing
two costs at most $w_A^{-1/2}$. More explicitly, insert independent
zero random rows for the rescaled weak parameters, composing each
interaction with the inverse rescaling in these arguments alone.
The summed first, mixed and second derivative bounds are then
controlled by the incidence sums of $w_A^{3/4}$ and $w_A^{1/2}$,
including any fixed powers needed for multiplicities. These sums
are smaller than the weak allowance in Proposition~\ref{reg:main}.
For shared shifts take the corresponding diagonal embedding, or
use the sum of their squared weights at a site as squared scale.

Write $\sigma$ for the pressure gradient in these normalized
coordinates and use $|h|$ for the corresponding increment norm.
The cap stresses are $O(e^{-c'L})$, the weak stresses
$O(w_A^{3/4})$ per occurrence and the tangent components bounded
by Proposition~\ref{reg:main}. The normalized Hessian has bounded
operator norm by \eqref{reg:hess}, and the parameter response in
the full quadratic metric is bounded by $C|h|$. To pass from the
normalized stress to the physical force before applying $D^*$,
multiply each component by its weight and the corresponding
bounded row direction, and sum on its edge. This map is bounded
on $\ell^2$ by the incidence sums of squared weights.

We prove, with $\sigma_*$ the infinite homogeneous stress at the
same offsets,
\begin{equation}\label{pm:stress}
 \sum_e|\sigma_e(P;0)-\sigma_{*,e}|^2
       \le C_\nu L^{C_\nu}\mathcal B_\nu .
\end{equation}
This estimate concerns the flat chart with the translation mode
removed when necessary. We compare at positive mass before summing
in scale. This order avoids a mean-zero Sobolev estimate on a
torus with only a few pins. Such an estimate for block averages
relative to the pinned value need not hold.

\paragraph{Local increments at positive mass.}
For the mass $M_r$ let two charts $X,Y$ agree on a complete
neighborhood of radius $R\ge C r^{1+\lambda}$ about an edge $e$.
Use a small increment $h$ of a tangent or cap argument at $e$, bounded by a
fixed small constant in the original units. Keep the offsets and
their perturbed values in the regular box. For any fixed $N$,
\begin{equation}\label{pm:change}
 |F_X(P+h)-F_X(P)-F_Y(P+h)+F_Y(P)|
       \le C_{N,\lambda}L^{C_{N,\lambda}}R^{-N}
\end{equation}
at this mass. We justify the estimate directly. It suffices to
consider $R\ge L^{C_\lambda}$, since the individual first derivative
bounds suffice at smaller radii.

Couple the optimizing laws of $X$ at $P+h$ and $Y$ at $P$ on a
common annulus between radii $c_1 R,c_2 R$ well inside the match.
Reserve proportional buffers on both sides, and restrict both laws
to the simultaneous good events of Lemma~\ref{ax:taper} with a
sufficiently large inverse power of $R$. The positive-mass comparison
just proved supplies a coupling on this annulus with rapidly small
expected gradient plus $r^{-2}$ site cost. This remains true for the
restrictions by total variation coupling and fourth moments.
To obtain one coupling on this whole annulus, start the
nested comparisons with the annulus as inner set and leave a
proportional unused buffer on both sides. The central change
at $e$ stays outside the enlarged annulus. Long weak terms
spanning either buffer cost a rapid error by \eqref{ax:weak}. Use the coupling as competitor in the
exchange metric $K$ of Section~\ref{ax:sec}, with diagonal mass
$1/r$. The extra site term is bounded by $C R^{-2}$ times the
squared site norm. Thus the new optimal cost $A$ is rapidly small
as well.

Exchange the interiors in this new optimal coupling, taking
$a_i=0$. For projected rows meeting the inner cut compare with
the exchanged original values, and at the outer cut keep the
original order. Within $2b_{2r}$ of either cut the errors in
this order are $O(R^{-p+.04})$ for arbitrarily large fixed $p$,
as in the positive-mass comparison. The interior mass rows travel
intact. Thus \eqref{ax:cost}, with the projected mass calculation
above and $B\le C(1+\log R)^C r^2 R^{-2} A$, gives a rapidly
small total entropy and energy error. The outputs have the
energies of $X$ at $P$ and $Y$ at $P+h$, since the changed
argument travels with the interior. For any terms too long for
this assertion use the preceding uniform tail bound.

We check the source terms in this variational comparison.
For tilt $k$ the functional is $\Phi+k\cdot\mathbb E v$. The
input deficit is the relative entropy of restriction. If the
removed probability is $O(R^{-P_1})$, each restricted mean is
$O(R^{-P_1/2})$ by Cauchy--Schwarz. This controls the mean
change in the exchanged interior. On the annulus let $\chi_i$
be the deterministic indicator of the inner transition. Then
$|\lambda_i-\chi_i|\le C u_i^*$ by \eqref{ax:fraction}. Indeed
if the adaptive depth changes sign the original depth has
absolute value $O(\log R)$ and $u_i^*\asymp1$. Consequently
\[
 \sum_{i\in Q}|\mathbb E(\lambda_i w_i)|
 \le C R^{d-P_1/2}
   +C\Big(\sum_{i\in Q}u_i^*\Big)^{1/2}r\sqrt A .
\]
For prescribed power $N$ take $P_1>2(N+d+1)$ and use the
rapid bound on $A$ at a sufficiently large power. This handles
even the small metric weights near the inner cut. Hence the
target tilt, whose entries are uniformly bounded, costs a
rapid error against the change of means.

The change of tilt paired with the original restricted mean
concerns the whole graph.
Integration by parts expresses $k$ as the adjoint of the flat
difference map applied to the physical stresses, up to sign.
Indeed the mass has zero mean force and all other arguments
use differences of free fields, extended by zero at pins.
The same expression holds at the changed offsets. By the
normalized Hessian estimate the difference of physical stresses
has norm at most $C|h|$. Poincar\'e in the full gradient metric
therefore gives, for an input good event $E$,
\[
 |(k_{P+h}-k_P)\cdot\mathbb E[v\mid E]|
 \le C|h|\sqrt{\Pr(E^c)}/\Pr(E).
\]
This controls all errors without a volume factor from the far
exterior. The opposite comparison exchanges the roles of the two
charts. This proves \eqref{pm:change}.

Take $h$ equal to a small fixed multiple of the difference of
the two normalized stresses in the chosen coordinate. The
unscaled step is small by the individual bounds above, since
the normalized cap stresses are at most a constant times their
normalization factor. Taylor's
inequality and \eqref{pm:change} bound the squared stress
difference at the central edge by the same rapid estimate.
This argument avoids differentiating a singular tangent force
in the coupling. For the weak stresses use the coupling of
the original laws on the complete inner ball. For a term of
diameter at most $R^{1/2}$, its rescaled derivative is Lipschitz
in the increments with bound $C w_A^{3/4}$. The resulting
squared errors sum to a rapid bound by the incidence hypothesis.
For longer terms use the suprema and reserve sufficiently many
range powers. This proves the same rapid estimate in squared sum
at a site, even for independent parameters per occurrence.

\paragraph{Changing a mass near an exceptional set.}
We need one consequence for two lists of row weights which agree in
a wide neighborhood of a possibly defective region. On an ambient
cube of side $b\ge C r^{1+\lambda}$ suppose the two lists agree in
a further $C b$ neighborhood on the same graph. Then their stresses
in this cube differ by a rapidly small amount in $b$, in squared
sum. To see this for a single edge take the inner region to be the
free sites at free-graph distance at most $c b$ from its free endpoints
and a band of distances between $c b$ and $2c b$. Take the
neighborhoods of this band of total width less than $c b/4$,
with $c$ sufficiently small for the ambient match. These
neighborhoods have $O(b^d)$ sites by volume growth, and the
mass buffers fit since $b_{2r}=o(b)$. The
change of one parameter at the edge affects forces only in the
inner region, up to rapidly small tails. For the massive coupling
on the band, use the neighborhoods of the band described above,
with an unused buffer on each side. For the exchange itself use
the two distance levels as cuts in the signed depth construction.
A depth changing by at most one along free edges is enough for
\eqref{ax:fraction}. If the band has no sites in a component the
entire affected component can be exchanged directly. At an edge
to a pin use the fraction of the free endpoint as before.
Every projection row is supported on free paths and every mass
row contained inside the inner cut agrees in the two systems.
The only quantities used in the proof of \eqref{pm:change} are
now the same, including the bound $O(b^d)$ on the number of
changed coordinates. This proves the assertion for tangent and cap rows by increasing
the decay exponent before summing over the cube. For weak rows
use the massive coupling on the enlarged cube, including
near defects, and the preceding Lipschitz estimate. Edges between
two fixed sites, if kept, are deterministic.

We also need a bound where the changed rows are close to the edge
being tested. For a change on any set $J$ of rows from $r$ to $2r$,
\begin{equation}\label{pm:rowstress}
                \|\Delta\sigma\|_2^2\le C|J|r^{-d}.
\end{equation}
Indeed the mass derivative is a difference of two matrices
$N=q^{-2}K_q^*{\bf1}_J K_q$ with $q=r,2r$. Uniformly on the
interpolation, $N\preceq C(A+M)$ by \eqref{pm:equiv} and
$\mathbb E\langle u,Nu\rangle\le C|J|r^{-d}$ by \eqref{pm:cost}.
The Wasserstein response bound of Proposition~\ref{reg:main}
applied to a normalized offset increment $h$, followed by
factoring the difference of squares in an optimal coupling,
bounds the change in this expectation by
$C|h|\sqrt{|J|r^{-d}}$. Integrate the pressure derivative in
the mass and take the difference quotient in $h$ to get
\eqref{pm:rowstress} by duality.

\paragraph{Summing the rounds.}
We give the summation also for use in
Section~\ref{sec:leech-connection}. It requires only bounded
squared norm per root, a rapid comparison both on complete
patches and on the same graph with distant mass changes, and
the row change bound \eqref{pm:rowstress}. The last step to
zero mass is estimated separately.

For every fixed mass scale, local comparison gives a limiting
stress on the homogeneous lattice. The argument applies also
to finite tori because the mass makes all local coordinates free.
At scale one the squared discrepancy from this limit is at most
$C_\nu L^{C_\nu}\mathcal B_\nu$, by the rapid bound on complete
regions and the bounded individual stresses near deficiencies.
The homogeneous stress change from $r$ to $2r$ has squared norm
per edge at most $C r^{-d}$ by \eqref{pm:rowstress} on tori
and translation invariance.

For a round put $b\asymp r^{1+\lambda}$, rounded to a dyadic
scale with a sufficiently large constant and clamped at $n$.
Beyond distance $C b$ from deficiencies, compare both endpoints
to their homogeneous limits by \eqref{pm:change}. There are at
most $C R^d N_R$ edges at distance comparable to $R$.
Summing the squared errors with weight $(1+\log r)^2$ costs at most
$C_\nu L^{C_\nu}\mathcal B_\nu$ by taking the decay exponent large.
Within distance $C b$, cover by $C N_b$ cubes of side $b$.
For each cube change just the rows in a large fixed enlargement,
then use the preceding comparison for changes outside that
enlargement. The cost in squared norm on that cube is at most
$C b^d/r^d$ by \eqref{pm:rowstress}, plus a rapid error. This
also bounds the homogeneous contribution. If $b=n$ change all
the rows at once. Taking $d\lambda<\nu/4$, the sum of these
bounds times $(1+\log r)^2$ is at most
$C_\nu L^{C_\nu}\mathcal B_\nu$. Indeed for unclamped scales
$(1+\log r)^2(b/r)^d\le C_\nu b^\nu$ and each $b$ occurs
boundedly often. For clamped scales sum the geometric series in
$r^{-d}$ starting at $r\asymp n^{1/(1+\lambda)}$.
The inverse weights are summable on dyadic $r$, giving the
required bound on the squared norm of the accumulated error.
The homogeneous tail beyond $r=n$ costs $O(1)$ in squared norm
over the chart by the per-edge bound.

Finally let $N=M_n$ at the last dyadic scale. At mass $lN$,
$0<l\le1$, use $N\preceq l^{-1}(A+lN)$ in the same difference
of squares argument. Diagonalization as for the last pressure
cost gives the uniform deterministic bound
\[
 \mathbb E_l\langle u,Nu\rangle
  \le C\operatorname{tr}(N(A+lN)^{-1})=:H(l),
 \qquad \int_0^1 H(l)\,dl\le C\log(2+n).
\]
Use only the orthogonal complement of constants on a complete
torus, since the last Gaussian has parameter-independent
normalizer and the polynomial preserves constants. On
$[n^{-2d},1]$ integrate $C\sqrt{H(l)/l}$ using Cauchy--Schwarz
to bound the stress difference by $C\log(2+n)$ in norm. On the
remaining interval use $N\preceq C n^d A$ and $H(l)\le C n^d$
to get a bounded contribution. This proves \eqref{pm:stress}.
On complete tori the limiting stress just obtained agrees with
the derivative of the limiting pressure in each homogeneous
direction by applying the normalized Hessian bound per site and taking
difference quotients after pressure convergence in a neighborhood.
All arguments also apply to the finitely many independent
translated weak interactions, with the indicated norm bounds.

One can restore any of the weak terms omitted close to geometric
pins provided they obey the same incidence and regularity bounds.
Their total supremum norm is at most $C\mathcal B_\nu$ by the
dyadic estimate following \eqref{pm:cost}. Hence the pressure
changes by at most this amount uniformly in the offsets, keeping
dummy coordinates for omitted arguments. The normalized stress
changes by at most $C\sqrt{\mathcal B_\nu}$ in norm. Indeed
Taylor-expand the difference of the two pressures along a small
fixed multiple of its normalized gradient, applying the uniform
Hessian bound to both. This step stays in the enlarged local box
by the individual tangent and cap bounds. There is no restriction
on weak parameters in their smooth extension. Thus the convention
of dropping these terms in the positive-mass couplings entails no
additional hypothesis on connectivity at pins for the final
pressure or stress estimate.

\subsection{Initialization at mass one}

We adapt \cite[Sections 13 and 16]{RD} to the rounded wall
\eqref{reg:wall}. Let $m\ge1$ and take the mass $m^2 I$.
In variables $v=mu$ the Hessian is bounded below by $I/2$ since
the mass absorbs the negative part of the weak terms. At any tilt
linear forms therefore have centered Gaussian tails in the $v$
coordinates by integrating the Brascamp--Lieb variance
bound \cite{BL} along a line of tilts. The transport calculation
of \eqref{reg:ot} in site coordinates retains a fixed multiple of
the squared distance and all wall remainders, since the mass
and weak terms together have Hessian at least $I/2$. On a
complete torus split off the independent Gaussian translation.

At the centering tilt and its shifts by $\pm c_1$ in any one
$v$ coordinate, the mean of any other $v$ coordinate changes
by at most $2c_1$ by the same variance bound. For small fixed
$c_1$, every mean slack stays bounded below by a positive
constant. The conditioning argument for \eqref{reg:jets} on
$s_e\ge b\ge\varepsilon$ thus gives
$\mathbb E[-V'(s_e)]\le C$ at all these tilts. Likewise the
cap derivative moments are $O_k(e^{-c_k m^2 L^2})$, using
the Gaussian bound for leaving the flat part and the transport
bound for the tail of the cap value. Returning to the centering
tilt and using the bounded exponential moments of $\pm c_1 v_{i,l}$
gives $\mathbb E[(1+|v_i|)(-V'(s_e))]\le C$. No further
smallness of the contact force is needed. Its coefficient
in the derivative in $v_i$ already contains $1/m$.
Integrating by parts against $v_i$ kills the tilt term by
centering and gives
\[
 \left|\mathbb E|v_i|^2-d\right|\le C/m .
\]
This uses the uniform bound on the weak force per site and
the fixed number of incident caps and contacts.

The massive comparison on common patches holds in the $v$
variables with constants uniform for $m\ge1$. To check the
only new condition, keep the actual slack $s_e=c_e+B_e v/m$
and use length $\min(1,s_e^2)$ for the lower wall. Its
Lipschitz and curvature estimates are uniform by \eqref{reg:wall}.
For a matching of $k$ rows, intervals of length $h$ cost at most
$(Cmh)^k$. Indeed translate one endpoint per edge in $v$ variables
by independent uniform scalars on $[-1,1]$, with unit derivative in
the selected scaled slacks $ms_e$. Increase all touched allowances
by $C/m$ and move both halves of the upper caps outward by $C/m$,
so the translated wall weights are at least their old values.
At the original tilt the enlarged integral costs at most $e^{Ck}$
by Pr\'ekopa's theorem \cite{lin:prekopa} and the original
slope bounds. Here the cap is split into its convex positive and
negative half profiles, each zero on the opposite half, with
an independent outward shift. This makes the enlarged integrand
jointly log-concave in $v$ and the shifts since, apart from the
shifted convex walls the mass absorbs the negative Hessian.
The matching uses one free endpoint per row with disjoint
supports, so the translations have squared norm $O(k)$.
The average mass and weak cost of the translations is
$O(k)$ by Taylor's inequality and centeredness of the
independent translation scalars. Their linear tilt cost
averages to zero as well. Jensen's inequality thus bounds the
original restricted integral by $e^{Ck}$ times the averaged
translated enlarged integral with the translated restrictions.
In this integral the inverse scalars are confined to intervals of length
$mh$. This proves the claim. For slacks in a fixed neighborhood
of zero the Gaussian bound applied to their sum gives also
$C^k\exp(-c m^2 k)$, since the $v$-gradient of the sum
has squared norm at most $2k/m^2$. The geometric mean gives
$(C\sqrt h)^k$ uniformly. This suffices for the short paths and
the cut margins. In the massive comparison all other estimates
use the scaled quadratic mass one, bounded derivatives of the
linear arguments, the usual cap margins and the scaled site
moments. There is no need for $R\ge L$ here. Use the
\emph{fractional} clearance $1-|z|/L$ for each cap, with
threshold $R^{-P_0}$ at a cut. The derivative on half this
margin is at most $C L^{-1}R^{(P_*+1)P_0}$ in its argument.
The simultaneous cap tail follows by keeping the convex cap
remainders in the transport bound, just as in
\eqref{ax:paths}. On the source side every cap is flat with
probability at least $1/2$, uniformly by the Gaussian tails.
The transport constant in the scaled gradient and site metric
is bounded independently of $L$ by the mass bound and bounded
degree. Hence the iteration of Proposition~\ref{ax:regular}
applies for $R$ above an absolute constant, giving local error
$C_N R^{-N}$ in $\mathbb E|v_i|^2$, uniformly in $m,L$.

Subtract the pressure of the independent Gaussian with precision
$m^2 I$. Differentiating in $\log m$ gives a contribution
$d-\mathbb E|v_i|^2$ per free site. Thus the increment from
$m$ to $2m$ is $O(m^{-1})$ per site. The discrepancy
from the homogeneous increment at distance $R$ from deficiencies
is at most $C_N m^{-1/2} R^{-N}$ by geometric interpolation with
the common-patch comparison. Sum over the distance layers and
the masses. At infinite mass the Gaussian-normalized pressure
tends to minus the energy at zero at each fixed graph. This
follows by scaling $v=mu$, using the untilted integral as an
upper bound and the independent Gaussian conditioned on a large
symmetric product of balls in $v$ as a centered lower trial.
The missing terms in the energy at zero cost at most
$C\mathcal B_\nu$ by the range moments. This gives the claimed
initialization.

\section{Comparison of the free energy in different local frames}
\label{sec:leech-connection}

Differentiating the energy in a frame angle pairs a contact
force with an undifferenced site displacement. Directly summing these terms
could give an error proportional to the sum of the angles.
We need a sum of \emph{squared} angles. At zero rotation the
linear coefficient vanishes by symmetry on the homogeneous
lattice. We estimate its discrepancy on a defective graph by
the same mass comparisons as for the flat stresses. For the
second derivative we use the projected covariance argument of
\cite[Proposition 10.3, (43), Lemma 11.4 and (64)--(65)]{OneWell}.
We keep the loss $\varepsilon^{-4}$ from the rounded contact
force explicit, since $\varepsilon=t^{-1/4}$ tends to zero.

\subsection{Frames and operators}

Work on a graph with geometric pins as in
Corollary~\ref{cor:leech-global-korn}. We use the geometry and notation
of \eqref{pm:sob}, with $D=D_0$ the flat vector differences. On a
chart write the physical fluctuation at $i$ as $Q_i u_i$ with $Q_i$
orthogonal. Changes of material chart act on the right of $Q_i$ by
the inverse change of frame. In a common chart at $e=ij$ define
\[
 G_e=\tfrac12\log(Q_i^{\mathsf T}Q_j),\qquad
 Q_e=Q_i\exp G_e=Q_j\exp(-G_e).
\]
The relative rotations are close enough to the identity to use the
small skew logarithm. We take $G_{ji}=-G_{ij}$. At $0\le s\le1$
the vector difference in the edge frame and its contact row are
\[
 (D_su)_e=\exp(sG_e)u_j-\exp(-sG_e)u_i,
 \qquad (B_su)_e=n_{b_e}\cdot(D_su)_e ,
\]
with $b_e=j-i$ in material coordinates, $n_b=b/2$ and the
reference lower allowance two. At $s=1$ the vector
difference equals $Q_e^{\mathsf T}(Q_j u_j-Q_i u_i)$. Use the independent edge arguments of
Section~\ref{diff:sec} for the weak terms. Each random argument
is the indicated edge difference, taken in the common local
numbering. In particular, an additional rotation depending on the
physical placement of a different site is not applied to that
random argument. Explicit frame parameters of a rule and all
deterministic shifts are held fixed in this calculation. Their
changes are estimated as changes in the offsets. For homogeneous
data use an extension covariant under inversion. The deterministic
map defining a weak term may involve paths, but its random
arguments are the listed increments only.

Define
\[
 a_i^2=\sum_{e\ni i}|G_e|^2,\qquad
 S=\operatorname{diag}(a_i I_d),\qquad
 g^2=\sum_e |G_e|^2 .
\]
Here $e$ in a sum denotes an undirected edge. During interpolation
include the energy $\|Su\|^2/2$. By
Remark~\ref{rem:leech-perturbed-korn},
\begin{equation}\label{cn:metric}
 K=D_0^*D_0+S^2\asymp B_s^*B_s+S^2
                  \asymp D_s^*D_s+S^2 .
\end{equation}
Thus comparison of the intermediate metrics requires no condition
on products of the interpolating rotations around loops. At $s=1$
without stabilization we require the ordinary Korn inequality in
the physical chart,
$\|D_1v\|_2\le C\|B_1 v\|_2$. We record its justification below.
Every free component is joined to a geometric pin, since otherwise
the field equal to one on the component would contradict the
scalar point evaluation bound after \eqref{pm:sob}. Thus $D_s$
is injective throughout since zero values propagate over edges.
To apply Proposition~\ref{reg:main}, factor $D_s$ at edge $e$ as
$\exp(-sG_e)(\exp(2sG_e)u_j-u_i)$. The first orthogonal factor
rotates the rows, changing the tangent normal by $O(|G_e|)$ and
leaving the cap frames orthonormal. It can be incorporated in
the arguments of the weak terms with the same derivative bounds.

Write $F_s(P;M)$ for the centered log integral with an extra quadratic
form $\langle u,Mu\rangle/2$. The stabilization is included in $M$
when used. The data $P$ are the independent regular contact offsets,
cap offsets and weak parameters. Write $\sigma_s(P;M)=\nabla_P F_s(P;M)$.
Use the parameter norms in the centered estimates
\eqref{reg:hess}. In particular, the response of the optimizing
law to a parameter velocity $h$ in the quadratic transportation
metric $D_s^*D_s+M$ is bounded by $C\|h\|_2$. Use the range
moments and normalized offsets from \eqref{pm:stress}, including
the $w_A^{1/4}$ scale for each independent weak parameter of a
term with $C^2$ bound $w_A$. For
cap offsets the normalized first and second derivative moments
used below are bounded, since the unnormalized derivatives have
exponentially small moments in $L$. In the statements at homogeneous
data a term can be omitted within a constant times its range of
a deficiency. Denote these data by $P_*$ and assume that the rule
on the full lattice is invariant under material inversion composed
with physical inversion.

\begin{proposition}\label{prop:leech-connection}
Use the preceding hypotheses on the data and the pinned chart
with the geometric realization specified below. Assume
$\max_e |G_e|\,L=o(1)$ so that all intermediate laws are
within the rotation tolerance of Proposition~\ref{reg:main}.
For every $\nu>0$,
\begin{align}
 |F_1(P_*;0)-F_0(P_*;0)|&
   \le C\varepsilon^{-4}g^2+
              C_\nu L^{C_\nu}\mathcal B_\nu,\label{cn:pressure}\\
 \|\sigma_1(P_*;0)-\sigma_0(P_*;0)\|_2&
   \le C\varepsilon^{-2}g.\label{cn:stress}
\end{align}
In particular if $g^2\le C\delta E/t$ and $\delta=o(1)$,
both the angular error in \eqref{cn:pressure} and the square of
\eqref{cn:stress} are $o(E)$. The estimate also applies with
$\varepsilon=t^{-p}$ for $0<p\le 1/4$.
\end{proposition}

\paragraph{Korn at the physical endpoint.}
Assume a realization $Y$ in the given lifts on the whole
complex around the free vertices, such that
\[
 Y_j-Y_i=Q_e b_e+O(\delta)
\]
on all edges of the neighborhood, and the relative rotations are
$O(\delta)$. The open images of the simplices around free vertices are
pairwise disjoint, the outer collar is pinned and the
displacement interpolant extends by zero. Only fixed neighborhoods enter the local derivative
bounds, with the collar chosen after their radii. In the
application one can take $Y=Z$ from Section~\ref{fr:subchoice} because
its images have multiplicity one by the signed face argument,
and its local fit has the stated errors because the prescribed
frames are the polar factors of the star fits. Use the same subdivision of the Voronoi cells as in
Section~\ref{sec:localvol}. Its vertices are affine combinations
of nearby sites with fixed bounded coefficients. For the
displacement $w_i=Q_i u_i$ use these same combinations. In
particular the interpolants recover the original nodal values
at the centers of the cells. There are finitely many
reference shapes and all simplices are nondegenerate. The graph
of the contact steps generates the lattice, so each edge of a
simplex can be read along paths of bounded length.

On a fixed patch, freeze the frame at one vertex, applying its
inverse to positions and vectors. Each scalar flat contact of
the rotated field differs from $B_1u$ by at most $C\delta$
times the corresponding vector increment norm. By
Lemma~\ref{lem:leech-local-korn}, the derivative on each reference
simplex differs from a single skew matrix $A$ in the frozen coordinates by at most
$C\max(|B_1u|+\delta|D_1u|)$ on a fixed larger patch. Indeed each
of the differences entering the affine interpolation may be
replaced by the same linear function of its reference step, up
to the error in that lemma. The change of variables from the
reference to the realized simplex has derivative $I+O(\delta)$
in these coordinates. Consequently
\[
 \|\operatorname{sym}\nabla w\|_{L^2}^2
     \le C(\|B_1u\|_2^2+\delta^2\|D_1u\|_2^2).
\]
Conversely the sum of squared contact differences is bounded by
$C\|\nabla w\|_{L^2}^2$ using fixed paths in the subdivision and
bounded overlap. Whole-space or periodic Korn follows by integrating
the cross term as in Corollary~\ref{cor:leech-global-korn}, first for
smooth functions and then by approximation. Absorbing $C\delta^2$
proves the assertion. The same interpolation verifies scalar
Sobolev in \eqref{pm:sob} by the ordinary continuum inequality
and equivalence of norms on the finite list of simplices.

\subsection{Controlling the rotations by a projected variance}

For $M=S^2$, let $U_s$ be the energy including the mass and
$\mathbb E_s$ the expectation at its centered optimizer. We use
the centered Poincar\'e estimate
\[
 \operatorname{Var}_s f\le C\mathbb E_s\|K^{-1/2}\nabla f\|^2.
\]
The same argument below applies with the flat gradient and any
of the masses in \eqref{pm:equiv}, using the corresponding $K$.
We will also use it when $s=0,1$ and $M=l S^2$,
$0\le l\le1$, with $K=D_s^*D_s+M$.
In the notation of Proposition~\ref{reg:main}, on the stabilized
path take $S_{\rm reg}=S$, $M_{\rm reg}=0$. At an endpoint
with mass $l S^2$ take $S_{\rm reg}=0$, $M_{\rm reg}=l S^2$,
using the Korn bound at that endpoint. The stabilization
inside the path is part of the metric comparison
\eqref{reg:metric}.
The diagonal blocks of $K^{-1}$ are uniformly bounded. On
pinned graphs this is immediate from
$|d|u||\le |D_su|$, scalar point evaluation following
\eqref{pm:sob} and the metric comparisons above. For the
averaging masses on complete tori use \eqref{pm:equiv} and
the bound on the constant mode. Thus Poincar\'e applied to
powers gives bounded site moments of every fixed order.

Let $f_j$ be scalar functions of the increments $q=D_su$ on
sets $A_j$ of diameter $O(b_j)$, with
$|A_j|\le C(1+b_j)^d$, such that
\[
 \|f_j\|_{L^4}+\|\nabla_q f_j\|_{L^4}\le C w_j,\qquad
 \sup_e\sum_{j:e\in A_j}(1+b_j)^{d+1} w_j^2\le C.
\]
A power higher than $d+1$ can be imposed on long interactions.
For $i(j)$ in the support and a coordinate $l(j)$, write
$T_j=f_j(q)u_{i(j),l(j)}$. Then
\begin{equation}\label{cn:variance}
 \operatorname{Var}\left(\sum_j c_j f_j\right)
 + \operatorname{Var}^{\perp}\left(\sum_j c_j T_j\right)
       \le C\sum_j |c_j|^2 ,
\end{equation}
where $\perp$ means projection off affine functions of all free
site variables. Indeed $D_s K^{-1}D_s^*\preceq CI$. For the first
variance use Poincar\'e and bound the $L^2$ norm of the derivative
at an edge by $C\sum_{j:e\in A_j}|c_j|w_j$. Cauchy--Schwarz
with weights $(1+b_j)^{d+1}$ and summation over edges proves
the claim. In the second variance subtract $\mathbb E f_j$ before
multiplication by the site variable, which changes only the affine
projection. The part differentiating $f_j$ is bounded in the same
way by H\"older's inequality and site fourth moments. The other part is
$N(f-\mathbb E f)$, where column $j$ of $N$ is $c_j$ times a site
coordinate vector. The first bound gives
$\operatorname{Cov}(f)\preceq CI$. Hence
\[
 \mathbb E\|K^{-1/2}N(f-\mathbb E f)\|^2
 \le C\operatorname{tr}(N^*K^{-1}N)\le C'\sum_j|c_j|^2
\]
by the diagonal estimate alone, even when several columns use
the same site. This also proves
\eqref{cn:variance} for finite sums of tests per edge direction.
Split each sum into terms divided by the square roots of positive
weights adding to at most one, and put those square roots into
the coefficients.

Hold $S$ fixed and replace each $sG_e$ in the formula for
$D_s$ by an independent skew variable $H_e$. In a fixed
orthonormal skew basis denote by $T_e$ the gradient of the
energy in $H_e$ at $H_e=sG_e$, multiplied by $\varepsilon^2$.
There are a fixed number of components per edge. Thus along
the path $sG$ we have
$\partial_sU_s=\varepsilon^{-2}\sum_e G_e\cdot T_e$.
These are tests of the preceding type. Differentiating
$\exp(\pm H_e)$ once or twice in a unit direction gives bounded
matrices. A derivative of the vector difference therefore gives
a linear combination of its two endpoint variables with bounded
coefficients. The contact force contains
$V'(c_e+(B_su)_e)$, where $V(z)=-\log\phi(z/\varepsilon)$.
By \eqref{reg:jets}, for each fixed $k$,
\[
 \|V'\|_{L^k}\le C_k\varepsilon^{-1},\qquad
 \|V''\|_{L^k}\le C_k\varepsilon^{-2}.
\]
The bounds for caps are smaller. These estimates hold also for
suprema along line segments between two input arguments with the
same potential. Indeed the potential on the segment is bounded by
the larger endpoint value by convexity, and the derivative bounds
by powers of one plus this value apply. For the cap keep the
exponentially small factor as well, since the derivative vanishes if
both endpoints lie in the flat interval. The complementary event
has probability $O(e^{-cL})$ by the individual increment tails
from Poincar\'e and the cap offsets $|q_i|\le L/8$.
Use H\"older's inequality and the exponential tail of cap
potentials on this event. Choose $c'$ in the cap normalization
smaller than the resulting exponent for the finite list of fixed
moments used in the mixed derivatives. For smooth weak terms, split
the derivative into occurrences of the edge using weights
proportional to the $C^2$ bounds $w_A$. More explicitly, choose
weights $w_A/C_0$ for a sufficiently large fixed $C_0$ so that
their sum at any edge is at most one. After division by their
square roots, $f_j$ and its derivative cost $O(\sqrt{w_A})$
up to fixed powers of the range. The total incidence of these
squares, including the number of arguments per term and the
power in \eqref{cn:variance}, is bounded by the assumed
summability. In particular all the normalized tests have
bounded fixed moments and the indicated derivative moments.

Consequently, with $P$ fixed,
\begin{equation}\label{cn:direct}
 \operatorname{Var}^{\perp}_s(\partial_sU_s)
       \le C\varepsilon^{-4}g^2,\qquad
 \mathbb E_s|\partial_s^2U_s|\le C\varepsilon^{-2}g^2.
\end{equation}
For the second estimate, the first and second derivatives of
the list of random arguments in a term are bounded in every fixed
$L^k$ by $C_k g_j$ and $C_k g_j^2$, where $g_j$ sums $|G_e|$
over the argument edges with multiplicity. Use the chain rule,
the displayed force bounds and Cauchy--Schwarz on each list. The resulting sum
of $g_j^2$ with the interaction weights is at most $Cg^2$ by
bounded incidence at fixed range and summability at large ranges.
At fixed graph one may differentiate the integral twice. The
Boltzmann factors for the cap and the contact extend by zero
with two continuous derivatives. The mass and the caps bound
the integrals locally uniformly in the parameters by a Gaussian
times a polynomial, using \eqref{cn:metric} and the pinning.
The centering equations have invertible derivative in the tilts,
given by the positive covariance matrix on the free coordinates.
Differentiation now gives
\[
 \partial_s^2 F_s(P;S^2)
   =\operatorname{Var}_s^\perp(\partial_s U_s)
                          -\mathbb E_s \partial_s^2 U_s .
\]
The affine projection here accounts for the changing tilt. In
particular the Taylor error at $s=0$ is at most
$C\varepsilon^{-4}g^2$.

\subsection{The linear term at zero rotation}

We show that in the flat, unstabilized law at $P_*$,
\begin{equation}\label{cn:flat}
            \sum_e|\mathbb E_{0,0} T_e|^2
                    \le C_\nu L^{C_\nu}\mathcal B_\nu ,
\end{equation}
where the second subscript denotes the mass.
On the homogeneous lattice each of these expectations vanishes
by inversion through the midpoint of its edge. Indeed inversion
reverses the orientation and conjugation by $-I$ leaves a skew
matrix unchanged, so that the parameter on the oriented edge
changes sign. For example, the contact derivative involves
$G_e(u_j+u_i)$ whereas the contact argument involves $u_j-u_i$.
The same statement for the whole derivative follows by applying
the inversion to the entire energy, including the independent
edge extension. This argument holds on a complete periodic
lattice with any
homogeneous mass $M_r$ of \eqref{pm:equiv}. It also holds on the
homogeneous interpolation from $M_r$ to $M_{2r}$.

Apply the summation of \eqref{pm:stress} to
$(\mathbb E T_e)_e$. Its homogeneous limit at every mass $M_r$
is zero. We verify the required comparisons, in particular for the
undifferenced factor in $T_e$.

First consider matching laws at positive mass. The coupling
following \eqref{pm:cost} has rapid error in squared gradients
and squared site norms divided by $r^2$ on the inner region,
for $R\ge C r^{1+\lambda}$. This holds both on complete matches
and on a fixed defective graph when distant mass rows change.
For a term $f(q)u_i$ of range at most $R^{1/2}$, split its
difference into a site change times one endpoint force, and a
force change times the other site value. Cauchy--Schwarz, the
segment derivative bounds after \eqref{cn:variance} and site
fourth moments give a rapid bound on the expectation. The
factor $r$ and any fixed power of $R$ from the support are
absorbed by increasing the decay exponent. Use the summable
range moments for the remaining terms. This proves the local
comparison in both settings.

For the change of a set $J$ of mass rows, each of the two
quadratic terms in the energy derivative has matrix
$N=q^{-2}K_q^*\mathbf1_J K_q$ with $q=r,2r$. At every intermediate
mass $M$, write $K=D_0^*D_0+M$. Then $N\preceq CK$ by
\eqref{pm:equiv}, and Poincar\'e gives
\[
 \operatorname{Var}\langle u,Nu\rangle
 \le C\mathbb E\langle u,NK^{-1}Nu\rangle
 \le C\mathbb E\langle u,Nu\rangle\le C|J|r^{-d}
\]
by \eqref{pm:cost}. The derivative of an expectation is minus
its covariance with the energy derivative after projection
off affine functions, by differentiation of the mean equations.
Now \eqref{cn:variance} and duality give the bound
\eqref{pm:rowstress} for $\mathbb E T$. Thus the same dyadic
cover, localized changes and summable inverse weights used for
\eqref{pm:stress} give \eqref{cn:flat} at the last mass $M_n$.

To remove $N=M_n$ put $M=l N$, $0<l\le1$. The same argument
bounds the norm of the derivative of $\mathbb E T$ by
$C\sqrt{H(l)/l}$ with $H$ from the last step of
\eqref{pm:stress}, since $NK^{-1}N\preceq l^{-1}N$. On
$[0,n^{-2d}]$ replace $l^{-1}$ by $Cn^d$ using the pinned gap.
The integrated cost is $O(\log(2+n))$ in norm, whose square
is absorbed by the top cube in $\mathcal B_\nu$. This proves
\eqref{cn:flat}.

If some weak terms up to the pinned collar were omitted in the
positive mass comparison, restore them linearly with parameter
$0\le z\le1$ at zero mass. Let $W$ denote their sum. Write $a_e$
for the sum of their $C^2$ bounds over occurrences at edge $e$.
As above, $\sup_e a_e\le C$ and $\sum_e a_e\le C\mathcal B_\nu$,
counting any fixed powers of the range. Then
$\operatorname{Var} W\le C\sum_e a_e^2\le C\mathcal B_\nu$
by Poincar\'e, since $W$ uses increments only. The direct
derivative of $T_e$ in $z$ has mean of size at most $Ca_e$
by the site moments. The derivative due to changing the centered
law is a projected covariance with $W$, hence has squared norm at
most $C\mathcal B_\nu$ by \eqref{cn:variance}. Integration restores
\eqref{cn:flat} at the same cost.

\subsection{Removal of the stabilization and comparison of stresses}

\begin{proof}[Proof of Proposition~\ref{prop:leech-connection}]
At either endpoint of the rotation path, adding the stabilization
costs at most $C g^2$ in pressure by using the unstabilized
optimizer as a trial and applying the diagonal estimate. In the
flat law, the change of $\mathbb E T$ in this operation is at
most $Cg$ in $\ell^2$. Indeed at mass $M=l S^2$,
\[
 \operatorname{Var}\|Su\|^2
  \le C l^{-1}\mathbb E\|Su\|^2\le C l^{-1}g^2 .
\]
Use \eqref{cn:variance} and integrate $l^{-1/2}$. Together with
\eqref{cn:flat} this bounds the absolute first derivative of the
stabilized pressure at $s=0$ by
\[
 C\varepsilon^{-2}g
          \left(g+C_\nu L^{C_\nu}\sqrt{\mathcal B_\nu}\right).
\]
Young's inequality and \eqref{cn:direct} prove \eqref{cn:pressure}.

We justify the derivative estimate \eqref{cn:stress} separately.
For a regular parameter direction $h$, the response of the
optimizer in metric $K$ is at most $C\|h\|_2$ as stated above.
At either endpoint and mass $l S^2$, differentiating the mass
expectation along this response gives
\[
 |\partial_h\mathbb E\|Su\|^2|
     \le C l^{-1/2}g\|h\|_2 .
\]
Indeed take an optimal coupling of the two laws, factor the
difference of squares and use $S^2\preceq l^{-1} K$ and the
bounded site moments. Integration in $l$ bounds the stress error
at either endpoint by $Cg$.

Along the stabilized rotation path we claim
\begin{equation}\label{cn:mixed}
 |\partial_h\mathbb E_s(\partial_s U_s)|
                \le C\varepsilon^{-2}\|h\|_2 g .
\end{equation}
Take an optimal coupling $u,\widetilde u$ at parameters $P,P+h$
and write $v=\widetilde u-u$. We have
$\mathbb E v=0$ and $\mathbb E\|K^{1/2}v\|^2\le C\|h\|^2$.
Write $\varepsilon^2\partial_sU_s$ as the sum of product tests
in \eqref{cn:variance}, with $\sum_j|c_j|^2\le Cg^2$. For
each product use the exact difference
\[
 \widetilde f_j\widetilde u_{i,l}-f_ju_{i,l}
    =f_j v_{i,l}+(\widetilde f_j-f_j)\widetilde u_{i,l}.
\]
In the sum of the first terms subtract $\mathbb E f_j$ by
centering. The matrix estimate for $N(f-\mathbb E f)$ in
\eqref{cn:variance} gives a bound $Cg\|h\|$ on the expected sum.

In the second terms integrate the derivatives along the
segment of both parameters and increments. Its direction
$(h,D_s v)$ has expected squared norm at most $C\|h\|^2$.
The weighted derivative estimate of \eqref{cn:variance} applies
along this segment by the supremum bounds there and the fourth
moments of $\widetilde u$. For clarity, in a weak term the
division by $\sqrt{w_A}$ in the test and $w_A^{1/4}$ in a
parameter derivative leaves $O(w_A^{1/4})$, with squared
incidence summable by the hypothesis of \eqref{pm:stress}.
The normalized cap derivatives have bounded moments as above.
Cauchy--Schwarz thus gives the same bound $Cg\|h\|$ for the
second sum. No covariance estimate is needed for interpolated
laws. Taking difference quotients proves \eqref{cn:mixed}. Since
$\partial_s F_s=-\mathbb E_s\partial_s U_s$, integrate in $s$
and take the supremum over unit $h$. Adding the endpoint costs
proves \eqref{cn:stress}.
\end{proof}

\paragraph{Complete tori and a common physical frame.}
\label{cn:constant}
For later use we give a variant independent of the shape of the
period lattice. On a complete material torus of bounded shape
work off constants in a single physical frame and put
\[
 (D'_s u)_e=\exp(sH_e)(u_j-u_i),\qquad
 g'^2=\sum_e|H_e|^2 ,
\]
with independent skew $H_e$ satisfying $L\max_e|H_e|=o(1)$.
Here the same skew is used in either orientation. Take the
dilational homogeneous offsets with equivariance under
$\operatorname{Aut}(\Lambda)$. Then
\eqref{cn:pressure}--\eqref{cn:stress} hold with $g'$ in place
of $g$ and the top cube cost $C_\nu L^{C_\nu}n^\nu$. The latter
is unnecessary on tori with periods $k\Lambda$ for integer $k$
and equivariant rules.

Indeed the strain estimate follows by absorbing a small multiple
of the ordinary gradient norm in the flat Korn inequality.
There is no stabilization. The normalized rotation derivatives
are now functions of increments alone, with the same derivative
moments as in \eqref{cn:variance}, by H\"older's inequality
using all fixed moments of increments. Thus the proofs of
\eqref{cn:direct} and \eqref{cn:mixed} apply without the terms
involving undifferenced sites. On a symmetric torus with periods
$k\Lambda$ the expectation of the derivative at the origin in
the single skew parameter on an edge is invariant under the
stabilizer of that step, for all homogeneous masses. This action
has no nonzero invariant skew matrix. In Golay coordinates with
step $(4,4,0,\ldots,0)/\sqrt8$, sign changes on octads excluding
the first two coordinates separate each of the last $22$
coordinates from any other coordinate. Indeed by the Steiner
$5$-design property of the octads \cite{localCS}, a given
coordinate belongs to $253$ octads, of which at most $3\cdot77$
also contain one of three prescribed others. This leaves only a skew
$2\times2$ block, which changes sign under an element of
$M_{24}$ interchanging the first two coordinates. Such an
element exists by double transitivity. Transitivity of the
Leech group on minimal vectors gives the assertion on every
edge \cite{localCS}.

For a general torus compare with larger symmetric tori at every
mass $M_r$. Use a complete neighborhood of radius $c n$. When
$n\ge C r^{1+\lambda}$ the positive mass comparison gives an
error at most $C_N L^{C_N}n^{-N}$ at each edge by the segment
estimate used for \eqref{cn:flat}. If a rule is longer than this
neighborhood the range weights give the same estimate. For
$r\gtrsim n^{1/(1+\lambda)}$ change the whole mass at once
in each dyadic round. The variance argument following
\eqref{cn:flat} gives $C(n/r)^d$ for the squared norm of the
change. Summing the square roots by the geometric series costs
$C n^{d\lambda/(2+2\lambda)}$ in norm. At the last mass project
off constants as for \eqref{pm:stress}, since the test is
translation invariant. This costs at most $C\log(2+n)$ in norm.
Choosing $d\lambda<\nu/4$ gives the claimed squared-norm bound
on the linear coefficient. Taylor's inequality and Young's
inequality give the assertion. This proof uses the stabilizer
only on the symmetric comparison tori.

\section{Smooth dependence of an auxiliary insertion}
\label{diff:sec}

The physical weights are merely measurable. Why should the
auxiliary interaction have two small derivatives? In the
reverse integral each physical weight either cancels or belongs
entirely to the old interior. We can hold that interior fixed
in physical coordinates. The more delicate issue is the tangent
wall of width $\varepsilon=t^{-1/4}$. A single derivative of size
$\varepsilon^{-1}$ would already exceed the available bound at
the first scale. We combine the positive integral argument of
\cite[Section~17]{RD} with a separate estimate at crossings.

Fix a labeled graph, the fixed walls and the discrete choices
of an auxiliary sector. Put $r=r_j^a$, $h=2{\mathcal K}r$, $R=10^5{\mathcal K}r$ and
$m=m_j^a$. In this section $d_a>0$ is the insertion exponent,
$\rho=\rho_a$ is the rejection exponent and $d=24$. We write
$P\ge1$ for a quantity bounded by $(2+R+L+\log(2+t))^C$ with
a fixed power allowed to increase. We write $\mathfrak P$ for
the material point group in this section. Derivative norms are
Euclidean operator norms, including Frobenius norms on matrices.
In particular, the number of sites in a determining patch,
$m$, and $1+j$ are bounded by $P$, since $m_0^a=L^{20}$ and
$\tau<B$. Then
\begin{equation}\label{diff:power}
 \sup_{j\ge0}\frac{1+\log P}{m_j^a}=o(1).
\end{equation}
This follows from $\log t=L^{40}$, $r_0^a=\lceil L^{N_0}\rceil$
and the geometric growth of $R_j^a$ and $m_j^a$.

We regard the vertex frames $Q_i$ as independent, prescribed
orthogonal matrices, and differentiate in the variables $tQ_i$
using local coordinates $Q_i\exp(H_i/t)$ with skew $H_i$.
We recenter these coordinates at each point. Use $y_i=tX_i$ for physical
positions in thermal units, with the additive constant fixed at
a retained vertex. The regular edge factor is
\[
 C_e\phi(g_e/\varepsilon),\qquad
 z_e=Q_e^{\mathsf T}(y_j-y_i)-t b_e,\quad
 g_e=n_e\cdot z_e,\qquad n_e=b_e/2 ,
\]
where $Q_e$ is the midpoint frame of Section~\ref{sec:leech-connection}
and $C_e$ is the product of the cap weights on the linear
coordinates of $z_e$. On a legal pair the
complementary factor is $1-C_e\phi(g_e/\varepsilon)$.
Both weights vanish on illegal pairs. All derivatives are taken
in the recorded determinant components, on the open set where
adjacent frames after transport are close enough for the
midpoint logarithm.

\subsection{Numerical tests and nested masks}

Discrete eligibility, representative selection, the ordered lists
in the logarithm and the footprints of physical marks depend in an
auxiliary pass only on the labeled graph, occupied sets and fixed
walls. In particular an allowed frame with zero numerical weight
keeps its place in every list. This is the auxiliary convention of
\cite[Sections 5 and 19]{RD}. Use the smooth step
$u=\vartheta$ of Section~\ref{pass:sec}. We test a norm by a
step on its square. Simultaneous conditions use a product, and
alternative choices of individual scores $f_i$ use the weight
$1-\prod_i(1-f_i)$.

On a complete numbered ball use its material origin $v_0$ as
the reference for the frames, and put $Q_*=Q_{v_0}$. The
retained anchor in Lemma~\ref{lg:locality} is a different site.
The matrix $Q_*$ is prescribed on the fixed graph, so its use
reveals no position in the core. Test frames out to radius $3R/4$,
as allowed in \eqref{pass:single}. All position arguments are
within $3h<10\mathcal K r$, including the enlarged retained
trace and the older terms of range $O(R_{j-1}^a)$ for $j>0$.
The larger searches for the class and its winner use only lists
and flags.

The frame mask is a product, one for
$t\|Q_v-Q_*\|\le r^{-1000}$ at every vertex and zero if one of
these quantities is at least $2r^{-1000}$. Use the Frobenius
norm throughout the test. Near its support use the coordinates
$\zeta_v=t\log(Q_*^{\mathsf T}Q_v)$ for $v\ne v_0$.
If a required development fails, no smooth test is attempted
and the corresponding numerical weight is zero.

Use affine candidates with physical thermal gradient
\[
               Q_* (t I+S+\Omega),\qquad
          S=S^{\mathsf T},\qquad \Omega=-\Omega^{\mathsf T}.
\]
Here $S$ is near $I$, and $\Omega$ is in a small fixed ball
about zero. Use a fixed mesh of spacing $h^{-120}$ in orthonormal
coordinates on the two matrix spaces. Take the grid inside a fixed
box containing the enlarged ranges below. Given a sufficiently
small fixed symmetric tolerance $a_S$ and a sufficiently small
fixed angular tolerance $a_\Omega$, the masks on $|S-I|,|\Omega|$
have full weight up to $a_S+r^{-1},a_\Omega+r^{-1}$ and vanish
from $a_S+2r^{-1},a_\Omega+2r^{-1}$, respectively.
Choose both tolerances strictly inside the range of the reference
comparison. The number of candidates is bounded by $P$, even
after adjoining their conjugates by all lattice isometries fixing
the origin. The absolute orientation of the patch does not
index the mesh.

On a smaller patch of level $i<j$ contained in the determining
patch, the thermal oscillation about its anchor $Q_*'$ is at
most $4r_j^{-1000}$ whenever the larger mask is positive.
The smaller frame mask is therefore one. Temporarily
transport both readings to the same coordinates.
The same physical affine map at the earlier anchor then has
thermal correction
\[
 T'=Q_*'{}^{\mathsf T}Q_*(tI+S+\Omega)-tI ,
 \qquad |T'-(S+\Omega)|\le C r_j^{-1000}.
\]
The symmetric and skew parts lie within the two smaller tolerances
enlarged by $1/(2r_i)$ for the fixed sufficiently large scale
ratio. Rounding at level $i$ still gives full mask weight.
A change of material reading by $U\in\mathfrak P$ conjugates
$T'$ by $U$ before rounding. Both matrix norms are invariant
under this operation.

Take the disjunction over the masked candidates. For one candidate
use on the observed inner annulus
\[
       x_v=Q_*^{\mathsf T} y_v-(tI+S+\Omega)v
\]
and write $\bar x$ for its annular average. The difference
$x_v-\bar x$ is unchanged when the same translation is added
to all $y_v$.
Apply the site and individual partition tests of
Proposition~\ref{ax:witness} using the windows of
Section~\ref{jo:sec} at the auxiliary scale. Write $s\asymp h$
for the radius parameter in those tests and use the squared
statistics $|x_v-\bar x|^2$ and
$s^{-2}\|P_l(x-\bar x)\|_2^2$ with upper bounds $s^{.08}$ and
$T=\epsilon_a m$, respectively. Each upper cutoff has full
weight up to half its bound and is zero from the bound.
For a cut within a prescribed window multiply the steps
$u(s^{P_0}s_e-1)$ over the required scalar clearances $s_e$
at the cut, using the actual tangent and cap rows. Take the
disjunction over cuts in that window and the product over
windows. Use absolute thermal units $g_e$ and
$L\pm\ell(z_e)$, where $\ell$ runs over the cap coordinates,
also for the outer gate below. A positive test permits
Proposition~\ref{ax:exchange}, and a failure to have weight one
at a fully admitted candidate gives a failure at the tighter
thresholds of Proposition~\ref{ax:witness}.

An error $v$ in the affine matrix changes each centered value
by at most $Ch|v|$, and changes
$s^{-1}\|P_l(x-\bar x)\|_2$ by at most $Ch^{12}|v|$,
since there are $O(h^{24})$ sites and $s\asymp h$.
Thus the mesh errors are smaller than the fixed slack in the
tests. On their transitions all derivatives of the squared
statistics through order two are bounded by $P$. Indeed the
diameter of the input on the indicated paths in thermal units
is at most $Cth$, so the angular derivative of each position
in the anchor coordinates costs $Ch$. One may evaluate a
squared statistic using its centered linear map directly, even
if the absolute translation was unbounded. The margin tests
cost at most fixed powers of $h$ and $L$. All observations here
are strictly inside the erased region. For the insertion bound,
on the positive set of the disjunction partition by one
successful choice per window as in the proof of
Proposition~\ref{ax:exchange}. There are polynomially many
candidates and the whole list of cuts costs $O(\log^2(2h))$
in the logarithm.

Form the complete test at the chosen center in each reading,
then average over readings as in Lemma~\ref{lg:packets}. In
estimating a rejection first record the reading, at a constant
cost. Every candidate with full mask weight must fail at least
one of its full-weight conditions if the combined weight is
below one. In the expansion of Section~\ref{pass:sec} the root
reading and the discovery tree fix the code independently of
all numerical outcomes. This gives covariance under the material
point group and physical isometries.

\subsection{The gate at the outer trace}

Let $z$ denote the retained thermal trace relative to a fixed
retained site chosen in the reading, written in the anchor
frame after subtracting $t$ times the corresponding material
differences. Take the same relative coordinates for each
hypothetical free site. In particular the gate does not read
the actual positions of any occupied sites in the core. For a
prospective regular filling write $s_e$ for each tangent
clearance and for each of the two linear clearances of each
cap, on rows with a free endpoint. Define
\[
 \sigma(z,\zeta)=\sup_{\text{free positions}}\min_e s_e,
 \qquad \alpha=e^{-\rho m},\qquad \beta=\alpha/4 .
\]
Here every vector argument on a row has the form
\[
 U_e^{\mathsf T}(t b_e+\Delta_e z)-t b_e,
 \qquad U_e=Q_*^{\mathsf T}Q_e ,
\]
with the free entries of $z$ varying in the supremum.
Dependence on the absolute orientation has disappeared. Every free component has paths to
the trace and the caps bound all differences on them on a
nonempty superlevel set. The supremum is attained. For the
positive levels used below, when one of the two parameter pairs
admits the prescribed margins, retaining its free coordinates
at the other pair changes every margin by at most
$C(\|\Delta z\|_\infty+\|\Delta\zeta\|_\infty)$ for parameter
distances at most one. This follows from the cap bound
$|z_e|\le CL$ at the first pair, and the $C/t$ derivative
bound on $U_e$ in the scaled variables, since only a fixed
number of parameters occur in each row and
$|t b_e+\Delta_e z|\le 2t+CL$ there. Only this comparison
near positive levels is needed.

Convolve $\mathbf1_{\{\sigma>2\alpha\}}$ in these variables
with a product of radial smooth probability kernels of radius
$c\alpha$ per vector or matrix, using the bump
$\exp(-1/(1-|x|^2))$ on the unit ball. Choose $c$ sufficiently
small. The gate $\chi$ is one for $\sigma\ge9\alpha/4$ and
supported on $\sigma\ge7\alpha/4$. For the first assertion
transport a feasible filling from the center to every point of
the kernel support, and for the second transport in the opposite
direction. The supremum norm of the change is $O(c\alpha)$
independently of the number of blocks in the product. Work on a slightly enlarged
neighborhood of the frame mask. No values of the indicator
outside that neighborhood are needed, by \eqref{diff:power}.
Use the additional factor
\[
 G(y,Q)=\prod_{e\ {\rm crossing\ the\ outer\ cut}}
                    u(g_e/\beta-1).
\]
Multiply the old acceptance by $\chi G$ and use $G$ in the new
density before normalization. The output factor $G$ is thus
retained in the inverse weight. The exchange is on an inner
annulus and does not change any of the arguments of this factor.
The regular normalizer will be denoted by $Z_0^G$.
Thus in \eqref{pass:gas} the parameter space may consist of
one point. The mass of the acceptance in a fixed reading is
$1-e^{-\rho m}$ times the product of the frame mask, the
inner disjunction, $\chi$ and $G$ on the input. A fixed
prohibition makes this mass zero. These are the conventions
of \cite[(7), (10)]{RD}.

\subsection{Derivative estimates for the factors}

For a number $B\ge1$ use the following bound on a nonnegative
factor $f$, with the right side interpreted as zero at $f=0$,
\begin{equation}\label{diff:relative}
       \|D^\nu f\|\le B^\nu f(1+|\log f|)^{2\nu},\qquad \nu=1,2 .
\end{equation}
For products of $n$ factors in $[0,1]$ one may use
$Cn\max B$, by the product rule and the additivity of
$-\log$ on positive factors. For an integral $F$ of such a
factor over a fixed
positive measure of mass at most $e^H$, $H\ge0$, one may use
$C(1+H)^2 B$, also for $F>1$. At $F>0$ split at
$-\log f=2(H+|\log F|+1)$. On the part with smaller $f$ use
$f(1+|\log f|)^4\le C\sqrt f$. Its integral there is at most
$C e^H e^{-H-|\log F|}\le C F$. Elsewhere use
$1+|\log f|\le C(1+H)(1+|\log F|)$.
For a fixed finite measure the uniform bounds on the first
two derivatives justify differentiation under the integral,
with both derivatives zero at a zero of $F$. These are the estimates in \cite[(123) and Section 17.2]{RD}.
They apply to positive sums and to complements of products by
summing over the first failed factor. Only a bounded depth of
products and disjunctions is needed for the numerical tests.

The functions $u,1-u,\phi,1-\phi$ satisfy \eqref{diff:relative}
with numerical constants in their unscaled arguments. For
$\phi$ this follows from the endpoint estimates of
\eqref{reg:wall} and the symmetry of the density. The cap
weights and their complements satisfy it uniformly as well.
For a scalar cap $b_*$ near its first increase at distance
$x>0$ in normalized coordinates one has
$b_*''\asymp e^{-c/x}$, $|b_*'|\le Cx^2 e^{-c/x}$ and
$b_*\asymp x^4 e^{-c/x}$ by direct integration. These give
the required bound for $1-e^{-b_*}$ there. At the outside
endpoint use the power divergence of $b_*$ and extend its
exponential by zero. Positive constant powers for finitely
many equivalent caps only change the constants.

The candidate masks, frame mask and inner tests, and their
complements, now have bound $P$. For $\chi$ and $1-\chi$ the
bound is $P/\alpha$, by differentiating only the translated
kernels in the convolution. At a fixed parameter one may
integrate over the product of balls of twice the kernel radii,
keeping that set fixed for a whole neighborhood of the
parameter. Put the normalization and the fixed indicator (or
its complement) in the measure. There are at most $P$ blocks
of bounded dimension, so its log mass is at most $P$ after
rescaling by the kernel radii. Each translated bump satisfies
\eqref{diff:relative} with constant $C/\alpha$, by the
same endpoint bound as for $u$. For $G$ and $1-G$ the bound is
$P/\beta$. In applying these bounds at fixed physical coordinates
the change to the anchor coordinates has derivatives bounded by
$P$ on the relevant relative positions. No derivative of the
algorithm prescribing the frames is taken.

There are two separate estimates for $\phi(g_e/\varepsilon)$.
First keep the physical positions fixed and differentiate the
frames. On the closed cap support,
\[
 y_j-y_i=Q_e(t b_e+z_e),\qquad
 \|D_Q g_e\|\le C L/t,\qquad
 \|D_Q^2 g_e\|\le C/t .
\]
Indeed $Q_e^{\mathsf T}D_Q Q_e$ is skew with norm $O(1/t)$,
so the leading term in the first derivative vanishes. The
second derivative of the midpoint frame is $O(t^{-2})$ on the
chosen neighborhood. Thus both derivatives of $g_e/\varepsilon$
are bounded, since $L/(t\varepsilon)=o(1)$. This proves the
bound $P$ for the regular factor and for its complement under
gauge differentiation, using
\[
          1-C_e\phi=(1-C_e)+C_e(1-\phi)
\]
on the cap support. Outside that support the complementary
factor is constant. At its boundary the cap weight and its
first two derivatives vanish.

Second, a derivative in retained positions can enter an
uncanceled old raw contact only at the crossing of the outer
cut, where the factor is regular. Use physical thermal
coordinates relative to one retained origin and hold the old
integration variables fixed in these coordinates. This also
handles a variation of the origin, since interior differences
are independent of it. On the crossing rows both the old
integral and the new normalizer include $G$. On its positive
set $g_e>\beta$. If $\varepsilon\le\beta$ the contact factor
$\phi$ equals one there. Otherwise $\varepsilon^{-1}<\beta^{-1}$
and \eqref{diff:relative} applies with constant $P/\beta$.
At zeros extend the product with the crossing step by zero.
The derivatives of $g_e$ itself through order two, including
mixed derivatives in the retained positions and frames, are
bounded on these edges. The composition rule therefore costs
at most $(P/\beta)^\nu$ in \eqref{diff:relative}. For $G$
on the output there is no accompanying raw contact to
differentiate.
For the new normalizer all noncrossing contacts involve only
integrated positions, held fixed in physical coordinates.
Consequently there is no free factor of $t^{1/4}$ in these
estimates.

\paragraph{The denominator.}
Cancel common activities. In a neighborhood of the joint
frame and feasibility supports there is a filling with margins
at least $3\alpha/2$. Here and below the trace comes from a
clear regular collar, so every retained edge needed in the
fixed neighborhoods through the cut satisfies the cap bound.
These bounds and the frame mask imply the local listed tests
as detailed below. A small product box of side $c'\alpha$
in thermal coordinates retains margins at least $\alpha$, since
the dimension of each site and the norms of the rows are
bounded. Its log volume has absolute value at most
$C R^d(1+|\log\alpha|)\le P$.
All crossing steps are one there. The cap costs at most
$C(L/\alpha)^{p_*}$ per row, with $p_*=100$, and the contact
cost is at most $C(1+\varepsilon/\alpha)$ by the lower tail
of $\phi$. The total size of the regular weak terms is at
most $P$ by the induction and the fixed dimension. For the
upper bound, paths along the caps and the frame mask confine
all free positions, after subtraction of the anchor affine
map, to a box of polynomial diameter. Hence
\[
                   |\log Z_0^G|\le P\alpha^{-p_*}.
\]
At each parameter take the integral over a fixed thermal box
containing all nearby supports, holding the anchor translation
and rotation of this box fixed. Apply the positive integral
bound to its integrand after removing constant majorants.
The logarithm of the measure of the box is at most $P$.
The fixed majorants may be included in that measure, still
with log mass at most $P$. Each of the at most $P$ factors
has constant at most $P/\alpha$ in \eqref{diff:relative}.
This includes the earlier regular terms by their inductive
bounds. Hence for $\nu=1,2$ we obtain
\begin{equation}\label{diff:den}
 \|D^\nu\log Z_0^G\|
 \le P\alpha^{-\nu}(1+|\log Z_0^G|)^{2\nu}
 \le P\alpha^{-\nu(1+2p_*)}.
\end{equation}
Indeed the first bound for $D^\nu Z_0^G/Z_0^G$ follows by
positive integration. In the second log derivative the
additional square of the first derivative satisfies the same
bound.
Use the quotient only on this neighborhood, setting the gated
expression to zero off it.

\subsection{The inverse weight}

Consider a connected component $\mathcal P$ of $k$ slots in
\eqref{pass:gas}. A conflict gives an identically zero term.
For a fixed tuple $\mathbf a$ of material readings use
\begin{equation}\label{diff:A}
 A_{\mathbf a}(\mathcal P)=\int J(\Gamma) D(\Gamma,H)
  \prod_{v\in\mathcal P}
  \frac{G_v(Y_v,Q)s_v(\Gamma) w_{1,v}(X_v)}{Z_{0,v}^G}\,dX_v .
\end{equation}
The desired $A(\mathcal P)$ is the average of these expressions
with weight $|\mathfrak P|^{-k}$ per tuple. We suppress the
subscript $\mathbf a$ until the averaging step.
As in Section~\ref{pass:sec}, $H$ is the output before new
tags, $\Gamma$ the input reconstructed from $X_v$, $J$ the
discrete eligibility indicator and $D$ the ratio of rejection
products. The old acceptance $s_v$ includes the crossing factor.
The integral includes all sums over old marks. The retained trace
and the prescribed frames determine $\chi$ and $Z_{0,v}^G$, so we
work on the neighborhoods in \eqref{diff:den} and use zero elsewhere.

For any component we differentiate the prescribed frames.
For a regular singleton we also differentiate output positions.
Three facts allow us to keep the integration measure fixed.

\begin{enumerate}
\item
The lists, $J$ and all maximal footprints, even those of
invalid codes, are fixed under differentiation. In particular
a zero numerical weight leaves the representative unchanged.
Each physical term present at erasure is internal or cancels.
We put the former in the integration measure, including its
domain test. Translating a whole interior leaves the term
unchanged. Absent terms have weight one.
\item
For the old interior keep the thermal positions fixed relative
to a retained site, using physical coordinates in the integral.
This origin is distinct from the material center used as the
frame reference. The frame at that center is prescribed data
even when its particle is erased.
The actual hard pair tests wholly in the interior are fixed.
On regular crossing rows the tangent inequality implies
hard exclusion. The cap bound and frame mask make every
full-star test across the cut strict. A path of bounded length
differs from its anchor image by $O((L+1)/t)=o(\delta)$, even
after slightly enlarging the cap bound. Graph tests farther
inside are fixed. Lemma~\ref{lg:motion} rules out any additional
constraint between separated portions. For a singleton this
argument is local. The restored interior and the output share
a regular collar, and the ball of radius $3R/4$ supplies the
lists through $R/2$. Thus the domain leaves no indicator
of a moving surface to differentiate.
\item
By the certificate argument of Lemma~\ref{lg:locality} all
earlier uncanceled tags, exceptional corrections and rejection
products lie on the old side of the clear collar. Thus their
positions need no differentiation. The current quotient $D$
is one for the regular singleton because on the old side every
affected raw frame has a trigger in the restored packet. Its
class is the accepted one and is omitted, as in \cite[Section 5.4]{RD}.
On general components only the frame derivatives of $D$ are
needed. By the numerical estimates, a rejection in each individual
reading and its average over readings satisfy
\[
 \|D^\nu\log d_A\|\le P\beta_i^{-\nu},\qquad \nu=1,2,
 \qquad \beta_i=e^{-\rho m_i^a}/4
\]
at any grade $i\le j$. To see this write the rejection as the positive sum of its floor
and a multiple of the complement of the numerical weight.
Apply \eqref{diff:relative} and use that the logarithm of the
rejection has magnitude at most $\rho m_i^a$. In a quotient
of products one sums these logarithmic derivatives.
\end{enumerate}

The induction hypotheses for earlier levels are the following.
The regular interactions have $C^2$ norms at most
$e^{-.85d_a m_i^a}$, and the exceptional summands have twice this
bound for their values and explicit frame derivatives. For
a tag of order $q\ge2$ at level $i$ put
$A_{i,q}^*=e^{-.87d_a q m_i^a}$. Its occupied weight satisfies
\[
 A_{i,q}^*\le T\le4A_{i,q}^*,\qquad
       \|D^\nu T\|/T\le e^{-.005d_a q m_i^a},\qquad \nu=1,2.
\]
These bounds and the count $(C R_i)^{Cq}$ per root make the sum
of the old logarithmic derivative costs per root bounded. Put
$4A_{i,q}^*$ into the fixed measure and combine all normalized
occupied weights into a single factor. The sum over finite
selections is bounded by the product of $1+4A_{i,q}^*$ over the
available codes. Thus a derivative bound does not require a
deterministic upper bound on the number of occupied tags.
One includes in the measure all constant majorants for the
other bounded log factors as well.

For an old sector with zero raw weight some expressions may
only have been defined on its positive set. Retain all vanishing
raw factors in the integrand. Their values and first two
derivatives tend to zero at their zeros by
\eqref{diff:relative}. The remaining normalized factors have
locally bounded derivatives on that set. Thus the product extends
by zero with the stated derivatives. This follows first on lines,
by integration on the open intervals of positivity, and then for
all partial derivatives by continuity. Canceled exterior factors
are evaluated only on the output domain. In particular, the
bounds on general components are on the positive set of the
prescribed output marks, as required for the next integral.

The fixed measure for a component can be taken with logarithmic
mass at most $kP$. Indeed a changed patch has $O(R^{24})$ sites
and each old thermal coordinate lies in an interval of size
$C t R$ by the physical length bounds along the fixed paths
to the trace. This costs $O(\log(2+tR))$ per coordinate. There
are boundedly many edge choices per site. Physical factors and
occupied tags sum with the majorants just described. The number
of old rejection and exceptional summands to be considered is
at most $C k(1+j)R^{24}$ with a fixed power enlargement allowed
for the determining searches. This includes the earlier tests
which saw temporary walls. All unchanged factors cancel.
The current rejection quotient $D$ is bounded by
$\exp(C k\rho m)$ by \eqref{pass:ratio}. Include this
constant majorant in the measure as well. The costs in its
logarithm are polynomial in the sense of \eqref{diff:power}.

Here is an explicit accounting before division by the $k$
normalizers. Denote the numerator by $F$. The normalized
rejection quotient has log derivatives bounded by $kP\beta^{-\nu}$
for $\nu=1,2$ by summation of the individual bounds and
$\beta_i\ge\beta$ at earlier grades. The same estimates hold
for the normalized product of the earlier tags, using
\[
 \sum_{i<j}\sum_{q\ge2}(C R_i)^{Cq}e^{-.005d_a q m_i^a}
 \le C,
\]
which follows from \eqref{pass:sum} and the geometric series
at each level. An old regular interaction in edge coordinates
has derivatives bounded by its inductive estimates times a
fixed polynomial in its range. On a physical edge
$|y_j-y_i|\le Ct$, and the frame derivatives bring a factor
$t^{-1}$. First and second derivatives of relative matrices
$t(Q_{\star}^{\mathsf T}Q_v-I)$ are likewise bounded in the
scaled frame variables. Thus after normalization there are at
most $kP$ factors with constant at most $kP/\alpha$ in
\eqref{diff:relative}, grouping all old tags together and
including both crossing factors. Apply the product and integral
bounds with $H=kP$. At $F>0$ they give
\[
 \frac{\|D^\nu F\|}{F}
        \le k^C P\alpha^{-\nu}(1+|\log F|)^{2\nu},\qquad \nu=1,2.
\]
At $F=0$ both derivatives vanish. The log of $F$ differs
from $\log A(\mathcal P)$ by the sum of the log normalizers,
of magnitude at most $kP\alpha^{-p_*}$. By \eqref{diff:den}
the derivatives of that sum cost at most
$kP\alpha^{-\nu(1+2p_*)}$. Differentiating the quotient now gives,
as in \cite[(125)]{RD},
\begin{equation}\label{diff:comp}
 \|D^\nu A(\mathcal P)\|
  \le k^C P\exp(4(p_*+1)\rho m)\,
    A(\mathcal P)(1+|\log A(\mathcal P)|)^4,
       \qquad \nu=1,2 ,
\end{equation}
with right-hand side zero at a zero of the coefficient.
Indeed each order $\nu$ costs at most
$\alpha^{-\nu(1+2p_*)}$ times the indicated polynomial and
logarithmic factors. This incurs no exponential in $k$ or
product of loss factors from earlier levels.

\begin{lemma}\label{diff:close}
Assume the preceding bounds through level $j-1$ and the
single insertion estimate at level $j$ giving
$A(\mathcal P)\le e^{-.89 d_a k m}$ as in \cite[(11)]{RD}.
The estimate is required for every prescribed admissible
frame array, and on the complete local patch for the regular
singleton. For $\rho$ sufficiently small in terms of $d_a$,
all regular interaction, exceptional term and tag estimates
above hold at level $j$.
\end{lemma}

\begin{proof}
Use $4(p_*+1)\rho<.001 d_a$ in addition to
\eqref{pass:small}. That value estimate holds for each fixed
tuple of readings before averaging, by the product comparison
of \eqref{pass:single} and \eqref{pass:ratio}.
By \eqref{diff:power} and \eqref{diff:comp} all component
derivatives through order two are bounded by $e^{-.885d_a k m}$,
uniformly in $k$. Indeed $x(1+|\log x|)^4$ is increasing for
sufficiently small $x$ and the polynomial loss has logarithm
at most $\log P+C\log(2+km)=o(km)$ uniformly. Averaging over
the reading tuples preserves the same derivative bound for
$A(\mathcal P)$. For a term $\Phi$ of
total order $k$ in the logarithm the product rule has at most
$C k^2$ terms, so its derivatives through order two are bounded
by $e^{-.88 d_a k m}$. For $k\ge2$ this gives the required
bounds for $T=\exp(2A_{j,k}^*+\Phi)-1$ and the derivative
ratios. The sharper value bound
$|\Phi|\le k^{-1}e^{-.89d_a k m}$ gives a logarithmic
likelihood ratio $O(e^{-.02d_a k m})$ for either outcome at
any two admissible carriers, including the invalid-code value
$\Phi=0$.

It remains to extend the regular singleton to independent
increments, retaining the bound after extension. Its negative
gives the regular interaction. Adding that interaction to the
actual singleton gives the exceptional summand. This concludes
the proof subject to the extension constructed next.
\end{proof}

\subsection{Extension in independent increments and frame arguments}

For the unobstructed singleton $D=1$. The class tests in the larger chart then have
no numerical arguments outside the ball of radius $3R/4$.
In particular, the hypothetical old core is the only source
of earlier obstructions. If an old mark in that integral
reaches the annulus, its proposal is excluded on that first
visit, independently of the data farther away. The regular
terms with free arguments have range much smaller than $h$.
Thus, given the complete lists, it suffices to extend the
function of the edge and frame data on the ball of radius
$3R/4$, ignoring unused arguments of the larger patch.

Take one common reading and write
\[
 q_e=Q_*^{\mathsf T}(y_j-y_i)-t b_e,
 \qquad U_e=Q_*^{\mathsf T}Q_e .
\]
The compatible $q$ form the linear space $E$ of edge gradients.
Indeed $q$ is the gradient of
$Q_*^{\mathsf T}y_v-t v$, and one recovers the relative positions
by integration on a fixed spanning tree at operator cost at
most $P$. On the ball, take all internal contact edges.
In these coordinates the scalar constraints of the regular
domain are
\[
 n_e\cdot[U_e^{\mathsf T}(q_e+t b_e)-t b_e]\ge0,
 \qquad
 |\ell[U_e^{\mathsf T}(q_e+t b_e)-t b_e]|\le L
\]
for all cap coordinates $\ell$. On a slightly larger neighborhood
of the frame mask these inequalities give the entire required
numerical domain. Indeed $|q_e|\le CL$ there since
$t|U_e-I|\le C r^{-1000}$. By the path estimate of
Section~\ref{lg:section}, differences between any two lattice
sites of this ball agree with the anchor placement up to a
relative error $O(L/t)$ in physical units. Non-nearest pairs
are thus separated by more than two, and all the required
listed tests through $R/2$ hold with room to spare.
For the value bound on such data, insert an old interior into
this local chart, retain the required clear annulus through
$R/2$, and discard the outer representative tests just as in
\eqref{pass:single}. These numerical data supply the entire
shortened domain with its buffers. For the singleton formula
itself the larger material lists determining the representative
can be kept without supplying numerical data there. In
particular no extension to an infinite packing is required.

The inequalities are affine in $q$ for each frame array.
The compatible array $q^*_e=b_e$ has all slacks greater than
one for large $t$, since its tangent clearances are
$2+O(r^{-1000})$ and its absolute cap clearances are at
least $L-3$. The derivative estimates just proved transfer
to these variables with polynomial loss. To check this also
when changing anchor, vary the overall
physical orientation by a common isometry, which preserves the
whole integral, or note that the derivative of $Q_*$ is $O(t^{-1})$
on relative positions of size $O(tR)$. The singleton has
jets continuous up to the closed domain. To see this, take
strict data tending to a boundary point, applying the fixed
measure formulas above to the function and both its derivatives.
All exterior data canceled in the regular singleton stay
canceled, including any retained factors tending to zero.
The only output crossing cutoff is smooth. In each old
integrand every factor which might cease to be defined at the
limit is either evaluated on internal coordinates or covered
by the extension at zeros proved above. The fixed-measure
bounds give domination at the fixed level. The resulting jets
are independent of the approaching sequence. Strict data are
dense by interpolation toward $q^*$ at the given frame.

Write the constraints as $l_i(q,\zeta)\le0$ and put
\[
 d_* = \Big(\sum_i (l_i)_+^4\Big)^{1/4},
 \qquad V_*= -2 d_*(q-q^*).
\]
For $0<d_*<1/16$, $q+j V_*$ lies strictly inside all the
constraints for $j=1,2,3$, by affinity in $q$. If $f$ is the
regular singleton, use the reflection formula of
\cite[Section~17.3]{RD}, following the extension method of
Hestenes \cite{Hestenes}. On this strip set the extension equal to
\[
 u(2-32d_*)\Big(3 f(q+V_*,\zeta)-3 f(q+2V_*,\zeta)
                         + f(q+3V_*,\zeta)\Big).
\]
Put zero farther out. The bounds
$|V_*|\le P d_*$, $\|D V_*\|\le P$,
$\|D^2 V_*\|\le P/d_*$ hold jointly, since the strip itself
bounds $|q_e|\le CL$ and the frame derivatives of $l_i$ there
are bounded. The formula near zero reproduces every joint
quadratic polynomial by its first two displacement moments.
Subtract the Taylor polynomial at the first interior point,
holding that polynomial fixed when differentiating. With
$\omega_2$ the local modulus of continuity of the interior
Hessian up to the boundary, the Hessian of the remainder has
size at most $P\omega_2(C|V_*|)$, because the factor $P/d_*$
multiplies a gradient remainder of order
$|V_*|\omega_2(C|V_*|)$. All points used in this comparison
have the same frame arguments.

For completeness, the boundary jets also match in varying
frame directions. Two points of the closed domain at distance
$\eta$ near a boundary point can be joined through the strict
domain by a path of length $O(P\eta)$. Move each increment
array a fraction $C P\eta$ toward $q^*$ at its own frame,
join the moved points by a segment and undo the move. The
inward margins dominate the possible error along this segment
from changing frames, by the first derivative bounds for the
constraints. Thus Taylor's formula on the closed domain, with
the usual little-oh remainders, follows by integrating along
this path and using continuity of the jets. Apply it also to
the three shifted points as an exterior argument approaches
the boundary. The zeroth and first derivative formulas have
bounded coefficients and first derivatives of the shifts,
so the same Taylor remainders hold there. Together with the
Hessian limit this gives a joint $C^2$ extension. Its norm
costs only a polynomial, using the uniform Hessian bound in
place of the modulus in the estimate above.

Extend by zero outside the slightly larger frame neighborhood,
where the original mask has already vanished. The reflection
changes no frame variable, so this vanishing holds also on
the extension strip.

\paragraph{Unrestricted arguments.}
To specify the actual global function, take independent inputs
$z_e$ in edge frames and independent real matrices $H_v$ at the
nonanchor vertices. At compatible arguments these have values
\[
 z_e=Q_e^{\mathsf T}(y_j-y_i)-t b_e,\qquad
 H_v=t(Q_*^{\mathsf T}Q_v-I).
\]
Here $H_v$ is a relative matrix offset, distinct from the skew
velocity used to differentiate along the orthogonal group.
Use the identity at the anchor and set
\[
 A_v=I+H_v/t,\qquad
 U_v=A_v(A_v^{\mathsf T}A_v)^{-1/2}
\]
where $\|A_v^{\mathsf T}A_v-I\|<1/2$. Multiply by a smooth
cutoff of the squared norm equal to one near zero and zero
from norm $1/3$ onward, setting the entire function to zero
outside the indicated polar neighborhoods. Within the slightly
enlarged frame mask use $\zeta_v=t\log U_v$ and compute
$U_e$ by the midpoint rule on the $U_v$. No logarithm is
required for a frame outside this neighborhood, where the
function is zero. On the cutoff support the first two
derivatives of polar projection in $H_v$ are bounded by
$C/t$ and $C/t^2$. In the mask neighborhood the corresponding
bounds for $\zeta_v$ are $C$ and $C/t$.

Form the array $U_e(z_e+t b_e)-t b_e$ and project it
orthogonally onto $E$ before using the extended formula.
Multiply by smooth cutoffs equal to one at $|z_e|\le C_0 L$
and zero at $|z_e|\ge2C_0 L$ for $C_0$ large enough for every
closed cap. On this support the factor $t b_e$ costs at most
a constant in the frame derivatives, by the estimates just given.
The projections and products of cutoffs cost only a polynomial
in the patch size. At compatible regular data all matrix and
vector cutoffs are one and the projected array is $q$ itself.

A change of reading by $U\in\mathfrak P$ permutes the sites,
conjugates every relative matrix by $U$, and acts by $U$
on the vector arguments, with a sign if the chosen orientation
of an edge is reversed. All transformations just used commute
with this action. In particular the gradient space is carried
orthogonally to the gradient space in the new reading. In the
original integral a change of reading permutes the full sum
over the representative readings, including their assigned
meshes and trace origins. A common physical isometry cancels
in the relative coordinates and preserves the thermal
integration measures. Thus one can average the entire extended
rule over the finite material readings without changing its
value on compatible regular data. This also gives covariance
under inversion for the independent arguments, as required
in Section~\ref{sec:leech-connection}.

By \eqref{diff:power}, the norm loss $P$ from
$e^{-.885d_a m}$ still leaves a bound of $e^{-.85d_a m}$
for the $C^2$ norm of the extended regular interaction in all
these arguments. On a legal marked output, its explicit frame
derivatives at fixed positions have the same bound after
allowing for the composition, since actual incident differences
have norm at most $Ct$. Here the polynomial cost of composition
is included before using the slack between $.885$ and $.85$.
Adding the actual singleton, bounded together with its explicit
frame derivatives by $e^{-.885d_a m}$, gives the exceptional
term bound in Lemma~\ref{diff:close}.

\section{The homogeneous pressure and the choice of dilation}
\label{ca:sec}

We choose the lattice spacing by maximizing the pressure per
unit volume. Stationarity at the optimum will cancel the entire
linear term of the volume comparison in Proposition~\ref{ab:master}.
This is the scalar counterpart of \cite[Section~25]{RD}.
Fix the physical factors of levels $i<j$ satisfying
\eqref{pass:physical} and the equivariance conditions. For this
list use the first $h(j)$ auxiliary passes, including activations at
time $h(j)$. We use Proposition~\ref{cl:aux} for their bounds.
It applies to every nearby affine map, so its proof is independent
of the present choice of spacing.

Write $\Delta\lambda_i^p,\Delta\lambda_l^a$ for the changes of
log activity from the code constants in \eqref{pass:coin}. Put
\[
 H_j=t-d\log t+\sum_{i<j}\Delta\lambda_i^p
                         +\sum_{l<h(j)}\Delta\lambda_l^a .
\]
The code lists are the same at every site, including invalid
codes. The bound $(CR_i)^{Ck}$ at order $k$ and \eqref{pass:sum}
give $H_j=t-d\log t+o(1)$ uniformly in $j$. Absent tags and
absent physical indices have weight one.

Write $f_j(s)$ for the infinite-volume centered log integral per
site on the homogeneous regular chart, excluding $H_j$, at frame
$I$ and physical gradient $a(s)I$, $a(s)=1+s/t$. Use
$n_b=b/2$, $K=196560$ for the number of minimal vectors and count
each unoriented edge once. The contact allowance is $2s$ and
the vector offset is $s b$ in the cap and weak arguments. All
relative frame parameters are zero. In particular the smooth
terms are those of the regular auxiliary chart alone, on the
independent extensions of Section~\ref{diff:sec}. On a complete
torus remove constant translations. The optimum tilt is zero
since the unshifted law is invariant under translation of the
material sites and the spatial mean is zero.

Restrict $s$ to a closed interval about one in the interior of
the range in Proposition~\ref{reg:main}. The limit defining $f_j$
exists by \eqref{pm:bulk}. On a torus of $N$ sites the velocity
of the allowance vector has squared norm $4KN/2=2KN$. The
squared velocities of all other offsets, normalized as in
\eqref{pm:stress}, sum to $o(N)$. Indeed the cap multiplier is
exponentially small in $L$, and the weak terms of bound $w_T$
have multiplier $w_T^{1/4}$, summable with all required range
powers by \eqref{pass:sum}. Hence \eqref{reg:hess} gives
\begin{equation}\label{ca:strong}
 -C\le f_j''(s)\le -c<0
\end{equation}
in the distributional sense, with $f_j$ uniformly $C^{1,1}$.
In fact the first derivatives are uniformly bounded by the
individual stress estimates. A first difference quotient of
step $h$ differs from that derivative by $O(|h|)$ uniformly in
the volume. Taking the volume limit first proves convergence
of the derivatives. This argument also identifies derivatives
in any fixed homogeneous direction in the regular box, allowing
one parameter per direction of an edge and per occurrence in a
translated weak rule.

Here is a uniform comparison with the linear volume in
Section~\ref{lin:sec}. Use the tori $\Lambda/n\Lambda$ with
$N=n^d$. If $F_{j,n}(s)$ is the total centered log integral
on the mean-zero space with the site constant omitted, and
$s_-=s-\varepsilon/2$, then
\begin{align*}
 s_-^{d(N-1)} Z_n(c_1L)e^{-N\eta_t}
      \ \le\ e^{F_{j,n}(s)}
      \ \le\ s^{d(N-1)} Z_n(\infty)e^{N\eta_t},
 \qquad \eta_t=o(1).
\end{align*}
Here $\eta_t$ bounds the sum of the weak suprema per site by
\eqref{pass:sum}. For the upper bound discard the caps and keep
the lower inequalities. For the lower bound a field in
$s_-\mathcal P_n(c_1L)$ has every lower clearance at least
$2s-2s_-=\varepsilon$ and $|s b+D_eu|\le 2s+s_-\sqrt d\,c_1 L$.
Choose $c_1$ small enough for all cap components to be flat.
Using \eqref{lin:tails} and \eqref{lin:constant}, with
$s_{\rm lin}$ denoting the entropy constant of
Theorem~\ref{fv:pressure}, we get
\[
       f_j(s)=s_{\rm lin}+d\log s+
                O(\varepsilon+e^{-cL}+\eta_t)
\]
uniformly in $s,j$.

The function
\begin{equation}\label{ca:def}
              p_j(s)=\frac{H_j+f_j(s)}{a(s)^d}
\end{equation}
has a unique maximizer $s_j$ on the chosen interval. Indeed
$p_j(s)-p_j(1)$ converges uniformly to $d(\log s-s+1)$, and
$p_j''=a^{-d} f_j''+O(t^{-1})$ almost everywhere by the
preceding bounds. The maximum is interior and tends to one
uniformly in $j$. Write $a_j=a(s_j)$ and $p_j=p_j(s_j)$.
Then $p_j/t=1+o(1)$ and
\begin{equation}\label{ca:match}
                H_j+f_j(s_j)=p_j a_j^d,\qquad
                f'_j(s_j)=(p_j/t)d a_j^{d-1}.
\end{equation}

For $i<j$ the auxiliary regular rules of births $l<h(i)$
agree in the two calculations. To see this, compare the
unobstructed singleton formulas in order of birth. A physical
index of birth $k\ge i$ is dormant until $h(k)+1>h(i)$.
If present on the determining patch it prohibits the proposed
move, so cannot occur among the erased terms there. If absent
it contributes one. Data outside the determining patch cancel.
The log activity per site cancels in the ratio since the
auxiliary positions have fixed labels. Earlier regular rules
therefore agree by induction, using the same deterministic
extensions and the same lists of codes. The remaining site changes and smooth
terms per site are bounded by $C\exp(-c m^a_{h(i)})$ using
\eqref{pass:sum} on both tails and $m^a_{h(i)}\asymp m_i^p$.
This bounds the sup norm of $p_j(s)-p_i(s)$ on the interval.
Hence strong concavity yields
\begin{equation}\label{ca:drift}
 |p_j-p_i|+|s_j-s_i|^2\le C e^{-c m^a_{h(i)}} .
\end{equation}
In particular $(r_i^p)^d|s_j-s_i|^2=o(m_i^p)$ uniformly.

\paragraph{The homogeneous derivatives.}
Use equivariant rules under $P=\operatorname{Aut}(\Lambda)$,
including the extensions to independent edge arguments. For
the physical rules use the coefficients with their random
readings and physical mesh rotations already averaged. The
symmetric tori $\Lambda/n\Lambda$ are preserved by $P$.
Thus the common derivative in an individual allowance is a
scalar $\lambda$, and the aggregate derivative in the vector
offset of an edge, including all its cap and weak occurrences,
is $\gamma n_b$ in the orientation $b$, with the same
$\gamma$ on all steps. Indeed $P$ acts transitively on the
minimal vectors, and the stabilizer of $b$ fixes just
$\mathbb R b$ pointwise. In the Golay coordinates of
\cite{localCS} take $b=(4,4,0,\ldots,0)/\sqrt8$. Sign changes
on octads missing the first two coordinates force all other
coordinates to vanish. Indeed in the Steiner system $S(5,8,24)$
each other coordinate lies in $253$ octads, only $77$ of which
also contain the first coordinate, and likewise for the second.
A permutation in $M_{24}$ interchanges the first two coordinates.
These assertions pass to the limit by the derivative comparison.
The individual cap and weak bounds give $|\gamma|\le C e^{-cL}$.
The $s$-derivative of each allowance is two and the derivative
of its vector input is $b$. Since $n_b\cdot b=2$ and there
are $K/2$ edges per site, \eqref{ca:match} gives
\begin{equation}\label{ca:radial}
 \lambda+\gamma=\frac{p_j}{t}\frac{d a_j^{d-1}}K,\qquad
               |\gamma|\le C e^{-cL}.
\end{equation}

\section{Reading several physical tests in one auxiliary integral}
\label{jo:sec}

Conditional on the particle positions, a physical test samples
an auxiliary process on a band. We will replace a product of
these experiments by observations of \emph{one} process, before
specifying its surviving marks. We then identify the observations
that survive the removal of temporary walls. We adapt
\cite[Sections 19, 20 and 26, in particular (134) and (179)]{RD}
to frames in $O(24)$.

\subsection{The domains and the order of choices}

Use the scales of Section~\ref{pass:sec}. A test at physical
level $i$ observes the auxiliary process at time $h(i)=h(0)+i$,
after $h(i)$ passes and the activations due at that time.
Its physical list contains the births $k<i$, since birth $k$
activates at $h(k)+1$. Recall that
\[
 r_i^p=C_*R_{h(i)}^a,\qquad
 \zeta m_i^p\le m_{h(i)}^a<\tau\zeta m_i^p .
\]
As before, $B>2\tau$ is chosen large after the reach constants.

Here is one choice of the regions. Work in a numbered frame
of Lemma~\ref{lg:packets}. Let $T$ carry the coordinate grid
of Section~\ref{ax:sec} to the material lattice. Fix
$0<c_-\le 1\le c_+$ with
$c_-|n|_\infty\le |Tn|\le c_+|n|_\infty$.
Use cubical exchange windows within
$s/10\le |n|_\infty\le s$, where
$s=\lfloor {\mathcal K}r_i^p/(10c_+)\rfloor$. Fixed changes to the
inner ratio are harmless by changing the constants below.
Use as observed band the round annulus
\[
         c_-s/40\le |v|\le 2c_+s
\]
and as determining region an enlargement, for instance
$c_-s/80\le |v|\le 3c_+s$. The observed band includes the
traces and a proportional margin on either side of all numerical
queries. More precisely, test for obstructions on the whole
observed band. Take the translation average and perform the
site test on $c_-s/20\le |v|\le 1.1c_+s$. The block and window
tests fit inside this smaller band, and the enlargement for
Lemma~\ref{ax:kernel} still fits strictly inside the observed
band. There is room in it for a fixed auxiliary separating
surface beyond the windows, with material radius between
$1.4c_+s$ and $1.6c_+s$, chosen off the lattice shells.
Take $\mathcal K$ large in terms of $c_\pm$. Then even the determining
region has proportional buffers in the clear physical frame,
between its inner trigger set and its physical cut of radius
$2{\mathcal K}r_i^p$. All these inclusions allow a fixed number of additional
layers. In particular a coordinate step crossing several layers
of a cube causes no change to the round cut.

Retain at most one test per earlier rejection on the present
physical configuration. Their determining regions are disjoint,
with gap at least a fixed fraction of the larger radius in
each pair. Indeed the smaller test has a trigger still present
in the larger prefix. It lies in the larger hole or outside
the larger clear frame. All queries of the smaller test are
within $O(\mathcal K r_{i-1}^p)$ of that trigger, where $i$ is
the larger level. Apply \eqref{lg:radial} and the buffers above.
At equal levels use class separation. The same proof separates
earlier interior tests from the current success even in a
shortened slot. One legal realization suffices for these checks.
Graph distances give the corresponding lower bounds up to
fixed factors since each step has bounded physical length.

For each reading take the finite mesh of orientations after
left multiplication by an independent Haar element of $O(d)$.
Use a mesh fine enough for the rounding in
Section~\ref{fr:subchoice}, namely with spacing at most
$t^{-1}\sqrt{\xi m_i^p/s^d}$ times a sufficiently small
constant. The logarithm of its cardinality can be taken to be
$O(\log(2+ts))$, by covering the bounded set of matrices in
the ambient Euclidean space. Keep the candidates of the determinant sign recorded
for this reading, in the original mesh order. This is a net
on the required component, since opposite components have
operator-norm separation two.
The average over material readings of a class is as in
Section~\ref{lg:section}. In each reading use material coordinate
partitions and compare positions in axes pulled back by the
candidate frame. Under a physical orthogonal change $W$, replace
each Haar element by its left translate by $W$. This preserves
the joint distribution and every scalar test, including the
choice of a winning index if ties are resolved by the order.
Translation of all physical positions cancels in the tests.
For example the field compared to the affine placement $aQ$
can be written $tQ^{\mathsf T}(X_v-X_*)-ta v$, with $X_*$
a retained anchor, and one subtracts its common sample average.
Use as $X_*$ in a current insertion a numbered point of the
original fixed physical trace. The earlier tests need no
translation bins, so there the choice of origin cancels.
Bins of that average, used only in the upper bound, have mesh
$s^{-d/2}$ in these axes as in Proposition~\ref{ax:exchange}.
The log count is $O(\log(2+ts))$ by the diameter bound on
the chart. This operation uses the \emph{observed} positions.
In particular the construction does not require a material
reflection to interchange the two components of $O(d)$.

At fixed physical positions, reading and Haar element, use
independent auxiliary experiments for the candidate frames.
Failure at $Q$ means an obstruction on the observed band or,
on a clear band, failure of the numerical conditions of
Section~\ref{ax:sec} with block threshold $T=\epsilon_p m_i^p$.
If $P_Q$ is its conditional probability, the rejection weight
before averaging is
\[
        e^{-\rho_p m_i^p}+(1-e^{-\rho_p m_i^p})\prod_Q P_Q .
\]
Use $G=1$ in \eqref{pass:draw}. The new physical filling is
independent of the trials, so the draw needs no additional
parameter. Average the decision over the Haar element and
the class readings.

For an upper bound expand each average separately. For the
current acceptance sum over a successful candidate and its
translation bin. The other trials integrate to one after
dropping the requirement that a given winner be first.
This union bound costs $O(\log(2+ts))=o(m_i^p)$ in the logarithm.
For these fixed data choose the gauge of Section~\ref{fr:subchoice}
before sampling any global auxiliary marks or additional pins.
The success and its bin are still imposed in the integral.
For each earlier rejection keep either its floor or the one
failure factor selected by this gauge. Bound the other factors
by one. Tests paid for separately can be dropped altogether.

On the determining regions take the chosen constant gauges,
continuing the winning gauge through the remaining outer
chart in an insertion. In the sample at level $i$ use $a_i$.
Rounding the gauge and changing to the comparison dilation
$a_j$ have total squared thermal gradient cost at most
$C\xi m_i^p+o(m_i^p)$ on this patch, by \eqref{ca:drift}.
The original acceptance rule uses all candidates and is
independent of the gauge chosen for this bound.

\paragraph{Zero normalizers.}
We use numerical rejections everywhere, even at data with
$Z_0=0$. Indeed the induction estimate at each earlier physical
grade bounds the old integral \emph{with the numerical
acceptance} by a finite multiple of $Z_0$ at fixed trace.
For one proposed move sum out all other choices. The old
domain is contained in the shortened one, and the exterior
factor in \eqref{pass:compare} is common. Fubini and the finite
number of attempts therefore give zero input mass to an
accepted move with $Z_0=0$. Rejecting it in the process has no
effect on the law. Use the numerical formula as the density
version in all reverse integrals, setting an accepted summand
with zero denominator to zero. This reasoning precedes any
enlargement of the domain. For the current grade the estimate
is again proved on the entire numerical acceptance.

\subsection{The conditional laws}

Fix the physical configuration. Begin by independently splitting
each eligible edge by \eqref{pass:edge} and each included physical
factor by presence with probability $U_\alpha/(1+U_\alpha)$.
The two outcomes sum to the original weight on either graph.
Use the fixed lists and deterministic footprints of
Sections~\ref{pass:sec}--\ref{pass:walls}, including dummy
codes. We need two consequences of those definitions.
\begin{enumerate}
\item Given the local flags, a decision and the associated
regular draw at level $l$ have range at most $CR_l^a$. All
prefix flags on the changed side can be cleared locally.
\item Each ordinary coin of order $n\ge2$ reads only its
predetermined certificate of diameter at most $CnR_l^a$,
including earlier flags. There are at most $(CR_l^a)^{Cn}$
such coins per vertex. Given the post-move state they are
independent, with probabilities at most $C e^{-cnm_l^a}$.
\end{enumerate}

Let $u$ run over the tests retained above, with level $i_u$,
observation time $h_u=h(i_u)$, radius $s_u$ and observed band
$D_u$. For a local experiment at time $h=h_u$ and scale
$s=s_u$ restrict the new random tag choices of each level
$l<h$ to orders with
\[
                C n R_l^a\le w_l,\qquad
                w_l=c_*s\,2^{l-h}.
\]
Here $C$ bounds the entire footprint diameter and $c_*$ is a
small fixed constant. Only the issued random labels are
restricted. In particular the coefficient formulas keep
all required sums over interior states, including old marks.
Read the positions and union of occupied sets on $D_u$ at
time $h_u$, denoting this observation by $O_u$.

On the entire graph run the auxiliary calculation through
time $J\ge\max h_u$ with the physical list of the integral.
Require on each determining region the prescribed constant
gauge and the full local list, with no geometric pin or
permanent prohibition there. These are the buffered regions
chosen above. From level $h_u$ on, prohibit any move whose
determining neighborhood meets $D_u$, irrespective of the
observation. Write $\mathbb P$ for the conditional global law.
Let $\mathcal N$ exclude, for every $u$, survival at $J$ of
any physical index of birth $k\ge i_u$ centered within
$C'R_{h(k)}^a$ of its determining region. Take $C'$ greater
than ten times the footprint constant.

\begin{proposition}\label{jo:dom}
For any nonnegative measurable functions $f_u$ of the indicated
observations, with $q$ retained tests,
\begin{equation}\label{jo:joint}
 \prod_u\mathbb E_{{\rm loc},u} f_u(O_u)
 \le \exp(o(1)q)\,
      \mathbb E_{\mathbb P}
        \left[{\bf1}_{\mathcal N}\prod_u f_u(O_u)\right].
\end{equation}
The error tends to zero uniformly in all the tests. The
observations on the right can be read on the terminal carrier.
\end{proposition}
\begin{proof}
Work backwards for one observation, keeping all the prefix flags
needed at the queried sites, as well as the positions. We use
deterministic supersets of the queries, allowing every answer to
a search. At time $l+1$ do the following.
\begin{enumerate}
\item Read any activations due then from the original physical
coins. Each such index was protected up to that instant.
The same applies to dormant wall flags. This includes time
$h$ itself. The required centers, their original arguments and
the initial edge tosses are terminal queries of this backwards
construction. They need no further evolution. All their ranges
are at most $CR_{h-1}^a$, since local births have $k<i_u$.
\item Include the complete certificates of all retained coins
of birth $l$ whose footprints can meet the current set. This
enlarges the required post-move region by at most $w_l$.
The coin parameters depend on the surviving earlier flags
there, even when the coefficients sum over old interiors of
arbitrarily high order.
\item Include every move capable of altering these positions
or flags, together with its decisions and all draw arguments.
This adds at most $CR_l^a$ to the region required at time $l$.
Erasure of a mark touching the region entails a move there,
regardless of the mark's diameter.
\end{enumerate}
The terminal queries in the first step enlarge the final union
only once. The total reach beyond $D_u$ is at most
\[
 C R_{h-1}^a+C\sum_{l<h}(R_l^a+w_l)
             \le C_1R_{h-1}^a+C_1c_*s .
\]
Take $c_*$ small and $B$ large. Since $s\asymp R_h^a$, all
queries and their buffers fit in the determining region.
All retained lists are finite at fixed $h$. To decide which of
the countably many long codes to suppress in the comparison
below we use only their fixed footprints.

In particular one can run it in a larger annulus, with constant
candidate gauge, a fixed collar, the indicated physical list
and the specified truncation of issued coins. Use full
coefficient formulas with those boundary conditions. The
observation law is independent of the boundary layers by the
reach bound. Each move glues back to the original realization
by Lemma~\ref{lg:motion}. Thus positive local success for a
candidate and bin supplies a witness with the prescribed
geometric pins in Section~\ref{fr:subchoice}, before choosing
the global gauge. The minimization there uses the fixed data
and bin alone.

Modify the global experiment by forcing absence at the first
toss of the physical indices listed in $\mathcal N$.
The likelihood cost in the logarithm per test is at most
\[
             C\sum_{k\ge i_u}(s_u+R_k^p)^C e^{-c m_k^p}=o(1).
\]
Indeed each forced toss costs $1+U_\alpha$, and graph balls
of radius $b$ contain $O((1+b)^{24})$ sites by packing in a
witness. An initial index needed by another local run would
have $k<i_{u'}$, so its reach is much smaller than the
separation from that larger test. No needed toss is suppressed.
Until the observation at $h_u$, the removed higher births
would be dormant. With their flags absent, the deterministic
kernels in the queried region are those for the shorter list.
In fact a dormant index cannot occur among the erased marks
in a coefficient at that time. Apply this argument recursively
to the earlier coefficient formulas, with the same deterministic
parameters and the same permanent boundary conventions.

At $l<h_u$ force absent all long codes violating the order
threshold whose footprints meet the region queried for birth
$l$ in step 2. Take the union of these deterministic lists over
the tests. A retained coin needed by a different experiment
cannot be suppressed, since its whole footprint lies in its
own disjoint determining region.
Conditionally on any state after the moves the log likelihood
cost per band at that level is bounded by
\begin{equation}\label{jo:long}
 C\sum_{n:\,C n R_l^a>w_l}
       (s+nR_l^a)^C(CR_l^a)^{Cn}\exp(-c n m_l^a).
\end{equation}
Indeed only roots within the indicated distance need be
counted, also for an invalid code. The threshold implies
$n\ge c'(B/2)^{h-l}$. In particular $h-l\le C\log(2+n)$
and $\log s\le\log R_l^a+C\log(2+n)$.
Uniformly in $l$, $\log(2+R_l^a)=o(m_l^a)$.
All the counting factors are therefore absorbed by half the
exponent for large $t$. Since
$n m_l^a\ge c'm_h^a(B/(2\tau))^{h-l}$, the sum of
\eqref{jo:long} over $l<h$ is $o(1)$ uniformly in $h$.

Use independent random variables for the initial tosses, the
class decisions, the resamplings and the new codes, indexed
by levels and graph addresses. For coupling only, a class may
be identified by the least vertex in a fixed enumeration of
its possible centers, before drawing its random reading.
Proceed forward in the regions just found. On identical data
the classes and all their conditional laws agree. The omitted
flags are absent and every retained coin has the local
parameter. Protection of another band cannot be read by
these local queries before observation, by the buffers and
scale separation. Hence under the modified global law the
observations have the independent local distributions.
The modified path law is supported on $\mathcal N$.
Its density relative to the global path law is bounded by
$\exp(o(1)q)$ by successive conditional integration of the
preceding bounds. For countably many coins use finite
cylinder bounds and the monotone class theorem,
or the convergent product of the forced absence probabilities.
Dropping all path restrictions except the terminal
$\mathcal N$ proves \eqref{jo:joint} for bounded observations.
For general nonnegative functions take $f_u\wedge n$ at every
test and let $n$ increase to infinity. The product on the left
is understood as the integral under the product law.

Finally protection fixes positions on $D_u$. A surviving mark
meeting $D_u$ at time $h_u$ can be erased only by a move
containing its whole occupied set, hence cannot be erased.
Ignore later births and later activations in reading $O_u$.
This proves the terminal assertion.
\end{proof}

\subsection{Removing temporary walls with observations present}

We carry the failure and binned success indicators through
the remote comparison, as in
\cite[Lemma 19.1 and Sections 19.2--19.5]{RD}.
Fix the physical graph, geometric pins, surviving physical
tags, readings and rejection branches. The graph and prefix
flags determine their searches, hence the bands as sets of
labels. Bound the physical tags and exceptional summands by
their uniform estimates, keeping every regular physical factor.
Now integrating \eqref{jo:joint} over physical positions gives
precisely the initial measure needed in \eqref{pass:prefix}.
No extra test of the initial positions is carried forward.

For a set $G$ of surviving physical indices of common activation
time $b$, write $V$ for the union of their enlarged footprints.
Apply Lemma~\ref{pass:remote} to their temporary walls.
The remote variables in \eqref{pass:unblock} include all
surviving labels meeting the remote part, even long tags,
and all other still dormant indices at activation.
Use the product \eqref{pass:later} at the terminal coordinates.
At times from $b$ onward retain $V$ in the occupied union
by replacement marks. We check that the observations used
here are among the allowed multipliers.

For an observation at $h_u\ge b$, the occupied union agrees
at that prefix. A numerical test on the clear alternative
uses only remote positions, including traces and the fixed
retained origin used to form the translation bin. On the
obstructed alternative it suffices to read the occupied union.
In particular we transfer only the indicator of failure in
this case. We do not retain the positions sampled on an
obstructed band in the descent.
If $h_u<b$, the terminal restriction $\mathcal N$ excludes
any member of $G$ whose footprint could reach that observation.
This explains the need to retain $\mathcal N$ even after
discarding all the other forced-absence restrictions.

Descend by complete grades, starting with the largest activation
time. For a forbidden index of birth $k\ge i_u$ its footprint
is within $2C'R_{h(k)}^a$ of the determining region for $u$.
At a larger birth $k'>k$ every allowed enlarged footprint lies
at least $C'R_{h(k')}^a/2$ away from that same region. Since
$B$ is large these sets are disjoint. Absence of the smaller
index is therefore a permitted remote condition during the
larger comparison. At its own grade sum over just the allowed
patterns. The factor through the current activation time with
that grade absent is the exact earlier measure with the
processed grades absent initially, since none of them could
have been erased by then. This allows the next descent.
One may retain exterior indices throughout by applying the
comparison only to the specified interior subset of a grade.
These arguments do not transfer arbitrary functions of hidden
coordinates in \eqref{jo:joint}. They transfer the observations
just listed. Split by extra pins, surviving ordinary tags and
numerical failure records on the resulting measure.

\paragraph{Local charge for an observed obstruction.}
We apply the local mass estimate proved in
Section~\ref{en:components}, following \cite[Section 22.1]{RD}.
In the determining buffer of $D_u$ the graph is complete,
the gauge is constant and no protection is active before
$h_u$. Temporary walls have just been removed. Thus the
observation of an obstruction has at least
$m_{h_u}^a\ge\zeta m_{i_u}^p$ mass in this buffer.
For disjoint tests these are disjoint amounts even for one
tag reaching several bands. A fixed fraction of the charge
can be reserved before summation over the auxiliary records.
The additional unavailable addresses and exceptional factors
from protection starting at $h_u$ cost at most
\[
           C\sum_{l\ge h_u}(s_u+R_l^a)^C e^{-c m_l^a}=o(1)
\]
per test. The remaining, clear failures use
Proposition~\ref{ax:witness} with the joint short-row records.
An earlier retained auxiliary rejection has a surviving trigger
within $O(R_{h_u-1}^a)$ of its test, so its numerical band
misses the interior numerical region of a clear observation.
Later moves reaching that region are prohibited. Hence the
two sets of numerical records can use the same joint estimate.

\subsection{The exterior measure for a physical insertion}
\label{jo:exterior}

At physical level $j$ take $J=h(j)$ and fix the winning
candidate $Q_0$, bin, reading and physical trace. Let $Z_0$
be the integral of the ideal physical filling, retaining every
factor with a free argument, even at exterior centers. Omit
purely fixed factors on both graphs. Run the auxiliary process
on the numbered ideal graph through $J$ with constant gauge
$Q_0$. Initial splittings and all passes preserve the mass
$Z_0$. Use the same permanent wall and exterior collar at the
physical cut on both graphs. If fixed collar vertices are
included, give them their universal tag lists and activity
shifts, summing their tags as usual, but no initial activity
or Lebesgue factor. Earlier observations on the old graph lie
deep inside the hole of the success band. Its own protection
starts only at $J$.

Use the auxiliary surface chosen beyond the exchange windows.
This cut separates \emph{labels}. Its exterior consists of
the common labels continued from the physical trace. Let $e$
specify their terminal positions and surviving marks. Require
the exterior part of the observed band clear in $e$ and its
remaining part clear in the inner integral. All included
physical indices have activated by $J$.

\begin{lemma}\label{jo:exteriorlemma}
There is a common positive exterior measure $\lambda(de)$
for the ideal and old integrals so restricted. Let $I_0(e)$
be the ideal inner integral with no surviving inner marks
and no numerical success condition. Then
\begin{equation}\label{jo:bound}
                   \int I_0(e)\,\lambda(de)\le Z_0 .
\end{equation}
The comparison removing the inner temporary walls in the old
integral is valid at $\lambda$-almost every $e$ for the
unnormalized inner measures.
\end{lemma}
\begin{proof}
In \eqref{pass:prefix} assign every interaction with an inner
argument to the inner integral. Define $\lambda$ by multiplying
the remaining factors against exterior thermal and counting
measure. This uses a single exterior coordinate space. The
physical trace labels the common annulus uniquely and cancels
its permutation factorial as in Proposition~\ref{pass:law}.
A multiplicity for choices of the old inner graph belongs
entirely on the inner side.

We verify that the exterior prescription is common. A surviving
certificate cannot cross the clear band by bounded steps.
Even for an invalid code or a tree of arbitrary order, a first
difference in a search between the two graphs would require
a visit to that band. Hence the exterior codes and weights
agree. Absent codes leave only the common site constants.
The same clear band separates enlarged physical indices.
All other earlier searches have radius at most
$C(R_{J-1}^a+R_{j-1}^p)$, omitting the physical term for
$j=0$. This is smaller than the clear margins. There is no
trigger or prohibition near the auxiliary cut, so only regular
terms cross it. The constant gauge and physical wall agree
throughout the exterior. The restriction $\mathcal N$ from
earlier observations concerns only interior indices since
$k<j$, and the current test imposes none.

For an old sector with a realization, Lemma~\ref{lg:motion}
reduces the graph constraints to local tests. On the ideal
side the complete ball with the numbered trace gives this
directly by Lemma~\ref{lg:rigid}, exclusion and gluing, even
without a prior realization. Thus $\lambda$ imposes no condition
of extendibility into either interior. At $e$ with no legal
ideal extension the ideal inner integral is zero. Elsewhere
the ideal restriction to no inner marks leaves the regular
formulas, including the universal activity shifts. Integrating
this restriction of a positive measure gives \eqref{jo:bound}.

In particular the ideal inner graph tests and the tests
affected by exchange on either graph follow from the cap
and tangent inequalities. On the required fixed paths the
caps give errors $CL/t=o(\delta)$ about the constant frame
with the prescribed sign, and the tangent inequalities give
hard exclusion. Thus positivity obtained by the exchange is
positivity on the original ideal domain, including in the
argument ruling out an accepted old part at $Z_0=0$.

On the old side multiply the terminal measure by any bounded
nonnegative measurable function of $e$ before the descent.
At each grade remove only the surviving physical indices on
the inside. Each enlarged footprint so removed lies strictly
inside the hole of the clear band. In the remote
marginal comparison the exterior labels and coordinates,
including the absence of marks reaching the collar, are
therefore preserved. Later tag choices are fixed during the
comparison of the products and summed afterwards. Physical
indices in the exterior retain their exact weights, including
the effects of all their temporary walls. This proves the
inequality of integrated measures for every such multiplier.
Taking densities with respect to the common exterior measure
gives the asserted almost-everywhere inequality. For the
measure statement first use a countable generating algebra
of the remaining observed data, then monotone classes.
Throughout, the exterior is specified at the output.
There is no division by a conditional probability of producing
that exterior.
\end{proof}

Consequently when comparing an old part at fixed $e$ by
Proposition~\ref{ax:exchange}, the normalizer on its ideal side
is $I_0(e)$. Positive mass of an admissible old part implies
$I_0(e)>0$ by the exchange. After the inner comparison one
integrates with \eqref{jo:bound}, retaining the full physical
normalization also when the two original particle counts differ.

\section{The sum over surviving defects and marks}\label{en:section}

An isolated defect survives a pass away from walls only if
a test rejects its packet or, in physical space, there is a
vacant annulus. Defects close enough to interfere can share
the cost of recording their positions. We quantify this
argument on the changing physical graph and the fixed
auxiliary graph, following \cite[Sections~21--22]{RD} and
\cite[Section~16]{OneWell}. The two initial estimates for
spheres concern a thin shell at contact and the propagation
of a large increment in a material ball.

\subsection{Scales and conventions}\label{en:scales}

Recall from Section~\ref{pass:sec} that $r_i=r_0B^i$,
$R_i=C_Rr_i$ with $C_R=10^5\mathcal K$ and $m_i=m_0\tau^i$
in both procedures. Put $\alpha=\log_B\tau$. The choice
of $h(0)$ gives
\[
 r_i^p=C_*R_{h(i)}^a,\qquad
 \zeta m_i^p\le m_{h(i)}^a<\tau\zeta m_i^p,\qquad
 R_0^p\asymp L^{N_0}(m_0^p/L^{20})^{1/\alpha}.
\]
In particular $R_0^p\gg t^3$ for the small $\alpha$ used below.

For either sequence, any $c>0$, fixed $P\ge0$ and sufficiently
small $\nu>0$, we have
\begin{equation}\label{en:clock}
 \sum_{i\ge k}R_i^P e^{-c m_i}\le C e^{-c m_k/2},\qquad
 \sum_{i\ge0}\frac{\log(2R_i)+R_i^\nu}{m_{\max(0,i-1)}}
 \le C_\nu\frac{R_0^\nu}{m_0}=o_t(1).
\end{equation}
Indeed $\log R_i=o(m_i)$ uniformly, and
$\tau^n\ge1+n(\tau-1)$ bounds the first tail. For the second
sum take $\nu<\min(1/N_0,\alpha/2)$ and sum a geometric
series. For the physical sequence the right side still tends to
zero after multiplication by any fixed power of $L$ since
the power of $t$ is $\nu/\alpha-1<0$.

A sector specifies the discrete graph where relevant and the marks.
We count surviving objects on the same graph through the successive
prefixes of its data. At time $i$ these are the marks of birth
strictly before $i$, including activations due at time $i$ and
the surviving initial occupations. These are prefixes of the
terminal density \eqref{pass:prefix} or \eqref{pass:later}.
In particular the objects we count can only accumulate as
the prefix is enlarged. The forward random evolution itself
need not have this monotonicity.
A tag of order $k$ born at $i$ enters after
the level-$i$ test. Its occupied set consists of the full determining
certificate, including the visited ends of failed searches. As in
Lemma~\ref{lg:locality} and \cite[Sections~3 and 5]{RD}, this set is
covered by $k$ balls of radius $C R_i$ joined by a tree of steps of
length at most $C R_i$, starting at the carrier. A failed search can
be padded with repeated centers. At a given carrier there are at most
$(C R_i)^{Ck}$ codes. The elementary integrations of order one are
part of the regular weight, so ordinary active tags have $k\ge2$.
We bound each sector conditionally on the preceding numerical
tests. The cost assigned to a rejection must therefore include
the sum over all records of that failure.

\subsection{Two costs at the marked edges}\label{en:marked}

Before integrating the endpoints of marked edges, fix the
geometric pins and the reference $Z$ of Section~\ref{fr:subchoice}.
Write $Y$ for a trial mean with the additional endpoints fixed.
For the pin and counting estimates include the mean penalty in
\[
 E'=1+E+\Xi+G_{\rm tr}
\]
with the notation of Proposition~\ref{ab:master}, setting
$\Xi=0$ in the auxiliary comparison. A fixed small fraction
of $E'$ is available there and in the physical comparison,
at the expense of $O(1+\Xi)$.

On a complete edge $e=(x,x+b)$ write $B_e=aQ_e b$ and
$\mathcal W=aO(d)$ in the physical comparison. In an auxiliary
insertion use $B_e=Q_0 A b$ and $\mathcal W=O(d)A$ on the
comparison torus, where $A=I+O(t^{-1})$ and $Q_0$ is the
anchor frame. Then $|B_e-Q_e b|\le C/t$ in either case, by
the frame mask in the second. The mean satisfies $|D_bY|\ge
2-C/t$ on the complete edges, and
\begin{equation}\label{en:inputs}
 \int\psi(t\operatorname{dist}(DY,\mathcal W))\le C E',
 \qquad
 \sum_e \chi_L\big(t(D_bY-B_e)\big)\le C L E' .
\end{equation}
These are \eqref{vol:err}, \eqref{fr:gauge} and
\eqref{vol:torus}. The right side of the Piola estimate
\eqref{fr:piolalog} is at most $C\log(2+t)E'$ by
\eqref{fr:min}, using the affine version on the auxiliary torus.

Split every edge with a free endpoint. Edges with both endpoints
fixed at the outset need no split. If such labels are used
at the permanent geometric collar, count their patterns
separately at cost $\exp(CD)$ and bound their weights by one. Denote by $\widehat J$ the
marked edges with at least one originally free endpoint. This
is the set $J$ of Proposition~\ref{ab:master}. In the count below
let $J\subset\widehat J$ consist of the edges with both endpoints
originally free, and $J_\partial=\widehat J\setminus J$.
Only the fixed geometric collar can contribute to $J_\partial$,
and $|J_\partial|\le CD$. In a conditional integral at a clear
cut there are no marked edges at the cut. Use subscripts $v,s$ on
each of these sets for the two alternatives below.

Let $0<c_1<1/2$ be fixed. An edge in $\widehat J_v$ has
$|t(D_bY(x)-Q_e b)|\ge c_1 L$ and the other marked edges, in
$\widehat J_s$, are called shell edges.
On a shell edge use the unit normal $n_e=Q_e b/2$ of its prescribed tangent
plane. For $u=t(D_bY(x)-2n_e)$ the small-vector condition gives
$|u|\le CL$, and the shell has
\begin{equation}\label{en:shell}
      -C L^2/t\le n_e\cdot u\le t^{-1/4}.
\end{equation}
Indeed these endpoints are actual pins, so the lower bound follows
by squaring the hard exclusion. The upper bound is the width of
the rounded lower wall. In fact $|u|<c_1L$ makes every cap
cost zero in \eqref{pass:edge}, including after symmetrization.
Then a positive complementary weight requires
$n_e\cdot u<t^{-1/4}$. All normals are fixed before integrating
these pins.

\begin{lemma}\label{en:pin}
Let $z$ list the additional pin coordinates in thermal units,
each site once. For every fixed $c>0$,
\[
 \int \sup_{Y:\,tY_{\rm added}=z} e^{-cE'(Y)}\,dz
 \le \exp\{C|\widehat J|\log\log t-c'\log t\,|\widehat J_s|\}.
\]
The supremum is over admissible means in the stated sector,
with the original pins fixed. It is zero on an empty set.
The assertion applies on the finite pinned complexes of
Lemma~\ref{fr:piola}, and on bounded-shape comparison tori with
a fixed pin or a quadratic anchor on a prescribed mean
with nonnegative weights summing to one. The
coefficient of this quadratic cost in the thermal mean is bounded
below by a fixed positive constant.
\end{lemma}

\begin{proof}
Put $u=t(Y-Z)\circ Z^{-1}$ and extend by zero as in
Lemma~\ref{fr:piola}. For the list $q$ take the scalar entries of
$Du/\log t$ on the simplices, appending the penalized thermal
mean if present. The shapes and volumes of the simplices are
uniformly controlled. Thus \eqref{fr:piolalog} and
$\psi(s/b)\le\psi(s)/b$ for $b\ge1$ give
$\sum_i\psi(q_i)\le CE'$.

Each additional thermal coordinate divided by $\log t$ is an
affine function of $q$ with uniformly bounded row norm. Indeed
the Sobolev argument at \eqref{pm:sob} bounds point evaluations
by $C\|Du\|_2$ on a pinned complex. On a complete torus it
gives this bound after subtracting the spatial mean. Evaluation
at a pin then fixes the constant, or one uses the appended mean,
whose difference from the spatial mean is bounded by the largest
centered value. Extend each row from the range of the list by
orthogonal projection. The offsets and rows use only the fixed
reference and the prescribed averaging weights.

For any $k$ such rows and any $c_2>0$ we use the projection
estimate of \cite[Lemma~4.2]{RD},
\[
 \int_{\mathbb R^k}\sup_{Tq=x}\exp\Big(-c_2\sum_i\psi(q_i)\Big)
 \,dx\le C_{c_2}^k .
\]
Here the offsets are translated away. If $T$ has deficient row rank,
its image has measure zero. Otherwise let $f$ be the density of
the image by $T$ of independent coordinates with density
proportional to $e^{-c_2 V(s)}$, $V(s)=\sqrt{1+s^2}-1$.
It is even and log concave by Pr\'ekopa's theorem
\cite{lin:prekopa}. Its second moment is $O(k)$ by the row
bound, so a ball of radius $C\sqrt k$ carries at least half
the mass. Hence $f(0)\ge c_3^k$. Translate the central fiber
by $\pm q$. Since
$V(z+a)+V(z-a)-2V(z)\le\min(a^2,2|a|)$, the arithmetic mean
of the translated integrands is at least the original one
times $\exp(-c_2\sum_i\psi(q_i))$. The coarea factor is the
same on all fibers. Thus $f(x)/f(0)$ dominates the supremum.
Taking $c_2$ small and undoing the scaling gives an integral
at most $(C\log t)^k$ for any retained coordinates with all
others optimized out.

Choose a matching of at least $c_4|\widehat J_s|$ shell edges
by the bounded degree. Rotate the coordinates at an originally
free endpoint of each matched edge so the first component is
parallel to $n_e$. Drop these first components from
the retained list. For fixed values of the rest,
\eqref{en:shell} confines each to an interval of length at most
$Ct^{-1/4}$ independently of the others. Apply the preceding
projection estimate to the retained list, whose row norms obey
the same bound under the rotations. Multiplication by these
interval lengths proves the claim. This argument integrates pins
shared by several marked edges just once. It also covers a marked
edge ending at the geometric collar, where the volume of the
originally free endpoint cannot simply be dropped.
\end{proof}

\begin{lemma}\label{en:ball}
Let $n_L$ be the size of a disjoint family of complete material
balls of radius $L$ centered at a chosen endpoint of each selected
edge of $J_v$. Require room for the interpolation and oscillation
$t\|Q_x-Q_y\|\le1$ in each ball. Then
\begin{equation}\label{en:ballprice}
                L |\widehat J_v|+L^{24} n_L\le C E'.
\end{equation}
\end{lemma}

\begin{proof}
Each vector in $\widehat J_v$ contributes at least $cL^2$
to the clipped sum in \eqref{en:inputs}, by the $O(1)$
difference in thermal units between the comparison and
prescribed steps. This holds even for a rotation by an angle
of order one. Count balls only at the edges in $J_v$, where
the center is free of the geometric collar. For these
balls we adapt \cite[Lemma~9.2]{RD}. Take a concentric subball
$U$ of radius $s=\beta L$ for a small fixed $\beta>0$. If
the first integral in \eqref{en:inputs} over $U$ exceeds $s^d$,
we have the required cost. Otherwise put
$f=t\operatorname{dist}(DY,aO(d))$ there, taking $a=1$ for
the nonscalar reference. Then
$\int_U f\le Cs^d$ by $z\le1+\psi(z)$ and the $O(1)$ change
in thermal units from $\mathcal W$ to $aO(d)$. On $\frac34 U$
also $\sup f\le Cs^d$, since each simplex meeting it lies in
$U$ and has volume bounded below.

Take the fit $P(x)=aQx+b_0$ in \eqref{fr:fit} on $\frac34 U$
and put $v=t(Y-P)$. Both bounds there give
\[
 \sum_{x\in\Lambda\cap\frac12 U}|v(x)|\le Cs^{d+1},\qquad
 \sup_{\frac12 U}|Dv|\le Cs^d .
\]
Indeed fixed simplex norms control vertex values by the
integral of $|v|$, and $\int_{\frac34 U} f^2\le Cs^{2d}$
controls the integral of $|Dv|^2$ on that same ball. For
steps in the inner third, expand
$|aQb+t^{-1}D_bv|^2\ge(2-C/t)^2$ to obtain
\begin{equation}\label{en:onesided}
               (Qb/2)\cdot D_bv(x)\ge -C-Cs^{2d}/t\ge-C'.
\end{equation}

Here $s^{2d}/t=O((\log t)^{48/40}/t)=o(1)$.

We claim that $|v(x)|\le C_0 s$ at both endpoints of the
central edge, with $C_0$ independent of $\beta$. Given fewer
than $d$ independent steps, the steps outside their span
still span the space. Indeed apply Lemma~\ref{star:gen}
to a nonzero normal. By symmetry and finiteness of the list
of spans we can therefore choose a new independent $b\in S$
with $(Qb/2)\cdot v\ge c|v|$ at the current site.
Starting at the indicated endpoint take between
one and $\lfloor s/(20d)\rfloor$ steps in the chosen direction,
then make a new choice at the resulting site. Iterate $d$ times.
All paths stay in the inner third. By \eqref{en:onesided} the
final norm is at least $c^d|v(x)|-C s$. There are at least
$c' s^d$ distinct endpoints, since for each ordered independent
list of directions an endpoint determines all step counts and
there are at most $K^d$ lists. The sum estimate on the half ball
proves the claim.

Take $\beta$ so small that $2C_0s<c_1 L/4$. The central
edge then has $t|(Q-Q_e)b|\ge c_1 L/2$, since $t|a-1|=O(1)$.
In the inner quarter of $U$, at least $cs^d$ translates
of this edge have both endpoint residuals at most $c_1L/16$.
Indeed the covering radius gives at least $c's^d$ potential
translates, and the sum estimate rules out at most
$C s^{d+1}/L=C\beta s^d$ of them. Decrease $\beta$ once more.
The midpoint frames differ by $O(1/t)$ on this ball.
Thus each such edge contributes at least $cL^2$ to the
clipped sum in \eqref{en:inputs}. The simplices and steps
used in either case have all their vertices in the selected
ball, so the costs add even in separately developed charts.
Summing the first integral and $1/L$ times the clipped sum
proves \eqref{en:ballprice}.
\end{proof}

\subsection{Components on the two graphs}\label{en:components}

We use one history up to time $j$ of the objects still present.
In a frame we sum over the old filling inside a prescribed clear
annulus at level $j$ with a nonempty core. In the physical case
take the cut at radius $100r_j\le s\le C R_j$ in that annulus,
with the chart from $s/2$ to $s$ prescribed. All inner triggers
are within $2r_j$ of the center by the covering argument
of Lemma~\ref{lg:packets}, which only uses the shortened
frame through $R_j/2$ for this assertion.
The earlier tests fit inside the cut since $R_{j-1}\ll r_j$.
In the auxiliary case the entire chart is fixed and the frame
has the corresponding buffer from unavailable tests. In a free
physical box $\Omega$ or on an unrestricted auxiliary graph we
must also allow objects near the boundary to remain untested.
We call such an obstruction to a test a wall.

\paragraph{Physical locations.}
Given a physical graph, geometric pins and tags, choose one
legal realization. Use the original cut and
numbered annular graph in a slot. Record bins for the $D$
deficient particles and the tag carriers in this realization.
Only the positions at pins are retained from this witness.

Write $V_\varnothing$ for the volume in \eqref{vol:full} at
distance greater than four from the particles.
Inside the box or the original retained cut this region is
invariant under legal changes at fixed graph and geometric
pins. Indeed if the nearest distance is at least two, a nearest
particle must be deficient. Otherwise its full patch would
cover the point two units along the segment to the query
point with radius strictly less than two, contradicting
minimality. Such a deficient particle is fixed. If the nearest
distance is less than two, even a moved particle's old position
is within two of a new particle by the unchanged filled
complex of Lemma~\ref{lg:motion}. Thus every point previously
within four remains within four. Interchange the realizations
to conclude.

In a frame we charge only vacant bands deep in the core.
Use \eqref{vol:cross} on the legal inner part of a witness at
the same pins before passing to the trial mean. The continuation
changes nothing near those bands, and no exclusion is required
on its artificial part.

\paragraph{Auxiliary locations.}
Use graph distance on the fixed material graph, scaled by a
fixed constant bounding both the physical step lengths and
the material step lengths in a complete chart. Equivalently
one may decrease all small diameter tolerances by this constant.
Complete material balls also have graph diameter bounded by a
fixed multiple of their radius on a buffered chart, since a
fixed lattice basis consists of bounded words in the contact
steps. No comparison in the other direction is required
between sites on opposite sides of a defect. A ball of radius
$R\ge1$ contains at most $CR^d$ sites by the bounded step lengths
and packing in a legal realization. Take all query sizes small
compared with the periods if a torus is used. The exceptional
addresses at level $i$ form a set $A_i$. Include a sufficiently
large $C R_i$ neighborhood of every geometric deficiency and
every compulsory pin, and of protected regions whose protection
begins at a time $h_U\le i$. An individual protected region has
diameter at most $C R_{h_U}$. For the geometric neighborhood one
can use physical distance in a fixed legal realization, since
every graph step has bounded physical length. Away from this
neighborhood the required material ball develops. Indeed the
physical ball with a sufficiently large constant enlargement
develops by Lemmas~\ref{lg:dev} and~\ref{lg:rigid}, and its
image contains the required material ball with its buffers.
Include also all sites whose enlarged developed ball has
oscillation of the transported frames in thermal units above
$c r_i^{-1000}$. All frame comparisons take place in the same
numbering on each such ball, and only on buffered stars where
\eqref{fr:gauge} is available. Include incomplete stencils
in the geometric exception. In a slot count addresses only
where an inner object can occur. All earlier determining
neighborhoods there lie beyond reach of the retained trace.
We discard a class rejection in the upper bound if \emph{any} of its possible
readings selects a candidate center failing a discrete eligibility
or wall test, or with frame mask below one. Make this decision
on the actual tests. The enlargement and threshold include
every trigger of any class so discarded. Membership of a
further point in this enlarged set does not cause another
discard. Failures of the numerical tests at admitted affine
candidates, including failures of the outer gate, are still
counted for a retained rejection.
Thus the sets $A_i$ are fixed before any auxiliary marks or
additional pin values. When defining geometric neighborhoods
keep one witness fixed throughout this sum. Which classes
actually occur and are discarded is decided on each prefix.

In the auxiliary calculation after removal of temporary walls,
an occupied cluster of diameter below $r_i/200$, isolated by
$C_5R_i$ and missing $A_i$, gives a retained rejection. Indeed
the complete developed ball gives a material frame about an
occupied site with empty testing annulus. Its class search and
every possible representative satisfy the gauge and eligibility
tests by the buffers. The paths detecting a competitor and
all its tests have graph reach at most $C_{\rm det}R_i$.
Take $C_5>2C_{\rm det}$, also larger than the diameter constant
of each packet. Thus isolation by $C_5R_i/2$ suffices here.
In a single framed auxiliary insertion we use the absence
of unavailable addresses in the determining regions of the
inner objects at all earlier times. In particular this holds
when the current ball has a full buffer and satisfies the stronger
current oscillation test, with $B$ sufficiently large. The
auxiliary wall introduced by freezing a trace for the descent
in Section~\ref{pass:walls} does not enter this count. Its
exact correction is carried through that comparison and the
inner occupied locations are separated from its strip.
No vacant volume enters the fixed graph calculation.

There is a bound
\begin{equation}\label{en:wall}
 |A_i|\le C R_i^{d+2002}
 \left(D+\sum_{v\sim w}\chi_1(t(Q_v-Q_w))+
               \#\{U:h_U\le i\}\right).
\end{equation}
Here $D$ may include geometric boundary exceptions and the
compulsory collar has size $O(D)$. Separately imposed walls add
their actual enlarged neighborhoods. To see the bound, a failed
oscillation test on a developed ball gives a step with thermal
difference at least $c' R_i^{-1001}$ by comparison along paths
of length $C R_i$. Such an edge is in at most $C R_i^d$
determining balls, and each geometric or protected region
costs at most $C R_i^d$ sites. In particular
\begin{equation}\label{en:wallpay}
 |A_0|e^{-cL}+\sum_{i<j}|A_i|e^{-c m_i^a}
 \le C e^{-c'L}(D+E')+ C\sum_{U:h_U\le j} e^{-c' m_{h_U}^a}
\end{equation}
when $h_U>0$ for all $U$ and there are no separately imposed
walls beyond those counted in \eqref{en:wall}. Indeed apply \eqref{fr:gauge} at one on complete stencils
and use the tail in \eqref{en:clock} from level zero or
$h_U$ respectively. The initial term also uses
$R_0^a=O(L^{N_0})$. These paths are all within a single
development, so no comparison around a hole occurs.
The left side of \eqref{en:wallpay} is independent of the
auxiliary sector, even though $E'$ on the right can depend
on the trial. We shall deduct the left side from each
trial's gain before optimizing or integrating any pins.

\paragraph{Initial objects.}
At physical time zero each deficient particle is an object of
mass $m_0^p$. In the auxiliary calculation record separately the pattern of
the $O(D)$ possible marked edges meeting compulsory pins. These
have at most $\exp(CD)$ patterns, including their types. The
integration at their originally free endpoints has already
been included in Lemma~\ref{en:pin}. Keep their real
occupation flags in the tests, treating their locations in
the location count as part of the wall. Include their fixed
search neighborhoods in $A_i$. In particular no retained
rejection need rely on a trigger there. We now describe the
objects for the edges in $J$.
Each shell edge is an object of mass $m_0^a$, with location its
two endpoints. For each large vector choose one endpoint and
test availability of its material $L$-ball. Require completeness,
a fixed buffer from compulsory pins and thermal frame oscillation
at most one. If necessary use a fixed enlargement for the buffer.
Take a maximal disjoint family among available balls. Assign each
available large vector to a selected ball it meets. The resulting
$n_L$ groups are objects of diameter $O(L)$ with mass $m_0^a$
each. All other large vectors are attached directly to the wall
before time zero at addresses in $A_0$. They retain their individual
costs. Indeed an incomplete or pinned $L$-ball is covered
by the geometric exception at scale zero, and an oscillation
above one is covered by the angular exception, since
$L\ll r_0^a$. These compulsory and initially unavailable
addresses must be counted even if $j=0$. These conventions are valid since
\[
     m_0^a=L^{20}=o(L^{24}),\qquad m_0^a=o(\log t).
\]
The cost for the first comparison comes from
Lemma~\ref{en:ball}, that for the second from
Lemma~\ref{en:pin}. In particular the shell sites do not require
a separate estimate on a ball.

\paragraph{Growth of mass.}
Hereafter use the parameters of the respective procedure.
At level $i<j$ join objects whose occupied locations are within
$C_5 R_i$, retaining all earlier joins. In a physical box attach
also to a single wall vertex $\partial$ when within $C_5R_i$
of its boundary. On the auxiliary graph attach to $\partial$
if a location meets $A_i$. Give the component of each retained
rejection an additional $\lambda m_i$, where
$0<\lambda<1/10$ and $1<\tau<1+\lambda$. All triggers of
that packet are in one component. We may use different $\lambda$
for the two sums. For a physical component off the wall still
below $m_{i+1}$ also give $\lambda m_i$ for a vacant annulus
as justified below. Finally introduce each ordinary tag of
order $k$ born at $i$ as an object with mass $.70 k m_i$.
In the auxiliary procedure a replacement for a surviving
physical factor of grade $l$ enters after $i=h(l)$, with
mass $2m_i$ and footprint of diameter $O(R_i)$.
Its index and center specify this footprint since
$R_l^p=C_R C_* R_{h(l)}^a$. Denote the resulting total masses by
\begin{align}
 \mathcal M_p&=m_0^p D+.70\sum_{\rm tags} k m_i^p
  +\lambda_p\sum_{\rm rej}m_i^p+
        \lambda_p\sum_{\rm vacant}m_i^p,\label{en:physicalmass}\\
 \mathcal M_a&=m_0^a(n_L+|J_s|)+.70\sum_{\rm tags} k m_i^a
  +2\sum_{\rm repl}m_i^a+\lambda_a\sum_{\rm rej}m_i^a .
       \label{en:auxmass}
\end{align}

Before the joins at $i$, including the terminal time $j$, every
component off the wall has mass $M\ge m_i$. For $i\ge1$ it has
diameter at most $C_4 R_{i-1} M/m_{i-1}$. This holds initially
with the separate diameter bound $O(1+L)$. For the induction a
merger of two components already has mass $2m_i$. An unmerged
one still below $\tau m_i$ has diameter below $r_i/200$, since
$C_4\tau^2 R_{i-1}<r_i/200$ on choosing $B$ sufficiently large.
Pick a trigger in it. On the auxiliary graph this gives the
retained rejection just proved. On the physical graph
Lemma~\ref{lg:packets} gives a rejection or an empty annulus
of radii $[R_i,2R_i]$ about this trigger. The free boundary and
every other component are farther than $C_5R_i$, and in a frame
the neighborhood fits inside the prescribed cut. We use the
geometric packet criterion on the single witnessing realization.
Whether the rejection is present is determined by the port graph
and the occupied prefix. A zero numerical acceptance still has
a rejection factor. In either case the new mass is at least
$(1+\lambda)m_i$. Newly introduced
objects have mass at least $1.4m_i$. For a merger add diameters
and join distances along a spanning tree. In units $R_iM/m_i$
this gives at most $C_4\tau/B+C_5+o_t(1)$. A new order-$k$ tag
has diameter at most $C k R_i$. Taking $C_4$ and then $B$ large
closes the induction. Thus $\mathcal M\ge m_j$ in a nonempty
frame, including when its only trigger is a replacement just
activated at time $j$. In the fixed graph frame there are
no unavailable initial marks. Its shortened eligibility
requires the entire determining patch and its mask, hence
every needed $L$-ball, including at $j=0$.

The middle vacant bands, of radii $[5R_i/4,7R_i/4]$, are
pairwise disjoint. At the same level use separation of the
components. At a later level $l$ an earlier center is still
a trigger, and so lies either within $r_l/200$ or beyond
$C_5 R_l$ of a new vacant center. Use $2R_i+r_l/200<R_l$.
The bands lie in the box or well inside the retained frame
and are at distance greater than four from all particles.
Consequently
\begin{equation}\label{en:vacpay}
 \sum_{\rm vacant}m_i^p\le C V_\varnothing
                  \sup_i m_i^p/(R_i^p)^d=o_t(1)V_\varnothing .
\end{equation}

\paragraph{Local mass for observations.}
Place each initial auxiliary mass at its representative site,
each rejection mass at one of its triggers, and $.70m_i^a$
at each of the $k$ covering centers of an ordinary tag born
at $i$, with repetitions. Place the replacement mass at its
center. Write $s_0=C L$ and $s_l=C_7 R_{l-1}^a$ for $l\ge1$,
with $C_7$ larger than all reach constants by a fixed factor,
then increase $B$ to ensure $6s_l<r_l^a/200$.
If $x$ is occupied at time $l$ and the ball of radius $2s_l$
about it misses all earlier $A_i$, there is mass at least
$m_l^a$ in the ball of radius $s_l$ from that prefix.
At $l=0$ we require the initial object not to be attached
directly to the wall. For $l>0$ the avoidance of $A_0$ by
the buffer already excludes initial wall objects there.

Indeed this holds at time zero by the group diameters.
For a new replacement the claim follows immediately. For
a new ordinary tag use the covering center nearest the given
location and an adjacent center in its tree, which exists since
$k\ge2$. For an older location at time $l+1$, the induction
hypothesis gives mass $m_l^a$ near it. If another location
at time $l$ is between $3s_l$ and $C_5 R_l^a$ away, its
$s_l$-ball is disjoint from the first and the earlier wall
conditions hold there by the larger buffer. Otherwise the
nearby cluster has diameter at most $6s_l$ with the remaining
locations separated from it by at least
$C_5R_l^a-3s_l>C_{\rm det}R_l^a$. Use a retained rejection
of this cluster to add $\lambda_a m_l^a$. The larger buffer
indeed covers all the previous balls used here, as we take
$C_7>2C_5$ and $C_7$ larger than twice the cover and link
constants for tags and replacements.
Thus a surviving obstruction at auxiliary time $h(i)$ in a
physical observation with the stipulated clear buffers has
already paid at least $\zeta m_i^p$ there. Disjoint enlarged
observation bands use disjoint portions of mass even when a
single tag crosses several of them. Protection may begin at
the observation time itself. More precisely, at the observation
time $h(i)$ the enlarged ball needed for this argument has
radius $2C_7R_{h(i)-1}^a$. The same scale, with another fixed
constant, covers all earlier availability tests there. This
is smaller than the constant-frame buffer in
Section~\ref{jo:sec} by the scale separation. The schedule
has no earlier protection there. Initial compulsory marks are
also excluded, and the temporary walls have been removed.

\subsection{Recording the positions}\label{en:codes}

Write $\mathcal M$ for the relevant total in
\eqref{en:physicalmass} or \eqref{en:auxmass}. At every level
contract the earlier components, retain a spanning forest of the
new joins and keep a specific pair of locations for each link.
This includes links to the wall. In a frame connect the remaining
components into one tree at time $j$, since the inner triggers
lie within $O(r_j)$ of the center. The number $e_i$ of links
at time $i$ satisfies
\begin{equation}\label{en:links}
                         e_i\le\mathcal M/m_i
\end{equation}
by the number of old components off the wall. On deleting
the wall retain the incident links as addresses. Each resulting
branch has one such link. If a later link joins a component
to an old wall branch by an actual pair of objects, keep the
component in that branch.

Assign each interior tree, including the one tree in a frame,
root mass $a_T=m_j$. Each physical boundary branch has
$a_T=m_0^p$. An auxiliary branch directly attached at level
$i$ receives $a_T=m_i^a$, since the old nonwall component
attached by that link had at least this mass. A branch initially
attached by an unavailable large vector uses $a_T=0$ and
retains one individual vector cost. Compulsory marks at the
wall can be handled as part of its address set. For a direct
link made at level $i$, root its tree at the
component adjacent to $\partial$. Distinct such links lead to
distinct pre-join components, since the contracted forest is
acyclic. A pre-join component used as a root becomes part of
the wall and cannot be used again. The same argument applies
to physical boundary links, for which we only need $m_0^p$.
Thus
\begin{equation}\label{en:rootmass}
                          \sum_T a_T\le\mathcal M .
\end{equation}

Expand each tag into its tree of covering centers and attach
every link at the covering center witnessing the corresponding
location. This avoids a separate choice among $k$ indices at
each of many incident links. A replacement has a single covering
center. For an initial auxiliary group join each large vector
to the selected center by an edge of length $O(L)$ and indicate
the individual marked bonds. A shell mark uses one bond.
The auxiliary labels are addresses on the fixed graph and
the physical labels are indices of occupied bins. An interior
tree has the external address of a named site. A physical
boundary branch starts at a bin meeting the boundary, and an
auxiliary wall branch starts at a site of $A_i$ for the level
of attachment. Include a step from that external address
to the covering center witnessing the wall link. For a link
to the physical boundary use a boundary bin within $C R_i$
of the location which made the link. An initially unavailable
large vector uses an address in $A_0$. In a frame include
the root type and the root location relative
to a known trace point in the word itself at cost
$O(\log(2R_j))$ bits.

At any fixed type and external address use a binary word as
follows. Order children and record a parenthesis on entering
and leaving each vertex. Give vertex and edge types and
distinguish the carrier of each tag. Include tag orders,
birth levels, the index among its $(CR_i)^{Ck}$ possible
codes and any replacement index, which has polynomially many
choices in $R_i$. For each link, including the boundary
link, record its level and the address of its endpoint
relative to its start. For the physical graph use the
difference of grid indices and for the auxiliary graph the
rank in a fixed ordering of the graph ball. Each choice
has at most $(CR_i)^C$ possibilities for a level-$i$ link.
Indeed each endpoint location is within $CR_i$ of its
own covering center, irrespective of the order of the tag.
Internal edges of the tag satisfy this bound at birth. Give orders and levels
in unary, then indices of known lists in fixed lengths.
The external type for an ordinary auxiliary wall link includes
its level, and the level will be summed with the corresponding
address set. A mark at a full root includes the index of a
reading among $|P|$ possibilities, interpreted using an
enumeration on the named graph after that graph has been chosen.
At a deficient vertex use the formal list. Repeated visits of
a code give distinct occurrences in its tree. Internal edges
recording these occurrences are distinguished from the links
between objects. Pad finite lists by dummy entries so all field
lengths used for physical words are known before a graph is
chosen. These words are prefix-free for each external address
and type, since the parentheses and types determine the number
and sizes of all fields.

Write $\ell(T)$ for word length and $J=J_v\cup J_s$ in the
auxiliary sum. In the physical sum put $J=\varnothing$. We have
\begin{align}
 \sum_T\ell(T)\le C\bigg(&\mathbf 1_{\rm frame}\log(2R_j)
       +\mathbf 1_{\rm physical} D + |J|\log(2R_0)
       +\sum_{i\le j}e_i\log(2R_i)\notag\\
       &+\sum_{\rm tags} k\log(2R_i)
           +\sum_{\rm repl}\log(2R_i)\bigg)
       =o_t(1)(\mathcal M+L|J|).\label{en:words}
\end{align}
Indeed $i+1=O(\log(2R_i))$, \eqref{en:links} gives the link
bound by \eqref{en:clock}, and $\log R_0^a=o(L)$.
Initial unavailable links, made before
level zero, are counted in the $|J|\log(2R_0)$ term and
are excluded from $e_0$. In a frame
$\mathcal M\ge m_j$. The cost for an initially unavailable
vector is needed because such a branch may have no mass from
\eqref{en:auxmass}.

\paragraph{The physical graph for fixed addresses.}
For the named bins of all deficient particles and tag carriers,
let $N_b$ count dyadic cubes of side $b$ within $C b$ of these
bins. Include a fixed enlargement for the geometric pins, one
extra point if needed, and in a free box a $C b$ neighborhood
of the boundary. Use dyadic $b$ from one to a constant times
the diameter, or to $O(R_j)$ in a frame. For a bounded-shape
free box write $V=|\Omega|$ and $A_\Omega=|\partial\Omega|$.
We claim
\begin{equation}\label{en:dyadic}
 \sum_b b^\nu N_b
 \le o_t(1)\mathcal M_p+
 \begin{cases}
 0 &\text{in a frame},\\
 C A_\Omega+C V(R_j^p)^{-d+\nu}&\text{in a free box}.
 \end{cases}
\end{equation}
All scales in this estimate are physical.
At scales through $R_0$ the number of names is at most
$C\mathcal M_p/m_0$. For $R_{i-1}<b\le R_i$, take the forest
just before the joins at $i$. Including internal tag edges and
wall links, its total length in physical coordinates is bounded by
\[
       C\mathcal M_p\sum_{l<i} R_l/m_l
            \le C'\mathcal M_p R_{i-1}/m_{i-1}.
\]
This uses \eqref{en:links} and the order contribution of the
tags. There are at most $\mathcal M_p/m_i$ nonwall components
and $C\mathcal M_p/m_i$ names yet to appear. Traversing the edges
twice covers a tree of length $s$ by $C(1+s/b)$ balls of
radius $b$. For a boundary branch of length below $b$ use the
boundary neighborhood, and for a longer one use $Cs/b$ balls.
Thus $N_b\le C\mathcal M_p/m_{i-1}$ apart from a constant
and $C(1+A_\Omega/b^{d-1})$ boundary cubes in a box. Sum using
\eqref{en:clock}. One extra point costs $O(R_j^\nu)=o(m_j)$
in a frame or $O(V^{\nu/d})=O(A_\Omega)$ in the box. Above
$R_j$ the box requires at most $C V/b^d$ cubes at each scale
and the frame has only a bounded number of further scales
and cubes. This proves \eqref{en:dyadic}.

For the dyadic error $\mathcal B_\nu$ in \eqref{pm:bulk}
use only the permanent geometric deficiencies, the free
boundary when present and one extra point on a torus.
In a framed comparison the deficiency positions are unchanged
in physical units, apart from one common rigid coordinate
change when recentering at the chosen translation bin. A dyadic cube sent by such a change is
covered by a bounded number of cubes of the same side. Taking
a quotient by the bounded-shape periods can only reduce the
cover count up to another fixed factor, including the top
scale. Moving tag addresses need only be used at the time
of the graph count.

Lemma~\ref{lg:count} now bounds the logarithm of the number of
graphs with those names by the right side of \eqref{en:dyadic}
after a change of constants, since $\log(2+b)\le C_\nu b^\nu$.
For the central named point in the frame use any deficiency
or tag carrier. One exists since an occupied certificate has
its carrier among its occupied sites and cannot cross the
clear band. All named points lie within $2r_j^p$ of the
frame center in the witness, enough for the two margins of
Lemma~\ref{lg:count} since $s\ge100r_j^p$. The bound includes the
orientations, so no separate count of continuous rotations
at every site occurs. By \eqref{en:clock} the same proof allows any fixed
power of $L$ multiplying the dyadic sum, provided we keep
it also on the boundary and volume terms.

\subsection{Summing the sector bounds}

\begin{proposition}\label{en:sum}
Let $d_p,d_a,c_0>0$ be fixed. Suppose the physical sector
and branch weights at fixed geometric pins are bounded by
$\exp(-d_p\mathcal M_p)$ after extracting common factors.
For the auxiliary sum on a fixed graph suppose the corresponding
bounds after the additional pin integration are
$\exp(-d_a\mathcal M_a-c_0 L |J|)$. In both sums allow a bounded
number of choices of reading and failure branch at each retained
rejection. In a nonempty frame the respective sums through
time $j$, including its terminal marks, are bounded by
\begin{equation}\label{en:framed}
              \exp(-.95 d_p m_j^p),\qquad
              \exp(-.95 d_a m_j^a).
\end{equation}
This allows any extra multiplier $\exp(o_t(1)m_j)$, in particular
a fixed polynomial in $R_j,t$ in the physical case or in
$R_j,L,\log t$ in the auxiliary case.
For a free physical box the sum is at most
\begin{equation}\label{en:freep}
 \exp\{C V(e^{-c m_j^p}+(R_j^p)^{-d+\nu})+C A_\Omega\}.
\end{equation}
Both physical bounds include integration of the geometric
pins in thermal coordinates. The auxiliary sum on an unrestricted graph with $n$
sites is at most
\begin{equation}\label{en:freea}
 \exp\{C D+C n e^{-c m_j^a}
       + C |A_0|e^{-c L}+C\sum_{i<j}|A_i|e^{-c m_i^a}\}.
\end{equation}
The free physical bound uses boxes of bounded aspect ratio with
inradius at least one.
\end{proposition}

\begin{proof}
At fixed geometric pins take any witnessing collection
$\mathcal W$ of addressed words. In the physical sum merge
coincident bins of carriers or deficiencies into one name.
A bin has diameter less than two and so names at most one
particle. Discard inconsistent data. Once the named graph is
given, the mark codes determine the occupied sets in birth
order by the rank and repetition rules of Section~\ref{pass:sec},
even for failed searches. Each artificial activation is determined
by its address and grade. Hence the classes are known by
Lemma~\ref{lg:packets} without any further assignment of enclosed
components to packets. On the fixed auxiliary graph the wall
schedule, frames and flags also specify the discarded classes.
The bounded list of readings and alternatives per retained
rejection costs $O(\mathcal M/(\lambda m_0))$ in the logarithm.
The hypothesis has already charged the joint numerical records.

Here are the additional costs in the physical sum. The unordered
measure gives a marked graph the factor $1/|U|$, with $U$ its
automorphism group fixing the exterior, by the orbit formula for
the label permutations. Summing over an orbit of assignments of
names changes this to $1/|\operatorname{Stab}_U(\text{assignment})|
\le1$. Thus counting named graphs also covers repeated
components. For a fixed named graph each of the $O(D)$ geometric
pins is a bounded graph distance from a \emph{specified}
deficiency, by the collar convention and the outward step
argument of Section~\ref{lg:section} for boundary sites.
Consequently their total thermal volume is at most $(Ct)^{CD}$.
Any one further pinned site in a frame costs only a polynomial
in $R_j,t$.

Let $G(\mathcal W)$ count the named graphs allowed by
Lemma~\ref{lg:count} for the names in $\mathcal W$. For every
witness yielding these words, \eqref{en:dyadic} bounds
$\log G(\mathcal W)$ in terms of that witness's mass.
Reserve a factor $1/G(\mathcal W)$ in its bound. After paying
for the readings and pin volumes separately on each graph,
summing this factor over graphs costs at most one. This
argument is pointwise in the geometric pins. We may majorize
by the sum over all possible words, keeping just their
prescribed pin neighborhoods in the integral. In particular
we impose no restriction on integrated carrier positions
from the witness used to record them.

Leave aside $\exp(CD)$ for patterns at the compulsory auxiliary
collar. In both sums the logarithmic expenses just listed,
apart from the free boundary and volume terms of \eqref{en:dyadic}
and including any permitted framed multiplier, cost at most
$.03 d_*\mathcal M$ for large $t$, with $d_*=d_p$ or $d_a$.
Use \eqref{en:words} for the binary words, allowing in addition
$c_0 L|J|/2$ in the auxiliary case. By \eqref{en:rootmass}
the remaining expression is bounded by the product over trees of
\[
                2^{-\ell(T)}e^{-.95 d_* a_T},
\]
with an extra $e^{-c_0 L/2}$ per initially unavailable branch.
All these factors depend only on the records. For each fixed
type and external address the sum of $2^{-\ell(T)}$ is at
most one by disjointness of the binary cylinders. This is
the countable Kraft inequality \cite[Theorem~5.2.2]{def:CT}. This proves
\eqref{en:framed}, since the sole framed tree includes its
own address.

Otherwise allow all multisets of addressed records. A possible
record of weight $z\le1/2$ contributes $(1-z)^{-1}\le e^{2z}$
to this bound. Interior addresses number at most $C V$ or $n$,
and physical boundary addresses number at most $C A_\Omega$.
The auxiliary wall has at most $C|A_i|$ direct addresses at
level $i$ and at most $C|A_0|$ initially unavailable addresses.
This gives \eqref{en:freep} and \eqref{en:freea}. For an empty
forest a free physical graph must be empty, since every finite
nonempty packing has a deficient particle by the outward step
argument. On the fixed graph the patterns at compulsory pins
were already counted.
\end{proof}

\subsection{Errors from exceptional terms}
\label{en:allocation}

We make explicit which losses are summable using these counts.
Suppose a regular term of level $i$ has absolute log size at most
$C e^{-.85d_*m_i}$ and determining radius $C R_i$, as for the
exceptional singleton terms in \cite[Section~22.2]{RD}.
Only count such errors where the term can be suppressed or
changed by an obstruction. If $k_l$ counts ordinary occurrences
and replacements born at $l$ with repetitions, the auxiliary
error after removing the temporary walls is at most
\begin{equation}\label{en:exceptions}
 C\sum_{i<j}e^{-.85d_a m_i^a}
   \left(|A_i|+(R_i^a)^d
         \left(D+|J|+\sum_{l<i}k_l\right)\right).
\end{equation}
Each object of birth $l<i$ is covered by its occurrence balls,
of radii $O(R_l)$, and each initial edge has two endpoints.
The balls of possible affected centers are thus of radius
$O(R_i)$, proving the bound. By \eqref{en:clock} and
\eqref{en:wallpay} this is at most
\[
 C e^{-cL}(D+E')+C\sum_{U:h_U\le j}e^{-c m_{h_U}^a}
     +C e^{-c m_0^a}\left(|J|+\sum_{l<j} k_l\right).
\]
In a frame without walls omit the first two terms involving
unavailable addresses and use the direct count
\eqref{en:exceptions}. The physical error has the same bound
$C e^{-c m_0^p}(D+\sum_{l<j} k_l)$ plus boundary terms. The
latter are at most $C A_\Omega\sum_i (1+R_i^p)^d e^{-c m_i^p}$
by covering the boundary with unit bins.

This use of \eqref{en:exceptions} requires the descent of
Section~\ref{pass:walls}. A dormant index of activation time
$h_\alpha$ could otherwise suppress even the first level terms
throughout a region of volume $O((R^a_{h_\alpha-1})^d)$.
After the descent it enters only at $i\ge h_\alpha$, where
$\sum_{i\ge h_\alpha}(R_i^a)^P e^{-c m_i^a}=o_t(1)$ for every
fixed $P$. The indices of grade $j-1$ enter at time $h(j)$,
in time for the observation and too late to change any of
the preceding regular terms.

We check the constants in Proposition~\ref{en:sum}. An
order-$k$ tag contributes $.86d_* k m_i$, of which we need
$.77d_* k m_i$ for the sector bound. The difference absorbs
the fixed costs and \eqref{en:exceptions}. A physical singleton
of grade $l$ contributes $.8 d_p m_l^p$. This exceeds
$2(1.1)d_a m_{h(l)}^a$ when $2.2 d_a\tau\zeta<.8 d_p$.
The geometric gain $ct\delta D$ covers $d_p m_0^p D$, the
fixed costs per defect and all errors $o(t\delta D)$.
For vacant annuli use \eqref{en:vacpay}.
For the auxiliary sum, reserve independent fixed small fractions
of the available Huber cost for Lemmas~\ref{en:pin}
and~\ref{en:ball}. The resulting gains cover
\[
        1.1 d_a m_0^a(n_L+|J_s|)+c_0 L|J|
\]
for $c_0$ small enough. Indeed $\log\log t=o(L)$, the shell
saving is of order $\log t$ per shell edge and the ball
saving is of order $L^{24}$ per disjoint ball. The same
single-edge gains for $J_\partial$ absorb their share of
$C|\widehat J|\log\log t$ and the fixed costs of restoring
their pins. The $\exp(CD)$ patterns at compulsory pins are
allowed separately. The same estimates allow for
fixed multiplicities per marked edge.

For each procedure we require a joint bound, after summing
the numerical records, of at least $1.1d_*\lambda_*m_i$ per
retained rejection including the floor alternative. At one
level the test bands are separated by Lemma~\ref{lg:packets}.
At distinct levels the earlier packet still has a trigger
in the later prefix. It lies in the core or outside the clear
band, and the earlier test lies within $O(R_{i-1})\ll r_i$
of this trigger at the larger level $i$. This also applies
in the developed coordinates of the fixed graph. In the next
comparison we reserve $.05d_a\mathcal M_a$ from the excess
auxiliary gain for physical observations of obstructions.

For a physical insertion the inner auxiliary sum at time
$H=h(j)$ uses \eqref{en:freea}. Its only walls come from
geometric exceptions, the frame tests and earlier protections.
In particular the auxiliary separating surface adds no wall
term. A surviving occupation lies wholly on one side of the
clear band, by connectedness, including an activation at $H$.
The earlier packets have surviving triggers there and all
their determining regions fit in the clear margin of width
much greater than $C R^a_{H-1}$. Every actual crossing remains
in the common comparison of Lemma~\ref{jo:exteriorlemma}.
The interior term in \eqref{en:freea} costs at most
$C(R_j^p)^d e^{-c m_H^a}=o_t(1)$ in the logarithm by
\eqref{en:clock}.

\section{The absolute comparison at a fixed set of pins}
\label{ab:sec}

We compare a trial law to a centered regular law on the same
graph. We first center the trial, then change the offsets of the
regular law to accommodate its mean. The pressure inequality
\eqref{reg:tangent} gives a strain loss and a linear term. On
a complete auxiliary torus that term vanishes to first order
by periodicity. In a physical comparison it is canceled by the
change in volume.

The new point in adapting \cite[Lemma~23.1 and
Proposition~25.1]{RD} to spheres is the choice of lower offset.
A marked bond can point far from its assigned direction. Since
both endpoints are fixed, we can use its actual length. On other
bonds projection onto the assigned direction gives a lower bound
on the length at the mean.

\subsection{Two applications}

Use the variational identity
\[
 \log\int e^{-U}\,dx
    =\sup_{\pi}\{\mathsf h(\pi)-\mathbb E_\pi U\},
\]
obtained by subtracting the relative entropy to the normalized
weight. For centered trials a linear tilt leaves the expression
in braces unchanged, so one may minimize the bound over tilts.
We apply this after Proposition~\ref{ax:exchange} or in a box
without exchange. Count each bond once and write $K=196560$.

\begin{enumerate}
\item In an auxiliary insertion the comparison torus is complete,
with prescribed frame $Q_0$ at the anchor. In these axes the
affine gradient is $A=I+t^{-1}(S+W)$ with $S$ near $I$ and
$W$ small skew, as in Section~\ref{diff:sec}. Use the regular
auxiliary interactions of the preceding passes. Let $F_*$ be
the centered regular log integral with the prescribed frames
and the Gaussian on the remote mean. One may include or omit
the same site constant $H$ in both integrals, since every
label is preserved. Put $H=0$ when omitting it. No choice from Section~\ref{ca:sec} is
used for this estimate.
\item In a physical comparison use the graph, geometric pins
and assigned frames of Section~\ref{fr:subchoice}, and
\eqref{ca:match} at step $j$. Use $H=H_j$ per particle,
including those whose thermal coordinates will be integrated
later. In a frame the comparison torus of volume $V$ has a
regular exterior at gradient $a_j Q_0$. In a free box use
its volume $V$ with the boundary convention of \eqref{vol:full}.
At this stage the auxiliary calculation through time $h(j)$
and removal of the temporary walls have been made.
\end{enumerate}

Let $N$ count all sites and $N_f$ the sites free of geometric
pins. As in \eqref{vol:full}, $E_f$ consists of edges incident
to these free sites and $E_p$ of the other complete edges.
In the auxiliary case $N_f=N$ and all edges belong to $E_f$.
Split $E_f$ by \eqref{pass:edge}. For the set $J$ of remaining
marked bonds, fix both endpoints, counting each new pin once.
This includes the free endpoint of a mark meeting the geometric
collar. Thus $J$ here is $\widehat J$ of Lemma~\ref{en:pin},
including $J_\partial$.

Keep the tangent and cap factors off $J$, and on $J$ retain
hard exclusion and the restrictions defining the mark type,
bounding the complementary weight by one. Edges entirely on
geometric pins cost at most $O(D)$ in log units by discarding
nonpositive log weights and counting their patterns.
Keep the explicit costs of marks, rejections and exceptions
outside the integral. Restore the regular weak terms as in
\eqref{en:exceptions}. Omit terms whose determining patches,
enlarged for the paths below, meet geometric pins. The range
moments bound the cost by $O(D)$. Retain all crossing terms at
the exchange interface, which is buffered from the pins.
Use the universal code constants at every site. Restoring them
at geometric pins costs $O(D)$ by \eqref{pass:sum}. Fixed
exterior constants are common to both sides as in
Section~\ref{jo:exterior}.

Let $\mathcal J$ be $NH$ plus entropy in the remaining thermal
coordinates minus the expected energy with these conventions,
including the remote Gaussian in a frame. Write $Y$ for the
mean placement, including both sets of pins, of a trial of
finite entropy and expected energy. Require the fixed graph,
lifts and chart bounds on the unchanged part and the admissibility
and exterior marginal of Proposition~\ref{ax:exchange} on the
comparison band and exterior. In the physical case use the
initial witness of Section~\ref{fr:subchoice} for \eqref{vol:full}.
Take a separated list $I$ of short margins of widths $w_i$ in
regular portions as in Lemma~\ref{ax:short}, each with a free
endpoint even after the additional pinning.

For the remote term let $r$ be the size of the comparison band
and write $\bar v_{\rm far}$ for the remote average of the
mean thermal displacement from the chosen affine placement,
including its translation bin. Put
$G_{\rm tr}=r^{d-2}|\bar v_{\rm far}|^2/2$ on the anchored
torus without geometric pins, even when additional pins
are fixed in the trial. In the other cases set $G_{\rm tr}=0$.

\begin{proposition}\label{ab:master}
Under the preceding conditions, for an auxiliary insertion with
$E=\sum_e\psi(s_e^A)$ one has
\begin{equation}\label{ab:aux}
 \mathcal J-F_*\le -c E-G_{\rm tr}
   -\sum_{i\in I}\log(1/w_i)+C(1+|I|+|J|).
\end{equation}
For a physical comparison put
$E=t\delta D+\sum_{e\in E_f\cup E_p}\psi(s_e)$ and use
$\Xi$ from Section~\ref{fr:subchoice}. For every fixed small
$\nu>0$,
\begin{align}
 \mathcal J-p_j V\le {}&
   -c E-ctV_\varnothing-G_{\rm tr}
   -\sum_{i\in I}\log(1/w_i)
      +C(1+|I|+|J|+\Xi)\notag\\
 &\quad+C_\nu L^{C_\nu}\mathcal B_\nu .
 \label{ab:phys}
\end{align}
Here $V_\varnothing$ is the vacant volume of
Section~\ref{en:section} and $\mathcal B_\nu$ uses the geometric
deficiencies alone with their fixed collars, the boundary if
present and the top cube as in \eqref{pm:bulk}. Include the
boundary error of \eqref{vol:full} in free boxes. In a frame
the estimate holds with $F_*$ for the ideal regular physical
torus in place of $p_jV$ at additional cost
$C_\nu L^{C_\nu}r^\nu$.
\end{proposition}

\begin{proof}
Write $E'=1+E+\Xi$ in the physical comparison and $E'=1+E$
in the auxiliary case.

\paragraph{Geometry of the mean.}
On $E_f\setminus J$ the tangent and cap constraints are
convex. Hence the mean has length at least two on those bonds,
and the same holds on $J$ because their endpoints are fixed.
Every bond with a moving endpoint is unmarked, so its increments
range over a ball of radius $CL/t$. Along the fixed paths in
a patch, compare the mean with one realization. Increments
between pins are unchanged, and all others differ by $O(L/t)$.
Thus each mean patch satisfies the oriented $O(\delta)$ fit.
On the comparison band and exterior this follows directly from
the caps and the prescribed frames.

At every unchanged exterior site the thermal mean differs from
the prescribed affine placement by $O(r^{-40})$. Indeed the
regular law was centered at that placement, its second moments
are bounded, and its restriction omits probability $O(r^{-80})$.
Apply Cauchy--Schwarz. The outer transition of
Section~\ref{fr:subchoice} lies in this region with room to spare.
Since $40>d+2$, \eqref{fr:min} and the ensuing estimates apply
to $Y$.

Without geometric pins a nonempty physical graph must be the
complete material torus of Section~\ref{fr:subchoice}. Indeed
a finite nonempty packing in a free box has a deficient site
maximizing a linear functional, since a full star has a step
of positive projection. Use the affine reference and the
rounded frames at the end of that subsection on the complete
torus. The empty box satisfies \eqref{ab:phys} directly for
small $c$ since $p_j/t\to1$.

\paragraph{Centered reference and slope conventions.}
Restore all additional pin variables in the regular comparison
law. Use physical thermal fluctuations with zero values on
geometric pins, or mean-zero representatives modulo common
translation in their absence. On an edge $e=ij$ use the row
\[
                 D_e^Q u=Q_e^{\mathsf T}(u_j-u_i).
\]
Write $F(P)$ for the centered regular log integral with
independent deterministic offsets $P$, excluding the activity
and the remote Gaussian. With $N_f=0$ put $F=0$ and take the
stress list empty. In the pinned case the volume-preserving
change $u_i=Q_i v_i$ turns $D_e^Q$ into $D_1$ of
Section~\ref{sec:leech-connection}.

At an oriented edge write $n_b=b/2$. At the reference $P_0$ put
\[
 (c_e,z_e^0)=
 \begin{cases}
  (2s_j,s_j b),&\text{physical},\\
  (n_b\cdot t(A-I)b,t(A-I)b),&\text{auxiliary}.
 \end{cases}
\]
The lower argument is $c_e+n_b\cdot D_e^Q u$. A scalar cap
$\alpha$ on this edge has unit linear form $\ell_\alpha$ and
argument $\ell_\alpha(z_e^0+D_e^Q u)$. The weak vector arguments
use $z_e^0+D_e^Q u$ with the correct orientations. Their
deterministic frame arguments at $P_0$ are zero. Use the
independent extension of Section~\ref{diff:sec}. Thus there
is no further rotation of a random argument in the field map.
All actual relative rotations of a rule are restored by changes
in its deterministic arguments.

Use the normalized coordinates of \eqref{pm:stress}. Multiply
each offset increment by its weight and divide its derivative
by that weight. The weights are one for allowances, $e^{-c'L}$
for caps with $c'>0$ sufficiently small and $w_T^{1/4}$ for a
weak argument of a term $T$ of $C^2$ bound $w_T>0$. Omit zero
terms. Rescale only deterministic weak arguments, using zero
random rows. Mixed and second parameter derivatives then cost
$w_T^{3/4}$ and $w_T^{1/2}$ respectively, with incidence sums
smaller than any fixed inverse power of $L$ by \eqref{pass:sum}.
Thus the weak bound $\omega$ of Proposition~\ref{reg:main} may
be taken this small. In normalized coordinates the local Hessian
is bounded by \eqref{reg:hess} and each first derivative is
bounded by a constant times its own weight. When applying
\eqref{reg:tangent} keep the cap offsets in original units.

Denote by $(\lambda^0,\tau^0,\sigma^0)$ the homogeneous
allowance, cap and weak stresses in the original units. In
the physical case these are the infinite-volume derivatives
at $s_j$. In the auxiliary comparison use those of the finite
torus with all frames $Q_0$, at the same $A$. Compare only
components present on the chart, using its local numbering.
Write $\nabla_{\rm n}$ for the normalized gradient, and
$\sigma^0_{\rm n}$ for all three homogeneous stresses after
normalization. Put
\[
   C_{\rm tr}=\frac d2\log\big(2\pi N/r^{d-2}\big)
\]
on a complete anchored torus, and zero in the other cases.
Then, with $\mathcal R$ specified below, we have
\begin{align}
 \|\nabla_{\rm n}F(P_0)-\sigma^0_{\rm n}\|_2^2
     &\le \mathcal R,\notag\\
 |NH+F(P_0)+C_{\rm tr}-F_*|
     &\le \mathcal R &&\text{(auxiliary)},\notag\\
 |F(P_0)-N_f f_j(s_j)|
     &\le \mathcal R &&\text{(physical)},\label{ab:ref}
\end{align}
where
\begin{equation}\label{ab:B}
 \mathcal R=
 \begin{cases}
 C,&\text{auxiliary},\\
 C_\nu L^{C_\nu}\mathcal B_\nu+o(1)E',&\text{physical}.
 \end{cases}
\end{equation}
In the auxiliary line $F_*$ includes $NH$ if that constant
is retained. The translation constant follows by decomposing
the thermal coordinates into the mean-zero representative and
the average over the remote set. This linear change has volume
factor $N^{d/2}$, by using first the spatial mean and then a
shear. The Gaussian on that average integrates independently.
The two variables must both have expectation zero in the centered
problem, so this factor also separates in the optimized pressure.

In pinned charts use \eqref{pm:bulk}, \eqref{pm:stress} and
Proposition~\ref{prop:leech-connection}. Its geometric hypothesis
holds with $Z$ from Section~\ref{fr:subchoice}. The open simplex
images have multiplicity one, the exposed data are pinned and
the star fits give $D_b Z=Q_e b+O(\delta)$. By \eqref{fr:gauge2}
the error in pressure and squared stress from the rotations is
at most
\[
 C\varepsilon^{-4}\sum_{e=vw}|Q_v-Q_w|^2
       \le C\varepsilon^{-4}\delta E'/t=C\delta E' .
\]
On the complete physical torus use the common frame variant
at the end of Section~\ref{sec:leech-connection} with
$t^2\sum_e |Q_e-Q_0|^2\le C\Xi$. This costs $C\Xi/t$ and the
top cube allowance in \eqref{ab:B}.

For an auxiliary insertion the frame mask and the continuation
by $Q_0$ give $t|Q_e-Q_0|\le Cr^{-1000}$ everywhere. At fixed
$P_0$ use independent edge rotations in common physical axes.
Korn follows by a small perturbation in gradient norm.
The mixed derivative estimate \eqref{cn:mixed} in this case
uses only increments and needs no lattice symmetry. The squared
stress error is at most $C\varepsilon^{-4}r^{d-2000}/t^2$.
Along the shortest arcs each single-edge derivative of pressure
is bounded by $C\varepsilon^{-2}$ by \eqref{reg:jets}, the
increment moments and weak incidence bounds. The pressure
change is $O(\varepsilon^{-2}r^{d-1000}/t)$. Both errors are
bounded uniformly. Finally \eqref{ax:framepressure} compares
the common-frame pressure, including $C_{\rm tr}$, to $F_*$
at the actual affine offsets. This proves \eqref{ab:ref}
without rotating any trial configuration.

\paragraph{Changes of offsets at the trial mean.}
Write
\[
 d_e=t(Q_e^{\mathsf T}D_bY-b)-z_e^0
\]
for the exact vector change. In the physical application
$d_e=q_e$ of \eqref{fr:gauge}. Set
$\widehat h_e=s_e$ on all of $E_f$. Then
\[
 c_e+\widehat h_e=t(|D_bY|-2)
       \ge t(n_b\cdot Q_e^{\mathsf T}D_bY-2).
\]
This replacement is favorable since $V$ of
Section~\ref{reg:sec} is nonincreasing.

For the auxiliary comparison write
$q_e^0=t(Q_0^{\mathsf T}D_bY-A b)$. In the $Q_0$ axes the
placement has the prescribed affine periods, so the sum of
$q_e^0$ over each oriented step vanishes and
$d_e=q_e^0+O(r^{-1000})$ by the frame mask. Put
\[
 \widehat h_e=
 \begin{cases}
 n_b\cdot d_e,&e\notin J,\\
 s_e^A,&e\in J .
 \end{cases}
\]
In particular the unmarked allowance is the exact mean tangent
clearance. On $J$ one has $c_e+s_e^A\ge-C/t$ since
$t(|A b|-n_b\cdot A b)=O(t^{-1})$. For every edge,
\begin{equation}\label{ab:markexp}
 |s_e^A-n_b\cdot q_e^0|
            \le C t^{-1}\big(|q_e^0|+|q_e^0|^2\big).
\end{equation}
Indeed $|A b/|A b|-n_b|\le C/t$. The remainder in the
supporting plane inequality at $A b$ is at most $C|q_e^0/t|^2$,
even for large changes by the triangle inequality. Squaring
lengths and telescoping the linear terms in each step yields
\begin{equation}\label{ab:quad}
 \sum_e |q_e^0|^2/t
    =\sum_e\big(2|A b|s_e^A+(s_e^A)^2/t\big)
    \le C\delta E .
\end{equation}
Use \eqref{vol:torus} for the first sum on the right and
$(s_e^A)^2/t\le C\delta\psi(s_e^A)$ for the second, since
$|s_e^A|\le Ct\delta$ and $t\delta\ge1$. Consequently the
absolute error in \eqref{ab:markexp} summed on $J$ is at most
$C|J|+C\delta E$. Its $\psi$ cost on \emph{all} edges is
$O(\delta E)$, by squaring the bound for $|q_e^0|<1$ and
using it linearly otherwise.

Call a row touched if it is incident to an additional pin or
a site used for a short-margin translation of Lemma~\ref{ax:short}.
Write $B$ for the set of touched edges and $q=|I|+|J|$.
Then $J\subset B$ and $|B|\le C q$. In both applications take
\[
 h_e=\widehat h_e+C_0{\bf1}_{e\in B},\qquad
 c'_e=c_e+h_e,\qquad
 k_\alpha={\bf1}_{e\notin J}\ell_\alpha(d_e)
\]
for a sufficiently large fixed clearance $C_0$ and cap
$\alpha$ on edge $e$. Use width $5L$ on all caps of edges in
$B$, at the reference and target, writing $F_+$ for this
centered log integral. Change only the explicit cap widths,
keeping every weak function fixed. All target allowances are
strictly positive by the strict tangent constraint on unmarked
edges and the extra clearance on touched edges. The target cap
offsets on unmarked edges are the actual mean arguments and
hence strictly inside the original widths. On $J$ they keep
their reference values. Thus zero lies inside the target chamber.

For a weak term $T$ let $l_T^0$ list all vector shifts $d_e$
and the entries of
\[
              \zeta_{T,v}=t(Q_{\star}^{\mathsf T}Q_v-I).
\]
Use one reading with $\star$ the frame reference $v_0$ of
Section~\ref{diff:sec}. In the ambient matrix extension there,
polar projection fixes the actual relative rotations. Define
$l_T$ by keeping precisely the entries of $l_T^0$ of absolute
value at most one and replacing the rest by zero.

For any fixed sufficiently large $A_0$ we have
\begin{align}
 \sum_e\psi(h_e)&\ge c E_f^s-C(1+q)-o(1)E',
                                           \label{ab:lower}\\
 \sum_e|\min(c'_e,A_0)-c_e|^2
        &\le C_{A_0}(E'+q),\notag\\
 \sum_\alpha |k_\alpha|^2&\le CL E',\notag\\
 \sum_T w_T^{1/2}|l_T|^2+
        \sum_T w_T|l_T^0-l_T|
        &\le C e^{-cL}\log(2+t)E'.
                                           \label{ab:offset}
\end{align}
Here $E_f^s$ is the sum of $\psi(s_e)$ over $E_f$ in the
physical comparison and $E$ in the auxiliary one. The first
two bounds use $\psi(x+y)\le C(\psi(x)+\psi(y))$ in both
directions, the fixed number of touched rows per pin or
translation, and \eqref{ab:markexp}--\eqref{ab:quad}.
The frame errors $O(r^{-1000})$ contribute a bounded total in
the auxiliary case. For the third, on unmarked edges the cap
bound gives $|d_e|\le CL$ by the fixed orthonormal system of
caps. Use \eqref{fr:gauge} or \eqref{vol:torus} at clipping
height $CL$.

For the last bound we have $\sum_e\psi(d_e)\le C\log(2+t)E'$
by \eqref{fr:gauge2} or the dyadic sum of \eqref{vol:torus}
up to $Ct$. In the physical case
$\sum_{v\sim w}\psi(t(Q_v-Q_w))\le CE'$ by the proof of
Proposition~\ref{fr:choice}. Bound $|\zeta_{T,v}|$ by the sum
of these thermal frame differences along a path of
$O(1+\operatorname{diam}T)$ contacts on the enlarged patch.
Jensen's inequality for the convex function comparable to
$\psi$ costs a fixed power of the range. The path multiplicity
costs another such power. In the auxiliary case each matrix
is $O(r^{-1000})$ directly. Sum with weights $w_T^{1/2}$
using \eqref{pass:sum}. The square of a retained entry and
the absolute value of a discarded entry both equal the
corresponding $\psi$ cost. This proves \eqref{ab:offset}.
The truncation thus costs $o(1)E'$ in function values and
in the linear term below since $\log t=L^{40}$.

\paragraph{From the trial law to the centered integral.}
Make the independent translations of Lemma~\ref{ax:short}
on $I$, gaining at least $\sum_{i\in I}\log(1/w_i)-C|I|$
in entropy. Give each additional pin independent uniform
noise in the centered unit cube in thermal units. This restores
its variables at zero entropy cost. Both operations preserve
the mean. Even if they meet the remote set, the increase in
expected Gaussian cost is at most $Cq$ by independence and
$r^{d-2}/|\mathrm{far}|^2\le C$.

Subtract the mean in physical thermal coordinates and call the
result $u$. Before the noises, an unmarked lower argument is
at least its old value. On touched edges choose $C_0$ larger
than the largest possible noise increment plus two. On $J$
both endpoints were fixed, so $D_e^Q u$ consists solely of
noise and the new lower argument is at least $C_0-C/t-O(1)$.
Thus all touched lower weights equal one. Untouched caps are
unchanged. A touched cap has its old argument plus bounded noise
or, on $J$, a bounded reference offset plus noise. Both lie
in the flat part of the cap of width $5L$.

With shifts $l_T^0$ the weak arguments before adding noise
are exactly their old values in the global extension. The noise
costs $Cq$ by the summed derivative bounds, and replacing
$l_T^0$ by $l_T$ costs $o(1)E'$ by \eqref{ab:offset}.
Only the centered comparison uses the perturbed samples.
The geometric restrictions are imposed on the original trials.

When geometric pins are present, drop any remote quadratic
penalty from the upper bound. Otherwise the expected Gaussian
cost splits off $G_{\rm tr}$ after subtracting the mean.
The centered variation on the translation quotient and the
independent Gaussian give the upper bound with additive
constant $C_{\rm tr}$, by the same decomposition as in
\eqref{ab:ref}. Thus in either case the centered variational
inequality yields
\begin{align}
 \mathcal J \le {}& NH+C_{\rm tr}-G_{\rm tr}
     +F_+(P_0+(h,k,l))-\sum_{i\in I}\log(1/w_i)
            \notag\\
 &\quad +C(1+q)+o(1)E' .
 \label{ab:centered}
\end{align}
All offsets in this formula are in original units. Constants
of size $O(D)$ for discarded geometric terms may always be
included on the physical side.

\paragraph{Changing widths and comparing slopes.}
For the same normalized parameter coordinates at both widths
we have
\begin{equation}\label{ab:width}
 0\le F_+(P_0)-F(P_0)\le Ce^{-cL}q,\qquad
 \big\|\nabla_{\rm n} F_+(P_0)-\nabla_{\rm n} F(P_0)\big\|_2^2
      \le C e^{-cL}q .
\end{equation}
Indeed, a cap $C_\alpha(x)=\beta_\alpha b_*(x/L_\alpha)$
contributes $\mathbb E[xC_\alpha'(x)]$ to the pressure
derivative in $\log L_\alpha$. Differentiate the smooth zero
extensions on the bounded chamber at fixed optimizing tilt,
whose derivative drops out by centering. This expectation lies
between zero and $CLe^{-cL}$ by \eqref{reg:jets} and
$|x|\le5L$. Integrating from $L$ to $5L$ proves the first
bound throughout the enlarged local box, decreasing $c$.
For the second apply Taylor's inequality to $F_+-F$ along
a small fixed multiple of its normalized gradient. The Hessian
is bounded and the unscaled coordinates stay in the enlarged
box by the individual derivative bounds. Thus a fixed multiple
of the squared gradient is bounded by the first estimate.

Write $(\lambda_+,\tau_+,\sigma_+)$ for the unscaled
derivatives of $F_+$ at $P_0$. Apply \eqref{reg:tangent}
at that point with widths between $L$ and $5L$. It gives
\begin{align*}
 F_+(P_0+(h,k,l))-F_+(P_0)
 &\le \lambda_+\cdot h+\tau_+\cdot k+\sigma_+\cdot l
      -c\sum_e\psi(h_e)\\
 &\quad-\sum_e(\lambda_{+,e}-\lambda_0/2)u_e^+
      +o(1)E',\qquad u_e^+=(c'_e-A_0)_+ .
\end{align*}
Indeed the possible error is at most
$C\omega(\sum_\alpha |k_\alpha|^2+\sum_T w_T^{1/2}|l_T|^2)$,
which is $o(1)E'$ by \eqref{ab:offset} and $\omega L=o(1)$.

On the excess $u_e^+$ the displayed subtraction leaves slope
$\lambda_0/2$, no greater than $\lambda_e^0$ since each
homogeneous contact slope is at least $\lambda_0$. For the
remaining pairing the squared normalized change is at most
\[
 \sum_e |h_e-u_e^+|^2+e^{-2c'L}\sum_\alpha |k_\alpha|^2+
            \sum_T w_T^{1/2}|l_T|^2\le C_{A_0}(E'+q).
\]
By \eqref{ab:ref}, \eqref{ab:width} and Young's inequality,
replacing its slopes by the homogeneous ones costs at most
$\eta E'+C_\eta(\mathcal R+1+q)$ for every fixed small
$\eta>0$. Remove the added clearance from the resulting linear
expression at cost $Cq$. Restore the full weak changes in it
using \eqref{ab:offset}. Restore also the omitted cap linear
terms on $J$ at cost
\[
  C e^{-cL}\sum_{e\in J}|d_e|
       \le C e^{-cL}\big(|J|+C\log(2+t)E'\big).
\]
Combining with \eqref{ab:lower} and \eqref{ab:centered} gives
\begin{align}
 \mathcal J \le {}&
 NH+C_{\rm tr}+F(P_0)-G_{\rm tr}
       -\sum_{i\in I}\log(1/w_i)-c E_f^s+\mathcal L
       \notag\\
 &\quad+(\eta+o(1))E'+C_\eta(\mathcal R+1+q+D),
 \label{ab:linear}\\
 \mathcal L={}&
 \sum_{e\in E_f}\lambda_e^0\widehat h_e
    +\sum_{\alpha}\tau_\alpha^0\ell_\alpha(d_e)
    +\sum_T\sigma_T^0\cdot l_T^0 .
 \notag
\end{align}
The cap sum uses the edge of each cap and $D=0$ on the
auxiliary torus. All components of $\mathcal L$ are now
in original units.

\paragraph{The auxiliary pairing.}
The homogeneous stresses are translation invariant in the
material sites. Replace every $d_e$ in a vector shift by
$q_e^0$ and all explicit frame changes by zero. The total cost
is $O(r^{d-1000})$ by the incidence bounds. Replace
$\widehat h_e$ by $n_b\cdot q_e^0$. This costs the same on
unmarked edges and $C\delta E+C|J|$ on $J$ by
\eqref{ab:markexp}--\eqref{ab:quad}. In the resulting linear
expression the coefficient of each $q_e^0$ depends only on
its step. Therefore the sum is zero by periodic telescoping.
Using \eqref{ab:ref} in \eqref{ab:linear}, choosing $\eta$
small and then $t$ large gives \eqref{ab:aux}.

\paragraph{The explicit frame pairing.}
In a common physical comparison chart put
$G_{ik}=\frac12\log(Q_i^{\mathsf T}Q_k)$
on each oriented contact. Along a path as in the proof of
\eqref{ab:offset} we have
\[
 \zeta_{T,v}=2t\sum_{e\text{ along the path}}G_e
             +O\left(t\left(\sum_{e\text{ along the path}}
                                         |G_e|\right)^2\right)
\]
with the signs for the given traversal. Indeed each factor is
$\exp(2G_e)=I+2G_e+O(|G_e|^2)$. Subtracting the sum of the
linear terms in the telescoping product costs the displayed
error since a preceding product of orthogonal factors differs
from $I$ by at most the sum of their individual distances
to $I$. This does not require a small total angle on a long
path. Average the choice of paths equivariantly. The remainders
paired with the homogeneous derivatives sum to at most
$C e^{-cL}t\sum_e |G_e|^2=o(1)E'$ by \eqref{fr:gauge2}
and the range moments.

In the homogeneous lattice the coefficient of each skew $G_e$
vanishes at each range. Inversion about the midpoint of $e$
preserves the homogeneous law and the family of terms and paths.
It conjugates the matrix arguments by $-I$ and reverses $e$.
Thus it negates an antisymmetric field supported on $e$, while
preserving its pairing. The pairing is zero.

Here is the cost of incomplete lists. At dyadic range $b$
every edge farther than $Cb$ from the deficiencies has the
complete list of homogeneous contributions in one numbering
by the development after \eqref{pm:sob}. Periods are larger
than the ranges in use. At most $C(1+b)^dD$ edges are exceptional
by packing, including the fixed collar. In a box the boundary
strip of width $Cb$ can also be charged, with a polynomial
factor in $b$ relative to the fixed strip. The coefficient
bounds including path multiplicities have summable range moments
of size $Ce^{-cL}$. Use $|x|\le1+\psi(x)$ at each exception.
Summed over ranges, the incomplete frame pairing and the cost
of completing the vector coefficients on $E_f$ are at most
\[
 Ce^{-cL}\left(D+\sum_{e=ik}\psi(t(Q_i-Q_k))
                      +\sum_e\psi(d_e)\right)\le CD+o(1)E'
\]
apart from the stated boundary cost. Only actual edges on
the retained patches are used for the frame sum. Missing terms
due to marks were already restored at the cost of
\eqref{en:exceptions}.

\paragraph{The physical volume term.}
By \eqref{ca:radial} the remaining pairing is
\[
              \sum_{e\in E_f}\big(\lambda s_e+\gamma n_b\cdot q_e\big)
\]
up to $O(D)+o(1)E'$. The supporting plane estimate for
the norm at $a_j b$ gives
$0\le s_e-n_b\cdot q_e\le C |q_e|^2/t$. Since $|q_e|\le Ct$,
\eqref{fr:gauge} at $h=Ct$ gives a total error
$C|\gamma|E'=o(1)E'$ on replacing $n_b\cdot q_e$ by $s_e$.
Consequently
\[
 \mathcal L\le \frac{p_j}{t}\frac{d a_j^{d-1}}K
                     \sum_{e\in E_f} s_e+C D+o(1)E'.
\]
The number of geometric pins is $O(D)$ and $f_j(s_j)$ is
bounded. By \eqref{ca:match} and \eqref{ab:ref},
\[
 NH+F(P_0)+C_{\rm tr}
      \le N p_j a_j^d+C D+\mathcal R+C\log(2+r)
\]
in a frame, omitting the logarithm in boxes. The logarithm
is covered by the top cube. Now multiply \eqref{vol:full}
by $p_j/t=1+o(1)$ and subtract it in \eqref{ab:linear}.
The term proportional to $\sum_{E_f}s_e$ cancels exactly.
Writing $E_p^s=\sum_{E_p}\psi(s_e)$ gives, up to the stated
box boundary error,
\begin{align*}
 \mathcal J-p_jV\le{}&
    -G_{\rm tr}-\sum_{i\in I}\log(1/w_i)
      -c(E_f^s+E_p^s+t\delta D+tV_\varnothing)\\
 &\quad+(\eta+o(1))E'+C_\eta(1+q+D)
                      +C_{\nu,\eta}L^{C_{\nu,\eta}}\mathcal B_\nu .
\end{align*}
Choose $\eta$ small, then $t$ large so $t\delta$ absorbs
the fixed multiple of $D$. This proves \eqref{ab:phys}
since $E'=1+E+\Xi$. On the ideal physical comparison torus
$V=N_* a_j^d$ with $N_*$ ideal particles. Equations
\eqref{pm:bulk} and \eqref{ca:match} give
$|F_*-p_j V|\le C_\nu L^{C_\nu}r^\nu$, including the
Gaussian normalization. This proves the asserted variant.
\end{proof}

\section{Closing the two estimates}
\label{cl:sec}

Following \cite[Sections~24 and 26]{RD} and
\cite[Section~17]{OneWell}, we prove \eqref{pass:single}
first with $\gamma_a=d_a$ on a fixed graph, then with
$\gamma_p=d_p$ for the gas. Time
$j$ follows passes $0,\dots,j-1$ and includes the activations
due at $j$. Use the numerical acceptance even at traces where
the ideal integral vanishes. We will bound the accepted mass
before dividing by this integral.

At either cut retain the trace of \eqref{pass:draw} through
$h_j+r_j/10$. The fixed collar determines the surface. The
wider trace contains all exterior arguments of every earlier
regular factor meeting the filling, even if its center is
outside the cut. Its reach is $O(R_{j-1})$ for $j>0$.
This also covers physical indices active at an auxiliary cut.
A later index still dormant could only block the cut and must be absent
if its patch meets the determining region. Keep all crossing
factors on both sides. Make the comparisons of unnormalized measures
before passing to a trial law. At fixed pins, marks and
observations a nonzero part has finite entropy and expected
energy by the bounded-domain argument in
Proposition~\ref{ax:exchange}.

\subsection{The calculation on a fixed graph}

Take a fixed list of the physical regular factors $1+U_k$ with
the value bounds \eqref{pass:physical}, for $k<j$. Use the same
measurable rule on every translated complete determining patch,
covariant under physical isometries and changes of material
reading. Set $U_k$ to zero on locally illegal data. Its connected
patch, including this domain test, has radius at most $C_1R_k^p$.
Its value is independent of the assigned auxiliary frames and
of all choices of presence of the indices. Allow the persistent
prohibitions of Section~\ref{pass:walls}. Through the following
induction the physical list and the frame parameters are fixed.
In particular no differentiability of the physical $U_k$ is assumed.

\begin{proposition}\label{cl:aux}
At each auxiliary level $l$, at a fixed prescribed trace of
the shortened slot in \eqref{pass:single}, write $Z_1^{\rm acc}$
for the integral of the old weight times the numerical acceptance
in a single reading. With the common crossing factor in the ideal
integral,
\[
                Z_1^{\rm acc}\le
                       e^{-.90 d_a m_l^a} Z_0^G .
\]
The regular extensions and derivative estimates of
Section~\ref{diff:sec} hold at all these levels. The estimates
are uniform in the physical list.
\end{proposition}

\begin{proof}
Induct on $l$, starting with no earlier auxiliary terms.
Write $m=m_l^a$ and let $r\asymp r_l^a$ be the radius
parameter in the windows of Section~\ref{jo:sec}. The outer
gate uses the cut of radius $2{\mathcal K}r_l^a$. The site
constants cancel. If the frame mask or feasibility gate
vanishes, so does the numerator. Otherwise the box used
in \eqref{diff:den} gives $Z_0^G>0$.

First remove the temporary walls of the surviving physical
indices inside the cut by Section~\ref{pass:walls}, carrying
the exact correction for freezing the trace. Dormant indices
meeting the determining region would preclude this slot.
The clear annulus puts each surviving active footprint in
the core, so replacing it by its artificial occupation preserves
the trigger, the clear annulus and the current observations.
This extracts at most $\exp(-.84d_p m_k^p)$ per index of
grade $k$. We may now specify the ordinary marks.

On the success event choose one affine candidate, one cut
per window and a bin for the sample average. This costs
$O(\log^2(2+r))=o(m)$ in the logarithm. Indeed the clear
annulus connects the sample to a fixed point of the outer
trace by paths of length $O(r)$ with thermal increments
$O(L)$ after subtraction of the affine map. Thus the possible
averages occupy only polynomially many bins in $r,L$.

Split the earlier rejections into readings, floors and failures
of a numerical test. Read them on prefixes of the regenerated
state. Each such trigger is still occupied at time $l$, so the
tests and buffers lie inside every current inner cut since
$R_{l-1}^a\ll r_l^a$ when $l>0$. The smaller
frame mask is one and the current affine gradient can be rounded
to a fully admitted candidate at each such test, by
Section~\ref{diff:sec}. Make the simultaneous observations of
Section~\ref{ax:testsec}, including the outer gate failures.
Record the types of the marked edges and pin both endpoints of
each. Bound the complementary marking weights by one, keeping
the actual exclusion and the alternatives specifying the types.
Use \eqref{pass:coin} for the other tags and
\eqref{en:exceptions} for the changed and missing regular terms.
At the current outer cut keep $G$ in both actual energies.
The exchange does not change its arguments.

For a nonzero part at fixed pins apply
Proposition~\ref{ax:exchange} with $T=\epsilon_a m$ and
$Z_{\rm id}=Z_0^G$. The ideal periodic law uses the winning
gradient and the actual frames in the determining region as
specified in that proposition. The source bound uses
the constant-frame law with the same affine map. Use the
thermal translation specified by the bin and a torus of bounded
shape, of side a sufficiently large fixed multiple of $r$.
The log ratio, apart from extracted multipliers, is at most
\[
         \mathcal J(\Pi)-F_*+C\epsilon_a m+o(m)
\]
by \eqref{ax:final} and \eqref{ax:clocks}. The law $\Pi$
retains the old core marginal, hence all its chart restrictions,
earlier failure records and pinned endpoints in the chosen bin
coordinates.

Apply \eqref{ab:aux}. Reserve a fixed fraction of the
strain loss for \eqref{fr:tests}, including its
$Cr_i^{d-200}$ rounding error at each earlier test. Use the
joint failure records of Section~\ref{ax:testsec}, charging
a short row by its margin gain. The bands are disjoint by
Section~\ref{en:allocation}. For an outer gate use a band
straddling its cut with its own average. The affine reference
has clearances bounded below there by a constant by the
mask. Thus after summing the numerical records, the floors
and failures give at least $c\min(\rho_a,\epsilon_a)m_i^a$
per rejection of grade $i$. The rounding error is $o(m_i^a)$.

Use separate fractions of the strain loss in Lemmas~\ref{en:ball}
and~\ref{en:pin}, including the mean penalty in the latter.
The affine map and translation bin are fixed throughout.
In particular we can take the supremum over trials at the
given pins, then integrate each additional pin once.

There are no unavailable inner addresses at the earlier levels.
Indeed the determining region of the present test has its full
buffer and no wall, and its thermal frame tolerance is stronger
than the earlier ones. The allocations of
Section~\ref{en:allocation} give at least
$d_a\mathcal M_a+c_0 L |J|$ in the negative logarithm, apart
from the common success expense. A trigger is required in the
shortened domain. Thus \eqref{en:framed} bounds the sum, giving
\[
     \log (Z_1^{\rm acc}/Z_0^G)
          \le (-.95d_a+C\epsilon_a+o(1)) m .
\]
Choose $C\epsilon_a<.02d_a$. This proves the asserted value
bound. Since the factor $G$ on the output is at most one, it
also proves \eqref{pass:single}. Equations \eqref{pass:small}
and \eqref{pass:term} and Lemma~\ref{diff:close} give the
next law and the required differentiability. The same comparison
holds in a complete determining chart at fixed local parameters.
It used only the prescribed outer data and an interior with
the local tests, and no estimate was conditioned on a typical
trace. The extensions at the boundary follow as in
Section~\ref{diff:sec}. This closes the induction.
\end{proof}

\subsection{The estimate with variable particle number}

At physical level $j$ use the dilation $a_j$ of
\eqref{ca:match} and the decision rule of Section~\ref{jo:sec}.
In each reading accept with probability $1-e^{-\rho_p m_j^p}$
times the Haar-averaged probability of at least one clear,
successful experiment at $T=\epsilon_p m_j^p$. Write
$r\asymp r_j^p$ for the radius parameter $s$ in that test.
Use $G=1$ in \eqref{pass:draw}. The new physical filling is regular,
with unsplit sphere contacts and every physical energy factor
meeting a free argument.

\begin{proposition}\label{cl:phys}
The shortened physical comparison in each reading satisfies
\[
                    Z_1^{\rm acc}\le
                          e^{-.90d_p m_j^p}Z_0 .
\]
At every $j$ the original free gas partition function in
boxes $\Omega$ of bounded shape satisfies
\begin{align}
 \limsup_{|\Omega|\to\infty}
   |\Omega|^{-1}\log Z_\Omega^{\rm fr}
 \le p_j+C_\nu L^{C_\nu}(R_j^p)^{-d+\nu}
       +C e^{-c m_j^p}+C e^{-c m_{h(j)}^a} .
 \label{cl:free}
\end{align}
\end{proposition}

\begin{proof}
At step $j$ we know the physical law and the regular
factors of grades $k<j$, an empty list at $j=0$. Apply
Proposition~\ref{cl:aux} with this list through time $H=h(j)$.
The physical factors of grade $j-1$, when present, activate
just at $H$. Section~\ref{ca:sec} now gives $a_j,p_j$ before
the physical pass of grade $j$ is defined. For an insertion
integrate the accepted old contents at fixed trace. In a free
box take the entire mass at time $j$.

\paragraph{The order of the choices.}
For a current acceptance fix the Haar element, sum over
one successful candidate and a bin, and drop the restrictions
on other candidates. Fix the physical graph, tags and geometric
pins. Use one realization for the graph count. The graph and
occupation flags determine the earlier classes. Use their
numerical rejections as justified in Section~\ref{jo:sec}.
Fix their readings and Haar elements and separate their floors.
By \eqref{pass:coin} and Section~\ref{en:allocation} the tags
contribute $.86 d_p\sum k m_i^p$ up to $o(1)D$ and the allowed box
boundary error. In a slot all earlier exceptional terms are
near surviving core triggers, well away from the outer cut.

Choose the reference and the earlier failure candidates of
Section~\ref{fr:subchoice} now, before splitting any edge or
fixing any additional pin. For a current success of positive
measure, the local realization in Proposition~\ref{jo:dom}
attains the observed bin with the original graph and geometric
pins. Thus the comparison complex exists for these data. On a
complete torus use the affine choice of Section~\ref{ab:sec}.
Retain just the failure factor for the chosen candidate in
each earlier observation, using \eqref{ca:drift} for the
change of dilation.

\paragraph{One integral with all observations.}
Apply \eqref{jo:joint} at the original coordinates and
integrate, retaining the restrictions $\mathcal N$. The
initial measure includes every chart test, contact and regular
physical weight, with \eqref{pass:edge} and the presence
choices for the physical factors. The single global calculation
through $H$ costs $o(1)$ in the logarithm per observation.
All possible activations have now occurred. Remove the
surviving temporary walls in decreasing order of activation,
preserving $\mathcal N$ and the observations as in
Section~\ref{jo:sec}. In a slot use Lemma~\ref{jo:exteriorlemma}
to remove only inner indices and work at almost every common
exterior $e$ with ideal integral $I_0(e)$.

Specify the inner auxiliary marks, or all auxiliary marks
in a free box. Split each observed earlier physical failure
between a surviving obstruction at the observation time and a
clear numerical failure. Record the latter as in
Proposition~\ref{ax:witness}. For the auxiliary rejections keep
those of Section~\ref{en:components}. Outside the unavailable
sets, the local mask has full weight. In its anchor coordinates
use the candidate $S=s_jI$, $\Omega=0$ rounded as in
Section~\ref{diff:sec}. It is fully admitted since $s_j\to1$
uniformly. Split these rejections into floors and failures
and make the records as in Proposition~\ref{cl:aux}. On a clear
auxiliary band of radius $b$, the local affine map differs
in thermal gradient from $a_jQ_v$ by at most $Cb^{-100}$.
Thus \eqref{fr:tests} applies with an additional $Cb^{d-200}$
per band, using
\eqref{fr:gauge} and the disjointness of enlarged bands.
Absorb this error in the bound for the corresponding failure.

Fix the additional pins and bound the remaining nonregular
weights as in Proposition~\ref{cl:aux}, keeping the restrictions
of the marks. All these operations precede normalization of the
part to a trial law. In a free box use \eqref{ab:phys} directly.
For an insertion perform the following exchange first.

\paragraph{The exchange for a physical slot.}
Keep the current sample restrictions with the observed bin
and choose successful radii for the windows. The extra log
count is $O(\log^2(2+r))$. All earlier physical test regions
are well inside every inner window by the frame separation.
Any earlier auxiliary test used on the inner graph has a
trigger there, at distance $O(R_{H-1}^a)$ from that test.
Its occupied site at the corresponding prefix is still occupied.
The clear observed band with its margins therefore puts this
test inside every inner window too. Exterior tests have already
been assigned to the common exterior.

Apply Proposition~\ref{ax:exchange} with $Z_{\rm id}=I_0(e)$
and the regular torus of gradient $a_jQ_0$ and the prescribed
translation bin. The common annuli carry precisely the regular
terms at auxiliary time $H$ with the same constant frame.
The torus may have periods $a_j Q_0 n\Lambda$ with integer $n$
a sufficiently large fixed multiple of the test size up to
rounding. Include the site constant $H_j$ on it. The old and
ideal interiors may have different numbers of particles.
They are exchanged whole in the first change of variables,
so their total dimension and the total site contribution
are unchanged. A part with positive mass implies $I_0(e)>0$.

The last assertion of Proposition~\ref{ab:master} permits
using $F_*$ in \eqref{ab:phys} for the comparison torus at
a cost $C_\nu L^{C_\nu}r^\nu=o(m_j^p)$ by \eqref{en:clock}.
Indeed use \eqref{vol:full} with the continuation of the
witness at the same geometric pins. It preserves the vacant
bands deep in the core by Section~\ref{en:components}. The
exterior mean differs from the affine placement by $O(r^{-40})$
in thermal units by Proposition~\ref{ax:exchange}, enough for
\eqref{fr:min}. Thus we can apply \eqref{ab:phys} to
$\mathcal J(\Pi)-F_*$ in \eqref{ax:final}, with total
exchange and reference error $C\epsilon_p m_j^p+o(m_j^p)$
by \eqref{ax:clocks}.

\paragraph{How the two sums are bounded.}
Allocate fixed positive fractions of the strain gain as follows.
\begin{enumerate}
\item As in Proposition~\ref{cl:aux}, use
\eqref{fr:tests}, the margin gains and the integration of the
additional pins. Include the errors of
Section~\ref{en:allocation}. Each retained auxiliary rejection
contributes $c\min(\epsilon_a,\rho_a)m_l^a$ after costs. With the tag
and replacement costs this leaves at least
$1.1d_a\mathcal M_a+c_0 L|J|$ for small enough $\lambda_a$.
The extra $C\Xi$ from using $E'$ is charged below.
\item An earlier physical floor gives $\rho_p m_i^p$.
On an observed clear band a failure gives
$c\epsilon_p m_i^p$ by Section~\ref{ax:testsec} and
\eqref{fr:tests}. Within each family the buffered tests are
disjoint. For both families together use the bounded
overlap version of the short margin estimate, with the exponent
$P_0$ chosen accordingly. On the obstructed alternative reserve
$.05d_a m_{h(i)}^a\ge .05 d_a\zeta m_i^p$ from the excess
auxiliary cost by the local mass estimate of
Section~\ref{en:components}. Its buffer has constant gauge and
no protection before the observation. Even when the same tag
obstructs several tests, these charges use disjoint portions
of its mass.
\item The total rounding expense satisfies
$\Xi\le C\xi\sum_{\rm observed}m_i^p$ over the earlier physical
tests. All losses $C\Xi$ are absorbed by the two observed
alternatives by taking $\xi$ small compared with
$\epsilon_p,d_a\zeta$. This leaves a fixed positive multiple
of $m_i^p$ per physical rejection, enough for
$2d_p\lambda_p m_i^p$ and the observation costs.
\end{enumerate}

We detail the order of the two sums because their wall
costs depend on the chosen frames. Fix the geometric pins
and physical branches. With the constants of \eqref{en:freea}
write
\[
 W=C|A_0|e^{-cL}+C\sum_{l<H}|A_l|e^{-c m_l^a}.
\]
The addresses, hence $W$, were fixed before the auxiliary
marks. At \emph{every} trial mean, \eqref{en:wallpay} gives
\[
 W\le o_t(1)(D+E')+o_t(1)\#\{\text{observations}\}.
\]
Here the walls near each protection start at its observation
time. In a slot there is no wall charge at the auxiliary
separating surface by Section~\ref{en:allocation}. Deduct
$W$ from the available strain and observation gains before
the supremum over trial means and the integration of the
additional pins. These deductions use only the unused
fractions of strain and observation gain and an $O(1)$ term,
since $E'=1+E+\Xi+G_{\rm tr}$. Thus the factor
remaining for the auxiliary sum, including the part reserved
for walls, is bounded by
\[
       e^{-W}\exp(-d_a\mathcal M_a-c_0 L|J|).
\]
Applying \eqref{en:freea} cancels $e^{-W}$ and leaves a log
cost at most $CD+Cn e^{-c m_H^a}+O(1)$, where $n\le Cr^d$
in a slot and $n\le C|\Omega|$ in a box. In the slot this
bound multiplies $I_0(e)$ and is uniform in $e$. Integrate
using \eqref{jo:bound} to recover the factor $Z_0$, including
the case $Z_0=0$.

Use \eqref{en:dyadic} for the error in \eqref{ab:phys}.
The top scale in the free box gives the first error term
in \eqref{cl:free}. At a fixed $t,j$ the boundary contributions
vanish after division by volume. In the frame
$r^d e^{-c m_H^a}=o(1)$ uniformly in $j$.
The $ct\delta D$ gain covers $CD$ and $1.1d_p m_0^p D$
since $m_0^p=t\delta^2$. Use \eqref{en:vacpay} for empty
bands. With $.86>1.1\cdot .70$ for tags and the factor two
reserved for rejections, we have $1.1d_p\mathcal M_p$ before
deducting the $o_t(1)\mathcal M_p$ dyadic cost. This leaves
at least $d_p\mathcal M_p$.
Apply \eqref{en:framed} and \eqref{en:freep}, including now
the integration of the geometric pins. Summing the net, bins
and successful radii costs $o(m_j^p)$ in the logarithm for a
frame. Its final bound is
\[
 Z_1^{\rm acc}\le Z_0
     \exp\{(-.95d_p+C\epsilon_p+o(1))m_j^p\}.
\]
There is no factor from the integration of the normalized
Haar measures. Take $C\epsilon_p<.02 d_p$. For the box we
obtain \eqref{cl:free}. This proves the two assertions and
\eqref{pass:single}, so Section~\ref{pass:sec} supplies the
physical list and law at the next level.
\end{proof}

\paragraph{The order of the constants.}
Choose the geometric ratios, grids, buffers and $C_*$ first.
For the insertion exchange fix $P_0$ large enough for the
joint margin count in Section~\ref{ax:testsec}, then the
taper exponent there. The rapid comparisons on regular laws
can use their own larger exponents. Fix small $d_a,d_p>0$
and take $\rho_a,\rho_p$ small enough for \eqref{pass:small}
and Lemma~\ref{diff:close}. Take $4.4d_a\zeta<.8d_p$,
then $\epsilon_a,\epsilon_p$ for the two success costs, then
$\xi$ for the rounding cost. The coefficients of the success
costs are independent of the block exponent and the ratio
between consecutive scales by Proposition~\ref{ax:exchange}.
The fractions of strain used for failures are fixed, so it
suffices to choose $0<\lambda_a,\lambda_p<1/10$ with
\[
  2d_a\lambda_a<c\min(\epsilon_a,\rho_a),\qquad
  2d_p\lambda_p<c\min(\epsilon_p,\rho_p,d_a\zeta)
\]
for a small fixed $c>0$. Now take
$1<\tau<1+\min(\lambda_a,\lambda_p)$, then $B$ large
for all the required containments and $\alpha=\log_B\tau<.005$.

For example take $N_0=10^4$,
$0<\eta<\min\{1/(48N_0),\alpha/100\}$ in \eqref{ax:clocks}
and $0<\nu<\min\{1/N_0,\alpha/4\}$ in \eqref{en:clock}.
In the positive mass comparison take
$0<\lambda_{\rm mass}<\nu/(8d)$ and
$0<\eta_{\rm mass}<\lambda_{\rm mass}/4$.
Section~\ref{de:sec} can use $\kappa=\alpha/2$. Fix the
finitely many decay powers and range moments, then take $A$
in $\delta=(\log t)^{-A}$ sufficiently large. The factor
$L^{C_\nu}$ in the dyadic error is harmless on the physical
sequence by \eqref{en:clock}. The auxiliary induction compares
with the finite reference integral itself by \eqref{ab:aux}.
Thus one lower bound on $t$ suffices for every stopping level.

\section{The ordered phase of the gas}\label{end:sec}

We now fix $t$ and let the volume grow. Our aim is to find a
Gibbs law in which the nearest center to the origin is typically
at distance $O(1/t)$ and the same is true at every site of a
single lattice. Write $\Gamma_Q$ for the resampling kernel
of Section~\ref{intro:sec} in a bounded Borel set $Q$,
and $\tau_y$ for translation by $y$.

By \eqref{ca:drift} there are limits $p_\infty$, $s_\infty$ and
$a_\infty=1+s_\infty/t$, with $s_\infty=1+o(1)$ as $t\to\infty$.
Set $a=a_\infty$, $\mathcal L=a\Lambda$, and let
$\mathcal L^*=\{G:G\cdot v\in 2\pi\mathbb Z\ \forall v\in\mathcal L\}$.
Use the Voronoi cell $D$ of zero in $\mathcal L$, assigning ties
by a translation-covariant ordering of the lattice, for example
lexicographic order in a basis. Write $T$ for a basis matrix
of $\Lambda$, and $G_i=2\pi(aT)^{-\mathsf T}e_i$.

\begin{theorem}\label{end:result}
There is a Gibbs law $\nu$ ergodic under $\mathcal L$, whose group
of translation symmetries is exactly $\mathcal L$. With
$\Delta_t=\exp(-c\sqrt{\log t})$ one has
\begin{align}
 h_G&=\mathbb E_\nu\int_D e^{\mathrm i G\cdot x}\,d\xi(x),
 & |h_G-1|&\le C|G|^2t^{-2}+\Delta_t
             \qquad (G\in\mathcal L^*),\label{end:fourier}\\
 \mathbb E_\nu|\xi(D)-1|&\le \Delta_t,
 & \nu\{\xi(B_{s/t}(0))=0\}&\le C e^{-cs}+\Delta_t
             \qquad (0<s\le t).\label{end:occupancy}
\end{align}
There is an extremal Gibbs law whose translation symmetries are
contained in $\mathcal L$. It has the same spatially averaged
Fourier coefficients $h_G$ in the sense of \eqref{end:empirical}.
Two translates of this extremal law are mutually singular whenever
the translation vectors differ by a vector outside $\mathcal L$.
The uniform translation average
of $\nu$ is a translation-ergodic Gibbs law with a finite group
of rotational symmetries.
\end{theorem}

We follow the periodic construction of \cite[Sections~1 and~27]{RD}.
The comparison has two tasks. We must retain the pressure of
the gas when we select a phase, and we must bound the number
of sites that lose their particle on undoing the replacements.
Both bounds will be used on the local observable in
\eqref{end:observable}.

\subsection{Naming the periodic chart}

For an integer $j\ge0$ take
\[
 \mathbb T_{\ell,j}=\mathbb R^d/(a_j\ell\Lambda),\qquad
 n=\ell^d,\qquad V=a_j^d n,
\]
where $\ell$ is an integer tending to infinity with $j$ fixed.
Let $Z^{\rm per}_{\ell,j}$ be the partition function of the
ordinary periodic gas and $P_{\ell,j}$ its law. Require $\ell$
large enough for the single searches through the finite list
of levels under consideration to lift as in Section~\ref{pass:sec}.
Perform the physical passes $0,\ldots,j-1$. Select the following
part of the resulting measure.
\begin{enumerate}
\item There are no surviving physical tags. Every particle is full
and the set of all particles admits a bijective numbering by
$\Lambda/\ell\Lambda$, respecting all ports and their transport,
with the recorded orientation of the standard embedding.
\item In this numbering the short physical lifts along a path with
      total material step $\ell w$, $w\in\Lambda$, have sum $a_j\ell w$
      in $\mathbb R^d$.
\end{enumerate}
The second condition is on closed paths. Equivalently, check it
on generators of the periods. Indeed a bounded relation among
the steps gives zero sum in the lifts, since its sum is a period
of bounded length. Use this for commuting pairs of basis steps
and a fixed expression of each port in basis steps. One can
take the minimal basis of Section~\ref{ax:sec}. These relations
reduce a path of total material step zero to the empty path.
The lift data here are cycle sums. Changing representatives
of individual points in the torus adds a vertex coboundary
to the integers used to express the short lifts. Conversely
two such arrays of integers with the same cycle sums differ
by a vertex coboundary, by integration along a spanning tree.
There is no additional restriction at a seam of the fundamental
parallelepiped.

There are exactly $n$ such numberings whenever there is one.
In fact, by the uniqueness in \eqref{lg:transport} a second
numbering differs from the first by a translation of the labels
and a single $U\in P$ propagated from one star. Comparison on the
periods gives $a_j\ell Uw=a_j\ell w$ for every $w\in\Lambda$.
Hence $U=I$. Any choice of the origin is allowed.

Before choosing a numbering, the unnormalized density on this
part in unordered thermal measure is
\[
 \mathbf1_{\{\text{legal packing with the specified graph and periods}\}}
 \exp\!\left(n\lambda^p_j-\sum_{i<j}\sum_v W_i^p[v]\right).
\]
Indeed the prefixes in \eqref{pass:prefix} use the present
positions and surviving marks. Every site is full, so these
prefixes have no trigger, all rejection factors equal one and
all exceptional terms vanish. There is no constraint on the
coordinates coming from an earlier filling.

Choose one numbering uniformly, using just the graph,
transported numberings and period data. On that fixed graph
use the identity frame in the chosen axes at every site.
Split every minimal edge as in \eqref{pass:edge} and every physical
factor as $e^{-W_i^p[v]}=1+U_i^p[v]$ as in
Section~\ref{pass:walls}. Perform auxiliary passes
$0,\ldots,h(j)-1$ and include the activations at time $h(j)$.
The list of physical indices, their patches, the label searches
and the rule assigning the frames
are fixed independently of the thermal displacements. The draws
use their specified weights in the present coordinates. In
particular there is no selection of a favorable frame by examining
a sampled field. Keep the numbering during every change. Each
such change is a displacement on the fixed labeled graph, with
lifts agreeing on the retained collar. It preserves all period
sums. Lemma~\ref{lg:motion} and the chart restrictions in the
kernel preserve the full graph and its numberings. Thus the
selection just made imposes no additional condition on the
history within this auxiliary calculation.

At the terminal time retain only the sector with no surviving
marks of any kind. Denote its unnormalized mass, including the
uniform naming, by $Z^{\rm h}_{\ell,j}$. This is part of an exact
joint law with original marginal $P_{\ell,j}$ after normalization
by $Z^{\rm per}_{\ell,j}$. Formally, outside the selected physical
part one may terminate the history and declare that it misses
this sector.

\subsection{The integral and the translation coordinate}

In a named chart the period condition gives unique coordinates
\begin{equation}\label{end:chart}
 X_v=\theta+a_jv+t^{-1}u_v \pmod{a_j\ell\Lambda},\qquad
 \theta\in\mathbb T_{\ell,j},\qquad \sum_{v\in\Lambda/\ell\Lambda}u_v=0 .
\end{equation}
Subtract the affine steps from the short lifts and integrate
the resulting exact differences, then subtract their mean from
the resulting displacement array. The common translation is
fixed modulo $a_j\ell\Lambda$. A change of origin to label $w$
replaces $\theta$ by $\theta+a_j w$ and $u_v$ by $u_{v+w}$.
In particular the phase modulo $a_j\Lambda$ is intrinsic.

Conversely the whole support of positive regular weight in
\eqref{end:chart} is included. On the periodic lift,
$|u_{v+b}-u_v|\le CL$ on every minimal step by the caps, so
\[
 |X_v-X_w-a_j(v-w)|\le CLt^{-1}|v-w|
\]
for the lifted array, by paths in the basis. This ensures
injectivity and excludes any change of the lists at the fixed
graph radius for large $t$. All listed fits have error
$O((1+L)/t)=o(\delta)$ about the identity, with the prescribed
orientation. Nonminimal distances stay above two by the lattice
gap, and the regular tangent constraints ensure the actual
exclusion at minimal distances. These statements on the lift
also handle pairs across the torus seams.

In \eqref{pass:prefix} every surviving prefix in this sector has
no trigger. All rejection factors are one and all exceptional
terms vanish. Absent physical indices in the auxiliary expansion
have weight one. In deriving the prefix formula at birth $i$,
the denominator $1+T_{i\sigma}$ of either tag probability
cancels the same factor in \eqref{pass:coin}. Hence each code
of order $k\ge2$ contributes the universal $e^{-2a_{ik}}$ to
the site weight, and only surviving tags would have separate
factors $T_{i\sigma}$. The sector permits earlier erased tags.
Thus we obtain the site constant $H_j$ and exactly the homogeneous
regular integral of Section~\ref{ca:sec} with auxiliary births
$l<h(j)$. For fixed $j$ each regular term has
bounded determining radius and is read on a lifted patch when
$\ell$ is large. Codes of higher order can wind around the
torus. The subtraction per site in \eqref{pass:coin} uses the
full list of codes even on failed searches. A certificate erased
inside an individual cut has to be contained there by connectedness
and the clear collar. Hence no winding certificate changes a
local regular integral.

Let $F_{\ell,j}$ denote the logarithm of this regular integral
in Euclidean measure on the zero-sum subspace. Its centering
source vanishes, since site translations preserve the law and
the sum of the displacements vanishes. The Jacobian in
\eqref{end:chart} is $n^{d/2}t^{-d(n-1)}$. Indeed the constant
mode is $\sqrt n\,\theta$ in orthonormal coordinates, and the
other $d(n-1)$ coordinates are scaled by $t^{-1}$. Taking lifts
only subdivides the domain into pieces with this same Jacobian.
To count names, fix an order on the labels and write $g(X)$
for a function of the named array, set to zero for incompatible
names. For product Lebesgue measure,
\[
 \frac{1}{n!\,n}\int\sum_{\sigma\in\mathfrak S_n}g(X_\sigma)\,dX
              =\frac1n\int g(X)\,dX .
\]
Precisely $n$ names in the sum on the left are compatible on
the selected part. This implements both unordering and the
uniform choice of the name.
With measure $t^d\,dX$ per site, the initial thermal adjustment
already included in $H_j$, this gives
\begin{equation}\label{end:mass}
 Z^{\rm h}_{\ell,j}
       =V n^{d/2-1}t^d \exp\{nH_j+F_{\ell,j}\}.
\end{equation}
In this sector $\theta$ is uniform and independent of $u$.

By \eqref{pm:bulk} and \eqref{ca:match},
$\lim_{\ell\to\infty}V^{-1}\log Z^{\rm h}_{\ell,j}=p_j$.
By shape independence in Section~\ref{fv:sec},
$V^{-1}\log Z^{\rm per}_{\ell,j}\to p(t)$ for each fixed $j$.
Since $Z^{\rm h}_{\ell,j}\le Z^{\rm per}_{\ell,j}$, applying
\eqref{cl:free} to the defining free cubes now gives
$p_j\le p(t)\le p_j+o_{j\to\infty}(1)$ at fixed $t$.
In particular $p(t)=p_\infty$. Choose a diagonal sequence
$\ell=\ell(j)$ tending to infinity, taking $\ell$ sufficiently
large at each fixed $j$ for both finite-volume pressures to be
within $1/(j+1)$ of their respective limits. Then
\begin{equation}\label{end:pressure}
 0\le \log\bigl(Z^{\rm per}_{\ell,j}/Z^{\rm h}_{\ell,j}\bigr)=o(V).
\end{equation}

\subsection{Edits, displacements and phase selection}

Denote the initial and terminal counting measures by $\xi$
and $\xi^{\rm h}$. At either type of pass, conditional on
the output before adding the new tags, the reverse law is
\eqref{pass:gas}. New tags and all future choices depend on
the past only through this output. Consequently the bound
\eqref{pass:prob} still holds on conditioning also on these
choices. Averaging out the output with these later data fixed
keeps the same uniform bound on the expected edit cost at
that pass. This applies successively, first undoing the auxiliary
passes and then the physical passes. The uniform naming, the
initial splits on the fixed graph and the terminal restriction
are included in this ordering.

There are at most $CV$ possible reverse slots at any one
level, by the bound on the number of readings per anchor and
hard separation. A physical replacement changes at most
$C(R_i^p)^d$ points, counting removals and additions, by the
size of the cut and hard separation on both sides. An auxiliary
replacement changes positions of at most $C(R_i^a)^d$ labels.
A zero-mean convention does not translate any retained point.
For example after a local change in the lifts at fixed $\theta$
let $\widehat u$ be the resulting array. Subtract
$\overline{\widehat u}$ from the array and add
$\overline{\widehat u}/t$ to $\theta$ in \eqref{end:chart}.
The actual positions are unchanged by this recentering.

For a signed measure write $|\cdot|$ for its variation measure,
so moving one point costs at most two. By conditional expectation,
the triangle inequality, \eqref{pass:prob} and \eqref{pass:sum},
on the terminal sector one has
\begin{align}
 \frac1n\mathbb E\left[
 |\xi-\xi^{\rm h}|(\mathbb T_{\ell,j})
 \ \middle|\ \text{terminal named state}\right]
 &\le C\sum_{\#\in\{a,p\}}\sum_{i\ge0}
                   (R_i^\#)^d e^{-c m_i^\#}
 \le e^{-c_1 L^{20}} .\label{end:budget}
\end{align}
Here $m_0^p=t\delta^2\gg L^{20}=m_0^a$.
Only physical replacements can change the total number of
particles. Thus for the expected absolute change in count per
site we may omit all auxiliary terms in \eqref{end:budget},
leaving the sharper bound $C e^{-c t\delta^2}$.

On this same sector the law of $u$ satisfies
\begin{equation}\label{end:field}
 \mathbb E u_v=0,\qquad
 \sup_v\mathbb E e^{c|u_v|}\le C .
\end{equation}
We check the hypotheses of Proposition~\ref{reg:main}.
The complete unpinned torus has identity transports,
$D_eu=u_{v+b}-u_v$, $B_eu=(b/2)\cdot D_eu$ and $S=M=0$.
Work off the constant modes. Lemma~\ref{lin:ell} gives
injectivity and \eqref{reg:metric}. The allowances $2s_j$ lie
in the local box by Section~\ref{ca:sec}. The scalar caps have
width $L$, fixed positive weights $1/|P|$ and offsets
$(Us_jb)_k$ of size less than $L/8$ for $U\in P$ and large $t$.
The domain contains zero in its interior and is bounded at
each fixed volume. For the smooth interactions use the
independent extensions of Section~\ref{diff:sec} supplied by
Proposition~\ref{cl:aux}, with zero relative frame arguments.
Both the number of variables of one term and the number of
occurrences of a given edge at birth $l$ are at most
$C(R_l^a)^C$. Thus the first coordinate derivatives and
the absolute row sums of the Hessian of the total weak
interaction are bounded by
\[
 C\sum_{l<h(j)}(R_l^a)^C e^{-c m_l^a}
       \le C'e^{-c' L^{20}}=o(L^{-7})
\]
by \eqref{pass:sum}, uniformly in $j$. The untilted law is
centered by site translation invariance and the zero-sum
constraint.

Proposition~\ref{reg:main} now bounds the Poincar\'e constant in
the coordinates $Bu$. Each scalar site coordinate $X$ has squared
dual norm at most $Cn^{-1}\sum_{\theta\ne0}|\theta|^{-2}\le C'$
by \eqref{lin:site}. As in \cite{RD}, apply Poincar\'e to
$\exp(\lambda X/2)$. For $M(\lambda)=\mathbb E e^{\lambda X}$,
\[
    (1-C\lambda^2)M(\lambda)\le M(\lambda/2)^2 .
\]
Iteration for either sign of small $\lambda$ gives
$\log M(\lambda)\le C'\lambda^2\sum_{k\ge0}2^{-k}$, since
$2^k\log M(2^{-k}\lambda)\to\lambda\mathbb E X=0$.
H\"older's inequality over the $d$ coordinates gives \eqref{end:field}.

\subsection{Selecting a phase by a local observable}

Choose $\gamma>0$ smaller than the exponent in \eqref{end:field}.
Put $M_t=\exp(c_1 L^{20}/2)$ with $c_1$ as in \eqref{end:budget}, and set
\begin{equation}\label{end:observable}
 W_t(X)=\min\{M_t,\exp(\gamma t\,\mathrm{dist}(0,X))\}.
\end{equation}
Use $W_t(\varnothing)=M_t$. This continuous function depends
only on the configuration within radius
$b_t=(\log M_t)/(\gamma t)=o(1)$. The truncation has a
specific purpose. Losing a particle in the reverse procedure
costs at most $M_t$, whereas the probability of such a loss
averaged over the lattice is at most $M_t^{-2}$.

Condition the joint law on the terminal sector and
$\theta\in B_{1/t}(0)$ on the full torus. Denote the combined
event by $B_{\ell,j}$. The extra condition has probability
$|B_{1/t}|/V$ in this sector and leaves $u$ unchanged.
Translate the original packing by $-a_j v$ for an independent
uniform label $v$. Denote its law by $\nu_{\ell,j}$, using the
periodic lift for local observations. This law is invariant under
$a_j\Lambda$. Translation invariance of $P_{\ell,j}$ and
\eqref{end:pressure} give
\begin{equation}\label{end:phase}
 \nu_{\ell,j}\le \Pr(B_{\ell,j})^{-1}P_{\ell,j},\qquad
 \log\Pr(B_{\ell,j})^{-1}
   =\log\bigl(Z^{\rm per}_{\ell,j}/Z^{\rm h}_{\ell,j}\bigr)
       +\log(V/|B_{1/t}|)=o(V).
\end{equation}
If the terminal particle at label $v$ belongs to the original
packing, its translated position gives
$W_t\le\exp(\gamma(1+|u_v|))$. Otherwise use $W_t\le M_t$.
The terminal labels name distinct particles, so the number
of exceptions is bounded by the variation in \eqref{end:budget}.
Averaging and applying \eqref{end:field} gives
\begin{equation}\label{end:cost}
                  \nu_{\ell,j} W_t\le C+M_t^{-1}.
\end{equation}
In particular, under the original gas, the event that the spatial
average of $W_t$ over $a_j\Lambda$ is at most $2(C+1)$ has
probability at least $\Pr(B_{\ell,j})/2$, by Markov's inequality
and \eqref{end:phase}.

\subsection{The Gibbs equations in the limit}

The space of packings is compact metrizable in the vague topology.
Indeed separation bounds all local counts and is preserved under
local limits. Along a subsequence the lifted laws converge to a
law $\nu_0$. It is invariant under $a\Lambda$ since $a_j\to a$,
and $\nu_0 W_t\le C+1$ by continuity.

We verify that $\nu_0$ is Gibbs. Fix a cube $Q$ and a continuous
local function $f$ with $|f|\le1$. It suffices here to use real
functions. On the torus take $q\ge c_{Q,f}V$ translates by
$a_j\Lambda$ of a fixed box containing $Q$, its two-neighborhood
and the support of $f$, separated also across the seams.
Such a family follows by greedy selection since each chosen
translate excludes a bounded number of other labels.
Under $P_{\ell,j}$, given the exterior of the union of these
copies of $Q$, the fillings are independent. Each corresponding
translate $Y_i$ of $f-\Gamma_Q f$ is conditionally centered
with range of length at most two. The local kernels agree with
the Euclidean kernels on the lifted tests for large $\ell$.
Hoeffding's lemma \cite[Section~4]{Hoeffding} bounds its
conditional log moment generating function at $s$ by $s^2/2$. Independence,
Jensen's inequality, lattice invariance and \eqref{end:phase}
now imply
\[
 s q\,\nu_{\ell,j}(f-\Gamma_Q f)
 \le \log\mathbb E_{\nu_{\ell,j}}\exp\Big(s\sum_{i=1}^qY_i\Big)
 \le \tfrac12 q s^2 + o(V).
\]
Taking first the volume limit and then $s\to0$ from both signs
gives $\nu_{\ell,j}(f-\Gamma_Q f)\to0$.

Choose increasing cubes exhausting space whose boundaries
contain no centers $\nu_0$-almost surely. The local count bound
leaves at most countably many excluded radii. At each packing
with no center on $\partial Q$, $\Gamma_Q f$ is continuous.
Indeed one can track the finitely many relevant exterior
points in a slightly larger compact set, taking its boundary
away from the packing. Contact equalities have zero Lebesgue
measure in the integration variables, there is a fixed count
bound, and the empty filling gives denominator at least one.
Dominated convergence applies. Passing to the limit proves
$\nu_0\Gamma_Q=\nu_0$ for this exhaustion because continuous
local functions determine the law. The identity
$\Gamma_Q\Gamma_{Q'}=\Gamma_Q$ for bounded Borel $Q'\subset Q$
follows by splitting the integration variables into the two
regions and canceling their permutation factors. This gives
all Gibbs equations. The same continuity argument proves
that the set of Gibbs laws at fixed $t$ is weakly closed.

\subsection{Choosing a lattice-ergodic phase}

The $\mathcal L$-invariant Gibbs laws form a nonempty compact
convex set. Choose an extreme point $\nu_*$ minimizing the
continuous affine functional $\nu\mapsto\nu W_t$. Such a point
exists by the Krein--Milman theorem applied to the minimizing
face \cite{Phelps}. It is ergodic under $\mathcal L$. Indeed,
as in \cite[Chapter~14]{Georgii}, the indicator of an invariant
event is measurable modulo null sets outside each bounded $Q$.
Approximate it in $L^1(\nu_*)$ by local functions, then translate
each approximation by a lattice vector far enough to avoid $Q$.
Invariance preserves the error. Conditioning on the event or its
complement thus preserves every Gibbs equation, contrary to
extremality if both probabilities are positive.

Let $A$ be the event that there is a point $Y$ in $B_{b_t}(0)$.
The covering radius of $\Lambda$ is strictly below two by
Lemma~\ref{star:gen}. Hence for large $t$ the cell $D$ contains
$B_{2b_t}(0)$ and lies in $B_{2-2b_t}(0)$. On $A$ there is
exactly one point in $D$, by the hard core. By \eqref{end:cost}
and minimality,
\[
 \nu_*(A^c)\le (C+1)/M_t,\qquad
 \mathbb E_{\nu_*}[\mathbf1_A e^{\gamma t|Y|}]\le C+1 .
\]
Set $y=\mathbb E_{\nu_*}[Y\mid A]$, so $|y|\le C/t$, and
translate the law by $-y$ to get $\nu$. On $A$, $Y-y$ remains
the only center in $D$. Outside $A$ the count in $D$ is bounded
by a geometric constant. This proves \eqref{end:occupancy} by
Markov's inequality, decreasing the constant in $\Delta_t$.
For the Fourier estimate, use $|e^{\mathrm i u}-1-\mathrm i u|
\le u^2/2$. The conditional mean of $Y-y$ on $A$ is zero. Hence
\[
 |h_G-1|\le \tfrac12|G|^2\mathbb E_{\nu_*}
        [\mathbf1_A|Y-y|^2]+C\nu_*(A^c)
      \le C'|G|^2t^{-2}+C'/M_t .
\]
Since $L^{20}=\sqrt{\log t}$ this gives \eqref{end:fourier}.

In particular every $h_{G_i}$ is nonzero for large $t$.
Integration of a lattice-periodic function against the periodic
intensity gives the same value on any fundamental cell, by
partitioning into translates of subsets of $D$. Hence a period
$y$ of the intensity must satisfy
$e^{\mathrm iG_i\cdot y}h_{G_i}=h_{G_i}$ for all $i$.
It follows that $y\in\mathcal L$. Conversely every element
of $\mathcal L$ preserves the whole law. Both the law and
its intensity have period group exactly $\mathcal L$.
Taking $D_a$ of Section~\ref{intro:sec} in the same integral
and using $t^{-2}=o(\Delta_t)$ proves \eqref{intro:fourier}.

\subsection{Extremal Gibbs laws}

We distinguish extremality among all Gibbs laws from ergodicity
under the lattice. Put $I_m=\{-m,\ldots,m\}^d$ and
$C_m=\bigcup_{k\in I_m}(D+aTk)$. For $\nu$-almost every configuration
and all $G\in\mathcal L^*$,
\begin{equation}\label{end:empirical}
       \lim_{m\to\infty}\frac1{|I_m|}
           \int_{C_m}e^{\mathrm iG\cdot x}\,d\xi(x)=h_G .
\end{equation}
This is the pointwise ergodic theorem \cite{Lindenstrauss} for
the lattice action applied to each of the countably many bounded
cell observables. The sets $I_m$ form a tempered F\o lner sequence,
since $\bigcup_{k<m}(I_m-I_k)\subset I_{2m}$.

Apply Choquet's theorem \cite{Phelps} to the compact metrizable
convex set of \emph{all} Gibbs laws, viewed in the dual of the
continuous functions on packings with its weak-star topology.
It represents $\nu$ as a mixture of extremal Gibbs laws. The
barycenter identity extends from continuous to bounded Borel
functions by a monotone class argument. Thus almost every
component gives probability one to \eqref{end:empirical}.
Fix such a component $\rho$.
Translating a configuration by a fixed $y$ multiplies
the limits in \eqref{end:empirical} by $e^{\mathrm iG\cdot y}$.
Indeed $C_m$ differs from a basis parallelepiped of side
$2m+1$ in lattice units only in a strip of bounded width,
and at most $O_y(m^{d-1})$ points lie in the changed boundary
strip. Since $h_{G_i}\ne0$, two translates of $\rho$ by
vectors differing outside $\mathcal L$ are mutually singular.
In particular every period of $\rho$ belongs to $\mathcal L$.
This argument does not assert invariance of $\rho$ under
all of $\mathcal L$.

\subsection{Translation averaging and rotations}

The probability law
$\bar\nu=a^{-d}\int_D(\tau_y)_*\nu\,dy$
is translation invariant and Gibbs. It is ergodic under all
translations. Indeed, for an invariant event modulo $\bar\nu$,
its indicator on $\tau_y\xi$ is lattice invariant modulo $\nu$
for almost every $y$, by countability of the lattice. Thus its
probability under $(\tau_y)_*\nu$ is zero or one for almost
every $y$. The resulting function of $y$ on the cell torus is
invariant almost everywhere under each translation. Integration
over translations makes it constant almost everywhere.
By \eqref{fv:rho}, the spatial density $a^{-d}h_0$ of the
ordered phase is $1-d/t+o(t^{-1})$.

For the Euclidean ball $B_R$ centered at zero and any
$G\in\mathcal L^*$, one also has, $\nu$-almost surely,
\[
 \lim_{R\to\infty}|B_R|^{-1}
   \int_{B_R} e^{\mathrm iG\cdot x}\,d(\tau_y\xi)(x)
       =a^{-d}e^{\mathrm iG\cdot y}h_G
               \qquad(y\in D).
\]
Indeed the sets of indices $k$ with $aTk\in B_R$ have size
$a^{-d}|B_R|+O(R^{d-1})$, by the bounded cell diameter. For integer $R$ these sets
form another tempered F\o lner sequence. Their differences with
all earlier sets lie in the corresponding ball of radius $2R$,
and a fixed translation affects only a boundary layer. Apply
\cite{Lindenstrauss} again. Boundary cells, translation by $y$
and rounding $R$ together affect at most $O(R^{d-1})$ points,
uniformly for $y\in D$. Bounded convergence gives
\begin{equation}\label{end:bragg}
 \lim_{R\to\infty}|B_R|^{-2}\mathbb E_{\bar\nu}
 \left|\int_{B_R}e^{\mathrm iG\cdot x}\,d\xi(x)\right|^2
                 = a^{-2d}|h_G|^2.
\end{equation}

To see the restriction on rotations, smooth the counting measure
with a radial probability bump supported in a sufficiently small
ball that its Fourier transform is nonzero at every $G_i$.
The resulting function is uniformly bounded by separation.
Its normalized Fourier integrals over $B_R$ equal the original
ones times this Fourier transform, up to $O(R^{-1})$ by the
boundary count. Thus on the orbit of each $G_i$ under the
orthogonal symmetries of $\bar\nu$ the smoothed integrals have
a common positive lower bound in limiting mean square. Any
fixed finite family of distinct frequencies gives asymptotically
orthonormal exponentials in normalized Lebesgue measure on
$B_R$, by scaling the ball. Hence the sum of their squared
Fourier integrals against the smoothed function is at most
$1+o(1)$ times its squared supremum norm, by the Gram matrix
bound. Taking expectations and limits bounds the cardinality
of every finite subset of each orbit by a fixed constant.
All the orbits of the basis vectors $G_i$ are finite and
their images determine the orthogonal map. The symmetry group
is finite. Rotating $\bar\nu$ gives uncountably many distinct
translation-ergodic Gibbs laws at the same activity.
This proves Theorems~\ref{end:result} and~\ref{intro:main}.
\hfill$\square$

\section{Prescribing the density}\label{de:sec}

For the gas in this paper, density means number per unit volume.
The corresponding fraction of volume occupied is $\pi^{12}/12!$
times that number. In particular the maximum number density is
one. We show that the activities in Theorem~\ref{intro:main}
realize an entire interval of densities.

\begin{theorem}\label{de:thm}
The pressure $p$ is continuously differentiable and satisfies
$c/t^2\le p''(t)\le C/t^2$ in distributions for all sufficiently
large $t$. At each such $t$, under any Gibbs law the number
of points per unit volume in growing cubes centered at the
origin tends almost surely to $p'(t)$. For
each $\rho<1$ sufficiently close to one, there is a lattice
ergodic Gibbs law of density $\rho$ as in
Theorem~\ref{intro:main}, with
\[
                 a=1+(1-\rho)/d+o(1-\rho).
\]
\end{theorem}

It is important here to control errors smaller than the
change in activity. The asymptotic formula of
Section~\ref{fv:sec} alone would allow small jumps of the
density at arbitrarily large activities. We give a separate
argument based on finite truncations of the two procedures.

Fix the central value $t$. Keep the thermal coordinates,
the radii, the costs, the reference numbers $a_{ik}$ for tags,
and the tests fixed at this value. In particular, the affine
dilation used in a physical \emph{test} of grade $i$ stays
$a_i$ even if the initial log activity is changed to $t+u$.
Change the initial physical site constant to $t+u-d\log t$.
Recompute each integral, regular resampling law, and tag
probability in the indicated order with these weights.
The conditional auxiliary experiments used for a physical
decision are recomputed as well, with the same deterministic
criteria for success. This last convention keeps the exact
probability law in Section~\ref{jo:sec}. Write $H_i(u)=H_i+u$,
$f_i(s,u)$, $p_i(s,u)$, $s_i(u)$, $p_i(u)$ for the corresponding
quantities of Section~\ref{ca:sec}. The value $s_i(u)$ is used
in the comparison, leaving $s_i(0)$ in the test.

\subsection{Variation of the weights}

We first record bounds valid through any finite number of
steps on an interval of $u$ on which the preceding single
insertion estimates hold. They also apply if the interval
shrinks with the number of steps. We take $|u|\le1$,
$t$ sufficiently large. On the compatible configurations of
a regular patch the auxiliary singleton interaction of grade
$l$ satisfies
\begin{equation}\label{de:du}
 \left|\partial_u W_l^a\right|+
 \left|\partial_u^2 W_l^a\right|\le C e^{-c m_l^a}.
\end{equation}
Here the derivative fixes the physical positions, frame
parameters and recorded data. There is no assertion about
the derivative of the choice of a reference map.
Uniformity here refers to all physical lists produced by the
preceding construction with tests fixed. The value bound in
Proposition~\ref{cl:aux} alone would allow arbitrarily rapid
variation with $u$.

One can compute the coefficients in the following order.
At integer $l$ first compute the auxiliary coefficients of
grade $l$ using physical births with $h(k)<l$. When $l=h(i)$
compute also the physical coefficients of grade $i$, using the
auxiliary experiment through time $l$ (births $<l$). For
coefficients needed with a shorter list, omit unavailable
births. A later physical birth still dormant at an earlier grade
cannot contribute an erased presence. On a fixed carrier the
flags of any such indices are fixed, their weights cancel for
the retained indices and their absence has weight one.
Thus no future numerical coefficient is used. This is the
same cancellation as for \eqref{ca:drift}. A proposed old
interior and all the deterministic choices and support
indicators in its test range over spaces independent of $u$.
For all $u$ use the explicit summands of \eqref{pass:gas}
with value zero at a zero normalizer and numerical rejection
weights as in Section~\ref{jo:sec}. At fixed data the supports
are then independent of $u$ by induction. The regular exponential
factors are positive, and a physical presence weight $e^{A_v}-1$
is positive exactly when the nonnegative integrand for $A_v$
is positive on a set of positive measure. Ordinary tag outcomes
are positive even on invalid codes. A zero normalizer remains
zero. This induction is pointwise before disintegration, so
it requires no intersection over uncountably many sets of
full measure. In an acceptance
experiment retain the entire random outcome before applying
the indicator of success or failure.

For a positive factor $b$ let
\[
 \mathcal D b=|\partial_u\log b|+
                       |\partial_u^2\log b|^{1/2}.
\]
The bound on a product or quotient is the sum of the bounds.
An integral or sum of positive functions with $\mathcal D\le M$
has $\mathcal D\le 3M$ wherever positive. Indeed the first
derivative of its logarithm averages the first derivatives of
the logarithms, and the second adds their variance to the
corresponding average. The uniform bound justifies the
differentiations by domination in a neighborhood of each
parameter. Apply this observation to each positive integral
before any subtractions. A zero factor with fixed support
can be ignored.

We give the bookkeeping for the bounds. Let a stage mean one
auxiliary or physical grade in the order just given. Use
\[
                  M_l=\exp\{C_0(1+\log t+l)^2\}
\]
as an upper bound after the stages at $l$, increasing the
constant $C_0$ as necessary. No auxiliary coefficient depends
on $u$ before an eligible physical birth. At the stages with
dependence on $u$, $l\ge h(0)$, and
\[
 (1+\log t+l)^2=o(m_l^a),\qquad
 m_i^p\asymp m_l^a\quad\text{when }l=h(i).
\]
The first estimate follows from $m_{h(0)}^a\asymp t\delta^2$
and geometric growth thereafter.

For a coefficient $A(I)$ of order $k=|I|$ in
\eqref{pass:gas} the inductive bound is
$\mathcal D A(I)\le kM_l$. Use the same bound on the local
singleton formula. For regular factors on the actual carrier
and occupied physical terms $U_i^p$, the bound is $C M_l$.
For ordinary tag factors of order $q\ge2$, their two coin
probabilities and their positive weight $T$, we have the
stronger bound
\begin{equation}\label{de:tag}
             \mathcal D\le C q M_l e^{-c q m}.
\end{equation}
Here $m$ is the price of the grade generating the tag.
Indeed each code contribution is one signed product divided
by its order, with a finite average over readings allowed.
The bounds on its first two derivatives are
$C(qM_l)^a e^{-.89\gamma q m}$, $a=1,2$, by
\eqref{pass:small}. The lower bound in \eqref{pass:coin}
gives \eqref{de:tag} with a smaller $c$. For
$U=e^{A_v}-1$ use that $(e^x-1)/x$ is positive smooth near
zero. Terms in a density of the form
$\exp(-\sum W+E)$ use just $\exp(\sum A_v)$.
Thus no extension off compatible data is needed in these
bounds. Before a degree-one coefficient has been separated
from its exceptional summand use the actual singleton.
An ideal resampling on a clear patch uses the unobstructed
singleton or the corresponding compatible regular weight.

Here are details that verify the growth bound for $A(I)$.
All factors of polynomial size in $t,R_l^a$, and in $R_i^p$
when $h(i)=l$, are bounded by $\exp(C(1+\log t+l))$.
The following counts cost only such factors.
\begin{enumerate}
\item In one shortened chart there are at most $C R^d$ sites,
by separation also for the possible old physical fillings.
There are at most $C(1+l)$ earlier grades per root, counting
both lists. All ordinary tag contributions at a single root
can be summed in the derivative bound even if the old
integral permits arbitrarily many of them. Use
\eqref{de:tag}, the code count and \eqref{pass:sum}. The
contribution from an unchanged retained factor cancels.
An index selected from the physical list uses the bound for
$U$, and an absent index has weight one. The derivative
of the original log activity is one.
\item On a local auxiliary trajectory the derivative bound
for one regular resampling density uses the sum over its
patch and the same bound for its normalizer. The auxiliary
numerical criteria are fixed. The initial physical coins
use $U/(1+U)$ and $1/(1+U)$. For the other coins apply
\eqref{de:tag}. By the deterministic query regions in
Section~\ref{jo:sec} there are at most polynomially many
sites and levels in this trajectory. The bound applies
to its joint density, including all decisions. Integration
with either indicator bounds the probability of either
outcome, however small. The number of candidates per test
is polynomial as well, by the angular mesh in that section.
We can therefore use the complete set of candidate trials
and average over the Haar variable to bound a physical
acceptance or rejection. This avoids dividing an absolute
error by a possibly very small rejection probability.
\item For $k$ slots use at most $k$ such counts up to fixed
factors, including the $O(k)$ uncanceled classes of
\eqref{pass:ratio}. All other old factors and normalizers
are products or positive integrals with these same counts,
by \eqref{pass:compare}. The bound applies before the
integration over the old interiors, marks and readings,
with the same bound for every choice of those variables.
\end{enumerate}
Thus each stage multiplies the preceding maximum bound,
after factoring out $k$, by at most $\exp(C(1+\log t+l))$.
There are at most two stages at an integer $l$. This proves
the stated bound with $C_0$ large. Combining the singleton
bound with \eqref{pass:small} proves \eqref{de:du}.

We will also use the bounds
\begin{equation}\label{de:mixed}
 \|D_z\partial_u W_l^a\|\le C e^{-c m_l^a},
\end{equation}
where $z$ denotes the independent thermal arguments on the
regular chart. To verify them, adjoin $u$ to the parameters
in Section~\ref{diff:sec}. We detail the one alteration to
that proof. Use the uniform upper bound $e^{-.85d_pm_k^p}$
for each selected physical factor of birth $k$ in the fixed
integration measure, and put the ratio of its weight to
that bound in the integrand. On its positive set the ratio has
logarithmic $u$ derivatives of orders one and two bounded by
$CM_{h(k)}$ and $CM_{h(k)}^2$. It is fixed for the other
derivatives, by the protected patch and the choice of physical
coordinates in the proof of \eqref{diff:comp}. Its zero set is
fixed as well. There are at most $k' P$ selected factors in a
component of order $k'$ at grade $l$, in the notation of
\eqref{diff:power}. They all have $h(k)<l$. All auxiliary
masks, cuts and numerical gates at fixed data are independent
of $u$. The earlier regular terms, exceptional summands and
ordinary tag probabilities use the same inductive derivative
bounds, now including $u$. Thus \eqref{diff:comp} holds
through order two with the extra multiplier
$(1+M_l)^C$ if $l>h(0)$, and without any change for $l\le h(0)$.
Indeed the new product of ratios is in $[0,1]$ and the first
and second derivatives cost at most $C k'P M_l$ and
$C(k' P M_l)^2$ times that product, respectively. The logarithm
of the additional loss is $o(m_l^a)$. The denominator and
support arguments are unchanged, since only the previous
regular terms vary in the ideal weight. Lemma~\ref{diff:close}
therefore applies with the same exponents. The extension in
that section acts in the increment and frame variables alone.
The inward rays and reflection distances are independent of
$u$, so the boundary Taylor argument applies with this additional
coordinate as well. Thus \eqref{de:du} and \eqref{de:mixed}
hold on all the independent arguments of the extension, with
one-sided derivatives at endpoints of the parameter interval.

\subsection{Response of the homogeneous optimum}

The following estimates are uniform on the intervals of validity
of the insertion estimates through the grades needed for the
homogeneous integral. Put $\theta_t=C\exp(-c m_{h(0)}^a)$,
decreasing $c>0$ as needed. In finite volume on a complete
torus write $f$ for the homogeneous regular log integral per
site at grade $i$, with the site constant omitted and the
translation fixed by zero average. Then
\begin{equation}\label{de:hess}
 |f_u|+|f_{uu}|+|f_{su}|\le \theta_t,\qquad
                  -C\le f_{ss}\le-c<0 .
\end{equation}
The second assertion was proved in Section~\ref{ca:sec}.
For the first, only weak terms of grade $l>h(0)$ can depend
on $u$. Let $D$ now denote the field difference operator
and let $U$ be the sum of the $u$ derivatives of the weak
energies. With $N$ sites the incidence bounds, \eqref{de:du}
and \eqref{de:mixed} give
\[
 |U|+|\partial_uU|+|\partial_sU|\le N\theta_t,\qquad
 |\nabla_{D v}U|\le \sqrt N\theta_t .
\]
Indeed each derivative in $s$ acts on independent vector
offsets with bounded velocities and all fixed powers of
the ranges are summable by \eqref{pass:sum}. The centered
law has zero optimizing source. Its gradient Poincar\'e
bound implies $\operatorname{Var}U\le C N\theta_t^2$.
Differentiating the finite integral at fixed $s$ gives
$f_u=-\mathbb E U/N$ and
$f_{uu}=(\operatorname{Var}U-\mathbb E\partial_u U)/N$.
For the mixed estimate one can use the parameter response
in Proposition~\ref{reg:main}. The distance in the difference
metric of the laws at $s$ and $s'$ is at most
$C\sqrt N |s-s'|$, using the normalized velocities of
Section~\ref{ca:sec}. Coupling and applying the two derivative
bounds on $U$ gives the claimed Lipschitz estimate for $f_u$
in $s$. This does not differentiate the lower wall in the
activity parameter. All bounds pass to the infinite-volume
$f_i$ as bounds on first derivatives and their difference
quotients by the uniform Taylor estimate as in
Section~\ref{ca:sec}.

For $P(s,u)=(H_i+u+f_i(s,u))/a(s)^d$ the derivatives now
satisfy, in the same sense,
\[
 -C\le P_{ss}\le-c<0,\qquad |P_{uu}|\le C\theta_t,\qquad
 -C/t\le P_{su}\le-c/t .
\]
Indeed the last derivative has leading term
$-d(1+f_u)/(t a(s)^{d+1})$. The maximum stays in the
interior by the uniform comparison in Section~\ref{ca:sec}.
Subtracting the equations $P_s=0$ gives for $u>v$
\begin{equation}\label{de:shift}
 c(u-v)/t\le s_i(v)-s_i(u)\le C(u-v)/t.
\end{equation}
By taking first differences $p_i'(u)=P_u(s_i(u),u)$.
Apply the bounds on $P_{uu}$ and $P_{su}$ to these last
values at $u,v$. Since $\theta_t=o(t^{-2})$, this yields
\begin{equation}\label{de:slope}
 c(u-v)/t^2\le p_i'(u)-p_i'(v)\le C(u-v)/t^2 .
\end{equation}

\subsection{Length of the parameter interval}

Take
\[
 0<\nu<\kappa<\log_B\tau,\qquad
 b_j=(R_j^p)^{-(d-\kappa)/2}.
\]
Decrease $\nu$ to satisfy all previous choices. We claim that
the calculation up to physical time $j$ is valid on
$|u|\le b_j$, with the same constants up to fixed changes.
In particular
\begin{equation}\label{de:error}
 0\le p(t+u)-p_j(u)\le
 C_\nu L^{C_\nu}(R_j^p)^{-d+\nu}
             +C e^{-c m_j^p}+C e^{-c m_{h(j)}^a}.
\end{equation}

To see this, proceed by induction in physical time, starting
with the empty list. Assume the preceding physical estimates
on this whole interval. At $i\le j$, the auxiliary calculation
through time $h(i)$ is valid by Proposition~\ref{cl:aux}
for each such list. Apply the derivative argument just proved
to these earlier physical coefficients and the current auxiliary
calculation. Thus \eqref{de:shift} already holds at $i$ before
estimating the physical insertion of grade $i$. In particular,
for each $k\le i$,
\[
 \begin{split}
 |s_k(0)-s_i(u)|&\le C e^{-c m^a_{h(k)}}+C|u|/t,\\
 (r_k^p)^d |s_k(0)-s_i(u)|^2&=o(m_k^p).
 \end{split}
\]
For the second bound use \eqref{ca:drift} at zero and
\[
 (r_k^p)^d b_j^2/m_k^p
 \le C (R_0^p)^\kappa (B^\kappa/\tau)^k/m_0^p=o(1).
\]
Here take $\kappa$ small enough also for
$(R_0^p)^\kappa=o(m_0^p)$ exactly as in \eqref{en:clock}.
The estimates are uniform in $k,i,j$.

For an earlier failure the last two bounds are precisely
the changes allowed in \eqref{fr:tests}. For a current success
use the same candidate orientation, with dilation
$1+s_i(u)/t$ in the comparison torus and the prescribed
continuation. Recenter the winning sample relative to this
affine map and bin its new average. Changing the dilation
by $\Delta s/t$ changes the centered thermal field on a band
of size $r$ by at most $Cr|\Delta s|$ at a site and each
$r^{-1}\|P_l v\|_2$ by at most $Cr^{d/2}|\Delta s|$.
The former is $o(1)$ and the latter is $o(\sqrt{m_i^p})$
at the current scale. The scalar clearances refer to actual
differences, which did not change. Thus the exchange uses
the same success bounds with at most a fixed enlargement of
the test constants, included when choosing $\epsilon_p$.
The number of bins is unchanged up to a fixed factor. The
mesh and local experimental laws satisfy precisely the same
comparisons as before. In particular the change of dilation
in the comparison has no effect on the auxiliary edge split.

All remaining activity terms in Section~\ref{cl:sec} use the
recomputed $H_i(u)$ and $p_i(u)$ with the exact identity
\eqref{ca:match}. Hence the physical upper bound and the next
single insertion estimate follow by Proposition~\ref{cl:phys}
and its proof. This closes the induction. For the other
side of \eqref{de:error} take the completely regular sector
of \eqref{end:mass} with dilation $1+s_j(u)/t$. Its integral
is a lower bound at $t+u$ by the exact finite-volume identities.
This gives \eqref{de:error}.

\begin{proof}[Proof of Theorem~\ref{de:thm}]
At fixed large $t$, for any sufficiently small $w>0$ choose
$j$ by $b_{j+1}<w\le b_j$. Then the error in \eqref{de:error}
is $o(w^2)$ since $b_j/b_{j+1}$ is fixed and $\nu<\kappa$.
Use \eqref{de:slope} and integrate in $u$ to get
\begin{equation}\label{de:second}
 \frac{c}{t^2}\le
 \frac{p(t+w)+p(t-w)-2p(t)}{w^2}\le\frac{C}{t^2}.
\end{equation}
Both estimates hold for all sufficiently small $w$, with
a threshold allowed to depend on $t$. Convexity of $p$ and
the upper bound preclude a jump between its two one-sided
derivatives. A differentiable convex function has continuous
derivative. The lower bound excludes an affine interval,
so $p'$ is strictly increasing. For the distributional claim
apply the following argument to $p(x)+\tfrac c2\log x$
and $-p(x)-2C\log x$. Each function has strictly positive
symmetric second differences for all sufficiently small
steps at each interior point, by \eqref{de:second}. It is
convex, since otherwise its difference from some chord has
a positive interior maximum. This gives the assertion with
adjusted constants.

The pressure inequalities used to prove \eqref{fv:rho}
place the density of any stationary Gibbs law between the
one-sided derivatives. For a periodic law average its
translates over a period. Its spatial density is therefore
also $p'(t)$. This function tends to one from below by
\eqref{fv:rho}. It takes every value in a left neighborhood
of one. Apply Theorem~\ref{intro:main} at the corresponding
activity and eliminate $t$ by \eqref{fv:rho} to obtain the
stated formula for the period.

There is a sharper estimate for the mean number of particles
in a primitive cell. Apply \eqref{de:error} at $0$ and $b_j$
and take a difference quotient. By \eqref{de:slope},
\[
 p'(t)=\lim_{j\to\infty}p_j'(0)
      =\lim_{j\to\infty}\frac{1+\partial_u f_j(s_j,0)}{a_j^d}.
\]
At fixed $t$, replacing $p$ by $p_j$ in the quotient costs
$o(b_j)$, and replacing the new quotient by $p_j'(0)$ costs
$O(b_j/t^2)$.
Since $m_{h(0)}^a\ge\zeta t\delta^2$, \eqref{de:hess} gives
$|a^d p'(t)-1|\le C e^{-c t\delta^2}$. This controls the net
excess per cell. For the probability of an individual discrepancy
see \eqref{end:occupancy}.

Finally let $Q$ be a cube and $Q^-$ the concentric cube with
a layer of thickness two removed. Under any Gibbs law, for
fixed real $v$ and almost every exterior, the conditional
exponential moment of $\xi(Q)$ is at most
\[
       \mathbb E[e^{v\xi(Q)}\mid X_{Q^c}]
       \le Z_Q^{\rm fr}(t+v)/Z_{Q^-}^{\rm fr}(t).
\]
The numerator drops all exterior restrictions and the lower
bound on the denominator keeps the layer empty. The logarithm
of the ratio divided by $|Q|$ tends to $p(t+v)-p(t)$.
For any $\varepsilon>0$, taking small fixed $v$ of both
signs bounds the probability of
$|\xi(Q)/|Q|-p'(t)|>\varepsilon$ by $2e^{-c_\varepsilon |Q|}$
for all sufficiently large cubes. Sum over integer side
lengths and use monotonicity of counts for concentric cubes
of a fixed orientation. Take the countable intersection over
finite $1/n$-nets of orientations, $n=1,2,\ldots$. A cube
with arbitrary axes is between two concentric cubes with the
nearest net axes and sides multiplied by $1\pm C_d/n$.
Let the side grow and then let $n\to\infty$.
\end{proof}

\phantomsection
\end{document}